\documentclass[11pt]{article}
\usepackage[backend=biber,bibencoding=utf8,texencoding=ascii,style=alphabetic,sorting=nyt,maxbibnames=99,
  maxalphanames=4,minalphanames=3,doi=false,url=false,eprint=false,isbn=false]{biblatex}
\DeclareLabelalphaTemplate{%
  \labelelement{%
    \field[final]{shorthand}
    \field[strwidth=3,strside=left,ifnames=1]{labelname}
    \field[strwidth=1,strside=left]{labelname}}
  \labelelement{\field{year}}}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.02in,bottom=1.07in,left=1.16in,right=1.16in,
            headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,enumitem,array,booktabs,graphicx,placeins}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{143553}
\definecolor{accent}{HTML}{086C68}
\definecolor{rust}{HTML}{9B462B}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,colorlinks=true,linkcolor=ink,
            citecolor=accent,urlcolor=accent,pdfdisplaydoctitle=true]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}

\usepackage{fancyhdr}
\newcommand{\shorttitle}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{stepclaim}{Claim}[section]

\crefname{stepclaim}{Claim}{Claims}
\Crefname{stepclaim}{Claim}{Claims}

\theoremstyle{definition}

\theoremstyle{remark}

\crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\newcommand{\titlekeywords}[2]{%
  \par\medskip\noindent\textbf{Keywords:} #1\par
  \noindent\textbf{MSC 2020:} #2\par}

\newcommand{\statementspace}[1][2.7]{%
  \par
  \ifdim\pagegoal<\maxdimen
    \ifdim\pagetotal<\pagegoal
      \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip
        \newpage
      \fi
    \fi
  \fi}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sign}{sign}

\setlist[enumerate]{leftmargin=*}
\setlist[itemize]{leftmargin=*}
\setlist{topsep=4pt,partopsep=0pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\date{}
\author{}

\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip .7em%
  \begin{center}%
    {\LARGE\color{ink}\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\large\@date\par}\fi
  \end{center}\par\vskip .55em}
\newcommand{\articlecontents}{%
  \begingroup
    \setcounter{tocdepth}{1}%
    \small
    \renewcommand*\l@section[2]{%
      \@dottedtocline{1}{0em}{2em}{##1}{##2}}%
    \tableofcontents
  \endgroup}
\makeatother

\usepackage{flafter}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\renewcommand{\shorttitle}{Trimodular integer programming}
\hypersetup{pdftitle={A Strongly Polynomial Algorithm for Trimodular Integer
Programming}}
\title{A Strongly Polynomial Algorithm for\\Trimodular Integer Programming}
\author{%
  \begin{tabular}[t]{c}Jonathan Bodine\\ \normalsize\texttt{jonathan.m.bodine@berkeley.edu}\end{tabular}
  \qquad
  \begin{tabular}[t]{c}Phillip Kerger\\ \normalsize\texttt{kerger@berkeley.edu}\end{tabular}
  \\[0.8em]
  \normalsize Department of Industrial Engineering and Operations Research\\
  \normalsize University of California, Berkeley}
\hypersetup{pdfauthor={ Jonathan Bodine, Phillip Kerger}}
\begin{document}
\maketitle
\vspace{-.75em}
\begin{abstract}
It has long been conjectured that integer linear programs \(\max\{c^\top x : Ax \le b,\ x \in \mathbb Z^n\}\) can be solved in polynomial time whenever \(A\) and \(b\) are integral, \(c\) is rational, and all rank-order subdeterminants of \(A\) are bounded in absolute value by a fixed integer \(\Delta\). In the unimodular case (\(\Delta = 1\)), every vertex of the linear programming relaxation is integral. In 2017, Artmann, Weismantel, and Zenklusen gave a strongly polynomial algorithm for the bimodular case (\(\Delta = 2\)). In this paper, we give a deterministic strongly polynomial algorithm for the trimodular case (\(\Delta = 3\)).
\titlekeywords{integer programming, $\Delta$-modular matrices,
bounded subdeterminants, total unimodularity, strongly polynomial
algorithms}{90C10 (primary); 90C27, 68Q25 (secondary)}
\end{abstract}

\articlecontents
\clearpage
\section{Introduction}\label{sec:intro}

Consider the integer linear program
\begin{equation}\label{eq:ip}
  \max\{c^\top x : Ax \le b,\ x \in \Z^n\}
\end{equation}
with integral constraints $A \in \Z^{m \times n}$ and $b \in \Z^m$, and
rational objective $c \in \Q^n$. When $A$ has rank $s$, we call its $s \times s$
subdeterminants its \emph{rank-order minors} (or \emph{maximal minors} when
$A$ has full column rank), and we write $\Delta(A)$ as the largest
absolute value of a rank-order minor of $A$. 
When $\Delta(A) \le 1$, the unimodular case, Cramer's rule implies that every minimal face of the
LP relaxation
$\{x \in \R^n : Ax \le b\}$ contains an integer point, and so \eqref{eq:ip}
reduces to linear programming.

A longstanding open question asks whether \eqref{eq:ip} remains solvable in
polynomial time whenever $\Delta(A)$ is fixed \cite{Shevchenko}; 
Artmann, Weismantel, and Zenklusen~\cite{AWZ} settled the first case beyond
unimodularity by giving a strongly polynomial algorithm for the
\emph{bimodular} case $\Delta(A) \le 2$. In this paper we settle the
next case, $\Delta(A) \le 3$, which we call \emph{trimodular} integer
programming.

To see where the difficulty lies, let $v$ be an optimal vertex of the LP
relaxation of \eqref{eq:ip}. If $v$ is fractional, the least common denominator $p$ of its entries is $2$ or $3$, and divides the determinant of every row basis
of the submatrix $T$ of inequalities tight at $v$. Since $\Delta(A) \le 3$,
every nonzero maximal minor of $T$ has absolute value $p$. A matrix of full
column rank whose nonzero maximal minors all share the same absolute value
$\Delta$ is called \emph{strictly $\Delta$-modular}. Choosing a row basis $B$
of $T$ and changing variables to $z = Bx$ transforms $T$ into $TB^{-1}$,
which is \emph{totally unimodular} (TU), meaning that every minor (of any order) lies
in $\{0, 1, -1\}$. Indeed, completing any square submatrix of $TB^{-1}$ with
rows of $BB^{-1} = I_n$ expresses its determinant as the ratio of two maximal
minors of $T$. In the $z$-coordinates, integrality of $x = B^{-1}z$ amounts
to $z \in B\Z^n$, a single linear congruence modulo the prime $p$.

The obstacle in the general trimodular problem is restoring the inequalities
that are slack at $v$. Even in two variables, an integer optimum of the tight
system can violate a slack inequality. For example, consider
\begin{equation}\label{eq:example}
  \max\{x + y : 0 \le x,\ 3x \le 2,\ y \le 0,\ y - 2x \le -1,\ x,y \in \Z\}.
\end{equation}
Here $\Delta(A) = 3$ and the unique LP optimum is $v = (2/3, 0)$. The
inequalities tight at $v$ are $3x \le 2$ and $y \le 0$, whose unique integer
optimum is $(0, 0)$. That point violates $y - 2x \le -1$, which had slack
$1/3$ at $v$, and the true integer optimum of \eqref{eq:example} is $(0, -1)$.

The size of the slacks matters. For a polyhedron $P = \{x : Ax \le b\}$ and an
integer $t \ge 1$, the dilation $tP$ multiplies every slack at $v$ by $t$.
Our companion paper \cite[Theorem~1.8]{Companion} gives a deterministic
strongly polynomial algorithm for trimodular integer programming over $tP$ for
every integer $t \ge 2$, because slacks of size at least $2/3$ allow one to
choose an integer optimum of the tight system that automatically satisfies all
omitted inequalities. Example~\eqref{eq:example} illustrates the breakdown at
$t = 1$, the case left open in \cite[Section~1.3]{Companion}.

\subsection{Main results}\label{sub:contributions}

We resolve the trimodular case in full generality.

\statementspace[6]
\begin{theorem}[Trimodular integer programming]\label{thm:main}
Let $A \in \Z^{m \times n}$ have all rank-order minors of absolute value at
most $3$, and let $b \in \Z^m$ and $c \in \Q^n$. There is a deterministic
strongly polynomial algorithm for \eqref{eq:ip}. It reports infeasibility,
returns an optimal integer solution if the optimum is finite, or returns a
feasible integer point together with an integral direction $d \in \Z^n$
satisfying $Ad \le 0$ and $c^\top d > 0$ if the problem is unbounded.
\end{theorem}

The algorithm is uniform in $m$ and $n$ and operates in the arithmetic model
of \cite[Section~2.1 and Appendix~J]{Companion}: exact rational arithmetic,
comparisons, and integer division with remainder by a positive integer have
unit cost, while operations on indices and explicit bit strings are charged at
bit cost. The number of operations is bounded by a polynomial in $m$ and $n$,
and every intermediate number has binary encoding length polynomial in the
encoding length of the input. The degree of the polynomial running time
depends on an absolute constant that we do not evaluate explicitly; the
algorithm discovers a valid parameter ``on the fly'' by successive doubling and
verifies its output directly.

\paragraph{Comparison with prior work.}
N\"agele, Santiago, and Zenklusen \cite[Theorem~1]{NSZ} gave a randomized
strongly polynomial algorithm for deciding \emph{feasibility} of a TU system
with a single congruence modulo $3$, which by the basis change above decides
feasibility of strictly $3$-modular integer programs. Our companion paper
\cite[Theorems~1.1 and~1.4]{Companion} gives deterministic strongly polynomial
\emph{optimization} for TU systems with a constraint in any fixed finite
abelian group (building on our earlier paper on congruence-constrained
submodular minimization~\cite{CompanionSFM}), and consequently for strictly
$\Delta$-modular integer programs
for every fixed $\Delta$. In this paper we invoke that deterministic
optimization subroutine only for the cyclic groups $\Z/2\Z$ and $\Z/3\Z$.
Polynomial-time algorithms for general fixed $\Delta$ are also known under
structural assumptions on the constraint matrix, such as two nonzeros per row
(Fiorini, Joret, Weltge, and Yuditsky~\cite{FJWY}) or cographic/regular
matroid structure (Aprile et al.~\cite{Aprile}; \cite[Theorem~1.5]{Companion}).
\Cref{tab:prior} summarizes the deterministic strongly polynomial optimization
results in this line of work. Unlike \cite[Theorem~1.5]{Companion},
\cref{thm:main} imposes no condition on the row matroid of $A$, and the
determinant bound applies only to rank-order minors; for instance, the matrix
with rows $(1, N)$ and $(0, 3)$ is trimodular for every integer $N$.

\begin{table}[!tb]
\caption{Deterministic strongly polynomial optimization for \eqref{eq:ip},
suppressing optional group constraints. The middle column lists the allowed
absolute values of nonzero rank-order minors of $A$ (with full column rank
required in the first two rows).}
\label{tab:prior}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.405\linewidth}
                   >{\raggedright\arraybackslash}p{.155\linewidth}
                   >{\raggedright\arraybackslash}p{.365\linewidth}@{}}
\toprule
Result & Magnitudes & Further hypothesis\\
\midrule
Artmann, Weismantel, and Zenklusen~\cite{AWZ} & $1, 2$ & None\\
Companion paper \cite[Theorem~1.4]{Companion} & $\Delta$ & Fixed $\Delta$\\
Companion paper \cite[Theorem~1.5]{Companion} & $1, \dots, \Delta$ &
  Fixed $\Delta$ and regular row matroid after deleting rows of bounded rank\\
Companion paper \cite[Theorem~1.8]{Companion} & $1, 2, 3$ &
  $b = tb'$ for integral $b'$ and integer $t \ge 2$\\
\Cref{thm:main} & $1, 2, 3$ & None\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Enumeration on a modularly dependent row set.}
As a first step, we reduce \eqref{eq:ip} in strongly polynomial time to a
short-data problem inside a unit box
\[
  0 \le a + Qx \le \mathbf{1}, \qquad x \in \Z^d,
\]
where $Q$ still has full column rank and $\Delta(Q) \le 3$, and specified row
values may be fixed to $0$. At every integer point, each row value
$s_i(x) = a_i + Q_i x$ is a bit in $\{0, 1\}$.

Suppose $J$ is a set of linearly independent rows of $Q$ that are linearly
dependent modulo $p$, for $p \in \{2, 3\}$. Every row basis of $Q$ containing
$J$ has determinant divisible by $p$, and hence of absolute value $p$. Once we
fix the binary values of $s_i(x)$ for $i \in J$ in a way consistent with the
modular dependence, every vertex of the resulting LP face is integral, so we
can optimize over that face by linear programming.

A set $J$ can be arbitrarily large, so enumerating all binary patterns on $J$
is infeasible. Instead, given a fractional point $u$ of the LP relaxation
satisfying an objective threshold, we search for a modularly dependent set $J$
whose row values $s_i = s_i(u)$ are close to binary in total:
\begin{equation}\label{eq:distance}
  \sum_{i \in J} \min\{s_i, 1 - s_i\} \le K_*,
\end{equation}
where $K_*$ is an absolute integer constant. Rounding each $s_i$ ($i \in J$)
to its nearest bit and enumerating all bit patterns on $J$ that differ from
this rounded vector in at most $K_*$ coordinates requires only $O(|J|^{K_*})$
branches. If none of the resulting integral-vertex LPs produces a qualifying
integer point, then every qualifying integer point must differ from the
rounded vector in at least $K_* + 1$ entries of $J$. Because the $\ell_1$
distance to a fixed binary vector is an affine function on $[0, 1]^J$, this
gives a valid separating inequality violated at $u$ by at least $1$.

\paragraph{Two structural theorems.}
Finding the row set $J$ in \eqref{eq:distance} rests on two structural results
that are of independent interest.

The first result converts a fractional cover of charged circuits in a TU
kernel into an integral representative of the congruence with bounded weighted
$\ell_1$-norm. Recall that a \emph{circuit} of a rational linear subspace
$V \subseteq \R^N$ is a nonzero integral vector $q \in V \cap \Z^N$ whose
entries have greatest common divisor $1$ and whose support is
inclusion-minimal among nonzero vectors of $V$; both $q$ and $-q$ are
circuits. When $V$ is the kernel of a TU matrix, every circuit has entries in
$\{0, 1, -1\}$. Given a prime $p$ and an integral row $h \in \Z^{1 \times N}$,
we call a circuit $q$ \emph{charged} if $hq \not\equiv 0 \pmod p$, and
\emph{neutral} otherwise.

\statementspace[8]
\begin{theorem}[Representing a congruence on a TU kernel]\label{thm:rep}
Let $p \in \{2, 3\}$, let $V \subseteq \R^N$ be the kernel of a TU matrix,
and let $h \in \Z^{1 \times N}$ be an integral row satisfying $|hq| \le 3$ for
every circuit $q$ of $V$. Let $x \in V$ be a nonnegative vector. If a
nonnegative row $c \in \R_{\ge 0}^{1 \times N}$ satisfies $cq \ge 1$ for every
nonnegative charged circuit $q$ of $V$, then there exists an integral row
$a \in \Z^{1 \times N}$ such that
\[
  ay \equiv hy \pmod p \quad \text{for all } y \in V \cap \Z^N,
  \qquad \sum_{i=1}^N |a_i| x_i \le 1170\, cx.
\]
Given the TU matrix, $p$, $h$, and rational $x$ and $c$, such a row $a$ can
be computed in polynomial binary time.
\end{theorem}

Conversely, the entrywise absolute values of any integral representative $a$
pay at least $1$ on every nonnegative charged circuit, so \cref{thm:rep}
bounds the integrality gap between fractional covers and integral
representatives of the congruence, tested against any nonnegative vector in
$V$. In our algorithm, the entries of $x$ are the displacements of tight rows
at a fractional vertex; once \cref{thm:rep} returns a representative $a$ of
bounded cost, eliminating linear dependences yields a row set $J$ satisfying
\eqref{eq:distance}.

The second structural theorem supplies the low-cost fractional cover needed to
invoke \cref{thm:rep}. At a fractional vertex $v$ of denominator $3$ of the
unit box, complement the tight rows so they start at $0$ and the remaining
(loose) rows so they start at $1/3$. Passing to tight-basis displacement
coordinates $y = B(x - v)$ produces a TU matrix $D$ containing $I_n$ and a
loose matrix $F$ such that $3F$ is integral and every row of $3F$ reduces to
the same nonzero row $\gamma$ modulo $3$. Every vector $y$ in the pointed cone
$K = \{y : Dy \ge 0\}$ decomposes as a nonnegative combination of primitive
integral generators of extreme rays of $K$, which we simply call \emph{rays}
of $K$. A ray $r$ is \emph{charged} if $\gamma r \not\equiv 0 \pmod 3$, and
\emph{neutral} otherwise. By LP duality, a fractional cover of charged rays
with cost at most $R$ on $Dz$ exists if and only if every nonnegative
decomposition of $z$ into rays of $K$ puts total weight at most $R$ on the
charged rays.

\statementspace[8]
\begin{theorem}[Weight of charged circuits]\label{thm:mass}
There exists an absolute integer constant $R \ge 2$ with the following
property. Let $D$ be an integral matrix with $n$ columns containing all rows
of $I_n$, and let $F$ be a matrix with $n$ columns and at least one row.
Suppose that every minor (of any order) of $\binom{D}{F}$ has absolute value at most
$1$, and that every row of $3F$ is integral and has the same nonzero reduction
$\gamma \in (\Z/3\Z)^{1 \times n}$ modulo $3$. Set
\[
  K = \{y \in \R^n : Dy \ge 0\}, \qquad
  Q_3 = \{y \in \R^n : 0 \le Dy \le \mathbf{1},\ -\tfrac13\mathbf{1} \le Fy
        \le \tfrac23\mathbf{1}\}.
\]
Let $L \in \R^{1 \times n}$ be a linear form that is nonnegative on $K$, and
let $z \in Q_3$ satisfy $Lz \le 2$. If there is no integral vector
$y \in Q_3 \cap \Z^n$ with $\gamma y \equiv 2 \pmod 3$ and $Ly \le 1$, then in
every representation of $z$ as a nonnegative combination of primitive integral
extreme rays of $K$, the sum of the coefficients on charged rays is at most
$R$.
\end{theorem}

The factor of $2$ between the allowed loss $Lz \le 2$ at the real point $z$
and the target loss $Ly \le 1$ at an integral point $y$ gives the headroom
needed when the LP optimum has denominator $2$ and the algorithm shifts to an
adjacent vertex of denominator $3$.

\subsection{Overview of the proof and organization}\label{sub:overview}

\Cref{fig:plan} displays the logical dependencies among the sections of the
paper.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[
  font=\small,
  block/.style={draw=ink,rounded corners=2pt,fill=ink!3,align=center,
          minimum height=1.04cm,text width=4.15cm,inner sep=3pt},
  part/.style={block,draw=accent,fill=accent!5},
  link/.style={draw=ink,semithick,-{Stealth[length=2mm]}}]
  \node[block] (rep) at (0,0) {Congruence\\representatives\\\cref{sec:rep} (\cref{thm:rep})};
  \node[block] (sites) at (5.15,0) {Sites and linkage\\\cref{sec:sites,sec:linkage}};
  \node[block] (caps) at (10.3,0) {Caps and integral bound\\\cref{sec:caps} (\cref{thm:integral})};
  \node[part] (round) at (5.15,-1.95) {Rounding and dyadic batching\\\cref{sec:round}};
  \node[part] (neg) at (5.15,-3.85) {Reduction to one sign\\\cref{sec:negative}};
  \node[part] (pos) at (5.15,-5.75) {Positive gains and weight\\\cref{sec:positive} (\cref{thm:mass})};
  \node[block] (unit) at (10.3,-5.75) {Reduction to a unit box\\\cref{sec:reduction}};
  \node[block,draw=rust,fill=rust!5,text width=5.5cm] (main) at (5.15,-7.65)
          {Trimodular integer programming\\\cref{sec:decision} (\cref{thm:main})};
  \draw[link] (sites) -- (caps);
  \draw[link] (caps) |- (round.east);
  \draw[link] (rep) |- (round.west);
  \draw[link] (round) -- (neg);
  \draw[link] (rep.south) |- (neg.west);
  \draw[link] (neg) -- (pos);
  \draw[link] (sites.south east) -- ++(.45,-.35) |- (pos.east);
  \draw[link] (pos) -- (main);
  \draw[link] (unit) |- (main.east);
  \draw[link] (rep.west) -- ++(-.4,0) |- (main.west);
\end{tikzpicture}
\caption{Dependencies in the proof of \cref{thm:main}. Arrows point from a
result to a section that uses it. \Cref{sec:reduction} invokes lineality
removal and column-space proximity \cite[Lemmas~11.2 and~H.1]{Companion}, and
\cref{sec:decision} invokes TU optimization with a single congruence modulo
$2$ or $3$ \cite[Corollary~5.4]{Companion}.}
\label{fig:plan}
\end{figure}

\paragraph{Reduction and algorithm (\cref{sec:reduction,sec:decision}).}
\Cref{sec:reduction} collects our notation, external subroutines, and basic
TU-kernel properties, and reduces \eqref{eq:ip} to a short-data unit-box
problem (\cref{prop:unit}). After clearing objective denominators and removing
lineality via \cite[Lemma~H.1]{Companion}, an integral lattice change of
variables makes all matrix entries small, column-space proximity and LP
preprocessing from \cite[Lemma~11.2]{Companion} restrict the search to short
row intervals around an optimal LP vertex, a single application of the weight
reduction of Frank and Tardos~\cite{FT} compresses the objective, and splitting
each row interval into bits preserves $\Delta \le 3$.

\Cref{sec:decision} proves \cref{thm:main} assuming \cref{thm:rep,thm:mass}.
To test an objective threshold $\ell x \ge t$, we run an elementary
fixed-margin separation search (\cref{lem:distance}) over the row values of
the thresholded LP relaxation. At a query $u$, if the LP optimum $v_0$ has
denominator $2$, we compute a minimum-loss odd ray $r$ in the tight box via
\cite[Corollary~5.4]{Companion}; either $v_0 + B^{-1}r$ is already feasible, or
the LP dual prices directly separate $u$ through \cref{thm:rep}, or shifting
by $B^{-1}r/3$ reaches a denominator-$3$ vertex $v$ with at most half the
budget spent. At a denominator-$3$ vertex $v$, we run a nested separation
search for a low-cost fractional cover of charged rays, testing candidate
prices with \cite[Corollary~5.4]{Companion}. Finding a cover feeds
\cref{thm:rep} and enumerates nearby bit patterns (\cref{lem:bit}); certifying
that no cover exists implies feasibility by \cref{thm:mass}. Finally, running
the decision procedure with a trial constant $\widehat R \ge 2$ preserves
every negative certificate, so binary search and bit-by-bit self-reduction
recover a verified optimum by doubling $\widehat R$ whenever verification
fails.

\paragraph{Congruence representatives (\cref{sec:rep}).}
To prove \cref{thm:rep}, we solve an auxiliary LP that splits the support of
$x$ into two internal pieces on which the dual bounds are tight, and an
exterior piece whose total price is at most $30\,cx$. The congruence descends
to the exterior projection while preserving a lower bound on the price of
charged exterior circuits. Representing the congruence on the remaining
internal coordinates and coloring them in $p$ colors produces $p$ integral
congruence representatives on the exterior space. Reversing two colors on a
connected component of the bipartite graph formed by $p$-element internal
circuits flips the sign of an associated linear form. A local obstruction
analysis (\cref{lem:cancel}) and a signed-cycle argument
(\cref{lem:consistent}) show that the sign flips required to make two color
forms agree on all cheap circuits are consistent. Each update strictly enlarges
the linear span of circuits annihilated by all $p$ color forms, yielding a
polynomial bound on the number of steps.

\paragraph{The integral decomposition bound (\cref{sec:sites,sec:linkage,sec:caps}).}
The proof of \cref{thm:mass} begins with the special case of an integral
vector $v \in K \cap \Z^n$ with bounded row values whose support face contains
no integral point of $Q_3$ of residue $2$ (\cref{thm:integral}, proved across
\cref{sec:sites,sec:linkage,sec:caps}). To bound the number of charged rays in
any integral decomposition of $v$, we represent $\gamma$ by a sum
$H = \sum_{i \in I} X_i$ of tight rows, called \emph{sites}, minimizing its
value at a common interior point across all vertices of denominator $3$. If
this minimum diverges, projecting the slab polytope onto the site coordinates
excludes every two-site indicator, so every pair of sites must share either a
projected inequality of right-hand side $1/3$ (a \emph{hit set}) or one of
right-hand side $1$ (a \emph{unit cover}). \Cref{sec:sites} builds the TU
selection, projection, and anchor-vertex machinery. \Cref{sec:linkage} develops the local
geometry of unit lifts, bordered minors, and crossings to prove that all
unit covers through unlinked pairs have bounded size and hence every pair of
sites is eventually linked in a hit set (\cref{thm:linked}). \Cref{sec:caps}
then studies \emph{caps}---sets of sites in which every pair, but no triple,
lies in a hit set. Every cap has at most seven sites, yet complete linkage
forces a cap of size at least five; after shifting the vertex to remove marked
triples, labeling all sites by a maximum cap and averaging over its triples
contradicts global minimality (\cref{thm:cap}).

\paragraph{From integral decompositions to real packings (\cref{sec:round,sec:negative,sec:positive}).}
\Cref{sec:round} derives a rounding lemma (\cref{lem:round}) that turns
\cref{thm:integral} into an upper bound on any bounded-coefficient linear form
evaluated on a real packing, a finite-form position-deletion lemma
(\cref{lem:delete}), a color-class selection lemma (\cref{lem:color-select})
built from the coloring machinery of \cref{sec:rep} and an
independence-number bound for graphs with bipartite neighborhoods, and a single
qualitative dyadic batching lemma (\cref{lem:dyadic}).
\Cref{sec:negative} treats a fixed row $h = 3F_1$, on which charged rays of
residue $1$ have gain either $-2$ or $1$. When $h \le 0$ on the support face,
combining \cref{lem:color-select,lem:delete} with \cref{lem:dyadic} bounds
gain-$-2$ packings (\cref{thm:negative}); a primal-dual induction and the
projection step of \cref{sec:rep} then reduce general charged packings to
gain-$1$ packings on faces where $h \ge 0$ (\cref{lem:onesign}). Finally,
\cref{sec:positive} settles the nonnegative-gain case (\cref{thm:positive}) by
applying \cref{lem:color-select,lem:delete,lem:dyadic} again to exclude
inexpensive vertices of height $1$ (\cref{lem:heightone}), then sampling small
tuples of sites, shifting to inexpensive vertices of denominator $2$ and $3$,
and invoking the local obstruction results of \cref{sec:sites,sec:linkage} to
reach a contradiction, completing \cref{thm:mass}.

Self-contained technical proofs are collected in three appendices: TU-kernel
and combinatorial proofs (\cref{lem:tu-basics,lem:tu-round,lem:clique,lem:neighbors})
in \cref{app:tu}, sign-ratio proofs for \cref{sec:rep} (\cref{lem:k4,lem:cancel})
in \cref{app:rep}, and local determinant and vertex-shifting proofs for
\cref{sec:linkage,sec:caps} (\cref{lem:border,lem:adjacent,lem:same,clm:stars,clm:remove})
in \cref{app:geom}. \Cref{app:lean} describes the Lean formalization.

\subsection{Open questions}\label{sub:open}

\paragraph{Larger subdeterminants.}
Does a fixed bound on $\Delta(A)$ suffice for polynomial-time integer
programming when $\Delta(A) \ge 4$? Although there was hope that resolving the
trimodular case $\Delta(A) \le 3$ would extend to arbitrary fixed $\Delta$, the
methods developed in this paper do not directly generalize beyond
$\Delta(A) \le 3$.

\paragraph{The weight bound and practical algorithms.}
What is the smallest valid constant $R$ in \cref{thm:mass}? Because $R$ enters
the enumeration budget (up to $\widehat K = 2340\widehat R < 4680 R$ after
doubling), it governs the exponent of our running time. Our proof of
\cref{thm:integral} proceeds by contradiction and Ramsey arguments, yielding no
explicit upper bound on $R$. Consequently, in its current form our algorithm is
a complexity result rather than a practical method, as both the constants and
the polynomial exponents are large. Obtaining a direct quantitative proof of
\cref{thm:mass} with an explicit bound on $R$, and developing a practical
polynomial-time algorithm for trimodular integer programming, remain worthwhile
directions for future work.
\FloatBarrier

\section{Preliminaries and reduction to a unit box}\label{sec:reduction}

This section fixes our notation and external subroutines, records the standard
properties of TU kernels used throughout the paper, and reduces \eqref{eq:ip}
in strongly polynomial time to a unit-box integer program with data of
dimension-polynomial binary length (\cref{prop:unit}).

\subsection{Notation, computation model, and TU-kernel foundations}\label{sub:prelim}

Throughout the paper, vectors in $\R^n$ are columns and linear forms are rows;
except in the standard formulation \eqref{eq:ip}, we write linear-form
evaluations without transposes, as $hx$, $Ly$, or $cx$. Inequalities between
vectors are componentwise. We write $\mathbf{1}$ for the all-ones vector and
$\mathbf{J}$ (or $\mathbf{J}_r$ for size $r \times r$) for the all-ones matrix
of conformable dimension, $\mathbf{1}_S$ for the indicator vector of a set $S$,
$e_i$ for the $i$-th standard basis vector, and $\supp(v) = \{i : v_i \ne 0\}$
for the support of $v$. For a vector $a$, $|a|$ denotes the vector of
entrywise absolute values, so $|a|x = \sum_i |a_i| x_i$. Given a matrix $M$,
$\|M\|_{\max}$ denotes the maximum absolute value of an entry of $M$. When a
matrix $M$ is partitioned into blocks of rows, we write $M_i$ for its $i$-th
row and $M_J$ for the submatrix of rows indexed by $J$.

\paragraph{Computation model and external subroutines.}
We work in the arithmetic model of \cite[Section~2.1 and Appendix~J]{Companion}:
exact rational arithmetic, register comparisons, and integer division with
remainder by a positive integer have unit cost, while index operations and
explicit bit strings are charged at bit cost. For rank, determinants, and
linear solves, exact Gaussian elimination meets both strongly polynomial and
polynomial bit-length bounds by clearing denominators and expressing pivoted
entries as ratios of minors \cite[Section~2.1]{Companion}. We call data
\emph{short} if their total binary encoding length is bounded by a polynomial
in the original dimensions $m$ and $n$. On short data, any ordinary
polynomial-time algorithm (charging bit operations in full) runs in strongly
polynomial time with respect to the original input.

We invoke three external algorithms as black boxes (in addition to the
preprocessing reductions of \cite[Lemmas~11.2 and~H.1]{Companion} used in
\cref{prop:unit}):
\begin{enumerate}
\item \emph{Exact rational linear programming}
  \cite[Theorem~6.6.3]{GLS}: given a rational LP, decide feasibility and
  boundedness in polynomial binary time. If the optimum is finite, return
  an optimal solution, choosing a vertex when the feasible region is pointed.
  We solve dual LPs explicitly whenever dual multipliers are needed.
\item \emph{Weight reduction} (Frank and Tardos \cite[Theorem~3.3]{FT}):
  given $w \in \Q^k$ and an integer $N \ge 1$, compute an integral vector
  $\bar w \in \Z^k$ satisfying
  \[
    \|\bar w\|_\infty \le 2^{4k^3} N^{k(k+2)}, \qquad
    \sign(\bar w d) = \sign(w d)
    \quad \text{for all } d \in \Z^k \text{ with } \|d\|_1 < N,
  \]
  using a number of arithmetic operations polynomial in $k$ and $\log N$, with
  all intermediate bit lengths polynomial in the input length. Here
  $\sign(0) = 0$, so equality is preserved as well.
\item \emph{TU optimization with a congruence constraint}
  \cite[Corollary~5.4]{Companion}: for $p \in \{2, 3\}$, given an explicit TU
  matrix $D \in \Z^{r \times n}$, a rational cost row $w \in \Q^{1 \times n}$,
  finite integral inequality and equality bounds on $Dy$ (such as
  $0 \le Dy \le \mathbf{1}$ with specified rows fixed to $0$), residue labels
  $\alpha_j \in \Z/p\Z$, and a target $r_0 \in \Z/p\Z$, solve
  \begin{equation}\label{eq:tu-label}
    \min\Bigl\{wy : 0 \le Dy \le \mathbf{1},\ (Dy)_{I_{\mathrm{fix}}} = 0,\
                y \in \Z^n,\ \sum_{j=1}^n \alpha_j y_j \equiv r_0 \pmod p\Bigr\}
  \end{equation}
  (or report infeasibility or unboundedness) in deterministic strongly
  polynomial time. In our applications all inputs to \eqref{eq:tu-label}
  are short.
\end{enumerate}

\paragraph{Elementary properties of TU kernels.}
A \emph{TU kernel} is a subspace $V = \ker(T) \subseteq \R^N$ for a TU matrix
$T$. Its coordinates are called \emph{positions}. A circuit of $V$ is
\emph{positive} if it is nonnegative. We say that a vector $q \in V$
\emph{sees} a linear form $f$ if $fq \ne 0$. Given a list of linear forms
$f_1, \dots, f_k$ on $V$, their \emph{appended graph} is the subspace
$\{(v, f_1 v, \dots, f_k v) : v \in V\} \subseteq \R^{N+k}$.

We summarize the structural properties of TU kernels needed in
\cref{sec:rep,sec:sites,sec:round}. Most follow directly from standard TU and
matroid theory~\cite{Oxley,Rockafellar,Schrijver} and
\cite[Lemma~2.2]{Companion}; \cref{app:tu} records the references and supplies
proofs for the remaining statements (\cref{app:tu-basics,app:tu-round}).

\statementspace[8]
\begin{lemma}[TU-kernel toolkit]\label{lem:tu-basics}
Let $V = \ker(T) \subseteq \R^N$ be a TU kernel.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Bases and circuits.} Parametrizing $V$ by any coordinate basis of
  $V$ yields a TU matrix $D$ containing the identity rows on that basis. Every
  circuit of $V$ is, up to sign, a column of the parametrization $D$
  associated with some coordinate basis of $V$, and therefore has entries in
  $\{0, 1, -1\}$. For any nonnegative weight vector $x \in \R_{\ge 0}^N$, every
  linear form that is integral on $V \cap \Z^N$ admits an integral coordinate
  representation of minimum weighted $\ell_1$-norm supported on linearly
  independent positions (and the same holds when weak sign constraints
  matching an existing representation are imposed).
\item \emph{Restrictions, projections, and sections.} Setting any subset of
  coordinates to zero, or projecting $V$ onto any subset of coordinates,
  produces another TU kernel. Fixing a coordinate basis of the kernel of a
  coordinate projection to zero defines a linear right-inverse
  (\emph{section}) that maps lattice points to lattice points and circuits to
  circuits.
\item \emph{Conformal and positive decompositions.} Every vector $v \in V$ is a
  nonnegative combination of circuits of $V$ conformal to $v$ (each summand
  has the same weak sign as $v$ in every coordinate), and if $v \in V \cap \Z^N$
  the coefficients can be taken to be positive integers. Given $T$ and
  rational $v \in V$, such a decomposition can be computed in polynomial
  binary time. In particular, if a set of positions is the support of a
  nonnegative vector in $V$, then the sublattice of $V \cap \Z^N$ supported on
  those positions is generated by positive circuits.
\item \emph{Signed lifts.} Suppose a set $U$ of positions is the support of a
  nonnegative vector in $V$, and let $q$ be a circuit of the coordinate
  projection of $V$ away from $U$. Then $q$ lifts to a circuit $q^+$ of $V$
  with $q^+_U \ge 0$ and to a circuit $q^-$ of $V$ with $q^-_U \le 0$.
\item \emph{Components, paths, and splitting.} Assume no coordinate vanishes
  identically on $V$. Choose a column basis $B_T$ of $T$, and form the
  bipartite graph joining each nonbasis column index $e$ to the indices of
  basis columns appearing in the fundamental circuit of $e$. The connected
  components of this graph decompose $V$ as a direct sum of TU kernels. Within
  a single component, any two positions lie in a common circuit, and any two
  linear forms that do not vanish identically on the component are both seen
  by a single circuit. Moreover, if $f$ is any nonzero linear form on a
  connected TU kernel, then every circuit missing $f$ is the sum of two
  circuits seeing $f$; hence circuits seeing $f$ generate the component's
  integral lattice.
\end{enumerate}
\end{lemma}

For a subset $S \subseteq \{1, \dots, N\}$ of positions of a TU kernel
$V \subseteq \R^N$, write $X(S) = \sum_{i \in S} e_i^\top$ for their
coordinate sum. We record two elementary rounding tools on the nonnegative cone
$C = V \cap \R_{\ge 0}^N$; their proofs (via transposed TU integrality) are
given in \cref{app:tu-round}.

\statementspace[6]
\begin{lemma}[TU mark rounding and exact splitting]\label{lem:tu-round}
Let $V \subseteq \R^N$ be a TU kernel with nonnegative cone
$C = V \cap \R_{\ge 0}^N$, and let $S \subseteq \{1, \dots, N\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Domination rounding.} If a linear form $a$ is integral on
  $V \cap \Z^N$ and satisfies $a \ge \lambda X(S)$ on $C$ for some
  $0 \le \lambda \le 1$, then there exists $S' \subseteq S$ with
  $|S'| \ge \lambda |S|$ and $a \ge X(S')$ on $C$.
\item \emph{Exact $p$-way split.} For $p \in \{2, 3\}$, if $X(S)/p$ is integral
  on $V \cap \Z^N$, then $S$ partitions into $p$ disjoint sets
  $S_1 \sqcup \dots \sqcup S_p$ such that
  $X(S_1) = \dots = X(S_p) = X(S)/p$ as linear forms on $V$. Given a TU
  equation matrix for $V$, $S$, and $p$, such a partition can be computed in
  polynomial binary time.
\end{enumerate}
\end{lemma}

\subsection{Reduction to short data in a unit box}\label{sub:unit-box}

We now reduce \eqref{eq:ip} to optimizing over an integral unit box whose
matrix still has maximal minors bounded by $3$.

\statementspace[6]
\begin{proposition}[Reduction to a short unit box]\label{prop:unit}
The integer program \eqref{eq:ip} with $A \in \Z^{m \times n}$ having all
rank-order minors of absolute value at most $3$, $b \in \Z^m$, and $c \in \Q^n$
can be solved in strongly polynomial time using at most one call to a
polynomial binary-time algorithm for optimizing an integral linear objective
over a unit box
\begin{equation}\label{eq:unit}
  0 \le a + Qx \le \mathbf{1}, \qquad x \in \Z^d,
\end{equation}
where $a \in \Z^{m'}$ and $Q \in \Z^{m' \times d}$ are integral, $Q$ has full
column rank and $\Delta(Q) \le 3$, specified row values $a_i + Q_i x$ may be
fixed to $0$, and all data in the single call are short (with $m', d = O(mn)$).
\end{proposition}

\begin{proof}
Multiplying $c$ by the product of its denominators makes the objective integral
in $O(n)$ operations with polynomial bit-length growth
\cite[Section~2.1]{Companion}. Applying \cite[Lemma~H.1]{Companion} (with
$\Delta = 3$ and trivial label group) reduces \eqref{eq:ip} in deterministic
strongly polynomial time to the case where $A$ has full column rank and
$\Delta(A) \le 3$, lifting every outcome (infeasibility, an optimal solution,
or a feasible point with an improving direction) back to the original
variables. If $n = 0$, we check $0 \le b$ directly. Assume henceforth that
$n \ge 1$, $A$ has full column rank with $\Delta(A) \le 3$, and $c \in \Z^n$.

\paragraph{Step 1: Making the constraint matrix small.}
Select a row basis $B$ of $A$ and set $p = |\det B| \in \{1, 2, 3\}$. For each
row $A_i$ of $A$, Cramer's rule expresses every entry of $A_i B^{-1}$ as the
ratio of a maximal minor of $A$ to $\det B$, so every entry of $pAB^{-1}$ is
an integer of absolute value at most $3$.

We construct a unimodular change of variables $U \in \mathrm{GL}_n(\Z)$ such
that $M = AU$ has entries in $\{-3, \dots, 3\}$. If $p = 1$, take $W = I_n$.
Otherwise $p \in \{2, 3\}$ is prime. Because $\det B = \pm p$, the integral
matrix $pB^{-1}$ cannot be divisible by $p$ (otherwise $B^{-1}$ would be
integral and $|\det B| = 1$). On the other hand, $(pB^{-1})B = pI_n \equiv 0
\pmod p$, while $\operatorname{rank}_{\F_p}(B) = n - 1$ (since $p$ divides
$\det B$ to the first power). Thus the rows of $pB^{-1}$ modulo $p$ span a
one-dimensional space over $\F_p$. Fix any row $h$ of $pB^{-1}$ that is
nonzero modulo $p$. For $u \in \Z^n$, we have $B^{-1}u \in \Z^n$ if and only
if $pB^{-1}u \equiv 0 \pmod p$, which holds if and only if
\[
  B\Z^n = \{u \in \Z^n : hu \equiv 0 \pmod p\}.
\]
Permute the rows of $B$ so that $h_1 \not\equiv 0 \pmod p$, and multiply $h$
by an inverse of $h_1$ modulo $p$ so that $h_1 \equiv 1 \pmod p$ and
$h_j \in \{0, \dots, p-1\}$ for $j = 2, \dots, n$. Let $W \in \Z^{n \times n}$
be the matrix with columns $p e_1$ and $e_j - h_j e_1$ for $j = 2, \dots, n$.
Eliminating coordinates $j \ge 2$ shows that the columns of $W$ form a lattice
basis of $B\Z^n$, so $U = B^{-1}W$ is integral with $|\det U| = 1$.

Substitute $x = Uq$ and set $M = AU = (AB^{-1})W$ and $w = c^\top U$. Since
$U$ is unimodular, $M$ has full column rank and the same maximal minor
magnitudes as $A$. Moreover, every entry of $AB^{-1}$ has magnitude at most
$3/p$, while each column of $W$ has $\ell_1$-norm at most $p$ (namely $p$ for
the first column, and $1 + h_j \le p$ for column $j \ge 2$). Hence
$\|M\|_{\max} \le 3$.

\paragraph{Step 2: Column-space proximity and objective compression.}
Apply \cite[Lemma~11.2]{Companion} (a column-space proximity theorem in the
spirit of Cook, Gerards, Schrijver, and Tardos~\cite{CGST}, with $\Delta = 3$
and trivial group $|G| = 1$) to $\min\{-wq : Mq \le b,\ q \in \Z^n\}$. In deterministic strongly
polynomial time, this performs the LP preprocessing of
\cite[Appendix~E.3]{Companion}:
\begin{itemize}
\item if the LP relaxation is infeasible, halt and report infeasibility;
\item if the LP relaxation is unbounded, it records an integral improving
  direction $d_0 \in \Z^n$ of polynomial bit length ($M d_0 \le 0$ and
  $w d_0 > 0$; save $d = U d_0$) and replaces $w$ by the zero working
  objective $w_0 = 0$;
\item if the LP optimum is finite, it keeps the working objective $w_0 = w$.
\end{itemize}
In both feasible cases, \cite[Lemma~11.2 and Appendix~E.5]{Companion} return
an optimal vertex $v$ for $w_0$, together with explicit rational fractions of
polynomial bit length for $v$ and $Mv$, such that whenever $Mq \le b$ has an
integer solution, some integer optimum $z$ for $w_0$ satisfies
\begin{equation}\label{eq:proximity}
  \|M(z - v)\|_\infty \le 3n.
\end{equation}

Set $s = \lfloor v \rfloor$ coordinatewise and translate $q = s + y$. Using
one integer division with remainder per coordinate and per row on the explicit
fractions for $v$ and $Mv$, form $M_i(v - s) = (Mv)_i - M_i s$. Because
$v - s \in [0, 1)^n$ and $\|M\|_{\max} \le 3$, each offset $M_i(v - s)$ has
magnitude at most $3n$. For each row $i$, define the integral interval
\[
  [l_i, u_i] = \bigl[\lceil M_i(v - s) - 3n \rceil,\
               \min\bigl(\lfloor M_i(v - s) + 3n \rfloor,\ b_i - M_i s\bigr)\bigr].
\]
Because $M_i v \le b_i$ and $b_i - M_i s \in \Z$, we have
$b_i - M_i s \ge \lceil M_i(v - s) \rceil \ge l_i$ and
$\lfloor M_i(v - s) + 3n \rfloor \ge l_i$ (as $n \ge 1$), so every $[l_i, u_i]$
is a nonempty integral interval of width $k_i = u_i - l_i \le 6n$ with
endpoints satisfying $|l_i|, |u_i| \le 6n$. By \eqref{eq:proximity}, these
short bounds retain an optimal integer solution for $w_0$ whenever
\eqref{eq:ip} is feasible.

Any two integer points $y, y'$ satisfying $l \le My \le u$ have difference
$d' = y - y'$ satisfying $\|M d'\|_\infty \le 6n$. Because $W = BU$ is a submatrix of $M$, we have $\|W d'\|_\infty \le 6n$;
from the definition of $W$, $|d'_j| \le 6n$ for $j \ge 2$ and
$p|d'_1| \le 6n + 6n(p - 1)(n - 1) \le 6p n^2$, so $|d'_1| \le 6n^2$ and hence
$\|d'\|_1 \le 6n^2 + 6n(n - 1) < 12n^2$. In the bounded case ($w_0 = w$), apply the
Frank--Tardos weight reduction \cite[Theorem~3.3]{FT} once to $w$ with cutoff
$N = 12n^2$ ($\log N = O(\log n)$) to obtain a short integral objective
$\bar w_0 \in \Z^{1 \times n}$ preserving the sign of $w(y - y')$ for all
feasible $y, y'$; in the unbounded case set $\bar w_0 = 0$.

\paragraph{Step 3: Binary splitting.}
Rewrite each interval constraint $l_i \le M_i y \le l_i + k_i$ as unit-box
constraints. If $k_i = 0$, keep the single row value $M_i y - l_i$ and fix it
to $0$. If $k_i \ge 1$, introduce $k_i - 1$ private variables
$t_{i,1}, \dots, t_{i,k_i-1}$ of objective coefficient $0$, and replace row
$i$ by the $k_i$ row values
\[
  t_{i,1},\ \dots,\ t_{i,k_i-1},\quad
  M_i y - l_i - \sum_{j=1}^{k_i-1} t_{i,j},
\]
each constrained to $[0, 1]$. For integral $y$, there exist binary
$t_{i,1}, \dots, t_{i,k_i-1}$ making all $k_i$ row values binary if and only
if $M_i y - l_i \in \{0, 1, \dots, k_i\}$.

Let $Q$ be the resulting constraint matrix, with $d = n + \sum_{k_i \ge 1}(k_i - 1)
= O(mn)$ columns and $m' = O(mn)$ rows. To verify full column rank and
$\Delta(Q) \le 3$, consider any nonsingular $d \times d$ submatrix $S$ of $Q$.
For each block $i$ with $k_i \ge 1$, $S$ must select at least $k_i - 1$ rows
from block $i$, otherwise the $k_i - 1$ private columns of block $i$ would
have fewer than $k_i - 1$ nonzero rows in $S$.
\begin{itemize}
\item If $S$ selects all $k_i$ rows of block $i$, add its first $k_i - 1$ rows
  to its last row; the last row becomes $(M_i, 0)$, and Laplace expansion
  along the $k_i - 1$ unit rows removes the private columns of block $i$ with
  factor $\pm 1$ while leaving row $M_i$.
\item If $S$ selects exactly $k_i - 1$ rows of block $i$, either they are the
  $k_i - 1$ unit rows (which expand with factor $\pm 1$ and leave no row of
  $M$), or (when $k_i \ge 2$) they consist of the last row together with
  $k_i - 2$ unit rows. In the latter case, the omitted private column has a
  single nonzero entry ($-1$, in the last row of block $i$), so Laplace
  expansion first along that column and then along the $k_i - 2$ unit rows
  removes all $k_i - 1$ private columns and all $k_i - 1$ rows of block $i$
  with factor $\pm 1$, again leaving no row of $M$.
\end{itemize}
Hence $|\det S|$ equals the absolute value of a maximal minor of $M$, so
$\Delta(Q) \le 3$. Conversely, any row basis of $M$ extends to a row basis of
$Q$ by taking all rows of each basis block (the single row if $k_i = 0$, or
all $k_i$ rows if $k_i \ge 1$) and the $k_i - 1$ unit rows of every other
block, proving full column rank.

All entries of $Q$, the offsets $-l_i$ (of magnitude at most $6n$), and the
compressed objective $\bar w_0$ are short and can be written in binary by
repeated division by $2$ in time polynomial in $m$ and $n$. Calling the
unit-box optimizer once on this short instance either proves infeasibility or
returns an optimal $(y^*, t^*)$. Setting $x^* = U(s + y^*)$ solves
\eqref{eq:ip} in the bounded case, and returning $(x^*, d)$ certifies
unboundedness in the unbounded case (with infeasibility taking precedence if
no integer point exists). By \cite[Section~2.1, Lemma~11.2, and
Appendix~E.5]{Companion} and \cite[Theorem~3.3]{FT}, every arithmetic step runs
in strongly polynomial time with polynomial intermediate bit lengths.
\end{proof}

\section{The algorithm in a unit box}\label{sec:decision}

In this section we prove \cref{thm:main} assuming \cref{thm:rep,thm:mass}. By
\cref{prop:unit}, it suffices to optimize an integral linear objective $\ell x$
over a short unit-box system
\begin{equation}\label{eq:box-instance}
  0 \le s(x) \le \mathbf{1}, \qquad s_i(x) = 0 \quad (i \in I_{\mathrm{fix}}),
  \qquad x \in \Z^n,
\end{equation}
where $s(x) = a + Qx$ with short integral $a \in \Z^m$ and
$Q \in \Z^{m \times n}$ of full column rank and $\Delta(Q) \le 3$, and
$I_{\mathrm{fix}} \subseteq \{1, \dots, m\}$ indexes the \emph{fixed rows}.
All computations in this section operate on short data and run in polynomial
binary time.

Our algorithm tests an objective threshold $\ell x \ge t$ using an elementary
fixed-margin separation search (\cref{lem:distance}) twice: an outer search
over the row values $s(x)$ of the thresholded LP relaxation, and an inner
search over candidate fractional covers of charged rays at a denominator-$3$
vertex. We conclude by showing how to recover an optimal integer solution
without knowing the value of the constant $R$ in \cref{thm:mass}.

\subsection{Search via fixed-margin separation}\label{sub:distance}

\statementspace[6]
\begin{lemma}[Separation with a fixed margin]\label{lem:distance}
Let $X \subseteq [0, 1]^k$ be the coordinate projection of an explicit rational
LP of polynomial encoding length, and let $S \subseteq X$ be an arbitrary
(unknown) subset. Suppose we are given a polynomial-time procedure that, on
any rational query $u \in X$, either halts with a valid answer to an
enclosing decision problem or returns a rational vector $a \in [-1, 1]^k$
satisfying
\begin{equation}\label{eq:margin}
  a^\top (w - u) \ge \tfrac12 \qquad \text{for all } w \in S.
\end{equation}
Then in polynomial binary time we can either obtain a halting answer or
certify that $S = \varnothing$.
\end{lemma}

\begin{proof}
First test whether $X = \varnothing$ by LP; if so, $S = \varnothing$. If
$k = 0$, a single call on the unique point of $X$ suffices. Assume $k \ge 1$,
set $\eps = 1/(4k)$ and $\eta = \eps/k = 1/(4k^2)$, and initialize
$y^{(0)} = 0 \in [0, 1]^k$.

In iteration $j \ge 0$, given $y = y^{(j)} \in [0, 1]^k$, solve the LP
\[
  t^* = \min\bigl\{t : u \in X,\ u - y \le t\mathbf{1},\ y - u \le t\mathbf{1}\bigr\},
\]
which computes the $\ell_\infty$ distance from $y$ to $X$, with an optimal
point $u \in X$.
\begin{itemize}
\item If $t^* \le \eps$, call the procedure on $u$. If it halts, return its
  answer. Otherwise it returns $a \in [-1, 1]^k$ satisfying \eqref{eq:margin}.
  Since $\|u - y\|_\infty \le \eps$ and $\|a\|_1 \le k$, every $w \in S$
  satisfies
  \[
    a^\top (w - y) = a^\top (w - u) + a^\top (u - y)
    \ge \tfrac12 - k\eps = \tfrac14 \ge \eps.
  \]
\item If $t^* > \eps$, let $\alpha, \beta \in \R_{\ge 0}^k$ be optimal dual
  multipliers for the constraints $u - y \le t\mathbf{1}$ and
  $y - u \le t\mathbf{1}$, respectively. Dual feasibility for the free
  variable $t$ forces $\mathbf{1}^\top(\alpha + \beta) = 1$, and strong
  duality gives
  \[
    \min_{u \in X} (\alpha - \beta)^\top (u - y) = t^* > \eps.
  \]
  Setting $a = \alpha - \beta$, we have $\|a\|_1 \le 1$ (in particular
  $a \in [-1, 1]^k$) and $a^\top (w - y) > \eps$ for all $w \in X$, hence for
  all $w \in S$.
\end{itemize}
In either case we obtain $a \in [-1, 1]^k$ with $a^\top(w - y) \ge \eps$ for
all $w \in S$. Form $y' = \operatorname{clip}_{[0,1]^k}(y + \eta a)$ by
clipping each coordinate into $[0, 1]$, and then define $y^{(j+1)}$ by
rounding each coordinate of $y'$ down to the nearest integer multiple of
$1/(64k^4)$.

For any $w \in S \subseteq [0, 1]^k$, clipping to the convex cube $[0, 1]^k$
does not increase Euclidean distance to $w$, so
\begin{align*}
  \|y' - w\|_2^2
  &\le \|y + \eta a - w\|_2^2
   = \|y - w\|_2^2 - 2\eta a^\top (w - y) + \eta^2 \|a\|_2^2 \\
  &\le \|y - w\|_2^2 - 2\eta\eps + \eta^2 k
   = \|y - w\|_2^2 - \frac{\eps^2}{k}.
\end{align*}
Because $s \mapsto s^2$ is $2$-Lipschitz on $[-1, 1]$ and
$|y^{(j+1)}_i - y'_i| \le 1/(64k^4)$ for every $i$, the grid rounding
increases the squared Euclidean distance by at most
\[
  2k \cdot \frac{1}{64k^4} = \frac{1}{32k^3} = \frac{\eps^2}{2k}.
\]
Thus $\|y^{(j+1)} - w\|_2^2 \le \|y^{(j)} - w\|_2^2 - \eps^2/(2k)$ at every
step. Since $\|y^{(0)} - w\|_2^2 \le k$ initially, after more than
$2k^2/\eps^2 = 32k^4$ continued steps no $w \in S$ can exist, certifying
$S = \varnothing$. Because $y^{(j)}$ always lies on the grid
$(64k^4)^{-1}\Z^k \cap [0, 1]^k$, every LP solved during the search has
encoding length bounded independently of the iteration count.
\end{proof}

\subsection{Vertex charts and face enumeration}\label{sub:charts}

To pass from a fractional vertex of the LP relaxation of
\eqref{eq:box-instance} to the hypotheses of \cref{thm:rep,thm:mass}, we
record the coordinate structure at any fractional vertex.

\statementspace[8]
\begin{lemma}[Coordinates at a fractional vertex]\label{lem:chart}
Let $v$ be a fractional vertex of the LP relaxation of
\eqref{eq:box-instance}, and let $p$ be the least common denominator of its
entries. Write $T$ for the matrix indexed by all constraint indices
$i \in \{1, \dots, m\}$ tight at $v$ (allowing repeated rows), with row $i$
oriented inward (that is, $Q_i$ if $s_i(v) = 0$ and $-Q_i$ if $s_i(v) = 1$;
for a fixed row $i \in I_{\mathrm{fix}}$, take $Q_i$). Choose a row basis $B$ of $T$, and define the \emph{chart} coordinates
$y = B(x - v)$ and $D = TB^{-1}$. Call a row $i$ \emph{loose} at $v$ if
$0 < s_i(v) < 1$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $p \in \{2, 3\}$, $|\det B| = p$, the matrix $D$ is TU and contains all
  rows of $I_n$, and every minor of the transformed full coefficient
  matrix $QB^{-1}$ has absolute value at most $3/p$.
\item For $y \in \Z^n$, integrality of $x = v + B^{-1}y$ is equivalent to a
  single congruence $Hy \equiv -HBv \pmod p$ for an integral row
  $H \in \Z^{1 \times n}$ satisfying $HB \equiv 0 \pmod p$ and
  $-HBv \not\equiv 0 \pmod p$. If there is a loose row, and $f$ is its
  transformed coefficient row in $y$-coordinates (possibly complemented to
  $-f$), then $H = pf$ is such a row and satisfies $|Hr| \le 3$ whenever $Dr$
  is a circuit of $\operatorname{col}(D)$.
\item When $p = 3$, complement each loose row if necessary so that its value
  at $v$ is $1/3$, and let $F$ be the matrix of their transformed coefficient
  rows in $y$-coordinates. If at least one row is loose, then $D$ and $F$
  satisfy the matrix hypotheses of \cref{thm:mass} with
  $\gamma \equiv 3F_i \pmod 3$, and the integrality target is
  $\gamma y \equiv 2 \pmod 3$.
\item Setting $K = \{y \in \R^n : Dy \ge 0\}$, the linear isomorphism
  $y \mapsto Dy$ identifies the primitive integral extreme rays $r$ of $K$
  bijectively with the nonnegative circuits $Dr$ of the TU kernel
  $\operatorname{col}(D)$. Every ray $r$ has $Dr \in \{0, 1\}^{m_T}$, and
  every vector in $K$ is a nonnegative combination of rays (with integral
  coefficients if the vector is integral).
\end{enumerate}
\end{lemma}

\begin{proof}
Because $v$ is a vertex, $B$ is a row basis of $Q$ with $Bv \in \Z^n$ (as the
offsets $a_i$ are integral). Hence $p$ divides $|\det B| \le 3$, and since $v$
is fractional, $p = |\det B| \in \{2, 3\}$. Completing any square submatrix of
$QB^{-1}$ with rows of $BB^{-1} = I_n$ and multiplying on the right by $B$
expresses its determinant as a maximal minor of $Q$ divided by $\det B$, so
every square minor of $QB^{-1}$ has absolute value at most $3/p$. For the
tight rows, $TB^{-1}$ is integral because $v$ is a vertex with $Bv \in \Z^n$
and $T_i v \in \Z$: indeed, every transformed row $f = Q_i B^{-1}$ is
integral on $B\Z^n$, and $Bv$ generates the cyclic quotient $\Z^n / B\Z^n$ of
prime order $p$, so $f$ is integral if and only if $f(Bv) = Q_i v$ is an
integer, which holds precisely when row $i$ is tight. Since $D = TB^{-1}$ is
integral with all square minors of magnitude at most $3/p < 2$, $D$ is TU; it
contains $I_n$ because $B$ is a submatrix of $T$. This proves~(a).

For~(b), as in \cref{prop:unit}, $B\Z^n = \{u \in \Z^n : Hu \equiv 0 \pmod p\}$
for any integral row $H$ that vanishes modulo $p$ on $B\Z^n$ and is nonzero
modulo $p$. Thus for $y \in \Z^n$, $x = v + B^{-1}y \in \Z^n$ holds if and
only if $B(x - v) + Bv = y + Bv \in B\Z^n$, that is,
$Hy \equiv -HBv \pmod p$. Since $v \notin \Z^n$, $HBv \not\equiv 0 \pmod p$.
If all rows are tight, take $H$ to be any row of $pB^{-1}$ nonzero modulo $p$.
If a loose row has transformed row $f = \pm Q_i B^{-1}$, then $H = pf$ is
integral, satisfies $HB = \pm p Q_i \equiv 0 \pmod p$, and is nonzero modulo
$p$ because $f$ is nonintegral. If $Dr$ is a circuit of $\operatorname{col}(D)$,
then by \cref{lem:tu-basics}(a), $r$ is (up to sign) a column of the inverse
of a row basis of $D$. Replacing that basis row by $f$ gives a square minor of
the tableau matrix whose value is $\pm fr$, so $|fr| \le 3/p$ and hence
$|Hr| \le 3$.

For~(c), when $p = 3$ and every loose row is oriented so that its value at $v$
is $1/3$, we have $a_i + Q_i v = 1/3$, so
$3 F_i (Bv) = 3 Q_i v \equiv 1 \pmod 3$ for every row $F_i$ of $F$. Because
all rows of $3F$ lie in the same one-dimensional space modulo $3$ (the
annihilator of $B\Z^n$ modulo $3$), agreeing on $Bv$ forces them to have the
same reduction $\gamma \equiv 3F_i \pmod 3$, and the target residue is
$-\gamma(Bv) \equiv -1 \equiv 2 \pmod 3$. Every minor of
$\binom{D}{F}$ has magnitude at most $3/3 = 1$, establishing~(c).

For~(d), reordering the rows of $D$ as $D = \binom{I_n}{E_D}$ identifies
$\operatorname{col}(D)$ with the TU kernel $\ker([-E_D\ \ I])$. Because $D$
contains $I_n$, $y \mapsto Dy$ is a lattice isomorphism from $\Z^n$ onto
$\operatorname{col}(D) \cap \Z^{m_T}$. A nonzero vector $r \in K$ generates an
extreme ray of $K$ if and only if $Dr$ has inclusion-minimal support among
nonzero vectors in $\operatorname{col}(D) \cap \R_{\ge 0}^{m_T}$. Since
perturbing within the active kernel preserves nonnegativity on positive
entries, inclusion-minimal support in $\operatorname{col}(D)_{\ge 0}$ is
equivalent to inclusion-minimal support in $\operatorname{col}(D)$, that is,
being a positive circuit. By \cref{lem:tu-basics}(a) and~(c), every ray has
$Dr \in \{0, 1\}^{m_T}$, and every $y \in K$ decomposes into rays (integrally
when $y \in \Z^n$).
\end{proof}

Next we formalize how a low-cost congruence representative from \cref{thm:rep}
turns into either a qualifying integer point or a separating cut
\eqref{eq:margin}.

\statementspace[8]
\begin{lemma}[Enumerating nearby bit assignments]\label{lem:bit}
Let $K_* \ge 1$ be a fixed integer, let $t \in \Z$ be an objective threshold
for \eqref{eq:box-instance}, and let $u \in \R^n$ be a rational point of the
LP relaxation satisfying $\ell u \ge t$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose $J \subseteq \{1, \dots, m\}$ is a set of rows of $Q$ that are
  linearly independent over $\R$ but linearly dependent modulo $p$ for some
  $p \in \{2, 3\}$, and satisfy
  \[
    \sum_{i \in J} \min\{s_i(u), 1 - s_i(u)\} \le K_*.
  \]
  Then in time polynomial in $m$, $n$, and the encoding length of $u$ (for
  fixed $K_*$), one can either return a feasible integer solution $x$ of
  \eqref{eq:box-instance} with $\ell x \ge t$, or return a vector
  $\alpha \in \{-1, 0, 1\}^m$ such that
  $\alpha^\top (s(x) - s(u)) \ge 1$ for every feasible integer solution $x$
  satisfying $\ell x \ge t$.
\item Let $v$ be a fractional vertex of the LP relaxation of denominator
  $p \in \{2, 3\}$ with at least one loose row, and let $(B, D, H)$ be its
  chart from \cref{lem:chart}. Set $x' = DB(u - v) \ge 0$, and let $h$ be the
  row indexed by the rows of $D$ that agrees with $H$ on the $I_n$ rows of $D$
  and is $0$ elsewhere. If $a'$ is an integral row satisfying
  $a' w \equiv h w \pmod p$ for all $w \in \operatorname{col}(D) \cap \Z^{m_T}$
  and $|a'| x' \le K_*$, then a row set $J$ as in~\textup{(a)} can be
  computed in polynomial binary time.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with~(b). The integral linear form $a' D$ is congruent to $H$ modulo
$p$ on $\Z^n$ (since $h(Dy) = Hy$). Express $a' D$ as a combination of rows of
$D$ with minimum weighted $\ell_1$-norm under the nonnegative weights $x'$ by
solving an LP; by \cref{lem:tu-basics}(a), we obtain an integral row $a''$
supported on a set of linearly independent rows of $D$ such that
$a'' D = a' D$ and $|a''| x' \le |a'| x' \le K_*$. Let $J$ be the set of
original rows of $Q$ corresponding to the nonzero entries of $a''$, so the
rows $Q_J$ are linearly independent over $\R$. Since $D = TB^{-1}$ and
$HB \equiv 0 \pmod p$, we have
\[
  a'' T = a'' D B = a' D B \equiv H B \equiv 0 \pmod p.
\]
Not all entries of $a''$ are divisible by $p$, because
$a'' D \equiv H \not\equiv 0 \pmod p$. Reversing signs on rows of $T$ that
were complemented at $v$ gives a nonzero linear dependence of $Q_J$ modulo
$p$. Finally, for each $i \in J$, $x'_i$ is the distance from $s_i(u)$ to its
tight bit $s_i(v) \in \{0, 1\}$, which is at least
$\min\{s_i(u), 1 - s_i(u)\}$. Because $|a''_i| \ge 1$ for every $i \in J$,
\[
  \sum_{i \in J} \min\{s_i(u), 1 - s_i(u)\} \le \sum_{i \in J} x'_i
  \le |a''| x' \le K_*.
\]

For~(a), compute a nonzero vector $\mu \in \F_p^J$ with
$\sum_{i \in J} \mu_i Q_i \equiv 0 \pmod p$. For each $i \in J$, let
$\hat b_i \in \{0, 1\}$ be the bit nearest to $s_i(u)$ (breaking ties
arbitrarily). Enumerate all binary vectors $b \in \{0, 1\}^J$ differing from
$\hat b$ in at most $K_*$ coordinates; there are $\sum_{r=0}^{K_*} \binom{|J|}{r}
= O(m^{K_*})$ such vectors. Discard any $b$ that violates $b_i = 0$ for some
fixed row $i \in J \cap I_{\mathrm{fix}}$, or fails the modular compatibility
check $\sum_{i \in J} \mu_i (b_i - a_i) \equiv 0 \pmod p$.

For each surviving pattern $b$, solve the continuous LP maximizing $\ell x$
over the LP relaxation of \eqref{eq:box-instance} with the additional
equations $s_i(x) = b_i$ ($i \in J$), and \emph{without} the threshold
inequality $\ell x \ge t$. Because the box is bounded, any nonempty face has
an optimal vertex $x^*$. We claim that $x^*$ is integral. Indeed, the tight
rows at $x^*$ contain $Q_J$ and hence include a row basis $B^*$ of $Q$
containing $Q_J$. Since $Q_J$ is dependent modulo $p$, $p$ divides
$|\det B^*| \le 3$, so $|\det B^*| = p$. Extending $\mu$ by zeros on
$B^* \setminus J$ spans the unique one-dimensional left kernel of $B^*$
modulo $p$. Writing $b_i = s_i(x^*) \in \{0, 1\}$ for the tight bit at each
$i \in B^* \setminus J$, the integral vector
$r^* = (b_i - a_i)_{i \in B^*}$ satisfies $\mu^\top r^* \equiv 0 \pmod p$ by
the compatibility check, so $r^* \in B^* \Z^n$ (as in Step~1 of
\cref{prop:unit}), proving $x^* = (B^*)^{-1} r^* \in \Z^n$.

If any branch returns a vertex $x^*$ with $\ell x^* \ge t$, output $x^*$.
Otherwise, every feasible integer solution $x$ of \eqref{eq:box-instance} with
$\ell x \ge t$ must differ from $\hat b$ in at least $K_* + 1$ entries of $J$.
Define $\alpha \in \{-1, 0, 1\}^m$ by $\alpha_i = 1$ if $i \in J$ and
$\hat b_i = 0$, $\alpha_i = -1$ if $i \in J$ and $\hat b_i = 1$, and
$\alpha_i = 0$ otherwise. For every $w \in [0, 1]^m$,
$\sum_{i \in J} |w_i - \hat b_i| = \alpha^\top w + \sum_{i \in J} \hat b_i$.
Therefore every qualifying integer solution $x$ satisfies
\[
  \alpha^\top (s(x) - s(u))
  = \sum_{i \in J} |s_i(x) - \hat b_i| - \sum_{i \in J} |s_i(u) - \hat b_i|
  \ge (K_* + 1) - K_* = 1. \qedhere
\]
\end{proof}

\subsection{Testing an objective threshold with a trial parameter}\label{sub:threshold}

Fix a trial integer $\widehat R \ge 2$ and set $\widehat K = 2340 \widehat R$.
We first describe the inner price-search subroutine at a denominator-$3$
vertex, and then assemble the full threshold test.

\statementspace[8]
\begin{lemma}[Inner price search at a denominator-$3$ vertex]\label{lem:denom3-test}
Assume \cref{thm:rep,thm:mass}, let $\widehat R \ge 2$, and set
$\widehat K = 2340\widehat R$. Let $t \in \Z$, let $u$ be a rational point of
the LP relaxation of \eqref{eq:box-instance} with $\ell u \ge t$, and let $v$
be a vertex of denominator $3$ of the LP relaxation with at least one loose
row. Let $(B, D, F, \gamma)$ be its chart from \cref{lem:chart}, and set
$z = B(u - v) \in Q_3$ and $x' = Dz$. Suppose $L \in \R^{1 \times n}$ is a
linear form nonnegative on $K$ with $Lz \le 2$ such that every integral
$y \in Q_3 \cap \Z^n$ satisfying $\gamma y \equiv 2 \pmod 3$ and $Ly \le 1$ yields a feasible integer solution $x = v + B^{-1}y$ of
\eqref{eq:box-instance} with $\ell x \ge t$.

In polynomial binary time (for fixed $\widehat R$), we can return one of three
outcomes:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a feasible integer solution $x$ of \eqref{eq:box-instance} with
  $\ell x \ge t$;
\item a vector $\alpha \in \{-1, 0, 1\}^m$ satisfying
  $\alpha^\top(s(x) - s(u)) \ge 1$ for every qualifying integer solution $x$;
  or
\item a certificate that the price system
  \begin{equation}\label{eq:prices}
    0 \le c \le \mathbf{1}, \qquad c x' \le \widehat R, \qquad
    cDr \ge 1 \quad \text{for every charged ray } r \text{ of } K
  \end{equation}
  is infeasible. Whenever $\widehat R \ge R$ (where $R$ is the constant in
  \cref{thm:mass}), outcome~\textup{(iii)} guarantees that a qualifying
  integer solution exists.
\end{enumerate}
\end{lemma}

\begin{proof}
Run \cref{lem:distance} on the explicit polytope
$X = \{c \in [0, 1]^{m_T} : cx' \le \widehat R\}$ with hidden set $S$ equal to
the feasible set of \eqref{eq:prices}. Given a rational query $c \in X$
(an optimal vertex of the inner $\ell_\infty$ LP at a grid point, hence of
short binary length), minimize $(cD)y$ over $y \in \Z^n$ satisfying
$0 \le Dy \le \mathbf{1}$ (omitting fixed-row constraints) and each nonzero
residue $\gamma y \equiv r_0 \pmod 3$ using \eqref{eq:tu-label} (setting
$w = Dy \in \operatorname{col}(D) \cap \{0, 1\}^{m_T}$). Ignore any residue
class that is infeasible.
\begin{itemize}
\item If one of the two nonzero residue classes yields a binary vector $q$
  with $cq < 1/2$, return $q \in [0, 1]^{m_T}$ as a separating vector for
  \cref{lem:distance}. Indeed, by \cref{lem:chart}(d), $q$ decomposes
  integrally into rays of $K$, and since $q$ is charged at least one ray in
  the decomposition is charged. Thus every $c^* \in S$ satisfies
  $c^* q \ge 1$, giving $(c^* - c) q \ge 1/2$.
\item Otherwise every binary charged vector in $\operatorname{col}(D)$ has
  price at least $1/2$ under $c$. Then $2c$ satisfies $2c(Dr) \ge 1$ for every
  charged ray $r$ of $K$, with cost $(2c)x' \le 2\widehat R$. Applying
  \cref{thm:rep} to $V = \operatorname{col}(D)$, $p = 3$, $h$ (agreeing with
  $H$ on the $I_n$ coordinates and $0$ elsewhere), $x'$, and $2c$ produces an
  integral representative $a'$ with
  $|a'| x' \le 1170(2\widehat R) = \widehat K$. Applying \cref{lem:bit}(b) and
  then \cref{lem:bit}(a) yields outcome~(i) or~(ii) and halts the inner
  search.
\end{itemize}
If \cref{lem:distance} does not halt early, it certifies that
$S = \varnothing$, giving outcome~(iii).

Finally, suppose $\widehat R \ge R$ and no qualifying integer solution exists.
Then no integral $y \in Q_3$ satisfies $\gamma y \equiv 2 \pmod 3$ and
$Ly \le 1$. By \cref{thm:mass}, every nonnegative decomposition of $z$ into
rays of $K$ puts total coefficient at most $R$ on the charged rays. Consider
the LP maximizing the total weight $\sum_r \lambda_r$ of a nonnegative
combination of charged rays subject to $\sum_r \lambda_r Dr \le x'$. Because
the unused nonnegative slack $x' - \sum_r \lambda_r Dr \in \operatorname{col}(D)$
splits into rays by \cref{lem:chart}(d), every feasible packing extends to a
ray decomposition of $z$, so the LP optimum is at most $R$. By LP duality,
there exists $c \in \R_{\ge 0}^{m_T}$ with $cx' \le R \le \widehat R$ and
$cDr \ge 1$ for every charged ray $r$. Truncating each entry of $c$ to
$\min(c_i, 1)$ preserves $cx' \le \widehat R$ and, since $Dr$ is binary,
also preserves $cDr \ge 1$ for every charged ray $r$. Thus the truncated
vector lies in $S$. By
contraposition, $S = \varnothing$ implies that a qualifying integer solution
exists.
\end{proof}

\statementspace[8]
\begin{lemma}[Testing a threshold with a trial parameter]\label{lem:threshold-test}
Assume \cref{thm:rep,thm:mass}. Given a short instance
\eqref{eq:box-instance}, an integral threshold $t \in \Z$, and a trial
integer $\widehat R \ge 2$, there is a polynomial binary-time procedure (for
fixed $\widehat R$) that returns either \emph{yes} or \emph{no}, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item whenever it returns \emph{no}, \eqref{eq:box-instance} has no feasible
  integer solution with $\ell x \ge t$ (for every $\widehat R \ge 2$);
\item whenever $\widehat R \ge R$, the answer is exact.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $\widehat K = 2340 \widehat R$. First solve the LP relaxation of
\eqref{eq:box-instance} \emph{without} the threshold inequality, maximizing
$\ell x$. If the LP is infeasible or its maximum is strictly below $t$, return
\emph{no}. Otherwise let $v_0$ be an optimal vertex. If $v_0$ is integral,
return \emph{yes}.

Assume $v_0$ is fractional, with denominator $p_0 \in \{2, 3\}$, and set the
optimality gap
\[
  g = \ell v_0 - t \ge 0.
\]
Let $(B_0, D_0, H_0)$ be the chart at $v_0$ from \cref{lem:chart}. By LP
duality, there exist optimal nonnegative dual multipliers $\lambda_i \ge 0$ on
the tight inward rows at $v_0$ such that
\[
  \ell v_0 - \ell x = \sum_i \lambda_i (D_0 B_0 (x - v_0))_i
\]
for all $x$ satisfying the fixed-row equations, with $\lambda_i = 0$ on fixed
rows (since their displacements vanish).

If all rows of \eqref{eq:box-instance} are tight at $v_0$, then in the chart
at $v_0$ the entire problem \eqref{eq:box-instance} is just minimizing
$(\lambda D_0) y$ over $y \in \Z^n$ satisfying $0 \le D_0 y \le \mathbf{1}$,
the fixed-row equations, and the target congruence modulo $p_0$. Solve this
directly via \eqref{eq:tu-label} and return \emph{yes} if the minimum is at
most $g$, and \emph{no} otherwise.

Assume now that at least one row is loose at $v_0$. Run \cref{lem:distance} on
the image $X = \{s(x) : x \text{ LP-feasible for \eqref{eq:box-instance} and }
\ell x \ge t\} \subseteq [0, 1]^m$, with hidden set $S$ consisting of the row
vectors $s(x)$ of qualifying integer solutions. On any query $s(u) \in X$,
recover $u$ uniquely by full column rank of $Q$, and branch according to
$p_0$:

\paragraph{Case 1: $p_0 = 2$.}
(Note that the ray $r$, minimum loss $\delta$, and shifted vertex $v$ below
depend only on $v_0$ and may be computed once before the outer loop.)
Using \eqref{eq:tu-label}, minimize $(\lambda D_0) r$ over $r \in \Z^n$
satisfying $0 \le D_0 r \le \mathbf{1}$, vanishing on all fixed rows, and
having odd residue $H_0 r \equiv 1 \pmod 2$, breaking ties in favor of the
fewest ones in $D_0 r$ (by clearing the common denominator of $\lambda$,
multiplying by $m + 1$, and adding $\mathbf{1}^\top D_0 r$). If this problem is
infeasible or its minimum loss $\delta$ satisfies $\delta > g$, then no
qualifying integer solution exists; halt and return \emph{no}.

Otherwise let $D_0 r$ be the selected optimizer. Then $r$ is a ray of $K_0$:
in an integral ray decomposition of $D_0 r$, at least one summand $r'$ is odd,
respects fixed rows, has loss at most $\delta$, and would have strictly fewer
ones if the decomposition had more than one term. If $v_0 + B_0^{-1} r$
satisfies all loose bounds of \eqref{eq:box-instance}, it is a qualifying
integer solution; halt and return \emph{yes}.

Next, suppose $\delta > 0$ and $g \le 2\delta$. Define prices $c_i$ on the
tight rows at $v_0$ by $c_i = \lambda_i / \delta$ on non-fixed rows and
$c_i = 1$ on fixed rows. Every odd ray $q$ either violates a fixed row (paying
at least $1$) or respects all fixed rows (paying at least $\delta/\delta = 1$
by optimality of $r$). At $x'_0 = D_0 B_0 (u - v_0)$, the fixed rows vanish,
so $c x'_0 = (\ell v_0 - \ell u)/\delta \le g/\delta \le 2$. Applying
\cref{thm:rep} with $p = 2$ gives an integral representative of cost at most
$1170 \cdot 2 = 2340 < \widehat K$, and \cref{lem:bit} either returns a
qualifying integer solution (halt with \emph{yes}) or returns a valid
separating cut \eqref{eq:margin} for the outer search.

In the remaining subcase, either $\delta = 0$ or $g > 2\delta$. Set
$v = v_0 + \frac13 B_0^{-1} r$. Because $D_0 r$ is binary, every row tight at
$v_0$ takes value $0$ or $1/3$ at $v$, and since $r$ is a ray, the rows
remaining at $0$ have rank $n - 1$. Every loose row starts at $1/2$ at $v_0$,
and by \cref{lem:chart}(b) its full change along $B_0^{-1} r$ is an odd
half-integer of magnitude at most $3/2$, hence $\pm 1/2$ or $\pm 3/2$. Because
$v_0 + B_0^{-1} r$ violated some loose bound, at least one loose row changes
by $\pm 3/2$. Every such row reaches $0$ or $1$ at $v$, while those changing
by $\pm 1/2$ land in $\{1/3, 2/3\}$. Any newly tight row is nonzero on
$B_0^{-1}r$, so the tight rows at $v$ have rank $n$ and $v$ is a vertex
of the LP relaxation. Moreover, some tight row at $v_0$ changed from $0$ to
$1/3$ (since $r \ne 0$), so $v$ has denominator $3$ and at least one loose
row. We proceed to Case~2 using this vertex $v$ and the value $\delta$.

\paragraph{Case 2: $p_0 = 3$ (or transfer from Case 1).}
If $p_0 = 3$, set $v = v_0$ and $\delta = 0$. Let $(B, D, F, \gamma)$ be the
chart at $v$ from \cref{lem:chart}, and set $z = B(u - v) \in Q_3$. Every row
tight at $v_0$ is either \emph{common} (still tight at $v$, with inward
displacement $(Dy)_i$ equal to its old inward displacement at $v_0$, which
includes all fixed rows since $r$ vanished on them) or \emph{lost} (moved from
$0$ to $1/3$ during the transfer, with total multiplier
$\sum_{\text{lost}} \lambda_i = \delta$). Define the loss form $L$ on $K$ by
\[
  Ly =
  \begin{cases}
    \dfrac{1}{g - \delta}\displaystyle\sum_{i\text{ common}} \lambda_i (Dy)_i
    + 2 \sum_{i \in I_{\mathrm{fix}}} (Dy)_i, & \text{if } g > 0,\\[1.2em]
    2\displaystyle\sum_{\substack{i\text{ common}\\ \lambda_i > 0}} (Dy)_i
    + 2 \sum_{i \in I_{\mathrm{fix}}} (Dy)_i, & \text{if } g = 0.
  \end{cases}
\]
Clearly $L$ is nonnegative on $K$. At $z = B(u - v)$, the fixed rows vanish;
if $g > 0$, then $g - \delta > g/2$ (either $\delta = 0$ or $g > 2\delta$), so
$Lz \le (\ell v_0 - \ell u)/(g - \delta) \le g/(g - \delta) \le 2$; if
$g = 0$, then $\ell u = \ell v_0$ forces $(Dz)_i = 0$ whenever $\lambda_i > 0$,
so $Lz = 0 \le 2$.

Conversely, let $y \in Q_3 \cap \Z^n$ satisfy $\gamma y \equiv 2 \pmod 3$ and
$Ly \le 1$, and set $x = v + B^{-1}y \in \Z^n$. Because $(Dy)_i \in \Z_{\ge 0}$
and $2\sum_{i \in I_{\mathrm{fix}}} (Dy)_i \le 1$, $x$ satisfies every fixed
row. If $g > 0$, then $\sum_{i\text{ common}} \lambda_i (Dy)_i \le g - \delta$,
while each lost row has value at most $1$ at $x$, contributing at most
$\delta$; hence $\ell v_0 - \ell x \le (g - \delta) + \delta = g$, so
$\ell x \ge t$. If $g = 0$, then $\delta = 0$ as well, so $\lambda_i = 0$ on
all lost rows, and $Ly \le 1$ with integrality forces $(Dy)_i = 0$ on every
common row with $\lambda_i > 0$, giving $\ell x = \ell v_0 = t$.

Thus the hypotheses of \cref{lem:denom3-test} hold. Call
\cref{lem:denom3-test}: on outcome~(i), halt and return \emph{yes}; on
outcome~(ii), pass the separating vector $\alpha$ to the outer
\cref{lem:distance} loop; on outcome~(iii), halt and return \emph{yes}.

If the outer \cref{lem:distance} loop certifies $S = \varnothing$, return
\emph{no}. Because every separating vector produced by \cref{lem:bit} and
every direct infeasibility check is valid independently of $\widehat R$, a
\emph{no} answer is always correct. The only step that relies on
$\widehat R \ge R$ is concluding \emph{yes} from outcome~(iii) of
\cref{lem:denom3-test}, so when $\widehat R \ge R$ every answer is exact.
Since the nesting depth of \cref{lem:distance} is $2$ and grid rounding bounds
every LP input length, the total running time is polynomial in the input bit
length for fixed $\widehat R$.
\end{proof}

\subsection{Recovering an optimizer without knowing \texorpdfstring{$R$}{R}}\label{sub:recovery}

\statementspace[6]
\begin{theorem}[Optimization in a unit box]\label{thm:decision}
Assuming \cref{thm:rep,thm:mass}, the unit-box integer program
\eqref{eq:box-instance} can be solved in polynomial binary time, returning an
optimal integer solution whenever one exists.
\end{theorem}

\begin{proof}
Because $Q$ has full column rank, solving for $x$ on a row basis of $Q$ shows
that every feasible point of \eqref{eq:box-instance} satisfies
$|\ell x| \le B_*$, where
\[
  B_* = n!\,\max\bigl(1,\ \|Q\|_{\max},\ 1 + \|a\|_\infty\bigr)^n\, \|\ell\|_1
\]
has binary encoding length polynomial in the input length.

Initialize $\widehat R = 2$ and repeat the following trial procedure:
\begin{enumerate}
\item Call \cref{lem:threshold-test} with parameter $\widehat R$ at threshold
  $t = -B_*$. If it returns \emph{no}, then by \cref{lem:threshold-test}(a)
  the problem is unconditionally infeasible; halt and report infeasibility.
\item Otherwise maintain an interval $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$
  initialized to $[-B_*, B_* + 1]$ such that $t_{\mathrm{lo}}$ received
  \emph{yes} and $t_{\mathrm{hi}}$ has no qualifying integer solution. While
  $t_{\mathrm{hi}} - t_{\mathrm{lo}} > 1$, test
  $t_{\mathrm{mid}} = \lfloor(t_{\mathrm{lo}} + t_{\mathrm{hi}})/2\rfloor$
  with \cref{lem:threshold-test}; set $t_{\mathrm{lo}} = t_{\mathrm{mid}}$ on
  \emph{yes} and $t_{\mathrm{hi}} = t_{\mathrm{mid}}$ on \emph{no}. At
  termination $t_{\mathrm{hi}} = t_{\mathrm{lo}} + 1$, and by
  \cref{lem:threshold-test}(a) no feasible integer solution has objective
  strictly greater than $t^* = t_{\mathrm{lo}}$ (even if provisional
  \emph{yes} answers were nonmonotone).
\item To recover a solution of value at least $t^*$, iterate over all
  non-fixed rows $i \notin I_{\mathrm{fix}}$ in order. Tentatively fix
  $s_i(x) = 0$ and test threshold $t^*$ using \cref{lem:threshold-test} with
  $\widehat R$; if it returns \emph{yes}, keep $s_i(x) = 0$, and otherwise
  complement row $i$ and fix $1 - s_i(x) = 0$ (fixing $s_i(x) = 1$).
\item Solve the resulting linear system $s(x) = b^*$ (uniquely determined, if
  consistent, by full column rank of $Q$) and check directly whether $x$ is
  integral, satisfies \eqref{eq:box-instance}, and achieves $\ell x \ge t^*$.
  If all checks pass, $x$ is guaranteed optimal (since no feasible integer
  point exceeds $t^*$); halt and return $x$.
\item If any check fails, double $\widehat R$ and restart from Step~1.
\end{enumerate}
Once $\widehat R \ge R$, \cref{lem:threshold-test}(b) ensures that every
threshold answer is exact; hence Step~1 detects infeasibility if the problem
is infeasible, Step~2 finds the true optimum $t^*$, and Step~3 preserves
feasibility at every bit-fixing step so Step~4 succeeds. Therefore the trial
loop executes at most $\lceil \log_2 R \rceil$ times, with $\widehat R < 2R$
throughout. Each trial performs $O(\log(B_* + 2) + m)$ calls to
\cref{lem:threshold-test}, yielding a polynomial binary-time algorithm.
\Cref{fig:alg} summarizes the overall procedure.
\end{proof}

\begin{figure}[!htb]
\centering
\setlength{\fboxsep}{8pt}%
\fbox{\begin{minipage}{.93\linewidth}
\small
\textbf{Procedure} \textsc{ThresholdTest}$(a, Q, I_{\mathrm{fix}}, \ell, t, \widehat R)$
\begin{enumerate}[label=\arabic*.,leftmargin=1.5em,itemsep=2pt,topsep=3pt]
\item Solve the LP $\max\{\ell x : 0 \le s(x) \le \mathbf{1},\ s_{I_{\mathrm{fix}}}(x) = 0\}$ for a vertex $v_0$; return \emph{no} if infeasible or $\ell v_0 < t$, and \emph{yes} if $v_0 \in \Z^n$.
\item If all rows are tight at $v_0$, minimize $\ell v_0 - \ell x$ in the chart via \eqref{eq:tu-label}; return \emph{yes} if and only if the minimum is at most $g = \ell v_0 - t$.
\item If $p_0 = 2$, find a minimum-loss, fewest-ones odd ray $r$ respecting $I_{\mathrm{fix}}$ via \eqref{eq:tu-label} (loss $\delta$); return \emph{no} if infeasible or $\delta > g$, and \emph{yes} if $v_0 + B_0^{-1}r$ satisfies all loose bounds.
\item Run \cref{lem:distance} on $X = \{s(x) : \text{LP-feasible and } \ell x \ge t\}$; on each query $s(u)$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em,itemsep=1pt,topsep=1pt]
  \item If $p_0 = 2$, $\delta > 0$, and $g \le 2\delta$: apply \cref{thm:rep} ($p = 2$) and \cref{lem:bit}; return \emph{yes} or pass the cut \eqref{eq:margin} to the outer search.
  \item Otherwise pass to the denominator-$3$ vertex $v$ ($v_0$ if $p_0 = 3$, or $v_0 + \frac13 B_0^{-1}r$ if $p_0 = 2$), form $z = B(u - v)$ and $x' = Dz$, and run the inner \cref{lem:distance} search on \eqref{eq:prices}: test each price query $c$ via \eqref{eq:tu-label} (returning a violated binary vector $q$ if $cq < 1/2$, or invoking \cref{thm:rep} and \cref{lem:bit} on $2c$ otherwise). Return \emph{yes} if \eqref{eq:prices} is certified empty or an integer point is found; otherwise pass the cut \eqref{eq:margin} to the outer search.
  \end{enumerate}
\item If the outer \cref{lem:distance} loop certifies $S = \varnothing$, return \emph{no}.
\end{enumerate}
\vspace{4pt}
\textbf{Procedure} \textsc{OptimizeUnitBox}$(a, Q, I_{\mathrm{fix}}, \ell)$
\begin{enumerate}[label=\arabic*.,leftmargin=1.5em,itemsep=2pt,topsep=3pt]
\item Set $\widehat R \leftarrow 2$ and compute the objective bound $B_*$.
\item Repeat:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em,itemsep=1pt,topsep=1pt]
  \item If \textsc{ThresholdTest}$(\dots, -B_*, \widehat R)$ returns \emph{no}, return \emph{infeasible}.
  \item Binary search $[t_{\mathrm{lo}}, t_{\mathrm{hi}}] = [-B_*, B_* + 1]$ using \textsc{ThresholdTest} to find $t^* = t_{\mathrm{lo}}$ with $t_{\mathrm{hi}} = t^* + 1$.
  \item For each $i \notin I_{\mathrm{fix}}$, run \textsc{ThresholdTest} at $t^*$ with $s_i(x)$ tentatively fixed to $0$. Keep $0$ on \emph{yes} and fix $s_i(x) = 1$ otherwise.
  \item Solve the fixed system for $x$; if $x$ is integral, feasible, and $\ell x \ge t^*$, return $x$. Otherwise set $\widehat R \leftarrow 2\widehat R$.
  \end{enumerate}
\end{enumerate}
\end{minipage}}
\caption{Summary of the unit-box optimization algorithm (\cref{lem:denom3-test,lem:threshold-test,thm:decision}).}
\label{fig:alg}
\end{figure}

\begin{proof}[Proof of \cref{thm:main}]
Combine \cref{prop:unit} with \cref{thm:decision}. The single call to
\cref{thm:decision} runs on short data of dimension $O(mn)$ in polynomial
binary time, and all preceding operations in \cref{prop:unit} are strongly
polynomial with polynomial intermediate bit lengths.
\end{proof}

\section{Representing a congruence on a TU kernel}\label{sec:rep}

This section proves \cref{thm:rep}. We also isolate two intermediate
propositions---one extracting a low-cost congruence representative from a
signed support decomposition (\cref{prop:rep-from-split}), and one producing
an internal $p$-coloring whose color forms vanish on all cheap circuits
(\cref{prop:coloring-switch})---that will be reused directly in
\cref{sec:round,sec:negative}.

Throughout this section we use the TU-kernel properties of
\cref{lem:tu-basics}. Given a TU kernel $V \subseteq \R^N$ and an integral
congruence row $h \in \Z^{1 \times N}$, we call the induced homomorphism
$\chi : V \cap \Z^N \to \Z/p\Z$ given by $\chi(y) = hy \bmod p$ the
\emph{character} of $h$ on $V$. For a nonnegative vector $x \in V$, the cost
of a coordinate representative $a \in \R^{1 \times N}$ is $|a|x = \sum_i |a_i| x_i$.
By LP duality (subtracting the lower-bound dual multipliers from the
upper-bound dual multipliers), any linear form $g$ on $V$ satisfies
\begin{equation}\label{eq:box-dual}
  \max\bigl\{gz : z \in V,\ -x \le z \le x\bigr\}
  = \min\bigl\{|a|x : a \in \R^{1 \times N},\ a|_V = g\bigr\}.
\end{equation}
When $g$ is integral on $V \cap \Z^N$, \cref{lem:tu-basics}(a) ensures that
the minimum on the right-hand side is attained by an integral row $a$ (which
can be found in polynomial time by reducing an optimal representation to
linearly independent positions). Our task is therefore to construct an
integral form $g$ on $V$ inducing the character $\chi$ modulo $p$ whose
maximum on the symmetric box $\{z \in V : |z| \le x\}$ is bounded by
$1170\,cx$.

\subsection{Projecting away two tight supports}\label{sub:rep-proj}

Let $V \subseteq \R^N$, $p \in \{2, 3\}$, $h \in \Z^{1 \times N}$ with
$|hq| \le 3$ on all circuits $q$ of $V$, and $x \in V_{\ge 0}$ be as in
\cref{thm:rep}. We first state the main structural reduction from a signed
support decomposition of $x$; \cref{thm:rep} follows from it by solving a
single LP.

\statementspace[8]
\begin{proposition}[Representative from a signed support decomposition]\label{prop:rep-from-split}
Let $p \in \{2, 3\}$, let $V \subseteq \R^N$ be a TU kernel, let
$h \in \Z^{1 \times N}$ satisfy $|hq| \le 3$ on every circuit $q$ of $V$, and
let $x \in V_{\ge 0}$. Suppose we are given vectors $y, z \in V_{\ge 0}$ with
$y + z \le x$, a row $b \in \R_{\ge 0}^{1 \times N}$ satisfying $bq \ge 30$ on
every positive charged circuit $q$ of $V$, and a row $a \in \R^{1 \times N}$
satisfying $|a| \le b$ entrywise and $a|_V = h|_V$, such that
\[
  a_i = b_i \quad \text{for } i \in U = \supp(y), \qquad
  a_i = -b_i \quad \text{for } i \in \supp(z).
\]
Set $R' = \supp(z) \setminus U$, $E = (U \cup R')^c$, and let
$W_0 \ge b_E x_E / 30$. Then there exists an integral row
$a^* \in \Z^{1 \times N}$ satisfying
\[
  a^* v \equiv hv \pmod p \quad \text{for all } v \in V \cap \Z^N,
  \qquad |a^*| x \le 1170\, W_0.
\]
Moreover, given the TU matrix, $p$, $h$, and rational $x, y, z, a, b$, we
can compute such a row $a^*$ in polynomial binary time.
\end{proposition}

Before proving \cref{prop:rep-from-split}, we verify that it immediately
implies \cref{thm:rep}.

\begin{proof}[Proof of \cref{thm:rep} from \cref{prop:rep-from-split}]
Set $W_0 = cx$. If $W_0 = 0$, then $cq = 0$ on every positive circuit $q$
supported in $\supp(x)$, so no such circuit is charged. By
\cref{lem:tu-basics}(c), positive circuits generate the lattice supported in
$\supp(x)$, so $\chi$ vanishes on $\ker(V \to V|_{\supp(x)^c})$ and descends
to $V|_{\supp(x)^c}$ via an integral section (\cref{lem:tu-basics}(b)).
Representing $\chi$ on a coordinate basis of $V|_{\supp(x)^c}$ by taking
residues in $\{-1, 0, 1\}$ on the lifted unit vectors and extending by $0$ on
$\supp(x)$ yields an integral representative $a^*$ with $|a^*|x = 0$.

Assume $W_0 > 0$, and solve the rational LP
\[
  \max\bigl\{h(y - z) - 30c(y + z) : y, z \in V,\ y \ge 0,\ z \ge 0,\ y + z \le x\bigr\}.
\]
Let $(y, z)$ be an optimal primal solution, and let $\lambda \in \R_{\ge 0}^{1\times N}$
(for $y + z \le x$) and $\alpha, \beta \in \R_{\ge 0}^{1\times N}$ (for
$-y \le 0$ and $-z \le 0$) be optimal dual multipliers. Dual feasibility for
$y, z \in V$ states that $\alpha = 30c + \lambda - h$ and
$\beta = 30c + \lambda + h$ as linear forms on $V$. Define the row vectors
\[
  b = \frac{\alpha + \beta}{2} \in \R_{\ge 0}^{1 \times N}, \qquad
  a = \frac{\beta - \alpha}{2} \in \R^{1 \times N}.
\]
Then $b - a = \alpha \ge 0$ and $b + a = \beta \ge 0$, so $|a| \le b$
entrywise. On $V$, we have $a = h$ and $b = 30c + \lambda$; hence every
positive charged circuit $q$ of $V$ satisfies $bq = 30cq + \lambda q \ge 30$.
By complementary slackness, $\alpha_i y_i = 0$ gives $a_i = b_i$ on
$U = \supp(y)$, $\beta_i z_i = 0$ gives $a_i = -b_i$ on $\supp(z)$, and
$\lambda(x - y - z) = 0$. Since $x - y - z \in V_{\ge 0}$ agrees with $x$ on
$E = (U \cup \supp(z))^c$ and $b \ge 0$, we obtain
\[
  b_E x_E \le b(x - y - z) = (30c + \lambda)(x - y - z)
  = 30c(x - y - z) \le 30cx = 30 W_0.
\]
Applying \cref{prop:rep-from-split} completes the proof.
\end{proof}

We now begin the proof of \cref{prop:rep-from-split}. Call coordinates in $E$
\emph{exterior} and coordinates in $U \cup R'$ \emph{internal}. Let
$V_E = V|_E$ be the coordinate projection of $V$ onto $E$. The first lemma
shows that the character descends cleanly to $V_E$ while preserving a large
lower bound on the exterior price $b_E$ of every charged positive circuit.

\statementspace[6]
\begin{lemma}[Descending to the exterior projection]\label{lem:exterior}
Under the hypotheses of \cref{prop:rep-from-split}, the character $\chi$ of
$h$ modulo $p$ vanishes on $\ker(V \to V_E) \cap \Z^N$ and therefore descends
to a character $\chi_E : V_E \cap \Z^E \to \Z/p\Z$. Moreover, every positive
circuit $q$ of $V_E$ that is charged under $\chi_E$ satisfies $b_E q \ge 18$.
\end{lemma}

\begin{proof}
We project out $U$ and $R'$ in two stages. First, on $U = \supp(y)$, we have
$a_U = b_U$, so every positive circuit $q$ of $V$ supported in $U$ satisfies
$bq = b_U q_U = a_U q_U = hq \le 3 < 30$. Hence no positive circuit supported
in $U$ is charged. By \cref{lem:tu-basics}(c), positive circuits generate the
sublattice of $V \cap \Z^N$ supported in $U$, so $\chi$ vanishes on
$\ker(V \to V|_{U^c}) \cap \Z^N$ and descends to $V|_{U^c}$.

Second, let $q_1$ be any positive circuit of $V|_{U^c}$ supported in $R'$. By
\cref{lem:tu-basics}(d) applied to the positive support $U = \supp(y)$, $q_1$
lifts to two circuits $A^+$ and $A^-$ of $V$ with $A^+_U \ge 0$ and
$A^-_U \le 0$. Because $A^+_{R'} = A^-_{R'} = (q_1)_{R'} \ge 0$ and both
circuits vanish on $E$, we use $a_{R'} = -b_{R'}$ and $a_U = b_U$ to compute:
\[
  b_{R'} A^-_{R'} = -a_{R'} A^-_{R'} = -h A^- + a_U A^-_U
  = -h A^- + b_U A^-_U \le -h A^- \le 3,
\]
since $b_U \ge 0$ and $A^-_U \le 0$. Likewise, $A^+ - A^-$ is supported in $U$
with $(A^+ - A^-)_U \ge 0$, so
\[
  b_U A^+_U \le b_U (A^+ - A^-)_U = a_U (A^+ - A^-)_U = h(A^+ - A^-) \le 6.
\]
Combining the two bounds gives $b A^+ = b_{R'} A^+_{R'} + b_U A^+_U \le 3 + 6 = 9 < 30$.
Thus $A^+$ cannot be charged, so $q_1$ is neutral. Since $z|_{U^c}$ is
nonnegative with support $R'$, \cref{lem:tu-basics}(c) implies that $\chi$
descends to $V_E = V|_E$.

Now let $q$ be any positive circuit of $V_E$ that is charged under $\chi_E$.
Applying \cref{lem:tu-basics}(d) first to $R'$ (covered by $z|_{U^c}$) and
then to $U$ (covered by $y$) yields two circuits $A$ and $B$ of $V$ projecting
to $q$ such that $A_{R'} \ge 0$, $A_U \le 0$ and $B_{R'} \le 0$, $B_U \ge 0$.
Because $B - A$ vanishes on $E$,
\[
  b_{R'}(A - B)_{R'} + b_U(B - A)_U
  = -a_{R'}(A - B)_{R'} + a_U(B - A)_U
  = a(B - A) = h(B - A) \le 6.
\]
Since $(A - B)_{R'} \ge A_{R'} \ge 0$ and $(B - A)_U \ge -A_U \ge 0$, each
nonnegative term on the left is at most $6$; in particular,
$b_{R'} A_{R'} \le 6$. Next, take the projection $A|_{U^c}$ and apply
\cref{lem:tu-basics}(d) to lift it through $U$ to a circuit $A'$ of $V$ with
$A'_U \ge 0$ (and $A'_{R'} = A_{R'} \ge 0$, $A'_E = q \ge 0$). Then $A'$ is a
positive charged circuit of $V$, and $A' - A$ is supported in $U$ with
$(A' - A)_U \ge A'_U \ge 0$, so
\[
  b_U A'_U \le b_U (A' - A)_U = a_U (A' - A)_U = h(A' - A) \le 6.
\]
Therefore $30 \le b A' = b_E q + b_{R'} A_{R'} + b_U A'_U \le b_E q + 12$,
which gives $b_E q \ge 18$.
\end{proof}

\subsection{Internal \texorpdfstring{$p$}{p}-colorings and exchange forms}\label{sub:rep-coloring}

We now set up the internal $p$-coloring framework in a general form that
serves both \cref{prop:rep-from-split} and the rainbow coloring lemma of
\cref{sec:round}.

\paragraph{Standing setup for internal coloring.}
Let $p \in \{2, 3\}$ and let $\widetilde V \subseteq \R^{I \sqcup E'}$ be a TU
kernel on disjoint coordinate sets $I$ (\emph{internal}) and $E'$
(\emph{exterior}), with exterior projection $V_{E'} = \widetilde V|_{E'}$ and
internal kernel $K_{\mathrm{int}} = \ker(\widetilde V \to V_{E'})$. Let
$r_{E'} \in \Z^{1 \times E'}$ be an integral row with support
$J = \supp(r_{E'}) \subseteq E'$, and define the \emph{gain}
\[
  \ell(v) = \mathbf{1}^\top v_I + r_{E'} v_{E'} \qquad (v \in \widetilde V).
\]
Assume that:
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $|\ell(q)| \le 3$ for every circuit $q$ of $\widetilde V$;
\item $K_{\mathrm{int}}$ contains a vector strictly positive on $I$, and
  $\ell(v) \equiv 0 \pmod p$ for every $v \in K_{\mathrm{int}} \cap \Z^{I \sqcup E'}$;
\item setting $V_{E',0} = \{q \in V_{E'} : q_J = 0\}$, every connected
  component of $V_{E',0}$ (after discarding identically zero coordinates) has
  a nontrivial character $\chi_{E'}(q) = \ell(v) \bmod p$ (where $v$ lifts $q$
  to $\widetilde V$); we call these \emph{working components};
\item we are given a price $b_{E'} \in \R_{\ge 0}^{1 \times E'}$ and constants
  $\beta_0 > 0$ and $0 < \delta_0 \le \beta_0 / 216$ such that
  $b_{E'} q \ge \beta_0$ for every positive charged circuit $q$ of $V_{E',0}$.
\end{enumerate}
Under~(C1) and~(C2), every positive circuit $q$ of $K_{\mathrm{int}}$ is
supported in $I$ and satisfies $0 < \ell(q) = \mathbf{1}^\top q_I \le 3$ and
$p \mid \ell(q)$, so $q$ has \emph{exact size $p$}. Since $p \in \{2, 3\}$,
all positive circuits of $K_{\mathrm{int}}$ can be listed in polynomial time
by testing the indicator of every $p$-subset of $I$ for membership in
$K_{\mathrm{int}}$ (any such indicator in $K_{\mathrm{int}}$ is necessarily
primitive).

A \emph{valid $p$-coloring} of $I$ is a partition of $I$ into $p$ color
classes $I_1, \dots, I_p$ such that every positive circuit of
$K_{\mathrm{int}}$ contains one position of each color. Given a valid
$p$-coloring, define the $p$ \emph{color forms} on $\widetilde V$ by
\begin{equation}\label{eq:color-forms}
  G_i(v) = \ell(v) - p \sum_{e \in I_i} v_e \qquad (i = 1, \dots, p).
\end{equation}

\statementspace[6]
\begin{lemma}[Existence of a valid coloring and exchange forms]\label{lem:color-exist}
Under \textup{(C1)--(C2)}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item A valid $p$-coloring of $I$ exists and can be computed in polynomial
  binary time.
\item For any valid $p$-coloring, each $G_i$ vanishes on $K_{\mathrm{int}}$
  and therefore descends to an integral linear form on $V_{E'} \cap \Z^{E'}$
  satisfying $G_i \equiv \chi_{E'} \pmod p$, $\sum_{i=1}^p G_i = p r_{E'}$,
  and $|G_i q| \le 3$ for every circuit $q$ of $V_{E'}$. In particular,
  $|r_{E'} q| \le 3$ on every circuit $q$ of $V_{E'}$.
\item Fix any two distinct colors, say $1$ and $2$, and form the bipartite
  graph on $I_1 \sqcup I_2$ joining the color-$1$ and color-$2$ positions of
  each positive circuit of $K_{\mathrm{int}}$. For each connected component
  $C_j$ of this bipartite graph, define the \emph{exchange form}
  \[
    f_j(v) = \sum_{e \in C_j \cap I_1} v_e - \sum_{e \in C_j \cap I_2} v_e.
  \]
  Then each $f_j$ descends to $V_{E'}$, interchanging colors $1$ and $2$ on
  $C_j$ reverses the sign of $f_j$ (and leaves every other $f_{j'}$ and any
  third color form $G_3$ unchanged), and
  \begin{equation}\label{eq:diff-exchange}
    G_2 - G_1 = p \sum_j f_j.
  \end{equation}
  Moreover, the appended graph $\widehat V = \{(q, (f_j(q))_j) : q \in V_{E'}\}$
  is a TU kernel, and every circuit $(q, (f_j(q))_j)$ of $\widehat V$ with
  $m = \sum_j |f_j(q)|$ nonzero exchange forms satisfies
  \begin{equation}\label{eq:marks}
    \begin{aligned}
      p = 2:& \qquad |r_{E'} q| + m \le 3,\\
      p = 3,\ q_J = 0:& \qquad 3m + |G_3 q| \le 6
        \quad \text{and} \quad G_3 q \equiv m \pmod 2.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), by~(C2) and \cref{lem:tu-basics}(c), positive circuits of size $p$
generate $K_{\mathrm{int}} \cap \Z^{I \sqcup E'}$, so $X(I)/p$ is integral on
$K_{\mathrm{int}} \cap \Z^{I \sqcup E'}$. Applying \cref{lem:tu-round}(b) to
the TU kernel $K_{\mathrm{int}}$ with $S = I$ computes in polynomial binary
time a partition $I = I_1 \sqcup \dots \sqcup I_p$ with
$X(I_1) = \dots = X(I_p) = X(I)/p$ on $K_{\mathrm{int}}$. Every positive
circuit $q$ of $K_{\mathrm{int}}$ has $X(I)q = p$ and hence meets each $I_i$
exactly once, so $I_1, \dots, I_p$ is a valid $p$-coloring.

For~(b), because every positive circuit of $K_{\mathrm{int}}$ hits each $I_i$
once, $G_i$ vanishes on all positive circuits of $K_{\mathrm{int}}$ and hence
on $K_{\mathrm{int}}$. Thus $G_i$ descends to $V_{E'}$, is congruent to
$\chi_{E'}$ modulo $p$, and satisfies
$\sum_{i=1}^p G_i = p\ell - p\mathbf{1}^\top v_I = p r_{E'}$. For any color $i$, no nonzero linear combination $\sum_{e \in I_i} \alpha_e v_e$
can vanish identically on $K_{\mathrm{int}}$: because $K_{\mathrm{int}}$
contains a vector strictly positive on $I$, every $e \in I_i$ belongs to some
positive circuit $q \in K_{\mathrm{int}}$, and since $q$ meets $I_i$ only at
$e$, evaluating the linear combination on $q$ gives $\alpha_e = 0$. Therefore
the coordinate forms in $I_i$ are linearly independent on $K_{\mathrm{int}}$
and extend to a coordinate basis of $K_{\mathrm{int}}$. Setting that basis to
zero gives an integral section $V_{E'} \to \widetilde V$
(\cref{lem:tu-basics}(b)) on which $v_{I_i} = 0$ identically, so
$G_i(q) = \ell(\text{lift of } q)$. Since sections map circuits to circuits,
(C1) gives $|G_i q| \le 3$ on every circuit $q$ of $V_{E'}$. Averaging over
$i = 1, \dots, p$ yields $|r_{E'} q| \le 3$.

For~(c), every positive circuit of $K_{\mathrm{int}}$ has either zero or two
positions in $C_j$ (one in $C_j \cap I_1$, one in $C_j \cap I_2$), so $f_j$
vanishes on $K_{\mathrm{int}}$ and descends to $V_{E'}$. The identity
\eqref{eq:diff-exchange} and the sign-flip effect of interchanging colors $1$
and $2$ on $C_j$ are immediate from \eqref{eq:color-forms}.

To see that $\widehat V$ is TU, project $\widetilde V$ away from $I_3$ (when
$p = 3$). By \cref{lem:tu-basics}(b), the projected space $\widetilde V'$ on
$I_1 \sqcup I_2 \sqcup E'$ is a TU kernel, and the kernel of
$\widetilde V' \to V_{E'}$ is spanned by the edge indicators of the bipartite
graph on $I_1 \sqcup I_2$ (the projections of the positive circuits of
$K_{\mathrm{int}}$). A vector in $\R^{I_1 \sqcup I_2}$ annihilates all edge
indicators of a connected bipartite component $C_j$ if and only if it is
constant on $C_j \cap I_1$ and takes the opposite constant on $C_j \cap I_2$.
Hence a vector $v_{I_1 \sqcup I_2}$ belongs to $\ker(\widetilde V' \to V_{E'})$
if and only if $f_j(v) = 0$ for every component $C_j$. Thus on each fiber over
$q \in V_{E'}$, the values $f_j(q)$ are the only constraints on
$v_{I_1 \sqcup I_2}$, so choosing one survivor position $e_j \in C_j$ per
component (on either side of the bipartition, at our choice) and setting all
other coordinates of $I_1 \sqcup I_2$ to zero defines a coordinate restriction
of $\widetilde V'$ whose surviving internal coordinates are precisely
$\pm f_j(q)$ (with signs chosen freely by picking $e_j \in C_j \cap I_1$ or
$e_j \in C_j \cap I_2$). By \cref{lem:tu-basics}(b), $\widehat V$ is a TU
kernel.

Finally, let $(q, (f_j(q))_j)$ be a circuit of $\widehat V$ with $m$ nonzero
exchange forms (each $\pm 1$ since $\widehat V$ is TU). Choosing the survivor
side $e_j \in C_j$ for each component $C_j$ arbitrarily lifts this circuit to
a circuit of $\widetilde V'$ whose internal sum $A = \sum_j (\pm f_j(q))$ can
be set to either $+m$ or $-m$. For $p = 2$, $\widetilde V' = \widetilde V$, so
(C1) gives $|r_{E'} q \pm m| \le 3$, which is $|r_{E'} q| + m \le 3$. For
$p = 3$ and $q_J = 0$, lift the circuit of $\widetilde V'$ through $I_3$ by a
section of $\widetilde V \to \widetilde V'$, obtaining a circuit $v$ of
$\widetilde V$ with $I_3$-sum $C = \sum_{e \in I_3} v_e \in \Z$. Then
$\ell(v) = A + C$ and $G_3(q) = \ell(v) - 3C = A - 2C$, so
$G_3(q) \equiv A \equiv m \pmod 2$ and $\ell(v) = (3A - G_3(q))/2$. Applying
$|\ell(v)| \le 3$ to both choices $A = +m$ and $A = -m$ gives
$3m + |G_3(q)| \le 6$.
\end{proof}

\subsection{Consistent sign flips on cheap circuits}\label{sub:rep-signs}

Fix a valid $p$-coloring and two colors $1, 2$, with exchange forms $f_j$.
To distinguish coordinates of $V_{E'}$ from the appended exchange-form
coordinates in $\widehat V$, we call the coordinates of $V_{E'}$
\emph{ordinary} and the circuits of $V_{E'}$ \emph{base circuits}. Note that
every base circuit $q$ lifts uniquely to a circuit $(q, (f_j(q))_j)$ of
$\widehat V$ (since the values $f_j(q)$ are determined by $q$).

We call a subset $B$ of ordinary positions in $V_{E',0}$ \emph{balanced} if
the character $\chi_{E'}$ vanishes on the entire sublattice of
$V_{E',0} \cap \Z^{E'}$ supported on $B$. For any base circuit $q$ supported
in a balanced set, $q$ is neutral ($G_3(q) \equiv 0 \pmod 3$ when $p = 3$;
$r_{E'} q = 0$ and $G_1(q) + G_2(q) = 0$ with $G_1(q) \equiv G_2(q) \equiv 0
\pmod 2$ when $p = 2$). By \eqref{eq:marks}:
\begin{itemize}
\item for $p = 2$, $m \le 3$, and since $G_2(q) - G_1(q) = 2\sum_j f_j(q)$ is
  a multiple of $4$ (as $G_1(q) = -G_2(q) \in \{-2, 0, 2\}$), $m$ is even, so
  $m \in \{0, 2\}$;
\item for $p = 3$, $3m + |G_3(q)| \le 6$ with $G_3(q) \in \{-3, 0, 3\}$ and
  $G_3(q) \equiv m \pmod 2$, so either $m = 0$ (and $G_3(q) = 0$), $m = 1$
  (and $|G_3(q)| = 3$), or $m = 2$ (and $G_3(q) = 0$).
\end{itemize}
In particular, every base circuit supported in a balanced set sees at most two
exchange forms.

To prove that two exchange forms have a unique relative sign on a balanced
set, we extract a $K_4$-structured restriction from opposite sign ratios using
the oriented-matroid inseparability characterization of Keijsper, Pendavingh,
and Schrijver~\cite{KPS} together with Heller's bound~\cite{Heller}. The
coordinate-algebra proofs of the next two lemmas are deferred to
\cref{app:rep}.

\statementspace[6]
\begin{lemma}[Opposite sign ratios in a TU kernel]\label{lem:k4}
Let $\widehat W$ be a TU kernel containing two coordinates $a$ and $b$.
Suppose $\widehat W$ contains two circuits $q^{(1)}$ and $q^{(2)}$ with
$q^{(1)}_a q^{(1)}_b = 1$ and $q^{(2)}_a q^{(2)}_b = -1$. Then setting a
suitable subset of coordinates outside $\{a, b\}$ to zero yields a
$3$-dimensional coordinate restriction of $\widehat W$, parametrized by
coordinates $(a, b, c)$, in which every surviving coordinate outside
$\{a, b\}$ is either identically $0$, or a signed copy of $a$ or $b$, or a
signed copy of one of the four forms
\[
  c, \qquad c + a, \qquad c + b, \qquad c + a + b,
\]
with each of these four forms occurring at least once.
\end{lemma}

\statementspace[6]
\begin{lemma}[Unambiguous sign ratio on a balanced set]\label{lem:cancel}
Under \textup{(C1)--(C3)}, let $L$ be a working component of $V_{E',0}$ and
let $B$ be a balanced subset of ordinary positions in $L$. For any two
exchange forms $f_1, f_2$, the product $f_1(q) f_2(q)$ has the same sign on
all base circuits $q$ (of either sign) supported in $B$ that see both $f_1$
and $f_2$.
\end{lemma}

The proofs of \cref{lem:k4,lem:cancel} appear in \cref{app:k4,app:cancel}.

Now we lift pairwise sign consistency from balanced sets to the entire family
of cheap circuits across all working components.

\statementspace[6]
\begin{lemma}[Consistent signs across working components]\label{lem:consistent}
Assume \textup{(C1)--(C4)}, and call a positive circuit $q$ in a working
component of $V_{E',0}$ \emph{cheap} if $b_{E'} q < \delta_0$. Fix a valid
$p$-coloring and two distinct colors $1, 2$, with exchange forms $f_j$. For
any family $\mathcal{Q}$ of cheap circuits each seeing exactly two exchange
forms, there exists a choice of signs $\sigma_j \in \{+1, -1\}$ (one per
exchange form $f_j$) such that
\[
  \sum_j \sigma_j f_j(q) = 0 \qquad \text{for every } q \in \mathcal{Q},
\]
simultaneously across all working components. Such signs can be found in
polynomial time by sign propagation on the input equations.
\end{lemma}

\begin{proof}
Treat the ordinary supports of the circuits in $\mathcal{Q}$ as \emph{blocks}.

\paragraph{Step 1: Every union of at most $108$ blocks is balanced.}
Let $q^{(1)}, \dots, q^{(r)} \in \mathcal{Q}$ with $r \le 108$, and set
$S = \sum_{t=1}^r q^{(t)}$. Each $q^{(t)}$ is neutral (since
$b_{E'} q^{(t)} < \delta_0 < \beta_0$). Suppose a signed charged circuit $q^*$
is supported in $\supp(S)$. Because each $q^{(t)}$ is binary and $q^*$ has
entries in $\{-1, 0, 1\}$, we have $0 \le S + q^* \le 2S$, and $S + q^*$ is
charged. In an integral positive circuit decomposition of $S + q^*$
(\cref{lem:tu-basics}(c)), at least one positive circuit is charged, yet its
price is at most
\[
  b_{E'}(S + q^*) \le 2 b_{E'} S < 2 \cdot 108\, \delta_0 \le \beta_0,
\]
contradicting~(C4). Thus the union of any $108$ blocks is balanced.

\paragraph{Step 2: Consistency on any balanced union.}
Let $B$ be a balanced union of blocks. We claim that the sign equations
$\sigma_j f_j(q) + \sigma_k f_k(q) = 0$ over all base circuits $q$ supported in
$B$ seeing two exchange forms $f_j, f_k$ are consistent.

First, consider a single connected component $L_0$ of the ordinary kernel
supported on $B$ (which lies inside a single working component of $V_{E',0}$).
By \cref{lem:tu-basics}(e), any two exchange forms that do not vanish
identically on $L_0$ are seen together by some base circuit $q$ in $L_0$, and
by \cref{lem:cancel} their required ratio
$\sigma_k / \sigma_j = -f_j(q)/f_k(q)$ is uniquely determined. Moreover, these
ratios are transitive on $L_0$: if $f_1, f_2, f_3$ are all active on $L_0$ and
$q_{13}$ is a base circuit seeing $f_1$ and $f_3$, then $q_{13}$ misses $f_2$
(since a circuit in a balanced set sees at most two exchange forms). Applying
the splitting rule of \cref{lem:tu-basics}(e) to $q_{13}$ with the single
appended form $f_2$ writes $q_{13} = q' + q''$ as the sum of two base circuits
in $L_0$ each seeing $f_2$. Each of $q', q''$ has room for at most one
additional exchange form, so $f_1$ and $f_3$ must lie on different summands
and $f_2(q') + f_2(q'') = 0$, proving transitivity.

Second, to check consistency across distinct ordinary components of $B$, form
the signed graph whose vertices are the exchange forms and whose edges encode
the required sign ratios from each component $L_0$ (with edge sign $+1$ if
$\sigma_j = \sigma_k$ and $-1$ if $\sigma_j = -\sigma_k$). If the system were
inconsistent, there would be a shortest negative closed walk (a cycle whose
product of edge signs is $-1$, possibly of length $2$). Because each component
$L_0$ induces a consistent complete signed clique, a shortest negative cycle
uses at most one edge from each component (a repeated component would supply a
chord creating a shorter negative cycle). Let $q^{(1)}, \dots, q^{(s)}$ be
witnessing base circuits on distinct ordinary components corresponding to the
edges of this cycle, involving exchange forms $f_{j_1}, \dots, f_{j_s}$.
Because the components are in direct sum, taking a coordinate basis in each
component separately shows that $q^{(1)}, \dots, q^{(s)}$ are simultaneous
inverse columns of one ordinary basis. The $s \times s$ submatrix of values
$(f_{j_u}(q^{(v)}))_{1 \le u, v \le s}$ is therefore a minor of the TU
appended graph $\widehat V$. If the two nonzero entries in column $v$ are
$a_v,b_v \in \{\pm1\}$, the corresponding edge has sign $-a_v b_v$.
Since $\prod_v(-a_v b_v)=-1$, the two determinant terms have the same
sign, giving magnitude $2$ (cf.\ Camion~\cite{Camion}) and contradicting total
unimodularity of $\widehat V$.

\paragraph{Step 3: Passing from bounded unions to all of $\mathcal{Q}$.}
Build an auxiliary signed graph $\Gamma$ on the exchange forms: join $f_j$ and
$f_k$ by an edge whenever they are both active on the same connected component
of the ordinary kernel supported on a union of at most four blocks from
$\mathcal{Q}$, assigning the unique ratio from Step~2 and recording one
inclusion-minimal witness set of at most four blocks for each edge. Because
every block is a circuit, the union of a minimal witness is connected in the
ordinary kernel. Two different witnesses for the same edge give the same ratio
because their union has at most $8 \le 108$ blocks and is therefore balanced.
Moreover, every required equation from a single block $q \in \mathcal{Q}$ is
an edge of $\Gamma$.

If no consistent sign assignment exists on $\Gamma$, let $\gamma_0$ be a
shortest negative closed walk in $\Gamma$. Then $\gamma_0$ is a simple cycle
and is isometric in $\Gamma$ (any shorter path between two vertices of
$\gamma_0$ would combine with one of the two arcs to produce a shorter
negative closed walk). Let $\mathcal{B}$ be the collection of all blocks
appearing in the recorded witnesses of edges of $\gamma_0$. By Step~2, the
union of $\mathcal{B}$ cannot be balanced. Choose an inclusion-minimal
unbalanced subfamily $\mathcal{B}_0 \subseteq \mathcal{B}$. By Step~1,
$|\mathcal{B}_0| > 108$.

Assign each block in $\mathcal{B}_0$ to the initial vertex of one cycle edge
of $\gamma_0$ whose witness contains that block; at most $4$ blocks are
assigned to each vertex of $\gamma_0$. Because each vertex of $\gamma_0$ is at
cycle distance at most $4$ from at most $9$ vertices of $\gamma_0$ (covering
at most $9 \cdot 4 = 36$ blocks), and $|\mathcal{B}_0| > 108 = 3 \cdot 36$, a
greedy selection yields four blocks $B_1, B_2, B_3, B_4 \in \mathcal{B}_0$
whose assigned vertices have pairwise distances strictly greater than $4$ along
$\gamma_0$.

We claim that $B_1, B_2, B_3, B_4$ see pairwise disjoint sets of exchange
forms and lie in four distinct ordinary components of the union
$B_1 \cup B_2 \cup B_3 \cup B_4$. Indeed, each $B_r$ is part of a connected
witness (of at most $4$ blocks) for an edge incident to its assigned vertex
$v_r$, so every exchange form active on $B_r$ is at distance at most $1$ from
$v_r$ in $\Gamma$. If $B_r$ and $B_s$ shared an exchange form or belonged to
the same connected component of $B_1 \cup B_2 \cup B_3 \cup B_4$ (a union of
four blocks), then an exchange form of $B_r$ and an exchange form of $B_s$
would be equal or adjacent in $\Gamma$, placing $v_r$ and $v_s$ at distance at
most $3$ in $\Gamma$, contradicting that $\gamma_0$ is isometric and
$\operatorname{dist}_{\gamma_0}(v_r, v_s) \ge 5$.

Now work in a TU equation matrix $T_0$ for the ordinary kernel supported on
$\bigcup \mathcal{B}_0$. Because $B_1, B_2, B_3, B_4$ are circuits in distinct
ordinary components of their union, deleting one column $e_r \in B_r$ from
each leaves four column sets whose spans are in direct sum; extend their union
to a column basis $\mathcal{C}$ of $T_0$ on $\bigcup \mathcal{B}_0$. Since
$\bigcup \mathcal{B}_0$ is unbalanced, some fundamental circuit $q^*$ with
respect to $\mathcal{C}$ is charged. Its nonbasis element $e^*$ lies outside
$B_1 \cup B_2 \cup B_3 \cup B_4$ (as each $B_r$ is neutral), and by
minimality of $\mathcal{B}_0$, $q^*$ must meet every block $B_r$ ($r = 1, 2, 3, 4$)
in at least one basis column $c_r \in B_r \setminus \{e_r\}$.

For each $r \in \{1, 2, 3, 4\}$, if $q^*$ sees neither of the two exchange
forms of $B_r$, swap $c_r$ out of the basis $\mathcal{C}$ and bring $e_r$ in.
This basis pivot replaces $q^*$ by $q^* \pm B_r$ (canceling the coefficient at
$c_r$), which is still a charged fundamental circuit of $T_0$. Because the
blocks $B_1, \dots, B_4$ see pairwise disjoint exchange forms and lie in
disjoint spans on the other blocks' columns, this pivot introduces both
exchange forms of $B_r$ onto $q^*$ while leaving $q^*$'s evaluations on all
other exchange forms and its coefficients on the other three blocks unchanged.
After performing this swap for every $r$ where $q^*$ initially missed both
exchange forms of $B_r$, the resulting base circuit sees at least one exchange
form from each of $B_1, B_2, B_3, B_4$---hence at least four exchange forms in
total, contradicting \eqref{eq:marks} (which forces $m \le 3$ for $p = 2$ and
$m \le 2$ for $p = 3$).

Therefore $\Gamma$ has no negative closed walk, and propagating signs along
spanning trees of the input equations from $\mathcal{Q}$ finds a consistent
sign assignment in polynomial time.
\end{proof}

\subsection{Rank-increasing switches and completion of the proof}\label{sub:rep-finish}

Combining \cref{lem:color-exist,lem:consistent} yields the reusable
coloring-and-switching engine needed both here and in \cref{sec:round}.

\statementspace[8]
\begin{proposition}[Eliminating color-form errors on cheap circuits]\label{prop:coloring-switch}
Assume \textup{(C1)--(C4)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Existential version (when $J = \varnothing$).} If $r_{E'} = 0$,
  there exists a valid $p$-coloring of $I$ such that every color form
  $G_1, \dots, G_p$ vanishes on every cheap positive circuit of $V_{E'}$.
\item \emph{Algorithmic version.} Given rational $b_{E'}$, $\delta_0$, and
  $x_{E'} \in (V_{E'})_{\ge 0}$, we can find in polynomial binary time
  (at most $\dim V_{E',0}$ recolorings) a valid $p$-coloring of $I$ whose
  $p$-th color form $G_p$ satisfies
  \[
    \max\bigl\{G_p z' : z' \in V_{E'},\ -x_{E'} \le z' \le x_{E'}\bigr\}
    \le 3\|x_J\|_1 + \frac{3}{\delta_0}\, b_{E'} x_{E'}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Maintain a valid $p$-coloring of $I$ (initialized via
\cref{lem:color-exist}(a)) and a list $\mathcal{L}$ of cheap positive circuits
in working components of $V_{E',0}$ on which \emph{all} $p$ color forms
$G_1, \dots, G_p$ currently vanish.

Suppose $q$ is a cheap positive circuit in a working component of $V_{E',0}$ on
which at least one color form is nonzero. Because $q$ is cheap,
$b_{E'} q < \delta_0 < \beta_0$, so $q$ is neutral by~(C4). Since $q_J = 0$,
\cref{lem:color-exist}(b) gives $G_i(q) \equiv 0 \pmod p$, $|G_i(q)| \le 3$,
and $\sum_{i=1}^p G_i(q) = p r_{E'} q = 0$. Therefore each $G_i(q)$ lies in
$\{-p, 0, p\}$, and since they sum to $0$ and not all vanish, \emph{exactly
two} color forms are nonzero on $q$, with opposite signs $+p$ and $-p$.

Temporarily relabel those two colors as $1$ and $2$, so that
$G_1(q') + G_2(q') = 0$ (and $G_3(q') = 0$ if $p = 3$) for every
$q' \in \mathcal{L} \cup \{q\}$. For each $q' \in \mathcal{L} \cup \{q\}$,
\eqref{eq:diff-exchange} gives $G_2(q') - G_1(q') = p\sum_j f_j(q')$, and by
\eqref{eq:marks} (using $G_3(q') = 0$ for $p = 3$, and even parity for
$p = 2$), $q'$ sees either $0$ or $2$ exchange forms. Apply
\cref{lem:consistent} to the subfamily of $\mathcal{L} \cup \{q\}$ seeing two
exchange forms, and interchange colors $1$ and $2$ on every bipartite
component $C_j$ assigned $\sigma_j = -1$. By \cref{lem:color-exist}(c), these
switches preserve $G_1 + G_2$ and any $G_3$, while setting $G_2 - G_1 = 0$ on
every member of $\mathcal{L} \cup \{q\}$ (circuits seeing $0$ exchange forms
already have $G_2 - G_1 = 0$). Hence all $p$ color forms now vanish on
$\mathcal{L} \cup \{q\}$. Restore the original color numbering and append $q$
to $\mathcal{L}$.

Because the old color form that was nonzero on $q$ vanished on
$\operatorname{span}(\mathcal{L})$, appending $q$ strictly increases
$\dim\operatorname{span}(\mathcal{L}) \le \dim V_{E',0}$. Thus this update can
occur at most $\dim V_{E',0}$ times.

For~(a), when $J = \varnothing$ every component of $V_{E'}$ is working, so
repeating the update whenever a cheap positive circuit has a nonzero color
form terminates in at most $\dim V_{E'}$ steps with all color forms vanishing
on every cheap positive circuit.

For~(b), in each round solve the rational LP
$\max\{G_p z' : z' \in V_{E'},\ -x_{E'} \le z' \le x_{E'}\}$ for an optimal
vector $z'$. Write $x_{E'} = \frac12(x_{E'} + z') + \frac12(x_{E'} - z')$ and
decompose both nonnegative vectors $\frac12(x_{E'} + z')$ and
$\frac12(x_{E'} - z')$ into positive circuits of $V_{E'}$ in polynomial binary
time (\cref{lem:tu-basics}(c)). This expresses $x_{E'} = \sum_q \lambda_q q$
and $z' = \sum_q \varepsilon_q \lambda_q q$ with $\lambda_q > 0$ and
$\varepsilon_q \in \{+1, -1\}$.
\begin{itemize}
\item If some circuit $q$ in this decomposition satisfies $q_J = 0$ (so $q$
  lies in a working component of $V_{E',0}$ by~(C3)), is cheap
  ($b_{E'} q < \delta_0$), and satisfies $G_p(q) \ne 0$, execute the color
  switch above with $q$ and repeat.
\item Otherwise, every circuit $q$ in the decomposition with $G_p(q) \ne 0$
  either meets $J$ (so $\sum_{j \in J} q_j \ge 1$) or satisfies
  $b_{E'} q \ge \delta_0$. By \cref{lem:color-exist}(b), every circuit $q$ of
  $V_{E'}$ satisfies $|G_p(q)| \le 3$, so
  \[
    G_p z' \le \sum_{G_p(q) \ne 0} \lambda_q |G_p(q)|
    \le 3 \sum_{q:\, q_J \ne 0} \lambda_q \sum_{j \in J} q_j
        + \frac{3}{\delta_0} \sum_{q:\, b_{E'} q \ge \delta_0} \lambda_q (b_{E'} q)
    \le 3 \|x_J\|_1 + \frac{3}{\delta_0}\, b_{E'} x_{E'},
  \]
  and halt.
\end{itemize}
Because at most $\dim V_{E',0}$ switches occur and only the current coloring
and the recorded unit circuits in $\mathcal{L}$ persist between iterations,
every LP and circuit decomposition has polynomial binary encoding length.
\end{proof}

We can now finish the proof of \cref{prop:rep-from-split}.

\begin{proof}[Proof of \cref{prop:rep-from-split}]
By \cref{lem:exterior}, $\chi$ descends to $\chi_E$ on $V_E = V|_E$ and every
charged positive circuit $q$ of $V_E$ satisfies $b_E q \ge 18$. If $W_0 = 0$,
then $b_E x_E = 0$, so $b_E$ vanishes on $\supp(x_E)$ and no positive circuit
supported in $\supp(x_E)$ is charged; as in the $W_0 = 0$ case of
\cref{thm:rep}, representing $\chi_E$ outside $\supp(x_E)$ and extending by
$0$ gives an integral representative $a^*$ with $|a^*|x = 0$.

Assume $W_0 > 0$. By \cref{lem:tu-basics}(a), represent the integral form
$h|_V = a|_V$ by an integral row $r \in \Z^{1 \times N}$ supported on linearly
independent positions such that $r$ agrees weakly in sign with $a$ in every
coordinate (keeping zeros of $a$ as zeros of $r$) and satisfies
$|r_E| x_E \le |a_E| x_E \le b_E x_E \le 30 W_0$. Explicitly, solve the LP
minimizing $\sum_{i \in E} |r_i| x_i$ over rows $r$ matching $h$ on $V$ with
the weak sign constraints of $a$, and reduce an optimal vertex to linearly
independent support. By \cref{lem:tu-basics}(a), the entries of $r$ are
integers of magnitude at most $3$ (evaluated on inverse columns). Set
$J = \supp(r_E) \subseteq E$; then
\[
  \|x_J\|_1 = \sum_{j \in J} x_j \le \sum_{j \in J} |r_j| x_j \le 30 W_0.
\]
If $r$ vanishes identically on all internal positions $U \cup R'$, then $r_E$
already represents $h$ on $V$ with $|r|x = |r_E| x_E \le 30 W_0 \le 1170 W_0$,
and we are done.

Otherwise construct the expanded internal kernel $\widetilde V$ as follows.
Start from $V$, project away all internal positions $i \in U \cup R'$ with
$r_i = 0$, negate every surviving internal position with $r_i < 0$, and
replace each surviving internal position $i$ by $|r_i|$ identical copies (each
copy adds one new coordinate and one two-term equality $v_{i'} - v_i = 0$,
preserving total unimodularity and circuits). Let $I$ denote this nonempty set
of copied internal positions, so the gain $\ell(v) = \mathbf{1}^\top v_I + r_E v_E$
equals $hv$ on $\widetilde V$, satisfies $|\ell(q)| \le 3$ on all circuits,
and induces $\chi_E$ modulo $p$. Observe that $y - z \in V$ has $y_i > 0$ on
$U \setminus \supp(z)$ (where $a_i = b_i \ge 0$), $-z_i < 0$ on $R'$ (where
$a_i = -b_i \le 0$), and $a_i = 0$ on $U \cap \supp(z)$ (where $b_i = -b_i$,
so $r_i = 0$ and those positions were projected away). After signing by $r_i$,
the image of $y - z$ is strictly positive on $I$ and lies in
$\ker(\widetilde V \to V_E)$.

Next, decompose $V_{E,0} = \{q \in V_E : q_J = 0\}$ into connected components
(\cref{lem:tu-basics}(e)), let $E_{\mathrm{triv}} \subseteq E \setminus J$ be
the union of the coordinate sets of the components of $V_{E,0}$ on which
$\chi_E$ is trivial, set $E' = E \setminus E_{\mathrm{triv}}$, and project
$\widetilde V$ onto $I \sqcup E'$. Because $E_{\mathrm{triv}}$ is disjoint
from $J$, the gain $\ell$ descends with unchanged circuit bound $3$. The new
internal kernel $K_{\mathrm{int}} = \ker(\widetilde V|_{I \sqcup E'} \to V_{E'})$
contains the old internal kernel (hence still has a strictly positive vector
on $I$) and still satisfies $\ell \equiv 0 \pmod p$ on its lattice (since only
trivial-character components were dropped). Moreover, because $V_{E,0}$ is the
direct sum of its connected components on disjoint coordinate sets,
$V_{E',0} = \{q \in V_{E'} : q_J = 0\}$ is precisely the direct sum of the
working components of $V_{E,0}$, and extending any $q \in V_{E',0}$ by $0$ on
$E_{\mathrm{triv}}$ gives a vector $(q, 0) \in V_{E,0} \subseteq V_E$. In
particular, every positive charged circuit $q$ of $V_{E',0}$ satisfies
$b_{E'} q = b_E (q, 0) \ge 18$ by \cref{lem:exterior}. Therefore conditions
(C1)--(C4) hold with $\beta_0 = 18$ and $\delta_0 = 1/12 = \beta_0/216$.

Apply \cref{prop:coloring-switch}(b) to $x_{E'}$ to obtain in polynomial time
an integral form $G_p$ on $V_{E'}$ congruent to $\chi_{E'}$ modulo $p$ such
that
\begin{align*}
  \max\bigl\{G_p z' : z' \in V_{E'},\ -x_{E'} \le z' \le x_{E'}\bigr\}
  &\le 3\|x_J\|_1 + 36\, b_{E'} x_{E'} \\
  &\le 3(30 W_0) + 36(30 W_0) = 1170\, W_0.
\end{align*}
By \eqref{eq:box-dual} and \cref{lem:tu-basics}(a), we compute an integral row
$a^*_{E'} \in \Z^{1 \times E'}$ representing $G_p$ on $V_{E'}$ with
$|a^*_{E'}| x_{E'} \le 1170\, W_0$. Extending $a^*_{E'}$ by $0$ on
$U \cup R' \cup E_{\mathrm{triv}}$ yields an integral row
$a^* \in \Z^{1 \times N}$ with $|a^*|x = |a^*_{E'}| x_{E'} \le 1170\, W_0$.
Because $\ker(V_E \to V_{E'})$ consists of the dropped trivial-character
components of $V_{E,0}$, on which $\chi_E$ vanishes, we have
$a^* v = a^*_{E'} v_{E'} = G_p(v_{E'}) \equiv \chi_{E'}(v_{E'}) = \chi_E(v_E)
= \chi(v) \pmod p$ for every $v \in V \cap \Z^N$.
\end{proof}

\section{Sites, projections, and anchor covers}\label{sec:sites}

We now begin the proof of \cref{thm:mass}. Retain $D$, $F$, $K$, $Q_3$, and
$\gamma$ from its statement, and write $M_0 = \binom{D}{F}$ for the matrix of
the full system. Throughout \cref{sec:sites,sec:linkage,sec:caps,sec:round,sec:negative,sec:positive},
we call the rows of $D$ \emph{positions} (identified with their evaluations on
displacements $y \in \R^n$), and the \emph{support face} of a vector $u \in K$
(or of a family of vectors in $K$) is the face of $K$ obtained by setting to
zero all positions that vanish on $u$ (respectively, on every member of the
family). Since every position is nonnegative on $K$, a positive combination of
a family has the same support face as the family.

The proof of \cref{thm:mass} is purely existential and proceeds in two main
stages. In \cref{sec:sites,sec:linkage,sec:caps} we first prove the following
integral decomposition bound, which involves no objective or loss function.

\statementspace[6]
\begin{theorem}[Integral decompositions]\label{thm:integral}
Under the matrix hypotheses of \cref{thm:mass}, let $v \in K \cap \Z^n$
satisfy $\|M_0 v\|_\infty \le 13$. Suppose the support face of $v$ contains no
integral vector $y \in Q_3 \cap \Z^n$ with $\gamma y \equiv 2 \pmod 3$. Then
there exists an absolute constant $R_I$ such that in every representation of
$v$ as a sum of primitive integral extreme rays of $K$ with positive integer
multiplicities, at most $R_I$ summands (counted with multiplicity) are charged.
\end{theorem}

To prove \cref{thm:integral}, we assume for contradiction that no such
constant $R_I$ exists and pass to a sequence of instances on which the number
of charged summands diverges. Throughout \cref{sec:sites,sec:linkage,sec:caps},
``bounded'' means bounded by an absolute constant (or a constant depending
only on previously fixed parameters), and whenever a quantity is unbounded
along the sequence we freely pass to a subsequence on which it tends to
infinity. We often write residues modulo $3$ as elements of $\Z/3\Z$ without
explicitly writing ``$\bmod 3$''.

In this section we restrict to the support face of $v$, represent $\gamma$ by
a minimizing sum of positions called \emph{sites}, pass to a global minimum
over all denominator-$3$ vertices at a common interior point, and analyze the
projection of the slab polytope onto the site coordinates. Because several
local structural lemmas from \cref{sec:sites,sec:linkage} are reused on
localized faces in \cref{sec:positive} without a global minimum, we separate
our results cleanly by hypothesis level: the \emph{local toolkit} under~(H1)
and~(H2) below (\cref{lem:projection,lem:anchor,lem:local,clm:six} here, and
\cref{lem:border,lem:multi,lem:avoid,clm:five,lem:masks,clm:gap,lem:triple,lem:adjacent,lem:cross,lem:two,lem:finite}
in \cref{sec:linkage}) requires no minimality assumption, whereas the
\emph{global-minimum contradiction machinery} under~(H3) (\cref{sub:origin},
\cref{lem:partners}(b), \cref{lem:large,thm:linked}, and \cref{sec:caps})
drives the proof of \cref{thm:integral}.

\subsection{Support restriction, minimizing sites, and TU selection}\label{sub:sites-min}

We negate the loose rows and write $P, Q, R, \dots$ for the rows of $-F$,
calling them \emph{centered rows}. In the slab box $Q_3$, every centered row
$P$ satisfies $-2/3 \le Py \le 1/3$, and $3P \equiv -\gamma \pmod 3$.

\statementspace[6]
\begin{lemma}[Restriction to the support face]\label{lem:support}
In \cref{thm:integral}, passing to the support face of $v$ yields an integral
vector $Y \in K \cap \Z^n$ with $1 \le DY \le 13\mathbf{1}$ and
$\|FY\|_\infty \le 13$ (after discarding identically zero rows of $D$), such
that $Q_3 \cap \Z^n$ contains no point of residue $2$. If the restricted
character $\gamma$ is nonzero, then no ray of $K$ has residue $2$.
\end{lemma}

\begin{proof}
Select linearly independent positions spanning the rows of $D$ that vanish at
$v$, complete them to a row basis of $D$, and delete the coordinates
corresponding to the zero positions. Because $D$ is TU and contains $I_n$,
this is a lattice isomorphism onto the support face of $v$, preserving the
minor bound on $M_0$ (by completing any minor with the deleted basis rows) and
preserving all ray decompositions of $v$. Discard identically zero rows of
$D$, and write $Y$ for the image of $v$; then $DY$ is integral and strictly
positive in every coordinate, and $Q_3 \cap \Z^n$ has no point of residue $2$.

If $\gamma$ vanishes identically on the support face, then no ray is charged
and \cref{thm:integral} holds trivially. Otherwise, any ray $r$ of $K$ has
$Dr \in \{0, 1\}^{m_D}$ by \cref{lem:chart}(d), and for every centered row $P$,
$3Pr \equiv -\gamma r \pmod 3$ with $|Pr| \le 1$. If $\gamma r = 2$, then
$Pr \in \{-2/3, 1/3\}$ for every centered row $P$, so $r \in Q_3 \cap \Z^n$, a
contradiction.
\end{proof}

We assume from now on that the restricted character $\gamma$ is nonzero. In
the next two lemmas, we require only that $Y \in K \cap \Z^n$ satisfies
$1 \le DY \le B\mathbf{1}$ for a fixed constant $B \ge 1$ (initially $B = 13$,
and later $B = 18 \cdot 13$).

\statementspace[6]
\begin{lemma}[A minimizing sum of positions]\label{lem:sites}
Suppose $Y \in K \cap \Z^n$ satisfies $1 \le DY \le B\mathbf{1}$ and no ray of
$K$ has residue $2$. Among all integral linear forms $H$ that are nonnegative
on $K$ and satisfy $H \equiv \gamma \pmod 3$, let $H$ minimize $HY$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H$ can be written as a sum $H = \sum_{i \in I} X_i$ of distinct
  positions $X_i$, called \emph{sites};
\item for every site $i \in I$, there exists a \emph{lift} at $i$, meaning a
  ray $r$ of $K$ with $X_i r = 1$ and $X_j r = 0$ for all $j \in I \setminus \{i\}$;
\item the sites $\{X_i : i \in I\}$ are linearly independent;
\item the \emph{height} $Hr$ of every ray $r$ of $K$ is congruent to $0$ or
  $1$ modulo $3$; and
\item if the number of charged summands in some integral ray decomposition of
  $Y$ diverges, then $|I| \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Taking least nonnegative residues of $\gamma$ on the identity rows of $D$
produces a valid candidate, so the minimum of $HY$ is attained by some form
$H$. By Farkas' lemma, $H$ lies in the nonnegative cone spanned by the rows of
$D$. Reducing to linearly independent support and completing to a row basis of
$D$ (which is TU) expresses $H = \sum_d \alpha_d d$ with integers
$\alpha_d \ge 0$. In \emph{any} such nonnegative integral expression of a
minimizer $H$, every coefficient satisfies $\alpha_d \le 2$: otherwise
replacing $\alpha_d$ by $\alpha_d - 3$ preserves nonnegativity on $K$ and
congruence modulo $3$ while strictly reducing $HY$ (since $dY \ge 1$).

Fix a position $d$ with $\alpha_d > 0$ in a representation of $H$, and write
$I$ for the set of used positions. Suppose $d$ has no lift. Because every ray
of $K$ has binary $D$-readings and rays generate $K$, the system
$\{y \in K : dy \ge 1,\ d'y = 0 \text{ for } d' \in I \setminus \{d\}\}$ is
infeasible. By Farkas' lemma, there is a linear dependence
$c_d d + \sum_{d' \notin I} c_{d'} d' + \sum_{d' \in I \setminus \{d\}} c_{d'} d' = 0$
with $c_d > 0$ and $c_{d'} \ge 0$ for all $d' \notin I$. Because
$c \in \ker(D^\top)$ and $D^\top$ is TU, decomposing $c$ conformally into
circuits via \cite[Lemma~2.2]{Companion} and picking a summand $c^*$ with
$c^*_d > 0$ yields a dependence with entries in $\{-1, 0, 1\}$, $c^*_d = 1$,
and $c^*_{d'} \in \{0, 1\}$ for all $d' \notin I$. Adding this zero identity to
$H = \sum \alpha_{d'} d'$ produces a new representation $H = \sum \alpha'_{d'} d'$
in which $\alpha'_d = \alpha_d + 1$, every entry outside $I$ stays
nonnegative, and every entry in $I \setminus \{d\}$ decreases by at most $1$,
remaining nonnegative.

Now, if $\alpha_d = 2$, this yields a contradiction in two cases: if $d$ has a
lift $r$, then $Hr = 2$, so $\gamma r = 2$, impossible; if $d$ has no lift,
adding the zero identity above produces a nonnegative integral representation
with $\alpha'_d = 3$, which we already ruled out. Hence $\alpha_d = 1$ for
every $d \in I$. Repeating the same zero-identity addition when $\alpha_d = 1$
and $d$ has no lift would produce a nonnegative integral representation with
$\alpha'_d = 2$, which is also impossible. Therefore every $i \in I$ has
$\alpha_i = 1$ and admits a lift.

Evaluating $X_i$ on the lifts shows that the sites are linearly independent.
For any ray $r$, $Hr \equiv \gamma r \pmod 3$ and $\gamma r \ne 2$, so
$Hr \equiv 0$ or $1 \pmod 3$. Finally, every charged ray has height at least
$1$, so the number of charged summands in any integral ray decomposition of
$Y$ is at most $HY \le B|I|$; thus diverging charged count forces
$|I| \to \infty$.
\end{proof}

Write $X$ for the matrix whose rows are the sites $X_i$ ($i \in I$), and let
$E = K \cap \ker X$ be the cone of directions vanishing on all sites. The
\emph{site support} of a ray $r$ is $\{i \in I : X_i r = 1\}$. A lift is also
called a \emph{unit ray}; a ray meeting at least two sites is a
\emph{multisite ray}. A \emph{marked triple} is the site support of a ray of
height $3$, and a set of sites containing no marked triple is called
\emph{triple-free}.

Before bounding positions used by nearly minimizing forms, we record a
self-contained combinatorial lemma on TU cones that will be invoked three times
in the paper (in \cref{lem:tu-select} below, in \cref{lem:finite}, and in
\cref{lem:neighbors}). Its proof is given in \cref{app:clique}.

\statementspace[6]
\begin{lemma}[Four mutually adjacent marks]\label{lem:clique}
Let $C = V \cap \R_{\ge 0}^N$ be the nonnegative cone of a TU kernel $V$, and
distinguish a subset of coordinates as \emph{marks}. Form a graph on the marks
by joining two marks whenever some vector in $C$ has those two marks as its
exact support among the marks. If no primitive integral extreme ray of $C$
meets exactly one or exactly four marks, then this graph has clique number at
most $3$.
\end{lemma}

We now prove a single selection lemma on TU cones (writing
$X(S) = \sum_{i \in S} e_i^\top$ as in \cref{lem:tu-round}) that simultaneously
drives our bound on nearly minimizing forms (\cref{lem:thin}) and our
extraction of jointly covered unhit sites (\cref{clm:unhit}). The key mechanism
upgrades a bound $g \ge j X(T)$ to $g \ge (j+1) X(P)$ on a large subset
$P \subseteq T$ by combining the congruence $g \equiv h \pmod 3$ with a bounded
signed lift $h$, isolating the double-equality face, removing a full mark
support on that face via \cref{lem:clique} and \cref{lem:tu-round}(b), and
rounding twice via \cref{lem:tu-round}(a).

\statementspace[6]
\begin{lemma}[TU mark selection]\label{lem:tu-select}
Let $V \subseteq \R^N$ be a TU kernel with nonnegative cone
$C = V \cap \R_{\ge 0}^N$, and let $J \subseteq \{1, \dots, N\}$ be a set of
marked coordinates. Let $g$ be an integral linear form on $V \cap \Z^N$ that
is nonnegative on $C$, takes residues $0$ or $1$ modulo $3$ on every positive
circuit of $V$, and satisfies $g \equiv h \pmod 3$ on $V \cap \Z^N$ for an
integral linear form $h$ obeying $|hq| \le 3$ on every signed circuit $q$ of
$V$. Assume $gr \ne 1$ for every positive circuit $r$ of $V$ meeting $J$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Coefficient upgrade.} If $g \ge j X(T)$ on $C$ for some
  $j \in \{1, 2\}$ and $T \subseteq J$, then there exists $P \subseteq T$ with
  $g \ge (j + 1) X(P)$ on $C$ and size
  \[
    |P| \ge \frac{|T|}{90} \quad (j = 1), \qquad
    |P| \ge \frac{1}{90}\bigl\lfloor |T|^{1/3} \bigr\rfloor \quad (j = 2).
  \]
\item \emph{Full selection.} If $g \ge \eps X(J)$ on $C$ for a constant
  $0 < \eps \le 1$, then there exists $P \subseteq J$ with $g \ge 3 X(P)$ on
  $C$ and $|P| \ge \frac{1}{90}\bigl\lfloor (\eps |J| / 90)^{1/3} \bigr\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(b) follows directly from part~(a) and \cref{lem:tu-round}(a): rounding
$g \ge \eps X(J)$ yields $T_1 \subseteq J$ with $|T_1| \ge \eps |J|$ and
$g \ge X(T_1)$, applying~(a) with $j = 1$ yields $T_2 \subseteq T_1$ with
$|T_2| \ge |T_1|/90$ and $g \ge 2 X(T_2)$, and applying~(a) with $j = 2$ yields
$P \subseteq T_2$ with $g \ge 3 X(P)$ and the stated size bound.

It remains to prove~(a) for a fixed $j \in \{1, 2\}$ and nonempty
$T \subseteq J$ (when $T = \varnothing$, take $P = \varnothing$).

\paragraph{Step 1: Projecting away the zero face of $g$.}
Let $U_0 = \supp(\{v \in C : gv = 0\})$ be the set of coordinates positive on
some vector of the face $\{v \in C : gv = 0\}$. Because $g \ge j X(T) \ge 0$
on $C$, every mark in $T$ vanishes on this face and thus lies outside $U_0$.
Project $V$ away from $U_0$ to the TU kernel $V' = V|_{U_0^c}$ with
nonnegative cone $C' = V' \cap \R_{\ge 0}^{U_0^c}$ (\cref{lem:tu-basics}(b)).
Because $U_0$ is the support of a nonnegative vector in $V$, the integral
sublattice of the projection kernel $K_0 = \{v \in V : v_{U_0^c} = 0\}$ is
generated by positive circuits supported in $U_0$ (\cref{lem:tu-basics}(c)).
Since $g \ge 0$ vanishes on a vector of full support $U_0$, it vanishes on
every positive circuit supported in $U_0$ and hence on all of $K_0$, so $g$
descends to a linear form $g'$ on $V'$ satisfying $g'(v|_{U_0^c}) = g(v)$ for
all $v \in V$.

Fix a circuit-preserving integral linear section $\sigma : V' \to V$
(\cref{lem:tu-basics}(b)), and set $h' = h \circ \sigma$. Since
$g'(v') = g(\sigma(v'))$, both $g'$ and $h'$ are integral on
$V' \cap \Z^{U_0^c}$ with $g' \equiv h' \pmod 3$, and every signed circuit
$q'$ of $V'$ satisfies $|h'(q')| = |h(\sigma(q'))| \le 3$. Moreover, every
positive circuit $r'$ of $V'$ lifts via \cref{lem:tu-basics}(d) to a circuit
$r^+$ of $V$ with $r^+_{U_0} \ge 0$, which is therefore a positive circuit of
$V$. Because $r'$ is nonzero on $U_0^c$, $r^+$ is not supported in $U_0$, so
$g'(r') = g(r^+) \ge 1$; the congruence $g'(r') \equiv 0, 1 \pmod 3$, the
inequality $g'(r') \ge j X(T) r'$, and the exclusion $g'(r') \ne 1$ when $r'$
meets $T$ all transfer from $r^+$. Finally, any bound $g' \ge (j+1) X(P)$ on
$C'$ (with $P \subseteq T \subseteq U_0^c$) pulls back immediately to
$g \ge (j+1) X(P)$ on $C$. Replacing $(V, C, g, h)$ by $(V', C', g', h')$, we
assume henceforth that $gr \ge 1$ for every positive circuit $r$ of $V$.

\paragraph{Step 2: Clearing the double-equality face.}
Set $s = X(T)$, $h_1 = -h$, and $h_2 = h$, so that $|h_j q| \le 3$ on every
signed circuit $q$ of $V$. Because $g - js \ge 0$ on $C$, the equality face
$F_1 = \{v \in C : (g - js)v = 0\}$ is a coordinate face of $C$: letting $V_1$
be the TU kernel obtained by fixing to zero all coordinates that vanish
identically on $F_1$, we have $F_1 = V_1 \cap \R_{\ge 0}^N$. By positive
circuit generation (\cref{lem:tu-basics}(c)), $g = js$ holds on all of $V_1$.
Hence $s + h_j$ is divisible by $3$ on $V_1 \cap \Z^N$ (for $j = 1$,
$s - h = g - h \equiv 0$; for $j = 2$, $s + h \equiv s + g = 3s \equiv 0$), so
the form
\[
  k = \frac{s + h_j}{3}
\]
is integral on $V_1 \cap \Z^N$.

Let $r$ be any positive circuit of $V_1$. Since $gr \ge 1$ and $gr = j sr$,
the circuit $r$ meets $T \subseteq J$, so $gr \ne 1$ and hence $gr \ge 3$:
\begin{itemize}
\item if $j = 1$, then $sr = gr \ge 3$, so $3kr = sr + h_1 r \ge 3 - 3 = 0$,
  with equality $kr = 0$ only if $sr = 3$;
\item if $j = 2$, then $2sr = gr \ge 3$ forces $sr \ge 2$. When $sr = 2$, we
  have $gr = 4 \equiv 1 \pmod 3$, so $h_2 r \equiv 1 \pmod 3$ with
  $|h_2 r| \le 3$ gives $h_2 r \in \{-2, 1\}$ and $3kr = 2 + h_2 r \ge 0$.
  When $sr \ge 3$, we have $3kr = sr + h_2 r \ge 3 - 3 = 0$, with equality
  only if $sr = 3$.
\end{itemize}
Thus $k \ge 0$ on $F_1$, and on the further coordinate face
$F_2 = \{v \in F_1 : kv = 0\}$, every positive circuit $r$ satisfies $sr = 3$
when $j = 1$ and $sr \in \{2, 3\}$ when $j = 2$.

We choose a subset $T' \subseteq T$ eliminating $2$-mark circuits on $F_2$.
When $j = 1$, no $2$-mark circuit exists on $F_2$ and we keep $T' = T$. When
$j = 2$, form the graph $G$ on $T$ joining two marks whenever some vector in
$F_2$ has those two marks as its exact mark support. Since no positive circuit
of $F_2$ meets $1$ or $4$ marks of $T$, \cref{lem:clique} implies that $G$ is
$K_4$-free. Set $m = \lfloor |T|^{1/3} \rfloor \ge 1$. If every vertex of $G$
has degree at most $m^2 - 1$, greedily selecting vertices and deleting their
closed neighborhoods removes at most $m^2$ vertices per step and yields an
independent set $T' \subseteq T$ of size at least $\lceil |T|/m^2 \rceil \ge m$.
Otherwise some vertex $v$ has at least $m^2$ neighbors; because $G$ is
$K_4$-free, the neighborhood $N(v)$ induces a triangle-free graph, so either
some $w \in N(v)$ has at least $m$ neighbors in $N(v)$ (which then form an
independent set) or every vertex in $N(v)$ has degree at most $m - 1$ inside
$N(v)$ (so greedy selection inside $N(v)$ yields an independent set of size at
least $\lceil m^2 / m \rceil = m$). In every case we obtain an independent set
$T' \subseteq T$ of size at least $\lfloor |T|^{1/3} \rfloor$.

Set all marks in $T \setminus T'$ to zero inside $F_2$ to obtain the face
$F'_2 = \{v \in F_2 : v_i = 0 \text{ for all } i \in T \setminus T'\}$. In
both cases $j = 1$ and $j = 2$, every positive circuit $r$ of $F'_2$ satisfies
$X(T') r = 3$. Let $V'_2$ be the TU kernel obtained by fixing to zero all
coordinates vanishing identically on $F'_2$, and split $T'$ into the marks
$T'_{\mathrm{act}}$ active on $F'_2$ and the marks $T'_{\mathrm{inact}}$
vanishing identically on $F'_2$. Because positive circuits of $F'_2$ generate
$V'_2 \cap \Z^N$ (\cref{lem:tu-basics}(c)) and each has
$X(T'_{\mathrm{act}}) r = X(T') r = 3$, the form $X(T'_{\mathrm{act}})/3$ is
integral on $V'_2 \cap \Z^N$. Apply \cref{lem:tu-round}(b) on $V'_2$ to
partition $T'_{\mathrm{act}} = S_1 \sqcup S_2 \sqcup S_3$ with
$X(S_1) = X(S_2) = X(S_3) = X(T'_{\mathrm{act}})/3$ on $V'_2$. Letting $S_3$
be a smallest class and setting
\[
  U = S_1 \cup S_2 \cup T'_{\mathrm{inact}} \subseteq T'
\]
retains $|U| \ge \frac23 |T'|$ marks. No positive circuit $r$ of $F_2$ can
satisfy $X(U) r = X(T) r$: such a circuit would vanish on $T \setminus T'$
(hence belong to $F'_2 \subseteq V'_2$) and vanish on $S_3$, contradicting
$X(S_3) r = X(T'_{\mathrm{act}}) r / 3 = 1$.

\paragraph{Step 3: Auxiliary form and two roundings.}
Returning to the full cone $C$, write $u = X(U)$, set $M = 3 + j \in \{4, 5\}$,
and define
\[
  b = \frac{h_j + u + M(g - ju)}{3}.
\]
Because $h_1 + u + 4(g - u) = 4g - h - 3u \equiv 3g \equiv 0 \pmod 3$ and
$h_2 + u + 5(g - 2u) = 5g + h - 9u \equiv 6g \equiv 0 \pmod 3$, the form $b$
is integral on $V \cap \Z^N$. We verify that $b \ge u/6$ on every positive
circuit $r$ of $V$. Since $g - ju \ge g - js \ge 0$ is integral, there are two
cases:
\begin{itemize}
\item if $gr - jur \ge 1$, then $h_j r \ge -3$ gives
  $3br \ge -3 + ur + (3 + j) = ur + j \ge ur$, so $br \ge ur/3 \ge ur/6$;
\item if $gr = jur$, then $j ur \le j sr \le gr = j ur$ forces $gr = j sr$
  (so $r \in F_1$) and $ur = sr$. By Step~2, $r \notin F_2$, so $kr \ge 1$.
  Hence $br = (h_j r + sr)/3 = kr \ge 1$, and $h_j r \ge -3$ gives
  $ur = sr = 3kr - h_j r \le 3kr + 3 \le 6kr = 6br$, so $br \ge ur/6$.
\end{itemize}
Therefore $b \ge \frac16 X(U)$ on $C$.

Apply \cref{lem:tu-round}(a) to obtain $V_0 \subseteq U$ with
$|V_0| \ge |U|/6$ and $b \ge v = X(V_0)$ on $C$. Since $u - v \ge 0$ on $C$
and $Mj - 1 \in \{3, 9\}$ is positive,
\[
  h_j + v + M(g - jv) = 3b + (Mj - 1)(u - v) \ge 3v \qquad \text{on } C,
\]
which rearranges to $M(g - jv) \ge 2v - h_j$. We check that
$g - jv \ge v/10$ on every positive circuit $r$ of $V$:
\begin{itemize}
\item if $vr = 0$, then $gr - jvr = gr \ge 0$;
\item if $vr = 1$, then $r$ meets $V_0 \subseteq J$, so $gr \ge 3$ and
  $gr - jvr \ge 3 - j \ge 1 \ge vr/10$;
\item if $vr \ge 2$, then $h_j r \le 3$ gives $2vr - h_j r \ge 2vr - 3 \ge vr/2$,
  so $gr - jvr \ge vr / (2M) \ge vr / 10$ (since $M \le 5$).
\end{itemize}
Applying \cref{lem:tu-round}(a) once more to the integral form
$g - jv \ge \frac{1}{10} X(V_0)$ yields a subset $P \subseteq V_0 \subseteq T$
with
\[
  |P| \ge \frac{|V_0|}{10} \ge \frac{|U|}{60} \ge \frac{|T'|}{90}
\]
and $g - jv \ge X(P)$ on $C$. Since $v \ge X(P)$ on $C$, we conclude that
$g \ge jv + X(P) \ge (j + 1) X(P)$ on $C$.
\end{proof}

As a direct corollary, we recover the bound on positions used by nearly
minimizing forms.

\statementspace[6]
\begin{corollary}[Positions used by a nearly minimizing form]\label{lem:thin}
Under the hypotheses of \cref{lem:sites}, let $f$ be an integral linear form
that is nonnegative on $K$, satisfies $f \equiv H \pmod 3$, and has
$(f - H)Y \le M$ for a fixed constant $M$. Let $J$ be a set of positions, and
write $X(J) = \sum_{d \in J} d$. If there is a fixed constant $\eta > 0$ such
that every ray $r$ of $K$ meeting $J$ satisfies
\[
  fr \ge \eta X(J) r \qquad \text{and} \qquad fr \ne 1,
\]
then $|J|$ is bounded. When $J \subseteq I$ consists of sites, the weaker
bound $fr \ge \frac14 Hr$ suffices in place of $fr \ge \eta X(J) r$. In
particular, for any single position $d$, the number of sites whose lifts all
use $d$ is bounded.
\end{corollary}

\begin{proof}
Work in position coordinates $V = \operatorname{col}(D)$ with nonnegative cone
$C = V_{\ge 0}$ (identified with $K$ via $y \mapsto Dy$). Since $f$ is
nonnegative on $K$ and $f \equiv H \equiv \gamma \pmod 3$, every positive
circuit $r$ of $V$ has $fr \equiv 0$ or $1 \pmod 3$. Fix any loose row $F_1$
of $F$ and set $h = 3 F_1$ on $V$. Then $h$ is integral on $V \cap \Z^N$ with
$f \equiv h \pmod 3$. Moreover, every signed circuit $q = Dy$ of $V$ is, up to
sign, a column of $D B^{-1}$ for some row basis $B$ of $D$
(\cref{lem:tu-basics}(a)), so Cramer's rule and the minor bound on $\binom{D}{F}$
give $|F_1 y| \le 1$, hence $|hq| \le 3$.

Set $\eps = \min(\eta, 1)$ (or $\eps = 1/4$ when $J \subseteq I$ and
$fr \ge \frac14 Hr \ge \frac14 X(J) r$). Then $f \ge \eps X(J)$ on $C$, since
rays avoiding $J$ have $X(J)r = 0 \le fr$. Applying \cref{lem:tu-select}(b) to
$g = f$ produces $P \subseteq J$ with $f \ge 3 X(P)$ on $K$ and
$|P| \ge \frac{1}{90}\bigl\lfloor (\eps |J|/90)^{1/3} \bigr\rfloor$. The form
$f' = f - 3 X(P)$ is integral, nonnegative on $K$, and congruent to
$\gamma \pmod 3$. Because every position satisfies $dY \ge 1$, minimality of
$HY$ (\cref{lem:sites}) gives
\[
  HY \le f' Y = fY - 3 X(P) Y \le HY + M - 3|P|,
\]
so $3|P| \le M$, which bounds $|P|$ and hence $|J|$.

Finally, for any single position $d$, let $J \subseteq I$ be the set of sites
whose lifts all use $d$, and apply the result to $f = H + 3d$. Clearly
$f \ge H$, $f \equiv H \pmod 3$, and $(f - H)Y = 3dY \le 3B$. Any ray $r$
meeting $J$ with $Hr = 1$ must be a lift at that site, hence uses $d$ and
satisfies $fr = 1 + 3 = 4 \ne 1$. Thus $|J|$ is bounded.
\end{proof}

\subsection{A globally minimizing vertex at a common interior point}\label{sub:origin}

The sites in \cref{lem:sites} depended on the initial origin $y = 0$. To compare
minima across different vertices of the same polytope, we switch to fixed
\emph{physical coordinates} independent of the choice of vertex.

Choose $y_0 \in \Z^n$ with $\gamma y_0 \equiv 2 \pmod 3$, and choose a lattice
basis $B_0 \in \Z^{n \times n}$ ($|\det B_0| = 3$) for
$\{y \in \Z^n : \gamma y \equiv 0 \pmod 3\}$. Setting $y = y_0 + B_0 x$
identifies the physical integer lattice $x \in \Z^n$ with the forbidden coset
$\{y \in \Z^n : \gamma y \equiv 2 \pmod 3\}$. In the $x$-coordinates, every
position $D_i y$ and every shifted loose row $\frac13 + F_j y$ becomes an
integral affine form $a_k + Q_k x$ bounded in $[0, 1]$, forming a unit box
with $\Delta(Q) \le 3$ containing no physical integer point. We call each such
value $a_k + Q_k x$ and its complement $1 - (a_k + Q_k x)$ a \emph{physical
slack}. Notice that the rows of $Q$ generate the entire dual lattice $\Z^n$:
the rows of $D B_0$ generate a sublattice of index $3$ (since $I_n \subseteq D$
and $|\det B_0| = 3$), and each row of $F B_0$ lies outside that sublattice
because $F$ is nonintegral. Consequently, every denominator-$3$ vertex of the
physical box has at least one loose physical reading.

Set $C = 13$ and define the common interior point $\mu$ by $y(\mu) = Y/(6C)$
in the initial chart. Because $1 \le DY \le C\mathbf{1}$ and
$\|FY\|_\infty \le C$, every nonconstant physical slack at $\mu$ is at least
\[
  \delta_1 = \frac{1}{6C}.
\]
(Indeed, each position $D_i y(\mu) \ge 1/(6C)$ and $1 - D_i y(\mu) \ge 5/6$,
while each loose reading $\frac13 + F_j y(\mu)$ lies in $[1/6, 1/2]$.)

\paragraph{Absence of small modularly dependent row sets.}
We claim that along our diverging sequence, the smallest size of a set $J$ of
linearly independent rows of $Q$ that are linearly dependent modulo $2$ or $3$
tends to infinity. Suppose to the contrary that such sets $J$ of bounded size
exist on a subsequence. Consider any unit lift $r$ in the initial chart that
vanishes on all positions belonging to $J$. Because $\gamma r \equiv 1 \pmod 3$,
the vector $y = -r$ satisfies $\gamma(-r) \equiv 2 \pmod 3$ and therefore
corresponds to a physical integer point $x_r \in \Z^n$. On every row in $J$,
its value is a bit: positions in $J$ evaluate to $0$ at $-r$, and loose rows
evaluate to $1/3 - F_j r \in \{0, 1\}$ (since $3F_j r \equiv 1 \pmod 3$ and
$|F_j r| \le 1$).

Each binary tuple $b \in \{0, 1\}^J$ arising in this way satisfies the modular
compatibility check of \cref{lem:bit}(a) (since $b_i = a_i + Q_i x_r$ comes
from the physical integer point $x_r \in \Z^n$), and must therefore lie
outside the projection of the physical box onto the $J$-coordinates:
otherwise, by the integrality proof in \cref{lem:bit}(a), the nonempty fiber
over $b$ would contain a physical integer point, contradicting that the
physical box is integer-free. Hence for each such $b$, Farkas' lemma provides
a nonnegative vector $\lambda \ge 0$ and $\alpha \in \R^J$ such that the
combined physical slack $\sum_k \lambda_k s_k(x) + \sum_{j \in J} \alpha_j(s_j(x) - b_j)$
is constant in $x$---so $(\lambda, \alpha) \in U = \ker(M_{\mathrm{rows}}^\top)$,
where the rows of $M_{\mathrm{rows}}$ are the inward slopes $Q'_k = \pm Q_k$
together with $Q_j$ ($j \in J$)---and evaluates to a strictly negative
constant $c(\lambda, \alpha) < 0$.

Because every row of $M_{\mathrm{rows}}$ is $\pm Q_i$ and $Q$ has full column
rank with $\Delta(Q) \le 3$, every maximal minor of $M_{\mathrm{rows}}$ has
magnitude at most $3$, so $\mu(U) = \mu(U^\perp) \le 3$ by
\cite[Lemma~E.2]{Companion}. Decomposing $(\lambda, \alpha) \in U$ conformally
into circuits via \cite[Lemma~2.2]{Companion} preserves nonnegativity of the
$\lambda$-coordinates on every summand, and linearity forces at least one
summand circuit $(\lambda^*, \alpha^*)$ to satisfy $c(\lambda^*, \alpha^*) < 0$.
By \cite[Lemma~E.2]{Companion}, $(\lambda^*, \alpha^*)$ is integral with all
entries bounded in absolute value by $3$. Evaluating at $\mu$ and using
$|s_j(\mu) - b_j| \le 1$ for every $j \in J$ gives
$\sum_k \lambda^*_k s_k(\mu) < 3|J|$. Since every nonconstant physical slack
at $\mu$ is at least $\delta_1$, at most $3|J|/\delta_1$ physical slacks carry
positive multipliers in this cancellation.

At the point $y = -r$, the only physical slacks that can be negative are the
lower positions $D_i(-r) = -D_i r$ (as $D_i r \in \{0, 1\}$ and
$1/3 - F_j r \in \{0, 1\}$). Therefore every initial lift $r$ avoiding $J$
must use at least one of these at most $3|J|/\delta_1$ positions. Collecting
these positions across all at most $2^{|J|}$ binary tuples $b \in \{0, 1\}^J$,
together with the positions in $J$ itself, yields a set $S_0$ of boundedly
many positions meeting \emph{every} initial unit lift. Applying \cref{lem:thin}
to $f = H + 3\sum_{d \in S_0} d$ with $J = I$ bounds $|I|$, contradicting
$|I| \to \infty$.

\paragraph{Choosing a global minimum.}
Among all denominator-$3$ vertices $v$ of the physical box and all nonnegative
integral sums of physical slacks tight at $v$ whose value on the physical
lattice is congruent to $2$ modulo $3$, choose a pair $(v_*, H_*)$ minimizing
the value $W_* = H_*(\mu)$ at $\mu$. The initial origin $y = 0$ is one
candidate, so the minimum is attained.

We claim that $W_* \to \infty$ along our sequence. Indeed, in the chart at
$v_*$, the target condition on the physical lattice is precisely the character
condition $H_* \equiv \gamma \pmod 3$ of \cref{lem:sites} (by
\cref{lem:chart}(c)). By \cref{lem:sites}, $H_*$ is a sum $H_* = \sum_{i \in I} X_i$
of linearly independent tight positions at $v_*$, whose coefficient rows in
$Q$ are linearly independent over $\R$ yet linearly dependent modulo $3$
(since $H_*$ is constant modulo $3$ on $\Z^n$ and its coefficients are $1$).
Because every tight slack at $v_*$ has value at least $\delta_1$ at $\mu$, we
have $|I| \le W_* / \delta_1$, so the absence of small modularly dependent
row sets forces $W_* \to \infty$.

Work henceforth in the chart at $v_*$, writing $H = \sum_{i \in I} X_i$ and
$\mu(A) = \sum_{i \in A} X_i(\mu)$ for any site set $A \subseteq I$, so that
$\mu(I) = W_*$. At $\mu$, every physical slack has denominator dividing $18C$
(position readings are multiples of $1/(6C)$, and loose readings
$\frac13 + F_j Y/(6C)$ have $3 F_j Y \in \Z$). Setting
$Y_{\mathrm{new}} = 18C\, y(\mu)$ in the chart at $v_*$ therefore yields an
integral vector with $1 \le D Y_{\mathrm{new}} \le 18C\mathbf{1}$ and
$\|M_0 Y_{\mathrm{new}}\|_\infty \le 18C$, so \cref{lem:sites,lem:thin}
remain valid with $B = 18C$. Moreover, at \emph{every} vertex $v'$ of the physical box on
the face $H = 0$, the denominator of $v'$ is $3$ (more generally, at any
vertex $v'$ with $H(v') \in \{0, 1\}$, its denominator $d$ satisfies
$d(H(v') - 2) \equiv 0 \pmod 3$, forcing $d = 3$), all sites $X_i$ stay tight
at $v'$, and $H = \sum_{i \in I} X_i$ remains a global minimizer with the same
value $W_*$ and the same independent sites, each still admitting a lift.
We call this choice $(v_*, H)$ a \emph{global minimum}.

\subsection{The site projection and the four certificate types}\label{sub:projection}

Because several lemmas below will be reused in \cref{sec:positive} on
localized faces without a global minimum, we distinguish three nested
hypothesis levels:
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item \emph{Local hypotheses:} $D$ and $F$ satisfy the matrix hypotheses of
  \cref{thm:mass}, $\{X_i : i \in I\}$ is a set of linearly independent
  positions with a lift at every site, and $H = \sum_{i \in I} X_i \equiv
  \gamma \pmod 3$. In particular, every site reads $0$ or $1$ on every ray.
\item \emph{Slab exclusion:} in addition to~(H1), $Q_3 \cap \Z^n$ contains no
  point of residue $2$ (in particular, no ray meets exactly two sites; some
  results use only the weaker hypothesis that no ray meets exactly two sites).
\item \emph{Global minimum:} in addition to~(H1) and~(H2), the chart and site
  sum $H$ are chosen as a global minimum at $\mu$ as in \cref{sub:origin}.
\end{enumerate}

Complete the site rows $X$ to a row basis of $D$, and write any displacement
in this basis as $(x, w)$, where $x = Xy \in \R^I$ gives the site coordinates
and $w$ gives the remaining (\emph{free}) coordinates. Every defining
inequality of the slab box $Q_3$---namely $0 \le Dy \le \mathbf{1}$ and
$-\frac23\mathbf{1} \le Py \le \frac13\mathbf{1}$ for all centered rows
$P$---takes the form
\[
  g x + q w \le \beta.
\]
Because $3P \equiv -H = -\sum_{i \in I} X_i \pmod 3$, the free-column block
$q$ is integral (and hence TU), while in every row the entries of $g$ share a
common fractional part in $\frac13\Z / \Z$, and $\beta \equiv 2 g_i \pmod 1$
for every site $i \in I$: for a position lower $-d \le 0$ or upper
$d \le 1$, both $g_i$ and $\beta$ are integral; for a centered upper
$P \le 1/3$, $g_i \equiv 2/3 \pmod 1$ and $2g_i \equiv 1/3 = \beta$;
and for a centered lower $-P \le 2/3$, $g_i \equiv 1/3 \pmod 1$ and
$2g_i \equiv 2/3 = \beta$. Let
\[
  \Pi = \{Xy : y \in Q_3\} \subseteq [0, 1]^I
\]
be the projection of the slab box onto the site coordinates. Because every
site has a lift (on which every centered row reads $-1/3$ or $2/3$, so the
half-lift lies in $Q_3$), $\Pi$ contains $0$ and a positive segment along each
coordinate axis $e_i$.

\statementspace[6]
\begin{lemma}[Inequalities of the site projection]\label{lem:projection}
Assume \textup{(H1)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The projection $\Pi$ is defined by the inequalities $gx \le \beta$
  obtained from inclusion-minimal nonempty nonnegative linear combinations of
  the defining inequalities of $Q_3$ that cancel the free columns $q$
  (including single rows with $q = 0$). In each such minimal cancellation, the
  multipliers normalize to $1$, every coefficient $g_i$ satisfies
  $|g_i| \le 1$, all entries $g_i$ share a common fractional part in thirds
  with $\beta \equiv 2 g_i \pmod 1$, and every inequality with $\beta = 0$
  satisfies $g \le 0$.
\item Call a minimal projected inequality $gx \le \beta$ a \emph{hit
  inequality} if $\beta = 1/3$ (its \emph{hit set} is $\{i : g_i = 2/3\}$) and
  a \emph{unit cover} if $\beta = 1$ (its \emph{positive set} is
  $\{i : g_i = 1\}$). Under \textup{(H2)}, no indicator vector $\mathbf{1}_S$
  with $|S| \equiv 2 \pmod 3$ (in particular, $|S| = 2$ or $5$) belongs to
  $\Pi$, and every pair of distinct sites belongs either to a hit set or to
  the positive set of a unit cover.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), Farkas' lemma shows that $\Pi$ is cut out by all nonnegative
cancellations of the free columns $q$, and every nonnegative cancellation
decomposes into inclusion-minimal ones. Because the free-column matrix is TU,
solving a minimal dependence on $q$ by cofactors yields $\{0, 1\}$
multipliers (hence integer cancellations also decompose integrally into
minimal ones). Bordering the free-column cofactor block by any site column
shows $|g_i| \le 1$ (since every minor of $M_0$ has magnitude at most
$1$). The fractional-part congruence persists under integer sums, and
$\beta = 0$ forces $g \le 0$ because $\Pi$ contains a positive segment on
every coordinate axis.

For~(b), let $x \in \{0, 1\}^I$ satisfy $\sum_i x_i \equiv 2 \pmod 3$. For
every defining inequality $gx + qw \le \beta$ of $Q_3$, the congruence
$\beta \equiv 2 g_i \pmod 1$ implies that $\beta - gx$ is an integer. Because
the free-column matrix is TU, any nonempty fiber over $x$ in $Q_3$ has an
integral vertex $w$, giving an integral point of $Q_3$ of residue $2$, which
(H2) forbids. In particular, for any pair $\{i, j\}$, the indicator
$e_i + e_j$ violates some minimal projected inequality $gx \le \beta$. Since
$g_i + g_j - \beta$ is a positive integer (by congruence) and $g_i, g_j \le 1$,
we must have $g_i + g_j \ge \beta + 1$, forcing $\beta \le 1$. If $\beta = 0$
then $g \le 0$; if $\beta = 2/3$ then $g_i \equiv 1/3 \pmod 1$ with
$|g_i| \le 1$ gives $g_i \le 1/3$, so $g_i + g_j \le 2/3$. Thus either
$\beta = 1/3$ (with $g_i = g_j = 2/3$, a hit set) or $\beta = 1$ (with
$g_i = g_j = 1$, a unit cover).
\end{proof}

\paragraph{Cone fibers, universal hits, and the four certificate types.}
For a site vector $x \in \R_{\ge 0}^I$, we distinguish its \emph{slab fiber}
$\{y \in Q_3 : Xy = x\}$ from its \emph{cone fiber} $\{y \in K : Xy = x\}$,
whose recession cone is $E = K \cap \ker X$. The cone fiber over $e_i$ is the
\emph{unit fiber} at site $i$. For a linear form $f$ nonnegative on $E$, its
minimum on the unit fiber at $i$ is called its \emph{unit minimum} at $i$.

\statementspace[6]
\begin{stepclaim}[Cone fibers over small indicator vectors]\label{clm:fibers}
Under \textup{(H1)}, the vertices of the unit fiber at $i$ are precisely the
lifts at $i$. If in addition no ray of $K$ meets exactly two sites, then for
any pair or unmarked triple $S \subseteq I$, the cone fiber over
$\mathbf{1}_S$ equals the Minkowski sum of $E$ and the convex hulls of the
lifts at $i \in S$.
\end{stepclaim}

\begin{proof}
Because $D$ is TU, every cone fiber over an integral site vector has integral
vertices. Decomposing a vertex $y$ of the cone fiber over $\mathbf{1}_S$ into rays of
$K$, no summand $r$ can lie in $E$ (writing $y = y' + r$ with $y'$ in the
fiber, both $y - r = y'$ and $y + r$ would lie in the fiber, contradicting
extremality), so the site supports of the summands partition $S$. When $|S| = 1$, or when $S$ is a pair or unmarked triple and
no two-site ray exists, every summand must be a lift. Conversely, every lift
is an extreme ray of $K$ and hence a vertex of its unit fiber. Taking convex
hulls and adding the recession cone $E$ yields the stated fiber formula.
\end{proof}

A centered row $P$ \emph{hits} a lift $u$ if $Pu = 2/3$ and \emph{misses} $u$
if $Pu = -1/3$ (the only two possibilities, since $3Pu \equiv -1 \pmod 3$ and
$|Pu| \le 1$). We say that $P$ \emph{universally hits} a site $i$ if $Pu = 2/3$
for every lift $u$ at $i$, and that $P$ is \emph{free} if $Py \ge 0$ for all
$y \in E$. Thus a free centered row $P$ universally hits $i$ if and only if
its unit minimum at $i$ is $2/3$.

Now inspect the positive-bound inequalities appearing in a minimal projected
cancellation $gx \le \beta$ of \cref{lem:projection}(a):
\begin{itemize}
\item A \emph{hit inequality} ($\beta = 1/3$) uses exactly one centered upper
  bound $P \le 1/3$ together with position lower bounds $-d \le 0$. Because
  the sum of lower-bound positions cancels $P$ on the free columns, $P$ is
  nonnegative on $E$ (hence free) and universally hits every site in the hit
  set. Conversely, assuming~(H1) and no two-site ray, if a free centered row
  $P$ universally hits both sites of a pair (or all three sites of an unmarked
  triple) $S$, then $S$ lies in a hit set: by \cref{clm:fibers}, $P$ has
  minimum $\frac23 |S|$ on the cone fiber over $\mathbf{1}_S$. By LP duality,
  expressing the minimizing form as a combination of the sites and nonnegative
  tight positions (reducing the nonsite rows to linear independence modulo $X$
  and completing to a row basis of $D$) writes $P = \sum_i g_i X_i + \sum c_d d$
  with $g_i = 2/3$ on $S$, $g_i \in \{2/3, -1/3\}$ elsewhere (by inverse
  columns), and $c_d = 1$ on the used positions (by TU). Combining with
  $P \le 1/3$ gives an integral cancellation of right-hand side $1/3$;
  decomposing off any zero-bound minimal cancellations (which have nonpositive
  site coefficients by \cref{lem:projection}(a)) leaves a minimal hit
  inequality containing $S$. By contrast, no marked
  triple can lie in a hit set, since $P \le 1$ on its height-$3$ ray whereas
  $gx = 2$ on the triple indicator.
\item A \emph{unit cover} ($\beta = 1$) combines position lower bounds with
  positive-bound inequalities whose right-hand sides sum to $1$. Since the
  available positive right-hand sides are $1$ (position upper $d \le 1$),
  $2/3$ (centered lower $-Q \le 2/3$), and $1/3$ (centered upper $P \le 1/3$),
  the positive-bound part of a unit cover is one of three forms: a single
  position $d$, a difference $P - Q$ of two centered rows, or a triple sum
  $\Phi = P_1 + P_2 + P_3$ of three centered rows (allowing repetitions). In
  every case, this positive-bound part is nonnegative on $E$ and has unit
  minimum at least $1$ at every site in the positive set of the unit cover.
\end{itemize}

We call any of these four forms---a free centered row $P$ universally hitting
both sites (\emph{single-row certificate}), or a form $d$, $P - Q$, or
$\Phi = P_1 + P_2 + P_3$ nonnegative on $E$ with unit minimum at least $1$ at
both sites (\emph{position}, \emph{difference}, or \emph{triple-sum
certificate})---a \emph{certificate} for a pair of sites.
\Cref{tab:terminology,tab:certificates} summarize this terminology.

\begin{table}[!htb]
\caption{Terminology for \cref{sec:sites,sec:linkage,sec:caps}. Here $y$ is
the displacement in the current chart, $x = Xy$, $E = K \cap \ker X$, and
$\Pi = \{Xy : y \in Q_3\}$.}\label{tab:terminology}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}
                   >{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule
Term & Meaning\\
\midrule
Physical slack & An affine unit-box row value or its complement\\
Position $d$ & A row of $D$, satisfying $0 \le dy \le 1$ in $Q_3$\\
Centered row $P$ & A row of $-F$, satisfying $-2/3 \le Py \le 1/3$ in $Q_3$\\
Site $X_i$ & A position in the sum $H = \sum_{i \in I} X_i$\\
Unit fiber at $i$ & $\{y \in K : Xy = e_i\}$, whose vertices are the lifts at $i$\\
\midrule
$P$ hits / misses $u$ & $Pu = 2/3$ / $Pu = -1/3$ on a lift $u$\\
$P$ is free & $Py \ge 0$ for all $y \in E$\\
$P$ universally hits $i$ & $Pu = 2/3$ on every lift $u$ at $i$\\
Hit inequality / hit set & Minimal projected inequality $gx \le 1/3$ / $\{i : g_i = 2/3\}$\\
Unit cover / positive set & Minimal projected inequality $gx \le 1$ / $\{i : g_i = 1\}$\\
Linked sites & Two sites belonging to a common hit set\\
Certificate for a pair & A form of one of the four types in \cref{tab:certificates}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htb]
\caption{The four certificate types excluding a pair of sites. Each form in
the third column is nonnegative on $E$, and the last column lists its required
unit minimum at both sites. Here $d$ is a position and $P, Q, P_1, P_2, P_3$
are centered rows.}\label{tab:certificates}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
\toprule
Certificate type & Projected bound $\beta$ & Positive-bound form & Unit minimum\\
\midrule
Single-row & $1/3$ & $P$ & $2/3$\\
Position & $1$ & $d$ & $1$\\
Difference & $1$ & $P - Q$ & $1$\\
Triple-sum & $1$ & $\Phi = P_1 + P_2 + P_3$ & at least $1$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Anchor vertices, cover weights, and six hit sets}\label{sub:anchors}

Two sites are \emph{linked} if they belong to a common hit set. A site is
\emph{hit} if it belongs to at least one hit set, and \emph{unhit} otherwise;
write $U_0 \subseteq I$ for the set of unhit sites. We compare unit covers by
inclusion of their positive sets, and say a set of sites is \emph{jointly
covered} if it is contained in the positive set of a single unit cover. When
one or two sites are held fixed as \emph{anchors}, we call the remaining sites
under consideration \emph{leaves}.

\statementspace[6]
\begin{lemma}[Unit covers through fixed anchors]\label{lem:anchor}
Assume \textup{(H1)} and \textup{(H2)}. Choose as anchors either a single
unhit site $p$, or two unlinked sites $p, j$ with $p$ hit. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the point $e_p$ (in the one-anchor case), respectively
  $\frac23 e_p + \frac13 e_j$ (in the two-anchor case), is a vertex of $\Pi$;
\item if $U$ is an inclusion-minimal set of leaves such that no unit cover
  contains both the anchors and $U$, then every unit cover containing the
  anchors and all but one member of $U$ has coefficient $-1$ at the omitted
  member;
\item consequently, any inclusion-maximal unit cover containing an unlinked
  pair has all entries in $\{+1, -1\}$ (no zero entries); and
\item in the two-anchor case, every hit set containing $p$ extends together
  with $j$ to the positive set of a unit cover.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x_0$ denote $e_p$ (one anchor) or $\frac23 e_p + \frac13 e_j$ (two
anchors). Checking every minimal projected inequality $gx \le \beta$ of
\cref{lem:projection}(a) shows that $x_0 \in \Pi$: in the one-anchor case $p$
is unhit, so every hit inequality has $g_p = -1/3$, and the tight nontrivial
inequalities at $e_p$ are precisely the unit covers through $p$ (including
$x_p \le 1$); in the two-anchor case $p$ and $j$ are unlinked, so no hit
inequality has $g_p = g_j = 2/3$, and the tight nontrivial inequalities at
$x_0$ are precisely the hit inequalities through $p$ (which satisfy
$\frac23 \cdot \frac23 + \frac13(-1/3) = 1/3$) and the unit covers through
both $p$ and $j$. Because at least one hit inequality passes through $p$ and
at least one unit cover passes through $\{p, j\}$, these tight equations
together with $x_i = 0$ ($i \notin \{p, j\}$) force $x = x_0$, proving that
$x_0$ is a vertex of $\Pi$.

Lift $x_0$ to a vertex $v$ of the slab polytope $Q_3$. Since $H(v) = 1$, $v$
has physical denominator $3$ (as $d(H(v) - 2) \equiv 0 \pmod 3$). In the
tight-basis chart at $v$ (\cref{lem:chart}), every primitive tangent ray $r$
changes every physical slack by at most $1$ in magnitude, and changes every
zero site by $0$ or $1$. Every projected tangent direction $w$ of $\Pi$ at
$x_0$ lifts to the tangent cone of $Q_3$ at $v$ (for sufficiently small
$\eps > 0$, pick a point of $Q_3$ over $x_0 + \eps w$, subtract $v$, and
divide by $\eps$). Moreover, \emph{no} primitive tangent ray $r$ at $v$ can
satisfy $dH(r) \equiv 1 \pmod 3$: in physical coordinates the linear part of
$H$ is divisible by $3$, so in the tight chart at $v$ the displacement to any
physical integer point has $dH \equiv 2 - H(v) = 1 \pmod 3$, which defines the
exact integrality coset of index $3$; hence a primitive tangent ray with
$dH(r) \equiv 1 \pmod 3$ would take a full step to a physical integer point in
$Q_3$ (each coordinate changes by at most $1$ from a value in $[0, 1]$ and
lands on an integer), contradicting~(H2).

Let $u \ge 0$ denote the leaf changes, and let $a$ (and $c$ in the two-anchor
case, taking $c = 0$ with one anchor) denote the anchor changes at $p$ (and
$j$). On the projected tangent cone at $x_0$, the tight unit covers impose
\[
  a + c \le -\max_g g u,
\]
where $g$ ranges over the leaf coefficient vectors of unit covers through the
anchors. In the two-anchor case, the tight hit inequalities through $p$
(each of the form $\frac23 x_p - \frac13 x_j + \sum_{i \in S} \frac23 x_i
- \sum_{i \notin S} \frac13 x_i \le \frac13$ on leaves) additionally impose
\[
  2a - c \le \sum u - 3 \max_S u(S),
\]
where $S$ ranges over the leaf parts of hit sets through $p$.

Now let $U$ be a minimal failure of size $m = |U|$. Set $u = \mathbf{1}_U$,
let $f = \max_g g \mathbf{1}_U$, and (with two anchors) let
$k = \max_S |S \cap U|$. By minimality of $U$, for every $i \in U$ there is a
unit cover containing the anchors and $U \setminus \{i\}$, which has score at
least $m - 2$ on $\mathbf{1}_U$ (since its entry at $i$ is at least $-1$),
while no unit cover achieves $m$; thus $m - 2 \le f \le m - 1$. Choose $a$ and
$c$ so that the tight inequalities above hold with equality (so $a + c = -f$,
and with two anchors $2a - c = m - 3k$), lift this projected tangent direction
to the tangent cone at $v$, and decompose the lift into primitive tangent
rays. Every tight equality at a maximizing cover $g$ (and maximizing hit set
$S$) persists on every summand ray. If every summand had proper leaf support
$U' \subsetneq U$, then by minimality of $U$ each summand would have a cover
with leaf score $|U'|$, forcing $a + c \le -|U'|$ on every summand and hence
$a + c \le -m$ on the sum, contradicting $f \le m - 1$. Therefore some
primitive tangent ray $r$ has leaf changes $\mathbf{1}_U$ and achieves all the
same equalities. On $r$, the change in $H$ is
\[
  dH(r) = m + a + c = m - f \in \{1, 2\}.
\]
Since $dH(r) \not\equiv 1 \pmod 3$, we must have $f = m - 2$. Thus every unit
cover containing the anchors and $U \setminus \{i\}$ achieves score $m - 2$ on
$U$, forcing its coefficient at $i$ to be $-1$. This proves~(b).

For~(c), let $A$ be the positive set of a maximal unit cover containing an
unlinked pair; choose anchors from that pair (using an unhit endpoint if one
exists, otherwise both endpoints). For any $i \notin A$, no unit cover
contains $A \cup \{i\}$, so an inclusion-minimal failure $U \subseteq
(A \cup \{i\}) \setminus \{\text{anchors}\}$ must contain $i$. Applying~(b)
to $U$ shows that our cover has coefficient $-1$ at $i$.

For~(d), in the two-anchor case, solving $a + c = 2 - m$ and $2a - c = m - 3k$
gives $a = \frac23 - k$ and $c = \frac43 - m + k$. If a minimal failure $U$
lay entirely inside a single hit set through $p$, then $k = m$, which forces
$c = 4/3$, contradicting $|c| \le 1$.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Large jointly covered subsets of unhit sites]\label{clm:unhit}
Assume \textup{(H1)} and \textup{(H2)}. For any unhit site $p \in U_0$, there
exists a subset $P \subseteq U_0 \setminus \{p\}$ of size
$|P| \ge \frac{1}{90}\bigl\lfloor (|U_0| - 1)^{1/3} \bigr\rfloor$ such that
$P \cup \{p\}$ lies in the positive set of a single unit cover. In particular,
if $|U_0| \to \infty$, then there exist arbitrarily large subsets of $U_0$
each jointly covered by a single unit cover.
\end{stepclaim}

\begin{proof}
Fix all sites outside $U_0$ to zero. By \cref{lem:anchor}(a), $e_p$ is a
vertex of the site projection $\Pi$, and lifting $e_p$ gives a vertex $v$ of
the restricted slab polytope $Q_3 \cap \{X_i = 0 : i \notin U_0\}$ (hence also
a vertex of $Q_3$). Because $H(v) = X_p(v) = 1$, $v$ has physical denominator
$3$. As noted in \cref{sub:origin} (which uses only~(H1)), the rows of the
physical constraint matrix $Q$ generate the dual lattice $\Z^n$, so at least
one row of $Q$ must be loose at $v$ (otherwise $v$ would be a physical integer).

Pass to the tight-basis chart at $v$ (\cref{lem:chart}) and restrict to the
coordinate face where all sites outside $U_0$ remain zero. In the inward tight
position coordinates, the tangent cone at $v$ on this face is the nonnegative
cone $C = V \cap \R_{\ge 0}^N$ of a TU kernel $V$. Set $T = U_0 \setminus \{p\}$,
let $s = X(T)$ sum the leaf changes, and set $t = -dX_p$. Because $X_p(v) = 1$,
the complemented position $1 - X_p$ is tight at $v$, so $t$ is integral on
$V \cap \Z^N$ and nonnegative on $C$.

Define $g = 2s + t$. Then $g$ is integral on $V \cap \Z^N$, satisfies
$g \ge 2 X(T) \ge 0$ on $C$, and satisfies $gr \ge 2 \ne 1$ on every positive
circuit $r$ of $V$ meeting $T$. Orient a loose row $F'_1$ at $v$ to have physical value $1/3$ at $v$, and set
$h = 3 F'_1$. By \cref{lem:chart}(b)--(c), on the full tight lattice at $v$
the integral form $h$ vanishes modulo $3$ on the index-$3$ physical difference
sublattice, takes value $2 \pmod 3$ on the physical integer coset, and obeys
$|hq| \le 3$ on every signed circuit $q$. Since $H \equiv 2 \pmod 3$ on the
physical integer lattice and $H(v) = 1$, the form $-dH$ satisfies the exact
same congruences on the full tight lattice at $v$; hence $-dH \equiv h \pmod 3$
there. Restricting to the coordinate face $\{X_i = 0 : i \notin U_0\}$
preserves signed circuits and gives $-dH = t - s \equiv 2s + t = g \pmod 3$,
so $g \equiv h \pmod 3$ on $V \cap \Z^N$ and $|hq| \le 3$ on every signed
circuit $q$ of $V$. Moreover, as shown in the proof of \cref{lem:anchor}, no
positive circuit $r$ of $V$ has $dH(r) \equiv 1 \pmod 3$, so
$gr \equiv -dH(r) \equiv 0$ or $1 \pmod 3$ on every positive circuit $r$ of $V$.

Apply \cref{lem:tu-select}(a) with $j = 2$ to $g \ge 2 X(T)$ on $C$. This
yields a subset $P \subseteq T$ of size
$|P| \ge \frac{1}{90}\bigl\lfloor (|U_0| - 1)^{1/3} \bigr\rfloor$ satisfying
$2s + t \ge 3 X(P)$ on $C$. Restricting further by fixing all leaves outside
$P$ to zero forces $s = X(P)$ and hence $t \ge X(P)$ on the resulting tangent
cone at $v$.

Finally, in the projected tangent cone of $\Pi$ at $e_p$, take the leaf vector
$u = \mathbf{1}_P$ (zero outside $P$) and anchor change
$a = -\max_g g \mathbf{1}_P$, where $g$ ranges over the leaf coefficient
vectors of unit covers of $\Pi$ through $p$. As verified in \cref{lem:anchor},
the only tight projected inequalities at $e_p$ are the unit covers through $p$,
the zero-bound inequalities (which have nonpositive coefficients), and the
nonnegativity bounds $x_i \ge 0$ ($i \ne p$), so $(a, u)$ belongs to the
projected tangent cone of $\Pi$ at $e_p$. Any lift of $(a, u)$ to the tangent
cone of $Q_3$ at $v$ has zero change on all sites outside $\{p\} \cup P$ and
therefore satisfies $t \ge X(P)$, giving
\[
  \max_g g \mathbf{1}_P = -a = t \ge |P|.
\]
Since every entry of $g$ is at most $1$ (\cref{lem:projection}(a)), a
maximizing unit cover through $p$ must take value $1$ on every site of $P$,
so $P \cup \{p\}$ lies in its positive set.
\end{proof}

\statementspace[6]
\begin{lemma}[Unlinked partners and cover weight bound]\label{lem:partners}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item Assume \textup{(H1)} and \textup{(H2)}. Let $p$ be a hit site, and let
  $J$ be the set of sites other than $p$ that are not linked to $p$. If every
  pair of sites in a subset $S \subseteq J$ is jointly covered together with
  $p$, then $S \cup \{p\}$ is jointly covered by a single unit cover.
\item Assume \textup{(H3)} (a global minimum with value $W_*$). If $A$ is the
  positive set of any unit cover containing an unlinked pair, then
  \[
    \mu(A) \le \frac{W_* + 1}{3}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), every singleton in $J$ is jointly covered with $p$ by
\cref{lem:projection}(b). Suppose $S \cup \{p\}$ is not jointly covered, and
choose an inclusion-minimal failure $U' \subseteq S$; then $|U'| \ge 3$. Pick
$j \in U'$ as second anchor alongside $p$, and set $U = U' \setminus \{j\}$
(so $m = |U| \ge 2$). Because no member of $U$ is linked to $p$, we have
$k = 0$ in the proof of \cref{lem:anchor}(d), which yields a primitive tangent
ray $r$ at the slab vertex over $\frac23 e_p + \frac13 e_j$ with leaf changes
$\mathbf{1}_U$, $a = 2/3$, and $c = \frac43 - m$. Since $|c| \le 1$ and
$m \ge 2$, we must have $m = 2$ and $c = -2/3$, with $dH(r) = m + a + c = 2$.
We claim that taking a half-step $v + \frac12 r$ stays inside the slab box
$Q_3$: every tight position changes by $0$ or $1$ (staying in $[0, 1]$), and
because $dH(r) = 2$, the opposite displacement $-r$ has residue $1$ modulo $3$,
so every loose reading starting at $1/3$ changes by $1/3$ or $-2/3$ along $r$
(hence by $1/6$ or $-1/3$ along $\frac12 r$, staying in $[0, 1]$). At this
feasible half-step, $X_p = 1$, $X_j = 0$, and the two sites of $U$ equal
$1/2$, which violates the assumed unit cover containing $\{p\} \cup U$ (whose
sum at this point is $1 + 1/2 + 1/2 = 2 > 1$).

For~(b), choose the one- or two-anchor vertex $x_0 \in \Pi$ of
\cref{lem:anchor}(a) on the unlinked pair contained in $A$ (using an unhit
endpoint if present), and lift $x_0$ to a denominator-$3$ vertex $v$ of $Q_3$.
Write the unit cover as $X(A) - X(N) \le 1$, where $N$ is the set of sites
with coefficient $-1$ and $Z = I \setminus (A \cup N)$ is the set of sites
with coefficient $0$. Its slack $S_{\mathrm{cov}} = 1 - X(A) + X(N)$ is a sum
of physical slacks that vanishes at $v$. Because every site in $N \cup Z$ also
vanishes at $v$, all terms in the identity
\[
  S_{\mathrm{cov}} + X(N) + 2 X(Z) = 1 + 2H - 3X(A)
\]
are nonnegative integral sums of physical slacks tight at $v$. On the physical
lattice (where $H \equiv 2 \pmod 3$), this sum has residue
$1 + 2(2) - 0 \equiv 2 \pmod 3$. Comparing its value at $\mu$ with the global
minimum $W_* = H(\mu)$ gives $1 + 2W_* - 3\mu(A) \ge W_*$, which rearranges
to $\mu(A) \le (W_* + 1)/3$.
\end{proof}

\statementspace[6]
\begin{lemma}[Projection without multisite rays]\label{lem:local}
Assume \textup{(H1)}, and let $U \subseteq I$ be a set of sites that supports
no multisite ray of $K$. Suppose $g$ is a position, difference, or triple-sum
certificate for two sites $i, j \in U$ that have no single-row certificate.
Then there exists a unit cover (in the original projection $\Pi$) whose
coefficients on $U$ are at least the respective unit minima of $g$.
\end{lemma}

\begin{proof}
Minimize $g$ over the cone fiber $\{y \in K : Xy = \mathbf{1}_U\}$. Because
$U$ supports no multisite ray, every vertex of this fiber is a sum of unit
lifts (one per site of $U$), so the minimum of $g$ equals the sum of its unit
minima on $U$. By the TU basis-duality calculation of \cref{sub:projection},
$g$ can be expressed as a linear combination of the sites $X_k$ plus a
nonnegative integral combination of tight positions, such that for every
$k \in U$ the coefficient of $X_k$ equals the unit minimum of $g$ at $k$.
Combining this identity with the positive-bound inequalities defining $g$
(whose right-hand sides sum to $1$) yields an integral cancellation of the
free columns of total right-hand side $1$.

Decompose this integral cancellation into minimal cancellations
(\cref{lem:projection}(a)). Any zero-bound summand has nonpositive
coefficients on all sites. If there were two or more positive-bound summands,
their right-hand sides would have to split as $1/3 + 2/3$ or $1/3 + 1/3 + 1/3$.
Because the total coefficients at $i$ and $j$ are at least $1$, in a
$1/3 + 2/3$ split (where the $2/3$-row has all entries $\le 1/3$) both $i$ and
$j$ must have coefficient $2/3$ in the $1/3$-row, giving a hit inequality
through $\{i, j\}$; in a $1/3 + 1/3 + 1/3$ split, each of $i$ and $j$ must
have coefficient $2/3$ in at least two of the three $1/3$-rows, so by the
pigeonhole principle some $1/3$-row hits both $i$ and $j$. Either case gives a
single-row certificate for $\{i, j\}$, a contradiction. Therefore there is a
single positive-bound summand, which is a unit cover whose coefficients on $U$
dominate the unit minima of $g$.
\end{proof}

We close this section with a local bound on the number of hit sets needed to
capture all sites linked to a given hit site $p$.

\statementspace[6]
\begin{stepclaim}[Six hit sets suffice for all linked partners]\label{clm:six}
Assume only \textup{(H1)}. For any hit site $p$, at most six hit sets
containing $p$ suffice to cover all sites linked to $p$ in their union.
\end{stepclaim}

\begin{proof}
Let $J$ be the set of sites other than $p$ that are linked to $p$, and fix all
sites outside $\{p\} \cup J$ to zero. By the coefficient bounds and
congruences of \cref{lem:projection}(a), the point $\frac12 e_p$ belongs to
$\Pi$, and the only tight projected inequalities of positive right-hand side
are the hit inequalities through $p$ (since $\frac23 \cdot \frac12 = \frac13$,
while every unit cover gives at most $\frac12 < 1$). Together with the zero
equations on $J$, these show that $\frac12 e_p$ is a vertex of the restricted
projection. Writing $a$ for the change at $p$, $u$ for the changes on $J$,
$s = \sum_{j \in J} u_j$, and $u(S) = \sum_{j \in J \cap S} u_j$, the
projected tangent cone at $\frac12 e_p$ is defined by
\begin{equation}\label{eq:halftangent}
  u \ge 0, \qquad
  t = \frac{s - 2a}{3} \ge u(S)
  \quad \text{for every hit set } S \text{ containing } p,
\end{equation}
because the slack of the hit inequality for $S$ is $\frac13(1 + H) - X(S)$.

Lift $\frac12 e_p$ to a vertex $v$ of the restricted slab polytope. In
physical coordinates (\cref{sub:origin}), the denominator of $v$ is even
(since $X_p(v) = 1/2$) and at most $3$, hence equals $2$. As in
\cref{lem:anchor}, the tangent cone of the slab at $v$ projects onto the
tangent cone \eqref{eq:halftangent}. For any primitive tangent ray $r$ in the
tight-basis chart at $v$, \cref{lem:chart}(a)--(b) gives $u \in \{0, 1\}^J$
and $|a| \le 3/2$ (as $X_p$ is loose at $v$ with denominator $2$). Moreover,
$t$ is integral on the tight lattice, because for any hit set $S$ through $p$,
$t - u(S)$ is a sum of derivatives of tight physical slacks. If $s > 0$, then
some $j \in J$ has $u_j = 1$, and choosing a hit set $S$ containing $\{p, j\}$
gives $t \ge u(S) \ge 1$, so
\[
  s = 3t + 2a \le 3t + 3 \le 6t.
\]
The inequality $6t - s \ge 0$ holds trivially when $s = 0$ as well (since
$t \ge u(S) \ge 0$).

Because $6t - s$ is integral on the tight lattice and nonnegative on the full
tangent cone (with sites outside $\{p\} \cup J$ fixed to zero), Farkas' lemma
and TU basis completion represent $6t - s$ as a nonnegative integral
combination of tight physical slacks plus an arbitrary integral combination of
the fixed sites. The nonnegative physical-slack part cancels the original free
columns $w$ (as $6t - s$ and the fixed sites depend only on $x$), so by
\cref{lem:projection}(a) it decomposes integrally into minimal cancellations
tight at $\frac12 e_p$. Each minimal cancellation with positive right-hand
side is a hit inequality through $p$, contributing $t - u(S_\nu)$ on
$\{p\} \cup J$, while each zero-bound cancellation contributes a nonnegative
combination of the $u_j$. Comparing the coefficient of $a$ on both sides
(namely $-4$ on $6t - s$, and $-2/3$ per hit inequality) forces exactly six
hit inequalities $S_1, \dots, S_6$ (counted with multiplicity), showing that
$\sum_{\nu=1}^6 u(S_\nu) - s$ has nonnegative coefficients on $J$. Hence every
$j \in J$ belongs to $\bigcup_{\nu=1}^6 S_\nu$.
\end{proof}

\section{Lift geometry, certificates, and complete linkage}\label{sec:linkage}

In this section we develop the local geometry of lifts, bordered minors,
triple-sum masks, marked triples, and crossings, and apply it to prove that
along any sequence of globally minimizing systems with $W_* \to \infty$, every
pair of sites is eventually linked (\cref{thm:linked}). As in \cref{sec:sites},
we state the exact hypothesis level (H1)--(H3) for each lemma so that the
local statements remain ready for reuse in \cref{sec:positive}.

\subsection{Lift selections, bordered minors, and disjoint supports}\label{sub:border}

Under~(H1), fix a cost form $c$ that is strictly positive on
$E \setminus \{0\}$. We say $c$ is \emph{generic} if it avoids the finitely
many tie hyperplanes and proper linear spans required by our construction;
a \emph{lift selection} for $c$ chooses the unique $c$-minimizing lift $u_i$
on each unit fiber $\{y \in K : Xy = e_i\}$. Any single prescribed lift at a
site can be selected by first exposing it via its zero positions and then
perturbing generically; similarly, any objective already constant on a
minimizing face can be refined by a sufficiently small generic perturbation.

Recall that two generic costs $c_0, c_1$ strictly positive on $E \setminus \{0\}$
can be joined by a two-segment piecewise-linear path in the open convex cone
$\{c : cy > 0 \text{ on } E \setminus \{0\}\}$ that crosses at most one
lift-tie hyperplane at a time (by choosing the intermediate breakpoint off the
finitely many pairwise intersections of tie hyperplanes spanned with $c_0$ or
$c_1$). Across each single tie crossing, all lifts that change move along
parallel bounded edges in the same orientation, with unit step size by
binarity of position readings.

We call a collection of vectors \emph{joint columns} if they occur together
(up to signs) as distinct columns of the inverse of a single row basis of $D$.
When a set of sites $S$ supports no multisite ray, the cone fiber over
$\mathbf{1}_S$ is the sum of the separate unit-lift hulls plus $E$, so every
lift selection sum $V = \sum_{i \in S} u_i$ is a vertex of that fiber, and
the lifts $\{u_i : i \in S\}$ are joint columns (take linearly independent
positions zero at $V$ together with the sites $X_i$, $i \in S$, to form a
basis). Any primitive incident edge direction $d$ at $V$ is likewise joint
with $\{u_i : i \in S\}$ (choose $n - |S| - 1$ linearly independent zero
positions at $V$ that vanish on $d$, one active zero position reading $\pm 1$
on $d$, and the sites $X_i$). Similarly, two primitive directions spanning a
$2$-face at $V$ are joint with $\{u_i : i \in S\}$ (by incomparability of
their supports on active zero positions, each has an active zero position
missing the other). Because $M_0 = \binom{D}{F}$ has all minors of
magnitude at most $1$ and any row basis $B$ of $D$ has $|\det B| = 1$, every
square submatrix formed by rows of $M_0$ evaluated on joint columns has
determinant of absolute value at most $1$.

\statementspace[8]
\begin{lemma}[Bordered minors]\label{lem:border}
Assume \textup{(H1)}. Let $u_1, \dots, u_k$ be the lifts chosen by a generic
cost $c$ on $k \ge 3$ sites (possibly alongside additional unmodified lifts
$u_{k+1}, \dots, u_r$ forming a full list of $r \ge k$ sites), and set
$V = \sum_{i=1}^r u_i$. Suppose that $V$ is not optimal for $c$ on the cone
fiber over the indicator of all $r$ sites, whereas for every tested site
$i \in \{1, \dots, k\}$ the single-deletion sum $V - u_i$ is uniquely optimal
on its own cone fiber. Let $L_0$ be the kernel of all $r$ sites and all
positions vanishing at $V$, and call a position \emph{exclusive to $i$} if it
reads $1$ on $u_i$ and $0$ on every other lift in the full list. Assume that
at least one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L_0 = \{0\}$;
\item two tested lifts share a centered hit; or
\item two tested lifts share a position, and either $k \ge 4$ or some third
  tested lift misses that position.
\end{enumerate}
Then there exists an integral vector $d \in \ker X$ with $cd > 0$ and
$V - d \in K$ such that for every row $f$ of the full system $M_0$ and every
subset $J \subseteq \{1, \dots, k\}$,
\begin{equation}\label{eq:border}
  \Bigl|f d - \sum_{i \in J} f u_i\Bigr| \le 1.
\end{equation}
Moreover, every tested site $t \in \{1, \dots, k\}$ admits a $t$-exclusive
position reading $1$ on $d$. When $L_0 = \{0\}$, all lifts $u_1, \dots, u_r$
and $d$ are joint columns; when $L_0 \ne \{0\}$, we have $\dim L_0 = 1$, and
for every choice of omitted tested site $i \in \{1, \dots, k\}$ avoiding the
shared centered hit in~\textup{(ii)} or missed by the shared position
in~\textup{(iii)}, the vectors $\{u_t : t \ne i\} \cup \{u_i - d, d\}$ are
joint columns.
\end{lemma}

The proof of \cref{lem:border} is deferred to \cref{app:border}. Observe two immediate consequences of \eqref{eq:border} on $k \ge 3$ tested
sites: (1) no position can hit three tested lifts (taking a $3$-element $J$
gives $|fd - 3| \le 1$, contradicting $|fd| \le 1$); and (2) on $k = 3$ tested
sites, no centered row can hit exactly two of the three lifts (taking $J$ to
be the two hits gives $|fd - 4/3| \le 1 \implies fd = 1$, while taking $J$ to
be the single miss gives $|fd + 1/3| \le 1$, impossible for $fd = 1$).

\statementspace[6]
\begin{lemma}[Every multisite ray contains a marked triple]\label{lem:multi}
Assume \textup{(H1)} and \textup{(H2)}. Every ray of $K$ meeting at least two
sites contains a marked triple in its site support.
\end{lemma}

\begin{proof}
Suppose a multisite ray contains no marked triple, and take a counterexample
ray $r^*$ whose site support $S$ is inclusion-minimal. Since no two-site ray
exists under~(H2) and $S$ is not a marked triple, $k = |S| \ge 4$. Expose
$r^*$ on the cone fiber over $\mathbf{1}_S$ and perturb generically to a cost
$c$ strictly positive on $E \setminus \{0\}$. By minimality of $S$, every
proper subset of $S$ supports no multisite ray, so every single deletion of
the lift selection $u_1, \dots, u_k$ for $c$ is uniquely optimal on its fiber,
while $V = \sum_{i \in S} u_i$ is not optimal (since $cr^* < cV$).

If some two lifts share a centered hit, \cref{lem:border}(ii) applies to
that centered row $P$ and gives $Pd = 1$ (from the two hits), forcing $P$ to
hit every lift in $S$ (since any miss gives $|1 + 1/3| > 1$ in
\eqref{eq:border}). Taking $J = S$ then gives $|1 - 2k/3| \le 1$, impossible
for $k \ge 4$.

Otherwise no two lifts share a centered hit. By \cref{lem:projection}(b),
every pair in $S$ has a certificate, and since no two lifts share a centered
hit, every pair must have a position certificate (a single-row, difference, or
triple-sum certificate requires a common centered hit on the two lifts). Since
$k \ge 4$, \cref{lem:border}(iii) applies directly, and its joint-column
conclusion yields three tested lifts $u_1, u_2, u_3$ that are joint columns
(avoiding the single omitted site when $L_0 \ne \{0\}$); let
$d_{12}, d_{23}, d_{31}$ be position certificates for
their three pairs. Each $d_{ij}$ misses the third lift (by the three-lift
exclusion above), so the $3 \times 3$ matrix of rows $d_{12}, d_{23}, d_{31}$ on the joint columns $u_1, u_2, u_3$ has $0$ on the
diagonal and $1$ off the diagonal, with determinant $2$, contradicting total
unimodularity of $D$.
\end{proof}

\statementspace[6]
\begin{lemma}[Disjoint supports and recession faces]\label{lem:avoid}
Assume \textup{(H1)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a centered row $P$ universally hits a site $i$ and a ray $a \in E$
  satisfies $Pa = -1$, then the position support of $a$ is disjoint from the
  position support of every lift at $i$. The same holds within any minimizing
  face of the unit fiber at $i$ when $P$ hits every lift of that face and $a$
  lies in its recession cone.
\item On any cone fiber (or minimizing face thereof) that is the Minkowski sum
  of its recession cone and the convex hulls of the lifts at its sites, if
  every contributing lift avoids the position support of a ray $a$ in the
  recession cone, then adding $\R_+ a$ to a vertex gives an exposed edge, and
  adding $\R_+ a$ to a bounded edge gives an exposed $2$-face.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $u$ be a lift in the (minimizing) unit fiber at $i$, and
decompose $a$ into incident extreme directions at $u$. Because $P$ hits every
lift of the face, no bounded incident edge can decrease $P$; hence some
unbounded incident ray $b$ in the recession cone satisfies $Pb = -1$. If a
position $d$ satisfied $du = 1$ and $db = 1$, then evaluating the rows $P, d$
on the joint columns $u, b$ would give
\[
  \det \begin{pmatrix} 2/3 & -1 \\ 1 & 1 \end{pmatrix} = \frac{5}{3} > 1,
\]
a contradiction. Thus $b$ is disjoint from $u$ in position support. Since
$b \in E$ is nonnegative on all zero positions of $u$ and vanishes on all
positive positions of $u$, its position support is contained in that of $a$;
extremality of $a$ forces $b = a$, so $a$ avoids $u$.

For~(b), it suffices to show that $F_0 + \R_+ a$ is a face of the polyhedral
fiber (every face of a polyhedron is exposed). Let $c_0$ be an exposing cost
for $F_0$, vanishing on $F_0$ and strictly positive on all other vertices of
the fiber and on $E_{\mathrm{face}} \setminus \{0\}$, where $E_{\mathrm{face}}$
is the recession cone of the fiber. Suppose
$q_0 + \theta a = \frac12(q_1 + r_1) + \frac12(q_2 + r_2)$ with $q_0 \in F_0$,
$\theta \ge 0$, $q_1, q_2$ in the convex hull of the contributing lifts, and
$r_1, r_2 \in E_{\mathrm{face}}$. Because every contributing lift vanishes on
$S_a = \supp(Da)$ and $da = 1$ for every $d \in S_a$, evaluating each
$d \in S_a$ gives $d\bigl(\frac12(r_1 + r_2)\bigr) = \theta = d(\theta a)$.
Meanwhile, for every position $d \notin S_a$ we have $da = 0 \le
d\bigl(\frac12(r_1 + r_2)\bigr)$. Thus $r' = \frac12(r_1 + r_2) - \theta a$
is nonnegative on every position and hence belongs to $E_{\mathrm{face}}$,
with $\frac12(q_1 + q_2) + r' = q_0 \in F_0$. Evaluating $c_0$ yields
$0 = c_0(q_0) = \frac12 c_0(q_1) + \frac12 c_0(q_2) + c_0(r')$, forcing
$q_1, q_2 \in F_0$ and $r' = 0$. Therefore $\frac12(r_1 + r_2) = \theta a$,
and extremality of $a$ in $E_{\mathrm{face}}$ forces $r_1, r_2 \in \R_+ a$,
so $q_1 + r_1, q_2 + r_2 \in F_0 + \R_+ a$. Hence $F_0 + \R_+ a$ is an exposed
face of dimension $\dim F_0 + 1$.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Fiber minimum of a free centered row]\label{clm:freevalue}
Assume \textup{(H1)} and \textup{(H2)}. Let $P$ be a free centered row, and
write $A(P) \subseteq I$ for the set of sites universally hit by $P$. Then for
every nonnegative site vector $x \in \R_{\ge 0}^I$,
\begin{equation}\label{eq:freevalue}
  \min\{Py : y \in K,\ Xy = x\}
  = \max_{\substack{W \subseteq A(P)\\ W\ \text{triple-free}}}
    \sum_{r \in W} x_r - \frac13 \sum_{r \in I} x_r.
\end{equation}
\end{stepclaim}

\begin{proof}
Set $k = P + H/3$, so $k \ge 0$ on $E$, $k = 1$ on lifts of sites in $A(P)$,
and $k = 0$ on missed lifts. By the TU basis-duality calculation of
\cref{sub:projection}, $\min\{ky : y \in K,\ Xy = x\}$ is attained by a form
$\sum_{r \in W} x_r$ where $W \subseteq I$ satisfies $k \ge X(W)$ on $K$
(each dual coefficient $\alpha_r$ lies in $\{0, 1\}$, as $P \in \{-1/3, 2/3\}$
on inverse columns and $k \ge 0$ on $K$). Evaluating on unit lifts forces
$W \subseteq A(P)$, and evaluating on height-$3$ rays (where $P \le 1$, hence
$k \le 2 < 3$) forces $W$ to be triple-free. Conversely, on the indicator
$\mathbf{1}_W$ of any triple-free subset $W \subseteq A(P)$, \cref{lem:multi}
implies that every vertex of the cone fiber is a sum of unit lifts, so the
minimum of $k$ is $|W|$, forcing $k \ge X(W)$ on all of $K$. Subtracting
$H/3 = \frac13 \sum_{r \in I} X_r$ yields \eqref{eq:freevalue}.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Five sites universally hit by one centered row]\label{clm:five}
Assume \textup{(H1)} and \textup{(H2)}. Let $S \subseteq I$ be a set of sites
all universally hit by a single centered row $P$. Then no $5$-subset of $S$
has all $10$ triples marked, and on any $4$-subset of $S$, if three triples
are marked then the fourth is also marked.
\end{stepclaim}

\begin{proof}
Fix all sites outside $S$ to zero, and discard all centered rows other than
$P$. We first reduce to the case where $P$ is free ($P \ge 0$ on $E$). Suppose
a ray $e \in E$ satisfies $Pe = -1$. By \cref{lem:avoid}(a), every lift of
every site in $S$ vanishes on $\supp(De)$. Project the cone $K$ along $\R e$
by retaining only the positions that vanish on $e$. Because any point can be
made nonnegative on the discarded positions by adding a large multiple of $e$,
the retained positions cut out the projected cone; completing a row basis of
the retained positions by one position reading $1$ on $e$ and setting that
coordinate to zero gives a coordinate realization preserving total
unimodularity, the minor bound on $P$, and $3P \equiv -H$. Every projected ray
lifts to an original ray with the same site values (by TU generation and
binarity). In particular, every unit lift $u'$ of the projected cone
corresponds to an original unit lift $u$ with the same projection modulo
$\R e$ (expressing $u' + Me$ as an integral sum of original rays, one summand
is a unit lift $u$ and the rest lie in $E$; projecting modulo $\R e$ and using
extremality of $u'$ shows $u'$ equals the image of $u$), so every projected
unit lift still has $Pu = 2/3$ (as $u$ avoids $e$). Every marked triple
persists: if a height-$3$ ray $r$ became non-primitive in the projection, it
would split with a unit-lift summand $u$, and since $u$ vanishes on the
discarded positions, $r - u$ would stay nonnegative on all original positions,
contradicting extremality of $r$. Repeating this projection eliminates all
rays of $E$ with $Pe = -1$, making $P$ free.

Now set $k = P + H/3$. Since $A(P) = S$, \cref{clm:freevalue} gives
$\min\{ky : y \in K,\ Xy = x\} = \max\{\sum_{i \in W} x_i : W \subseteq S\ \text{triple-free}\}$
for every $x \in \Z_{\ge 0}^S$. Consequently, on every ray $r$ of $K$, $kr = 1$
if $r$ is a lift, $kr \ge 2$ if $r$ is a multisite ray (as every pair is
triple-free), and $kr \ge 3$ if the site support of $r$ contains an unmarked
triple.

If $5$ sites in $S$ had all $10$ triples marked, then at $x = \mathbf{1}_5$
every triple-free subset has size at most $2$, so $\min k \le 2$. Yet in an
integral ray decomposition of an optimizer, no $5$-site ray exists (height
$5 \equiv 2 \pmod 3$), so any decomposition uses either at least two multisite
rays or at least one lift plus a $3$- or $4$-site ray (or five lifts),
giving cost at least $3$, a contradiction. Similarly, if $4$ sites in $S$ had
exactly $3$ marked triples, assign weight $2$ to the unique site belonging to
all $3$ marked triples and weight $1$ to the other three sites (so total
weight $5$). Every triple-free subset has weight at most $3$ (if it contains
the weight-$2$ site, it can hold at most one other site; if it omits the
weight-$2$ site, it can hold all three others, which form the unmarked triple
and still have weight $3$). Yet in an integral ray decomposition of an
optimizer over $(2, 1, 1, 1)$, the total site weight is $5$, and the only
single rays of height $\ge 3$ have height $3$ (leaving weight $2$, cost
$\ge 2 + 2 = 4$) or height $4$ (which contains the unmarked triple and costs
$\ge 3$, leaving weight $1$, cost $\ge 3 + 1 = 4$), forcing $\min k \ge 4$, a
contradiction.
\end{proof}

\subsection{Masks, marked triples, and adjacent directions}\label{sub:masks}

For a triple-sum certificate $\Phi = P_1 + P_2 + P_3$ (allowing repetitions
among the centered rows $P_1, P_2, P_3$), the \emph{mask} of a lift $u$ is
the multiset of indices $t \in \{1, 2, 3\}$ such that $P_t u = 2/3$. Thus
$\Phi(u) = |\text{mask}(u)| - 1 \in \{-1, 0, 1, 2\}$. We call a site
\emph{$\Phi$-positive} if its unit minimum under $\Phi$ is at least $1$, and
\emph{$\Phi$-empty} if its unit minimum is $-1$.

A \emph{$\Phi$-minimizing lift selection} means a lift selection chosen by a
generic refinement of $\Phi$ (giving a vertex of the Minkowski-sum pair fiber
by \cref{clm:fibers}).

\statementspace[6]
\begin{lemma}[Masks at a minimum of a triple-sum certificate]\label{lem:masks}
Assume \textup{(H1)} and that no ray of $K$ meets exactly two sites. Suppose
a triple-sum certificate $\Phi = P_1 + P_2 + P_3$ certifies a pair $\{i, j\}$
that has no single-row certificate. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item at every $\Phi$-minimizing lift selection on $\{i, j\}$, the two lifts
  have identical masks of size $2$ (so $\Phi$ has unit minimum $1$ at both $i$
  and $j$);
\item within the $\Phi$-minimizing face of the unit fiber at $i$ (and at $j$),
  either of the two currently hitting summands of $\Phi$ can decrease along
  some extreme direction (bounded edge or recession ray) of that face; and
\item more generally, conclusions~\textup{(a)} and~\textup{(b)} hold for any
  two $\Phi$-positive sites (not just $\{i, j\}$).
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{clm:fibers}, minimizing $\Phi$ on the pair indicator fiber amounts to
minimizing $\Phi$ on the two unit fibers separately. On any $\Phi$-minimizing
lift selection $(u_i, u_j)$, both masks have size at least $2$, so they share
at least one summand $P_1$.

Suppose first that the two masks differ, or that one has size $3$. Then $P_1$
shares a lift with $P_2$ (on one of $u_i, u_j$) and also shares a lift with
$P_3$ (on one of $u_i, u_j$). We claim that $P_1$ cannot decrease along any
extreme direction $d$ of the $\Phi$-minimizing pair face: since $\Phi d = 0$
and $P_1 d = -1$, some other summand $P_t$ ($t \in \{2, 3\}$) must satisfy
$P_t d = +1$, yet $P_1$ and $P_t$ share a lift $u \in \{u_i, u_j\}$, producing
on rows $P_1, P_t$ and joint columns $u, d$ the determinant
\[
  \det \begin{pmatrix} 2/3 & -1 \\ 2/3 & 1 \end{pmatrix} = \frac{4}{3} > 1,
\]
a contradiction. Thus $P_1$ hits every $\Phi$-minimizing lift at both $i$ and
$j$ and is nonnegative on every recession ray preserving $\Phi$. Every lift
missing $P_1$ at $i$ or $j$ would have mask size at most $2$, hence
$\Phi \le 1$, and would therefore minimize $\Phi$---impossible since $P_1$
hits all minimizing lifts. Hence $P_1$ universally hits both $i$ and $j$.
Could $P_1$ be negative on some recession ray $r \in E$? If so, decomposing
$r$ at a minimizing lift gives an unbounded ray $d \in E$ with $P_1 d = -1$,
which must strictly increase $\Phi$ (as $P_1 \ge 0$ on $\Phi$-preserving
recession rays). Thus $P_2 d = P_3 d = +1$, contradicting the same
$4/3$-determinant with whichever of $P_2, P_3$ hits that lift. Therefore $P_1$
is free and gives a single-row certificate for $\{i, j\}$, a contradiction.

Thus the masks of $u_i$ and $u_j$ coincide and have size $2$, say
$\{P_1, P_2\}$. Next, if $P_1$ could not decrease along any extreme direction
of the $\Phi$-minimizing unit face at $i$, then $P_1$ would hit every
minimizing lift at $i$ and be nonnegative on $\Phi$-preserving recession rays.
By mask equality, $P_1$ would also hit every minimizing lift at $j$, and the
exact same argument as above would make $P_1$ a single-row certificate for
$\{i, j\}$. This proves~(a) and~(b).

For~(c), let $k$ be any $\Phi$-positive site, and consider a $\Phi$-minimizing
lift selection $(u_i, u_k)$ on $\{i, k\}$, where $u_i$ has mask $\{P_1, P_2\}$.
By~(b), the $\Phi$-minimizing unit face at $i$ has extreme directions
decreasing $P_1$ and $P_2$, respectively. Viewing these inside the
$\Phi$-minimizing tangent cone of the pair fiber at the vertex $u_i + u_k$
(which is the Minkowski sum of the two unit minimizing faces plus the
$\Phi$-preserving recession cone) and decomposing them into extreme rays of
that pair tangent cone yields extreme directions (joint with $u_i$ and $u_k$)
whose derivative triples on $(P_1, P_2, P_3)$ are
\begin{equation}\label{eq:patterns}
  (-1, 0, 1) \qquad \text{and} \qquad (0, -1, 1)
\end{equation}
(since the sum of derivatives is $0$, and any summand increasing on a
direction that decreases $P_1$ cannot share the hit $u_i$ with $P_1$). Because
$u_k$ has mask size at least $2$, $u_k$ hits at least one of $P_1, P_2$, so by
the $4/3$-determinant with the corresponding direction in \eqref{eq:patterns},
$u_k$ cannot hit $P_3$. Hence $u_k$ also has mask $\{P_1, P_2\}$. Finally,
if the direction of the first kind in \eqref{eq:patterns} at $u_i + u_k$ is a
bounded edge, crossing the tie hyperplane to the adjacent $\Phi$-minimizing
lift selection changes the mask of $u_i$ to $\{P_2, P_3\}$ and therefore by
mask equality must change $u_k$ to mask $\{P_2, P_3\}$ as well, yielding a
bounded decreasing direction for $P_1$ in the $\Phi$-minimizing unit face at
$k$; if it is an unbounded ray in $E$, it directly lies in the recession cone
of the $\Phi$-minimizing unit face at $k$ (and decomposing it into extreme
rays there yields an extreme ray decreasing $P_1$). Thus~(b) holds at $k$ as
well.
\end{proof}

For a marked triple $T \subseteq I$ and a cost $c$, define the gap between
three separate lifts and a triple ray:
\[
  \phi_T(c) = \sum_{i \in T} \min\{cu : u \text{ a lift at } i\}
              - \min\{cr : r \text{ a ray with site support } T\}.
\]

\statementspace[6]
\begin{stepclaim}[Strict gap on a marked triple]\label{clm:gap}
Assume \textup{(H1)} and that no ray of $K$ meets exactly two sites. If $g$ is
a single-row, difference, or triple-sum certificate for a pair inside a marked
triple $T$, then $\phi_T(g) \ge 1$. Moreover, at any lift selection on $T$
minimizing $g$ separately on the three unit fibers, no centered row hits
exactly two of the three lifts and no position hits all three.
\end{stepclaim}

\begin{proof}
Because $T$ is a marked triple, exposing a height-$3$ ray on $T$ and
perturbing produces a generic cost $c$ strictly positive on
$E \setminus \{0\}$ with $\phi_T(c) > 0$. For any generic cost $c'$ with
$\phi_T(c') > 0$, the lift-selection sum $V$ on $T$ is not optimal on the
$\mathbf{1}_T$ cone fiber, while every single-deletion sum is uniquely optimal
by \cref{clm:fibers}. Because $g$ certifies a pair in $T$ (and any single-row,
difference, or triple-sum certificate forces the two lifts of that pair to
share a centered hit), \cref{lem:border}(ii) produces $d \in \ker X$ with
$c' d > 0$ and $V - d$ in the $\mathbf{1}_T$ cone fiber. Every vertex of that
fiber is either a sum of three lifts or a height-$3$ ray, so the minimum is
attained at a height-$3$ ray and $\phi_T(c') \ge c' d$.

We claim that $g d \ge 1$. By the two remarks following \cref{lem:border}, any
centered row hitting two lifts of $V$ hits all three and reads $1$ on $d$; any
centered row hitting exactly one lift reads $0$ on $d$ (using \eqref{eq:border}
on the hit and on the two misses: $|fd - 2/3| \le 1$ and $|fd + 2/3| \le 1$
force $fd = 0$); and any centered row missing all three lifts reads at most
$0$ on $d$ (using $J = T$: $|fd + 1| \le 1 \implies fd \le 0$). Therefore:
\begin{itemize}
\item if $g = P$ (single-row), $P$ hits the certified pair, hence $gd = Pd = 1$;
\item if $g = P - Q$ (difference), $P$ hits the pair ($Pd = 1$) while $Q$
  misses the pair ($Qd \le 0$), so $gd \ge 1$;
\item if $g = P_1 + P_2 + P_3$ (triple-sum), either two summands hit both
  endpoints of the pair (each reading $1$ on $d$, while the third reads at
  least $-1$, giving $gd \ge 1$), or one summand hits both endpoints (reading
  $1$) and the other two each hit one endpoint (reading $0$ each, giving
  $gd = 1$).
\end{itemize}

Now trace the ray of costs $c(s) = c + s g$ for $s \ge 0$, where $c$ is chosen
generic enough that $c(s)$ fails genericity at only finitely many $s \ge 0$.
Suppose $\phi_T(c(s))$ vanished at some first parameter $s_0 > 0$. Approaching
$s_0$ from below through generic parameters and passing to a subsequence with
a single recurring direction $d$ (by finiteness of row bases of $D$), we have
$\phi_T(c(s)) \ge c(s) d = cd + s(gd)$. Because $cd + s_1(gd) > 0$ at the
first generic $s_1 < s_0$ in the subsequence and $gd \ge 1$, the lower bound
is strictly increasing, contradicting $\phi_T(c(s_0)) = 0$. Hence
$\phi_T(c(s)) > 0$ for all $s \ge 0$. Letting $s \to \infty$ along a
subsequence with fixed $d$, dividing $\phi_T(c + sg) \ge cd + s(gd)$ by $s$,
and using continuity and positive homogeneity of $\phi_T$ yields
$\phi_T(g) \ge gd \ge 1$.

Finally, any lift selection minimizing $g$ on the three unit fibers can be
selected by a small generic perturbation of $g$, on which $\phi_T > 0$ still
holds; hence \cref{lem:border}(ii) applies and excludes both a centered row
hitting exactly two lifts and a position hitting all three.
\end{proof}

\statementspace[6]
\begin{lemma}[Propagation of universal hits on a marked triple]\label{lem:triple}
Assume \textup{(H1)} and that no ray of $K$ meets exactly two sites. Let
$T = \{i, j, k\}$ be a marked triple.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\{i, j\}$ has a single-row, difference, or triple-sum certificate,
  then some centered row universally hits $i$, $j$, and every third site $k$
  forming a marked triple with $\{i, j\}$. For a single-row certificate $P$,
  this row can be taken to be $P$; for a difference $P - Q$, it can be taken
  to be $P$.
\item Conversely, if a centered row $P$ universally hits $i$ and $j$, and the
  pair $\{i, k\}$ admits \emph{any} certificate (including a position
  certificate), then $P$ also universally hits $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $g$ be the certificate for $\{i, j\}$. By \cref{clm:gap}, at any
$g$-minimizing lift selection on $T$, no centered row hits exactly two of the
three lifts.
\begin{itemize}
\item If $g = P$ (single-row), $P$ hits all lifts of $i$ and $j$; if $P$
  missed some lift $u_k$ at $k$, then $u_k$ would minimize $P$ at $k$, giving
  a $P$-minimizing selection where $P$ hits only $u_i$ and $u_j$, impossible.
\item If $g = P - Q$ (difference), $P$ hits all lifts of $i$ and $j$. At $k$,
  any lift missing $P$ has $P - Q \le 0$ whereas any lift hitting $P$ has
  $P - Q \ge 0$, so if $P$ missed any lift at $k$, some $g$-minimizing lift
  at $k$ would miss $P$, again impossible.
\item If $g = \Phi = P_1 + P_2 + P_3$ (triple-sum), either $\{i, j\}$ already
  has a single-row certificate (handled above), or \cref{lem:masks} applies.
  At a $\Phi$-minimizing lift selection on $T$, \cref{lem:masks}(a) gives $u_i$
  and $u_j$ the same size-$2$ mask, say $\{P_1, P_2\}$. By \cref{clm:gap},
  both $P_1$ and $P_2$ must also hit $u_k$, so $k$ is $\Phi$-positive and
  \cref{lem:masks}(c) forces all three lifts to have the exact same size-$2$
  mask. Along any path of $\Phi$-minimizing lift selections on $T$, this
  common mask cannot change: at a crossing where the mask changed, all three
  lifts would move together in parallel, so any position changing along that
  parallel direction would be common to all three lifts either before or after
  the crossing, contradicting \cref{clm:gap}. Since every $\Phi$-minimizing
  lift at $i, j, k$ can be prescribed, and every non-minimizing lift has mask
  size $3$ (hitting all of $P_1, P_2, P_3$), both $P_1$ and $P_2$ universally
  hit $i$, $j$, and every completion $k$.
\end{itemize}

For~(b), let $g$ be the certificate for $\{i, k\}$. We first observe that $g$
may be taken constant on the unit lifts of $k$: this holds automatically if
$g$ is a position ($1$ on all lifts of $k$), single-row ($2/3$ on all lifts of
$k$), or difference ($1$ on all lifts of $k$). If $g = \Phi = P_1 + P_2 + P_3$
is a triple-sum without a single-row certificate, let $P_1, P_2$ be the two
rows universally hitting $i$ and $k$ from~(a). If neither $P_1$ nor $P_2$ is
negative on $E$, then $P_1$ is already a single-row certificate for $\{i, k\}$.
Otherwise, say $P_1 a = -1$ for a ray $a \in E$. By \cref{lem:avoid}, every
lift of $i$ and $k$ avoids $a$ and $u_k + \R_+ a$ is an exposed edge of the
unit fiber at $k$, so $u_k$ and $a$ are joint columns. Since $\Phi a \ge 0$,
some summand---necessarily $P_3$, since $P_1, P_2$ hit $u_k$---satisfies
$P_3 a = +1$, and by the $4/3$-determinant with $P_1$ on $u_k, a$, $P_3$ must
miss every lift of $k$ (and $i$). Hence $\Phi = 1$ on every lift of $k$.

Now fix any lift $u_k$ at $k$, and choose a lift selection on $T$ refining
$g$ that prescribes $u_k$. If $g$ is a single-row, difference, or triple-sum
certificate, \cref{clm:gap} immediately forbids $P$ from hitting only $u_i$
and $u_j$, so $P$ hits $u_k$. If $g = d$ is a position certificate for
$\{i, k\}$, then $d$ has value $1$ on $u_i$ and $u_k$, and on any height-$3$
ray $r$ we have $dr \le 1$, so $d(u_i + u_j + u_k) \ge 2 > 1 \ge dr$; hence
$V = u_i + u_j + u_k$ is not $d$-optimal on the $\mathbf{1}_T$ fiber, while
every pair deletion is optimal for a generic refinement of $d$. Because $P$
hits $u_i$ and $u_j$, \cref{lem:border}(ii) applies and forces $P$ to hit
$u_k$ as well.
\end{proof}

\statementspace[6]
\begin{lemma}[Adjacent directions for a triple-sum certificate]\label{lem:adjacent}
Assume \textup{(H1)} and \textup{(H2)}. Let $\Phi = P_1 + P_2 + P_3$ be a
triple-sum certificate for a pair that has no single-row certificate, and let
$p$ be a $\Phi$-positive site and $z$ a $\Phi$-empty site.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If all three summands $P_1, P_2, P_3$ are free, then $\{p, z\}$ has no
  certificate of any kind.
\item Suppose a second triple-sum certificate $\Psi$ certifies $\{p, z\}$
  without a single-row certificate, and let $p, y, z$ be an unmarked triple
  admitting a lift selection that simultaneously minimizes both $\Phi$ and
  $\Psi$ on the three unit fibers, with $y$ being $\Phi$-positive and
  $\Psi$-empty. Then at this lift selection on $\{y, z\}$, some incident ray
  $a \in E$ decreases both a centered row hitting only $u_y$ and a centered
  row hitting only $u_z$.
\end{enumerate}
\end{lemma}

The proof of \cref{lem:adjacent} (via adjacent extreme directions of the
$\Phi$-preserving face cone and small determinant exclusions) is given in
\cref{app:adjacent}.

\subsection{Crossings and two-vertex differences}\label{sub:crossings}

A \emph{crossing} along a primitive ray $a \in E$ between two sites $i$ and
$j$ is a pair lift selection $(u_i, u_j)$ at which $u_i + u_j + \R_+ a$ is an
exposed edge of the cone fiber (or of a minimizing face thereof) and there
exist two centered rows $P, Q$ with $Pa = Qa = -1$ such that $P$ hits $u_i$
and misses $u_j$ while $Q$ hits $u_j$ and misses $u_i$. Write
$\mathcal{F}_a = \{R : Ra = -1\}$ for the set of centered rows negative on $a$,
and call a difference $R_1 - R_2$ with $R_1, R_2 \in \mathcal{F}_a$ a
\emph{match} on $a$.

\statementspace[6]
\begin{lemma}[Crossings and matches]\label{lem:cross}
Assume \textup{(H1)} and \textup{(H2)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $g = P - Q$ be a difference certificate for a pair without a
  single-row certificate. Then $Pa = Qa = -1$ for some ray $a \in E$. If $g$
  is negative on some lift of a site $z$, then each such ray $a$ gives a
  crossing between $z$ and every site of $g$-unit minimum $1$.
\item Conversely, at any crossing along $a \in E$ between two sites, the only
  possible certificates for that pair are matches on $a$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), if $P$ were free it would be a single-row certificate; hence $Pa = -1$
for some ray $a \in E$, and since $g = P - Q \ge 0$ on $E$, we must have
$Qa = -1$ as well. Now let $i$ have $g$-unit minimum $1$ and $z$ have $g$-unit
minimum $-1$. Minimize $g$ on $\{i, z\}$: in the $g$-minimizing unit face at
$i$, every lift satisfies $P = 2/3, Q = -1/3$, while in the $g$-minimizing
unit face at $z$, every lift satisfies $Q = 2/3, P = -1/3$. By
\cref{lem:avoid}(a), every lift in both minimizing faces avoids $a$, so
\cref{lem:avoid}(b) shows that adding $\R_+ a$ to a minimizing pair vertex
gives an exposed edge, forming a crossing along $a$ witnessed by $P$ and $Q$.

For~(b), let $(u_i, u_j)$ be a crossing along $a$ witnessed by $P_0, Q_0 \in
\mathcal{F}_a$ (so $u_i, u_j, a$ are joint columns, $P_0$ hits $u_i$ and
misses $u_j$, $Q_0$ hits $u_j$ and misses $u_i$). Any centered row $R$ hitting
both $u_i$ and $u_j$ must satisfy $Ra = -1$: if $Ra = 1$, then $R$ and $P_0$
give determinant $4/3$ on $u_i, a$; if $Ra = 0$, then $P_0, Q_0, R$ give
\[
  \det \begin{pmatrix}
    2/3 & -1/3 & -1\\
    -1/3 & 2/3 & -1\\
    2/3 & 2/3 & 0
  \end{pmatrix} = \frac{4}{3} > 1
\]
on $u_i, u_j, a$. This rules out single-row certificates (which need $Ra \ge 0$).
Any position $d$ hitting both $u_i$ and $u_j$ must satisfy $da = 0$ (since
$da = 1$ gives determinant $5/3$ with $P_0$ on $u_i, a$, and $da \ge 0$),
which then yields
\[
  \det \begin{pmatrix}
    2/3 & -1/3 & -1\\
    -1/3 & 2/3 & -1\\
    1 & 1 & 0
  \end{pmatrix} = 2 > 1
\]
on $P_0, Q_0, d$ and $u_i, u_j, a$, ruling out position certificates. In a
triple-sum certificate $\Phi = R_1 + R_2 + R_3$, the masks at $u_i$ and $u_j$
have size at least $2$ and hence share a common hit (which has derivative $-1$
on $a$). Since $\Phi a \ge 0$, some summand $R_3$ must satisfy $R_3 a = +1$;
by the $4/3$-determinant with the common hit, $R_3$ must miss both $u_i$ and
$u_j$, leaving two common hits with total derivative $-2$ on $a$, contradicting
$\Phi a \ge 0$. Thus the only possible certificate is a difference $R_1 - R_2$,
where $R_1$ hits both $u_i$ and $u_j$ (so $R_1 a = -1$) and $R_1 - R_2 \ge 0$
on $E$ forces $R_2 a = -1$; hence $R_1 - R_2$ is a match on $a$.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Origin shift along a recession ray]\label{clm:shift}
Assume \textup{(H1)} and \textup{(H2)}. Let $d \in E$ be a ray such that some
centered row $R_0$ satisfies $R_0 d = 1$. Then $d/3$ is a vertex of $Q_3$ on
the face $H = 0$, and its chart again satisfies \textup{(H1)} and \textup{(H2)}
with the same sites $I$, site projection $\Pi$ (including all hit sets), and
global minimum $W_*$ (when \textup{(H3)} holds). In the shifted chart at $d/3$,
the positions vanishing on $d$ remain positions, every position $b$ with
$bd = 1$ becomes a centered row $-b$, and every old centered row $R$ with
$Rd = 1, -1, 0$ becomes respectively a tight position $-R$, a centered row
$-R$, or an unchanged centered row $R$. Moreover, the old and new cones have
the same image modulo $\R d$: any linear form $g$ with $gd = 0$ retains the
same unit minima at all sites, and every free centered row $R$ with $Rd = 0$
remains free.
\end{stepclaim}

\begin{proof}
Because $d \in E$ is a ray with binary position readings, centered readings in
$\{-1, 0, 1\}$, and $R_0 d = 1$ (making $R_0$ newly tight at $d/3$), $d/3$ is
an adjacent vertex of $Q_3$ on the face $H = 0$, with the stated roles of old
positions and centered rows. By \cref{lem:chart}, its chart again satisfies
(H1) and (H2) with unchanged sites, $\Pi$, and $W_*$. Adding a sufficiently
large positive multiple of $d$ carries any vector of the new cone
$K_{\mathrm{new}}$ into $K$ (since every discarded position has $bd = 1$), and
subtracting a large multiple of $d$ carries any vector of $K$ into
$K_{\mathrm{new}}$ (since every new position $-R$ has $(-R)(-d) = 1$). Because
$Xd = 0$, both cones have the same image modulo $\R d$ over every site vector
$x$; hence any form $g$ with $gd = 0$ has the same fiber minimum (and in
particular the same unit minima) in both charts, and any free centered row $R$
with $Rd = 0$ remains nonnegative on $E_{\mathrm{new}} \subseteq K_{\mathrm{new}}$.
\end{proof}

\statementspace[6]
\begin{lemma}[The same difference at two vertices]\label{lem:same}
Assume \textup{(H1)} and \textup{(H2)}. Suppose an inclusion-maximal unit
cover containing an unlinked pair has positive set $A$ and positive-bound form
a match $g = P - Q$ on a ray $a \in E$, and suppose some centered row $T_0$
satisfies $T_0 a = +1$. Then the unit minima of $g$ are $1$ on every site in
$A$ and $-1$ on every site outside $A$, and no marked triple contains two
sites of $A$.
\end{lemma}

The proof of \cref{lem:same} (by shifting to $a/3$ via \cref{clm:shift} and
projecting along $\R a$) is given in \cref{app:same}.

\subsection{Eliminating unlinked pairs}\label{sub:linkage}

We now apply the geometric tools above to rule out crossings and large unit
covers through unlinked pairs, culminating in \cref{thm:linked}.

\statementspace[6]
\begin{lemma}[Two unit covers suffice at a crossing]\label{lem:two}
Assume \textup{(H1)} and \textup{(H2)}, and fix all sites outside a subset
$U \subseteq I$ to zero. If a crossing along $a \in E$ occurs on $U$, then two
unit covers containing unlinked pairs suffice to cover all of $U$, provided
that either:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U$ is triple-free, or
\item some centered row $T_0$ satisfies $T_0 a = +1$.
\end{enumerate}
In particular, under \textup{(H3)} (a global minimum with $W_* \to \infty$),
neither type of crossing can occur on the full site set $I$ for sufficiently
large indices.
\end{lemma}

\begin{proof}
Work with the projected inequalities restricted to $U$ (setting sites outside
$U$ to zero does not change lifts on $U$, $E$, or free-column cancellations).
Call an unlinked pair in $U$ \emph{forced} if its only certificates are
matches on $a$; by \cref{lem:cross}(b), the crossing pair is forced. For each
forced pair, pick an inclusion-maximal unit cover in $U$ containing it, with
positive-bound match $R - Q$ on $a$. Its unit minima on $U$ are $1$ on its
positive set and $-1$ on the complement in $U$: under~(ii) this is
\cref{lem:same}, and under~(i) it follows from \hyperref[lem:local]{Lemmas~\ref*{lem:local}} and~\ref{lem:multi} and
\cref{lem:anchor}(c). Thus the positive set of each chosen cover is precisely
the set of sites in $U$ universally hit by $R$.

Suppose for contradiction that no two chosen covers suffice to cover $U$. Then
every chosen positive set $A$ has an omitted site $z \in U \setminus A$, and
every pair separated by $A$ crosses along $a$ by \cref{lem:cross}(a) and is
therefore forced. Consequently, every site of $U$ lies in some chosen cover,
and every pair in $U$ does as well (either some chosen cover separates the
pair, making it forced, or both sites belong to the exact same chosen covers).
In case~(ii), the last conclusion of \cref{lem:same} now implies that $U$ is
triple-free as well.

Moreover, every ray $b \in E$ that is negative on any listed first row $R$ is
also negative on its partner $Q$ (since $R - Q \ge 0$ on $E$). Repeating the
separated-pair test with $b$ in place of $a$ shows that every site of $U$ is
universally hit by some centered row negative on $b$ (the first row of a match
at the resulting crossing). By \cref{lem:avoid}(a), every lift of every site
in $U$ avoids $b$. In particular, every lift in $U$ avoids $a$.

\paragraph{Simultaneous minimization.}
Because $U$ is triple-free, \cref{lem:multi} implies that the vertices of the
cone fiber over $\mathbf{1}_U$ are precisely the lift-selection sums on $U$.
Choose a vertex $V = \sum_{i \in U} u_i$ minimizing the sum $\sum R$ of all
listed first rows $R$. By \cref{lem:avoid}(b), every bounded edge incident to
$V$ is joint with $a$. Because every listed first row $R$ satisfies $Ra = -1$,
all derivatives $R d$ along a bounded incident edge $d$ must share the same
weak sign (otherwise two rows $R_1, R_2$ with opposite derivatives $\pm 1$ on
$d$ and both $-1$ on $a$ would yield determinant $2$ on $d, a$). If some
listed first row $R_0$ did not attain its minimum on some $u_i$, decomposing
the displacement from $V$ to a better lift at $i$ into incident directions at
$V$ would give a decreasing extreme direction $d$ for $R_0$. If $d$ is a
bounded edge, all listed first rows are nonincreasing on $d$, contradicting
minimality of $\sum R$ at $V$. If $d \in E$ is an unbounded ray with
$R_0 d = -1$, then by the preceding paragraph $d$ avoids all lifts of $U$
(both old and new), so all other summands in the decomposition are nonnegative
on $\supp(Dd)$ while their sum with $d$ vanishes on $\supp(Dd)$, impossible.
Hence at the single lift selection $V$, every listed first row $R$ attains its
exact cover trace ($2/3$ on its positive set, $-1/3$ outside).

Fix one chosen positive set $A$. Since two chosen covers do not suffice,
$U \setminus A$ is not contained in any single chosen cover; let $S_0 \subseteq
U \setminus A$ be an inclusion-minimal uncovered subset (so $|S_0| \ge 3$).
Pick three distinct sites $x_1, x_2, x_3 \in S_0$. By minimality, for each
$t \in \{1, 2, 3\}$ there is a listed first row $R_t$ hitting the two sites of
$\{x_1, x_2, x_3\} \setminus \{x_t\}$ and missing $x_t$, while the first row
$R_A$ of $A$ misses all three. On the four joint columns $u_{x_1}, u_{x_2},
u_{x_3}, a$, the four rows $R_1, R_2, R_3, R_A$ form the matrix
\[
  \begin{pmatrix}
    -1/3 & 2/3 & 2/3 & -1\\
    2/3 & -1/3 & 2/3 & -1\\
    2/3 & 2/3 & -1/3 & -1\\
    -1/3 & -1/3 & -1/3 & -1
  \end{pmatrix}.
\]
Subtracting the last row from each of the first three leaves a $3 \times 3$
block with $0$ on the diagonal and $1$ off the diagonal (determinant $2$) and
$-1$ in the corner, giving determinant $\pm 2$, a contradiction.

Finally, under~(H3), if two unit covers containing unlinked pairs covered $I$,
then \cref{lem:partners}(b) yields $W_* = \mu(I) \le 2(W_* + 1)/3$, which is
impossible once $W_* > 2$.
\end{proof}

\statementspace[6]
\begin{lemma}[Unit covers through unlinked pairs are bounded]\label{lem:large}
Assume \textup{(H3)} (a global minimum with $W_* \to \infty$). The positive
sets of all unit covers containing an unlinked pair have uniformly bounded
size.
\end{lemma}

\begin{proof}
Suppose for contradiction that along a subsequence there are inclusion-maximal
unit covers containing unlinked pairs whose positive sets $A$ satisfy
$|A| \to \infty$. By \cref{lem:partners}(b), $A \ne I$ for large indices. The
physical slack sum defining the unit cover has value $1$ identically on the
face $H = 0$. At every vertex $v$ of the face $H = 0$, the sites, the global
minimum, and the projection $\Pi$ persist (\cref{sub:origin}), and every
physical slack takes values in $\frac13\Z$.

We classify how the constant $1$ splits into positive physical slacks at a
vertex $v$ of $H = 0$:
\begin{itemize}
\item A single slack of value $1$ yields a position universally hitting $A$,
  contradicting \cref{lem:thin} as $|A| \to \infty$.
\item A split $1/3 + 2/3$ yields a difference certificate $g = P - Q$
  certifying $A$. Since $A$ contains an unlinked pair, \cref{lem:cross}(a)
  gives a ray $a \in E$ with $Pa = Qa = -1$. If some centered row is positive
  on $a$, then \cref{lem:same} gives a negative lift at an omitted site
  $z \notin A$, producing a crossing along $a$ by \cref{lem:cross}(a) and
  contradicting \cref{lem:two}. If \emph{no} centered row is positive on $a$,
  then $2a/3$ is a vertex of the same face $H = 0$ (all position changes are
  $0$ or $2/3$, all centered changes are $0$ or $-2/3$, and the opposite
  $P$-slack becomes tight at $2a/3$); at $2a/3$ the entire slack sum of $1$
  sits on the single old $P$-upper (now a position), again contradicting
  \cref{lem:thin}.
\end{itemize}
Consequently, at \emph{every} vertex of the face $H = 0$, the unit cover
splits as three centered slacks of value $1/3$. Returning to our chart, write
its triple-sum certificate as $\Phi = P_1 + P_2 + P_3$. Because each summand
has physical slack at most $1/3$ at every vertex of $H = 0$, each $P_t$ is
nonnegative on $E$, so all three summands $P_1, P_2, P_3$ are free.

By \cref{lem:adjacent}(a) and the existence of certificates for every pair, no
site of $I$ can be $\Phi$-empty. Moreover, no marked triple $T$ can contain
two $\Phi$-positive sites: \cref{lem:masks}(c) gives all $\Phi$-positive sites
equal size-$2$ masks and the decrease property \eqref{eq:patterns}; on a
marked triple $T$ containing two $\Phi$-positive sites, \cref{clm:gap} rules
out a centered row hitting exactly two lifts or a position common to all three,
so the constant-mask argument in the proof of \cref{lem:triple}(a) forces both
current hits to persist on all $\Phi$-minimizing lifts, while freeness forbids
either hit from decreasing on recession, contradicting \cref{lem:masks}(b).

Therefore, for any omitted site $z \notin A$, the set $A \cup \{z\}$ is
triple-free (every site of $A$ is $\Phi$-positive), hence supports no
multisite ray by \cref{lem:multi}. Because $z$ is not $\Phi$-empty, its
$\Phi$-unit minimum is at least $0$. Applying \cref{lem:local} to
$U = A \cup \{z\}$ yields a unit cover retaining $A$ with coefficient at least
$0$ at $z$, contradicting either maximality of $A$ or \cref{lem:anchor}(c).
\end{proof}

The next result is purely local (requiring no global minimum) and will also
supply the final contradiction in \cref{sec:positive}.

\statementspace[6]
\begin{lemma}[A local finite obstruction]\label{lem:finite}
Assume \textup{(H1)} and \textup{(H2)} (no global minimum is required). There
is an absolute upper bound on the number of pairwise unlinked hit sites no
three of which lie in a single unit cover.
\end{lemma}

\begin{proof}
By finite Ramsey's theorem, it suffices to derive a contradiction from five
pairwise unlinked hit sites $S_5$ that have either all $10$ triples marked or
no triple marked.

First observe that for any three distinct sites $p, y, z \in S_5$, the
midpoint $m_{p;yz} = e_p + \frac12 e_y + \frac12 e_z$ belongs to $\Pi$:
every hit inequality meets at most one site of $S_5$ (giving at most
$\frac23(1) - \frac13(\frac12 + \frac12) = \frac13$); every unit cover
containing two of $\{p, y, z\}$ omits the third and therefore has coefficient
$-1$ at the omitted site by \cref{lem:anchor}(b) (giving at most
$1 + \frac12 - \frac12 = 1$ or $\frac12 + \frac12 - 1 = 0$); and every other
minimal projected inequality passes by the coefficient bounds and congruences
of \cref{lem:projection}(a).

\emph{Case 1: All $10$ triples of $S_5$ are marked.} By \cref{lem:triple}(a)
and \cref{clm:five}, no pair in $S_5$ can have a single-row, difference, or
triple-sum certificate (any such certificate would yield a centered row
universally hitting all $5$ sites, contradicting \cref{clm:five}). Hence every
pair in $S_5$ has a position certificate.

Fix $p \in S_5$. Since $p$ is hit, it belongs to a hit inequality whose
positive-bound centered row $P$ satisfies
$P = X_p - \frac13 H + \sum_{d \in D_p} d$ on $S_5$ for a set $D_p$ of lower
positions. In the \emph{position box} $\{y : 0 \le Dy \le \mathbf{1}\}$, fix
all sites outside $S_5$ to zero, fix $X_p = 1$, and fix every $d \in D_p$ to
zero. Every $p$-lift satisfies these equations (as $P = 2/3$ on $p$-lifts), and
so does every slab lift of every midpoint $m_{p;yz}$ (since $P \le 1/3$ on
$Q_3$, while $X_p - \frac13 H = 1 - \frac23 = 1/3$ at $m_{p;yz}$, forcing
$\sum_{d \in D_p} d = 0$). Take the tangent cone of this face at a $p$-lift,
marking the four leaves $S_5 \setminus \{p\}$. Because all positions are
binary at a $p$-lift, this is a nonnegative TU kernel whose primitive rays
take feasible unit steps inside the position box. No primitive ray can meet
$1$ leaf $j$ (its endpoint would lie in the cone fiber over $e_p + e_j$, hence
split into lifts at $p, j$ plus recession, evaluating to at least $2$ on the
position certificate for $\{p, j\}$, contradicting the position box) or $4$
leaves (since $X_p$ and $D_p$ stay fixed, changing $4$ leaves would change $P$
by $-4/3$, impossible for a primitive ray). Yet every pair $\{y, z\}$ of leaves
is realized by the direction from the $p$-lift to a slab lift of $m_{p;yz}$.
This contradicts \cref{lem:clique}.

\emph{Case 2: $S_5$ is triple-free.} By \cref{lem:multi}, $S_5$ supports no
multisite ray. Because no three sites of $S_5$ are jointly covered, every
certificate of right-hand side $1$ for a pair in $S_5$ has unit minimum $-1$
at the other three sites (by \cref{lem:local} and \cref{lem:anchor}(b)). This
immediately rules out position certificates (which are nonnegative). It also
rules out difference certificates: by \cref{lem:cross}(a), a difference
certificate gives a crossing along some ray $a \in E$, contradicting
\cref{lem:two}(i) because two unit covers can cover at most $4$ sites of $S_5$.

Thus every pair in $S_5$ is certified by a triple-sum certificate. Pick three
distinct sites $p, y, z \in S_5$, and let $\Phi$ and $\Psi$ be triple-sum
certificates for $\{p, y\}$ and $\{p, z\}$, respectively (so $y$ is
$\Phi$-positive and $\Psi$-empty, while $z$ is $\Psi$-positive and
$\Phi$-empty). At a slab lift $w$ of the midpoint $m_{p;yz}$, both $\Phi$ and
$\Psi$ equal $1$ (their projected inequalities on $\{p, y, z\}$ are
$x_p + x_y - x_z \le 1$ and $x_p + x_z - x_y \le 1$, both tight at $m_{p;yz}$).
Decomposing $w$ into unit lifts (with weights $1$ at $p$ and $1/2$ at $y, z$)
plus recession, both $\Phi$ and $\Psi$ are bounded below by their unit minima
on every summand; hence every contributing lift attains the unit minimum of
both $\Phi$ and $\Psi$ simultaneously. Minimizing $\Phi + \Psi$ on the three
unit fibers therefore yields a simultaneous minimizing lift selection on
$\{p, y, z\}$. By \cref{lem:adjacent}(b), this produces a crossing between $y$
and $z$, again contradicting \cref{lem:two}(i).
\end{proof}

We now assemble the results of \cref{sec:sites,sec:linkage} to establish
complete linkage.

\statementspace[6]
\begin{theorem}[Complete linkage]\label{thm:linked}
Along any sequence of globally minimizing systems with $W_* \to \infty$, all
pairs of sites are linked for all sufficiently large indices.
\end{theorem}

\begin{proof}
First, every endpoint $p$ of an unlinked pair has only boundedly many linked
partners: this is immediate if $p$ is unhit; if $p$ is hit and unlinked to
$j$, then by \cref{lem:anchor}(d) every hit set through $p$ extends with $j$
to a unit cover through the unlinked pair $\{p, j\}$, hence has bounded size
by \cref{lem:large}, and by \cref{clm:six} at most six such hit sets cover all
sites linked to $p$.

Second, the set $U_0$ of unhit sites has bounded size: otherwise
\cref{clm:unhit} produces growing subsets of $U_0$ each contained in a single
unit cover (which necessarily contains an unlinked pair), contradicting
\cref{lem:large}.

Now suppose an unlinked pair persists along a subsequence. Every site linked
to all other sites must be linked to both endpoints of that unlinked pair, so
by the first paragraph only boundedly many such sites exist. Since
$|I| \ge W_* \to \infty$ (as $X_i(\mu) \le 1$ for every site $i$), removing
$U_0$ and greedily selecting hit sites (at each step deleting the bounded set of partners linked to the chosen
site) produces arbitrarily large sets of pairwise unlinked hit sites. Apply
finite Ramsey's theorem to whether each triple of sites in these growing sets
is jointly covered by a single unit cover. If arbitrarily large subsets have
all triples jointly covered, fix one site $p$ in such a subset and apply
\cref{lem:partners}(a) to conclude that the entire subset lies in one unit
cover, contradicting \cref{lem:large}. Otherwise we obtain arbitrarily large
sets of pairwise unlinked hit sites with no three jointly covered,
contradicting \cref{lem:finite}.
\end{proof}

\section{Caps and the integral bound}\label{sec:caps}

By \cref{thm:linked}, to complete the proof of \cref{thm:integral} it remains
to exclude sequences of globally minimizing systems with $W_* \to \infty$ in
which every pair of sites is linked.

\statementspace[6]
\begin{theorem}[Exclusion of complete linkage]\label{thm:cap}
There is no sequence of globally minimizing systems with $W_* \to \infty$ in
which every pair of sites is linked.
\end{theorem}

Throughout this section we assume for contradiction that such a sequence
exists, so every pair of sites belongs to a hit set. By a \emph{witness} for
a pair (or set) of sites we mean a free centered row universally hitting both
(or all) of them, and we say a row is \emph{through $p$} if it universally
hits $p$. All vertex changes in this section stay on the physical face $H = 0$, where
the sites, the global minimum $W_*$, and the projection $\Pi$ persist
(\cref{sub:origin}). At the global minimum $v_*$, we work with the scaled
vector $Y_{\mathrm{new}} = 18C\, y(\mu)$ satisfying
$\|M_0 Y_{\mathrm{new}}\|_\infty \le 18C$.

We prove \cref{thm:cap} in four steps: we bound the size of a \emph{cap}
(a set of sites with every pair, but no triple, in a hit set) from above by
$7$; we show how to shift the vertex to remove marked triples; we prove that
a cap of size $5$ exists; and we use a maximum ordinary cap to label all
sites and average over its triples to contradict global minimality.

\subsection{Caps, spokes, and graphs of pair traces}\label{sub:cap-basics}

A \emph{cap} is a set of sites in which every pair belongs to some hit set,
whereas no triple belongs to any hit set. A cap is \emph{ordinary} if it
contains no marked triple. Recall from \cref{sub:projection} that a pair or
an unmarked triple lies in a hit set if and only if some free centered row
universally hits it. Moreover, by \cref{lem:triple}(a), every free witness of
a pair inside a marked triple universally hits all three sites of the triple.
Every lift selection on the triple therefore minimizes the witness on
each unit fiber, so \cref{clm:gap} forbids any centered row from hitting
exactly two of the three lifts.

\statementspace[6]
\begin{stepclaim}[Cap size bound and the four-site rule]\label{clm:capbound}
Every cap has at most $7$ sites. Moreover, on any $4$ sites, if three of the
four triples belong to no hit set, then the fourth triple belongs to no hit
set either.
\end{stepclaim}

\begin{proof}
Let $p$ be a site and let $J$ be a set of $m$ sites linked to $p$ such that
no two members of $J$ lie in a hit set together with $p$. Restricting the
tangent cone \eqref{eq:halftangent} at $\frac12 e_p$ to $\{p\} \cup J$ gives
\[
  u \ge 0, \qquad \frac{1}{3}\Bigl(\sum_{j \in J} u_j - 2a\Bigr) \ge \max_{j \in J} u_j.
\]
The vector $u = \mathbf{1}_J$, $a = (m - 3)/2$ satisfies every inequality with
equality (except $u > 0$) and generates an extreme ray of this projected
tangent cone. Lifting to a slab vertex over $\frac12 e_p$ (as in
\cref{clm:six}), some primitive tangent ray projects onto this extreme ray.
By binarity of the $J$-changes, all its $J$-entries must equal $1$, so its
$p$-change is $a = (m - 3)/2$. By \cref{clm:six}, $|a| \le 3/2$, which gives
$m \le 6$ and hence at most $7$ sites in any cap.

When $m = 3$, we have $a = 0$, so the projected edge leaving $\frac12 e_p$ in
direction $(0, \mathbf{1}_J)$ keeps the $p$-coordinate fixed at $1/2$. Its
other endpoint lifts to a vertex of $Q_3$ of denominator at most $3$ that is
even (since $X_p = 1/2$), hence of denominator $2$. Therefore the step length
along this edge is at least $1/2$, placing $\frac12 e_p + \frac12 \mathbf{1}_J$
in $\Pi$. Any hit inequality containing the three sites of $J$ would evaluate
on this point to $3 \cdot \frac23 \cdot \frac12 - \frac13 \cdot \frac12 =
\frac56 > \frac13$, so $J$ belongs to no hit set.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Simultaneous minimization of intersecting free rows]\label{clm:simultaneous}
Any finite family of free centered rows whose sets of universally hit sites
intersect pairwise can be minimized simultaneously on every unit fiber by a
single lift selection. If all rows in the family universally hit a common site
$p$, then any lift at $p$ may be prescribed.
\end{stepclaim}

\begin{proof}
Minimize the sum $\Sigma$ of all rows in the family on each unit fiber,
breaking ties generically. Suppose some row $P$ in the family fails to attain
its unit minimum at the chosen lift $u_i$ of some site $i$. Because $P$ is
free, some bounded edge $d$ incident to $u_i$ on the unit fiber decreases $P$
($Pd = -1$), and by minimality of $\Sigma$ some other row $Q$ in the family
must satisfy $Qd = +1$. Choose a site $j$ universally hit by both $P$ and $Q$.
Expose the edge $d$ on the unit fiber at $i$ and perturb generically among
costs annihilating $d$ to avoid non-parallel ties at $j$; on the pair fiber
over $e_i + e_j$ (which is the sum of the two unit hulls plus $E$ by
\cref{clm:fibers}), the minimizing face is still a bounded edge in direction
$d$, so $d$ and the chosen lift $u_j$ at $j$ are joint columns. Evaluating
$P$ and $Q$ on $u_j, d$ yields
\[
  \det \begin{pmatrix} 2/3 & -1 \\ 2/3 & 1 \end{pmatrix} = \frac{4}{3} > 1,
\]
a contradiction. Finally, if all rows in the family universally hit $p$, then
every lift at $p$ minimizes $\Sigma$ on the unit fiber, so tie-breaking can
prescribe any such lift.
\end{proof}

Given a family of free centered rows through a site $p$, call a site
$i \ne p$ a \emph{private leaf} of $S_i$ if $S_i$ is the only row in the
family universally hitting $i$. We call the rows $S_i$ \emph{spokes}.
Whenever we choose several private leaves, we take them from distinct spokes.
At the simultaneous minimizing lift selection of \cref{clm:simultaneous}, each
spoke $S_i$ hits $p$ and its own private leaf $i$, and misses all other
private leaves in the family. Moreover, for any two private leaves $i, j$, the
triple $\{p, i, j\}$ cannot be marked (otherwise \cref{lem:triple}(a) would
force $S_i$ to universally hit $j$).

\statementspace[6]
\begin{stepclaim}[The spoke bound]\label{clm:spokes}
Let $i_1, i_2, i_3$ be three private leaves of spokes $S_1, S_2, S_3$ through
$p$, and suppose $\{i_1, i_2, i_3\}$ is unmarked. At a simultaneous minimizing
lift selection $(u_1, u_2, u_3, u_p)$ for $S_1, S_2, S_3$, every row $f$ of
$M_0$ satisfies
\[
  \bigl|f(u_1 + u_2 + u_3)\bigr| \le \tfrac32.
\]
In particular, no centered row can hit all three of $u_1, u_2, u_3$.
\end{stepclaim}

\begin{proof}
Because $\{p, i_1, i_2, i_3\}$ is triple-free, \cref{lem:multi} implies that
$u_1, u_2, u_3, u_p$ are joint columns. Consider the $4 \times 4$ matrix of
rows $S_1, S_2, S_3, f$ on columns $u_1, u_2, u_3, u_p$, and replace the
first column by the sum $u_1 + u_2 + u_3$ (an elementary column operation
preserving determinants):
\[
  \begin{pmatrix}
    0 & -1/3 & -1/3 & 2/3\\
    0 & 2/3 & -1/3 & 2/3\\
    0 & -1/3 & 2/3 & 2/3\\
    f(u_1 + u_2 + u_3) & f u_2 & f u_3 & f u_p
  \end{pmatrix}.
\]
The first three entries of the first column vanish (each spoke hits one leaf
and misses two, giving $2/3 - 1/3 - 1/3 = 0$). The complementary $3 \times 3$
submatrix in the upper right has determinant $2/3$ (subtract row~1 from rows~2
and~3 to get $I_2$ in the first two columns, then expand on column~3). Hence
the full determinant has magnitude $\frac23 |f(u_1 + u_2 + u_3)| \le 1$,
giving $|f(u_1 + u_2 + u_3)| \le 3/2$. A centered row hitting all three leaves
would give sum $2 > 3/2$.
\end{proof}

We next record a determinant classification of how pair-hitting centered rows
can behave on one additional joint column.

\statementspace[6]
\begin{stepclaim}[Graphs of pair traces]\label{clm:stars}
Let $u_1, \dots, u_k$ ($k \ge 4$) and one additional column $u_x$ be joint
columns (unit lifts at distinct sites). Suppose that for every unordered pair
$\{i, j\} \subseteq \{1, \dots, k\}$ we have chosen a centered row $P_{ij}$
that hits $u_i$ and $u_j$ and misses all other $u_\ell$ ($\ell \in \{1, \dots, k\}
\setminus \{i, j\}$). Define a graph $G$ on $\{1, \dots, k\}$ by drawing edge
$ij$ if $P_{ij}$ also hits $u_x$.
\begin{itemize}
\item If $k = 4$, and in addition there are four centered rows $S_1, \dots, S_4$
  such that $S_i$ hits $u_i, u_x$ and misses the other three $u_\ell$, then
  $G$ is either empty or a full star on all $4$ vertices.
\item If $k \ge 5$ and $G$ has no isolated vertex, then $G$ consists either of
  all edges incident to one vertex (a full star) or of all edges incident to
  at least one of two fixed vertices (a \emph{double star}); see
  \cref{fig:stars}.
\end{itemize}
\end{stepclaim}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[
  dot/.style={circle,fill=ink,inner sep=1.9pt},
  hub/.style={circle,fill=rust,inner sep=2.6pt},
  link/.style={draw=accent,thick},
  font=\small]
\foreach \i in {0,1,2,3}{
  \begin{scope}[xshift=\i*3.45cm]
  \ifnum\i<2
    \foreach \j in {1,2,3,4}
       \coordinate (v\i\j) at ({90+90*(\j-1)}:.84);
    \ifnum\i=1
       \foreach \j in {2,3,4} \draw[link] (v11) -- (v1\j);
    \fi
    \foreach \j in {1,2,3,4}\node[dot] at (v\i\j) {};
    \ifnum\i=1 \node[hub] at (v11) {};\fi
  \else
    \foreach \j in {1,...,6}
       \coordinate (v\i\j) at ({60+60*(\j-1)}:.95);
    \foreach \j in {2,...,6} \draw[link] (v\i1) -- (v\i\j);
    \ifnum\i=3
       \foreach \j in {3,...,6} \draw[link] (v32) -- (v3\j);
    \fi
    \foreach \j in {1,...,6} \node[dot] at (v\i\j) {};
    \node[hub] at (v\i1) {};
    \ifnum\i=3 \node[hub] at (v32) {};\fi
  \fi
  \end{scope}
}
\node at (0,-1.22) {Empty};
\node at (3.45,-1.22) {Full star};
\node at (6.9,-1.22) {Full star};
\node at (10.35,-1.22) {Double star};
\draw[ink,thin] (-1.07,-1.58) -- (4.52,-1.58);
\draw[ink,thin] (5.83,-1.58) -- (11.42,-1.58);
\node at (1.725,-1.93) {$k = 4$ with four spokes};
\node at (8.625,-1.93) {$k \ge 5$ without isolated vertices};
\end{tikzpicture}
\caption{The allowed graphs of pair traces in \cref{clm:stars}, illustrated
for $k = 4$ (left) and $k = 6$ (right). An edge $ij$ indicates that the
pair-hitting row $P_{ij}$ also hits the extra column $u_x$.}\label{fig:stars}
\end{figure}

The proof of \cref{clm:stars} excludes three small induced configurations via
$4 \times 4$ and $5 \times 5$ determinant checks and is deferred to
\cref{app:stars}.

\subsection{Shifting the vertex to remove marked triples}\label{sub:remove-marks}

We next show how to shift the origin on the face $H = 0$ to unmark a marked
triple without disturbing the projection or unrelated free rows.

\statementspace[6]
\begin{stepclaim}[Removing a marked triple]\label{clm:remove}
Suppose $T = \{1, 2, 3\}$ is a marked triple and a fourth site $p$ has three
spokes $S_1, S_2, S_3$ to $T$ attaining their private traces at a lift
selection $(u_1, u_2, u_3, u_p)$. Then we can shift the origin to another
vertex on the face $H = 0$ so that $T$ becomes unmarked, all hit sets persist,
and every free centered row not universally hitting all of $T$ remains free
with the exact same set of universally hit sites.
\end{stepclaim}

The proof of \cref{clm:remove} (establishing support disjointness via
\cref{lem:border} and shifting the origin via \cref{clm:shift}) is deferred to
\cref{app:remove}.

\statementspace[6]
\begin{stepclaim}[Four private leaves]\label{clm:fourleaves}
Let $1, 2, 3, 4$ be four private leaves of spokes through a site $p$, and let
$H_p$ be the graph on $\{1, 2, 3, 4\}$ joining two leaves if they belong to a
hit set together with $p$. Then $H_p$ is either empty or a full star. In the
empty case, $\{p, 1, 2, 3, 4\}$ forms a cap. Moreover, in any ordinary cap of
size $5$, every free witness of a pair hits those two sites and misses the
other three on \emph{every} choice of lifts.
\end{stepclaim}

\begin{proof}
First we remove all marked triples among the four leaves in at most two vertex
shifts. If two leaf triples are marked, a free witness of their common pair
universally hits all four leaves (\cref{lem:triple}(a)), so every leaf triple
must be marked (by \cref{clm:spokes} on any unmarked triple). Applying
\cref{clm:remove} to one marked triple leaves all four spokes intact with
their exact sets of universally hit sites (each spoke misses at least two
leaves of the removed triple), so afterward at most one leaf triple remains
marked (by the same all-or-at-most-one dichotomy). If one leaf triple $T$ is
marked (initially or after the first shift), apply \cref{clm:remove} to $T$:
every free witness of a pair involving the fourth leaf cannot universally hit
all of $T$ (by \cref{clm:spokes} on unmarked triples), so it persists with
unchanged coverage, preventing any new marked triple from arising by
\cref{lem:triple}(a). Thus after at most two shifts, all four leaf triples
are unmarked, while $H_p$ (defined via hit sets) is unchanged.

Work in this unmarked system. Prescribe any lift $u_p$ at $p$ and
simultaneously minimize the four spokes (\cref{clm:simultaneous}). By
\cref{clm:spokes}, every free witness $P_{ij}$ of a leaf pair $\{i, j\}$ hits
$u_i, u_j$ and misses the other two leaf lifts. Choosing one free witness per
leaf pair and applying \cref{clm:stars} ($k = 4$, extra column $u_p$) shows
that the graph $G$ of pairs whose witness hits $u_p$ is either empty or a full
star. Changing one witness at a time cannot switch between empty and a full
star (which differ in $3$ edges), so $G$ is independent of the chosen
witnesses. Note that $H_p \subseteq G$.

We claim that if $ij \in H_p$, then for any third leaf $\ell$, at least one
of $i\ell, j\ell$ lies in $H_p$. Otherwise both pairs $\{i, \ell\}$ and
$\{j, \ell\}$ admit free witnesses that miss some lift at $p$. Because both
witnesses universally hit $\ell$, \cref{clm:simultaneous} minimizes both
simultaneously at $p$, producing a lift $u_p$ missed by both witnesses. At
that $u_p$, $G$ contains $ij$ (since $ij \in H_p$) yet omits both $i\ell$ and
$j\ell$, so $G$ cannot be a full star, a contradiction. Consequently, if
$H_p$ is nonempty it contains two adjacent edges (determining the star center),
and every third edge at that center must also lie in $H_p$ (otherwise a
witness missing some $u_p$ would leave $G$ with $2$ edges, impossible). Thus
$H_p$ is either empty or a full star.

If $H_p$ is empty, then \cref{clm:capbound} (the four-site rule applied to $p$
and each triple of leaves) shows that no triple of $\{p, 1, 2, 3, 4\}$ lies in
a hit set, so $\{p, 1, 2, 3, 4\}$ is a cap (and ordinary in the shifted
system). Moreover, minimizing three leaf-pair witnesses through leaf~$1$
simultaneously at $p$ (all three universally hit leaf~$1$, so
\cref{clm:simultaneous} applies) yields a lift $u_p$ missed by all three
witnesses, forcing $G$ to be empty at that $u_p$.

Finally, consider any ordinary cap $C$ of size $5$. Fix any site $p \in C$,
and take one free witness $S_i$ for each pair $\{p, i\}$ ($i \in C \setminus \{p\}$);
these are four spokes with private leaves $C \setminus \{p\}$ because no
triple of $C$ lies in a hit set. By the preceding paragraph, there is a lift
$u_p$ at $p$ where the leaf-pair hit graph $G(u_p)$ is empty. We show that
$G(u_p)$ stays empty across every bounded edge $d$ of the unit fiber at $p$.
Suppose instead that $G$ changes from empty at $u_p$ to a full star at
$u'_p = u_p + d$. Minimize the sum of the four spokes $S_1, \dots, S_4$ first
and then expose the edge $d$ on the $p$-fiber, perturbing generically to avoid
non-parallel ties on the other four fibers (possible because the spokes are
constant on the $p$-lifts and nonnegative on $E$). On the other four unit
fibers, the four spokes achieve their private traces, so by \cref{clm:spokes}
every leaf-pair witness hits only its pair among the four leaves. Because $C$
is ordinary, the $5$-site cone fiber is the sum of the five lift hulls plus
$E$, and its tied face is a bounded edge in direction $d$. Let $i_0$ be the
center of the gained star at $u'_p$, and pick two other leaves $j, \ell$. On
the three joint columns $u_j, u_\ell, d$, the three pair witnesses
$P_{i_0 j}, P_{i_0 \ell}, P_{j\ell}$ have derivatives $(1, 1, 0)$ on $d$ and
evaluations
\[
  \begin{pmatrix}
    2/3 & -1/3 & 1\\
    -1/3 & 2/3 & 1\\
    2/3 & 2/3 & 0
  \end{pmatrix},
\]
whose determinant has magnitude $4/3 > 1$, a contradiction. By connectivity of
the $1$-skeleton of the unit fiber at $p$, $G(u_p)$ is empty at \emph{every}
lift $u_p$. Since $p \in C$ was arbitrary, every free pair witness hits its
two sites and misses the other three on every choice of lifts.
\end{proof}

\subsection{Existence of a cap of size five}\label{sub:exist-cap}

We first record a consequence of \cref{lem:thin} bounding the overlaps among
three free rows that together universally hit every site.

\statementspace[6]
\begin{lemma}[Three free rows universally hitting all sites]\label{lem:three}
Assume the hypotheses of \cref{lem:sites} together with $\|FY\|_\infty \le B$.
There is an integer constant $D_*$ depending only on $B$ such that whenever
three free centered rows $P_1, P_2, P_3$ (allowing repetitions) together
universally hit every site in $I$, at most $D_*$ sites of $I$ are universally
hit by at least two of the three rows $P_1, P_2, P_3$ (counted with
multiplicity). In particular, once $|I| > 2 D_*$, no two free centered rows
can together universally hit all of $I$, so in any covering triple of free
centered rows each row has a private site.
\end{lemma}

\begin{proof}
Let $J_2 \subseteq I$ be the set of sites universally hit by at least two of
$P_1, P_2, P_3$ (counting repeated rows with multiplicity), and set
$\Phi = P_1 + P_2 + P_3$. On every lift $u$, at least one summand hits $u$ and
the other two read at least $-1/3$, so $\Phi(u) \ge 0$; if $u$ is a lift at a
site in $J_2$, then at least two summands hit $u$, so $\Phi(u) \ge 1$.
Observe also that on any ray $r$ of height $4$ whose site support $S$ meets
$J_2$, we have $\Phi(r) \ge 0$: by the pigeonhole principle, some summand
$P_t$ universally hits at least two sites $a, b \in S$, so its dual lower
bound from \cref{sub:projection} gives $P_t \ge X_a + X_b - H/3$ on $K$ and
hence $P_t r \ge 2 - 4/3 = 2/3$, while the other two summands each read at
least $-1/3$ (since $3 P_s r \equiv -4 \equiv -1 \pmod 3$ and $|P_s r| \le 1$).

For any nonempty site set $S \subseteq I$, let $m(S) = 1$ if
$S \cap J_2 \ne \varnothing$ and $m(S) = 0$ otherwise. We claim by induction
on $|S|$ that on the cone fiber $\{y \in K : Xy = \mathbf{1}_S\}$,
\[
  \min \Phi(y) \ge m(S) - \lfloor |S|/3 \rfloor.
\]
The case $|S| = 1$ holds by the unit minima above (and $|S| = 0$ holds because
$\Phi \ge 0$ on $E$). If $3 \mid |S|$, delete one site $i$ from $S$ while
preserving $m(S)$, obtaining $S'$ of size $|S| - 1$. Expressing the minimum
of $\Phi$ on the $S'$-fiber by a TU dual lower bound and adding back $i$
decreases the lower bound by at most $1$: on the inverse column $u$ of site
$i$, each $P_t$ satisfies $3 P_t u \equiv -1 \pmod 3$ and $|P_t u| \le 1$, so
$P_t u \ge -1/3$ and $\Phi(u) \ge -1$. Thus
$\min \Phi \ge m(S) - \lfloor (|S|-1)/3 \rfloor - 1 = m(S) - |S|/3$.
If $3 \nmid |S|$, decompose an integral optimizer on the $S$-fiber into rays
of $K$. If the decomposition has at least two terms, summing the inductive
bound over the proper parts yields the desired bound (since
$\lfloor a/3 \rfloor + \lfloor b/3 \rfloor \le \lfloor (a+b)/3 \rfloor$ and
at least one part meets $J_2$ if $S$ does). If the optimizer is a single ray
$r$, then $|S| \equiv 1 \pmod 3$ (hence $|S| \ge 4$ and each $P_t r \ge -1/3$,
so $\Phi(r) \ge -1$): for $|S| \ge 7$ we have
$\Phi(r) \ge -1 \ge m(S) - \lfloor |S|/3 \rfloor$, for $|S| = 4$ with
$m(S) = 0$ we have $\Phi(r) \ge -1 = 0 - \lfloor 4/3 \rfloor$, and for
$|S| = 4$ with $m(S) = 1$ the height-$4$ check above gives
$\Phi(r) \ge 0 = 1 - \lfloor 4/3 \rfloor$.

Set $f = H + 3\Phi$. Since $3\Phi \equiv -3H \equiv 0 \pmod 3$, $f$ is
integral, congruent to $H \pmod 3$, and nonnegative on $K$ (on every ray $r$
of height $h \ge 1$, $fr \ge h - 3\lfloor h/3 \rfloor \ge 0$). On every ray
$r$ meeting $J_2$, we have $fr \ge h + 3(1 - \lfloor h/3 \rfloor) \ge 3$ (so
$fr \ne 1$) and $fr \ge Hr - 9$ (since $\Phi(r) \ge -3$), which together yield
$fr \ge \max(3, Hr - 9) \ge \frac14 Hr$. Moreover, $(f - H)Y = 3\Phi Y \le 9B$.
Applying \cref{lem:thin} with $J = J_2$ and $M = 9B$ yields a uniform upper
bound $|J_2| \le D_*$ depending only on $B$.

Finally, if $|I| > 2 D_*$ and two free centered rows $P_1, P_2$ together
universally hit all of $I$, repeating the row with larger hit set as $P_3$
would yield a covering triple with at least $|I|/2 > D_*$ double-hit sites,
a contradiction. Thus each row of a covering triple has a private site.
\end{proof}

\statementspace[6]
\begin{stepclaim}[Existence of a five-site cap]\label{clm:existcap}
Along any sequence of globally minimizing completely linked systems with
$W_* \to \infty$, a cap of size $5$ exists for all sufficiently large indices.
\end{stepclaim}

\begin{proof}
Suppose for contradiction that no cap of size $5$ exists along a subsequence.

\paragraph{Step 1: Three free rows through each site universally hit all sites.}
Fix any site $p$, and choose a minimum-cardinality family $\mathcal{R}_p$ of
free centered rows through $p$ whose universally hit sets cover all of $I$.
By minimality, every row in $\mathcal{R}_p$ has a private leaf. Because no
$5$-cap exists, \cref{clm:fourleaves} implies that on any four private leaves
of distinct rows in $\mathcal{R}_p$, the graph $H_p$ is a full star ($3$
edges). There cannot be five rows in $\mathcal{R}_p$: on five private leaves, every
$4$-subset would induce $3$ edges, so counting incidences between edges and
$4$-subsets gives $3\binom{5}{4}/3 = 5$ edges in total, and each vertex has
degree $5 - 3 = 2$. A $2$-regular graph on $5$ vertices is a $5$-cycle, whose
$4$-subsets induce paths of length $3$ rather than stars.

If $|\mathcal{R}_p| = 4$, let $1, 2, 3, 4$ be private leaves of the four rows
with $H_p$ a full star centered at $1$. Replacing any single private leaf
keeps the same star center (visible from the unchanged non-edges among the
other three leaves). Pick two noncentral rows $R_a, R_b \in \mathcal{R}_p$ (with leaves $2, 3$),
and let $U$ be the set of sites universally hit by neither $R_a$ nor $R_b$.
Every pair $\{x, y\} \subseteq U$ lies in a hit set with $p$: either both are
universally hit by one of the two remaining rows of $\mathcal{R}_p$, or they
are private leaves of those two rows (rows $1$ and $4$), in which case
completing them with leaves $2, 3$ forms a full star centered at $1$, which
contains the edge $xy$. We claim a \emph{single} free row through $p$
universally hits all of $U$ (reducing $|\mathcal{R}_p|$ to $3$, contradicting
minimality). Otherwise, take an inclusion-minimal subset $U' \subseteq U$ not
universally hit by any single row through $p$; then $|U'| \ge 3$. Pick three
sites $x_1, x_2, x_3 \in U'$. By minimality, for each $t \in \{1, 2, 3\}$
there is a free row $R_t$ through $p$ universally hitting
$\{x_1, x_2, x_3\} \setminus \{x_t\}$ and missing $x_t$ (at some lift), while
$R_a$ universally hits $p$ and misses all of $x_1, x_2, x_3$. No triple in
$\{p, x_1, x_2, x_3\}$ can be marked (by \cref{lem:triple}(a), since every
pair of $\{x_1, x_2, x_3\}$ has a witness missing the third, and $R_a$ hits
$p$ while missing $x_1, x_2, x_3$). Simultaneously minimizing
$R_1, R_2, R_3, R_a$ (\cref{clm:simultaneous}) on the four joint lifts
$u_{x_1}, u_{x_2}, u_{x_3}, u_p$ yields the matrix
\[
  \begin{pmatrix}
    -1/3 & 2/3 & 2/3 & 2/3\\
    2/3 & -1/3 & 2/3 & 2/3\\
    2/3 & 2/3 & -1/3 & 2/3\\
    -1/3 & -1/3 & -1/3 & 2/3
  \end{pmatrix}.
\]
Subtracting row~4 from the first three gives determinant magnitude
$\frac23 \cdot 2 = \frac43 > 1$, a contradiction.

Thus every site $p \in I$ admits three free rows through $p$ that together
universally hit all of $I$.

\paragraph{Step 2: Selecting homogeneous centers inside a hit set.}
Throughout Steps~2 and~3, we identify each free centered row $R$ with its set
of universally hit sites, writing $x \in R$ to mean that $R$ universally hits
$x$. For each site $p \in I$, let $\mathcal{A}_p = \{R_{p,1}, R_{p,2}, R_{p,3}\}$
be the covering triple of free rows through $p$ from Step~1. Let $D_*$ be the
uniform double-hit bound of \cref{lem:three} (applied at the global minimum
$v_*$ with $Y_{\mathrm{new}} = 18C\, y(\mu)$), and pass to large enough
indices that $|I| > 2 D_*$, so that every row in every $\mathcal{A}_p$ has a
private site.

Fix any site $q \in I$. By complete linkage (\cref{thm:linked}) and
\cref{clm:six}, at most six hit sets containing $q$ cover all of $I$. Choose
one such hit set $S_0$ of largest size, so $|S_0| \ge |I|/6 \to \infty$, and
let $P_0$ be its free centered row. Because $S_0$ is a hit set, it is
triple-free (\cref{sub:projection}), and $P_0$ hits every lift at every site
of $S_0$. Consequently, \cref{clm:spokes} yields a \emph{spoke exclusion}: for
any site $x \in I$, no three distinct sites of $S_0$ can be private leaves of
three free centered rows through $x$ (since $P_0$ would hit all three leaves
at their simultaneous minimizing lifts).

Form the directed graph on $S_0$ with an arc $p \to p'$ whenever $p' \ne p$ is
universally hit by at least two rows of $\mathcal{A}_p$. By \cref{lem:three},
every vertex has outdegree at most $D_*$, so every induced subgraph of the
underlying undirected graph has average degree at most $2 D_*$. Greedily
choosing a vertex of minimum total degree (at most $2 D_*$) and removing it
together with its neighbors produces an independent set $S_1 \subseteq S_0$ of
size at least $|S_0|/(2 D_* + 1) \to \infty$ such that for all distinct
$p, p' \in S_1$, the site $p'$ belongs to \emph{exactly one} row of
$\mathcal{A}_p$.

Order $S_1$ arbitrarily, and color each ordered pair $(p, p')$ with $p < p'$
by the pair of indices $(a, b) \in \{1, 2, 3\}^2$ such that $p' \in R_{p, a}$
and $p \in R_{p', b}$. By finite Ramsey's theorem, for sufficiently large
indices there exist $m = \max(D_* + 1, 10)$ centers $p_1 < \dots < p_m$ in
$S_1$ and fixed indices $a, b \in \{1, 2, 3\}$ such that for all
$1 \le i < j \le m$, $R_{p_i, a}$ is the unique row of $\mathcal{A}_{p_i}$
hitting $p_j$, and $R_{p_j, b}$ is the unique row of $\mathcal{A}_{p_j}$
hitting $p_i$.

\paragraph{Step 3: Contradiction in the two index cases.}
\emph{Case 1: $a = b$.} Set $U_i = R_{p_i, a}$ for each $i \in \{1, \dots, m\}$,
so every $U_i$ hits all $m$ centers, whereas each unused row in
$\mathcal{A}_{p_i} \setminus \{U_i\}$ hits $p_i$ and misses every other center
$p_j$ ($j \ne i$). For each $i$, pick an unused row
$B_i \in \mathcal{A}_{p_i} \setminus \{U_i\}$ and choose a private site $x_i$
of $B_i$ in $\mathcal{A}_{p_i}$ (so $x_i \in B_i$ and $x_i \notin U_i$).

For any fixed $i$, at most one other index $j \ne i$ can satisfy
$x_i \notin U_j$: if two distinct indices $j, k \ne i$ had $U_j$ and $U_k$
missing $x_i$, then some unused rows $F_j \in \mathcal{A}_{p_j} \setminus \{U_j\}$
and $F_k \in \mathcal{A}_{p_k} \setminus \{U_k\}$ would hit $x_i$; together
with $B_i$, the three rows $B_i, F_j, F_k$ would be free rows through $x_i$
having $p_i, p_j, p_k \in S_0$ as private leaves, contradicting the spoke
exclusion. Form the undirected exception graph on $\{1, \dots, m\}$ joining
$i$ and $j$ if $x_i \notin U_j$ or $x_j \notin U_i$. Every induced subgraph
has average degree at most $2$, so starting from $m \ge 10$ vertices and
greedily deleting a minimum-degree vertex (at most $2$ neighbors, removing at
most $3$ vertices per step) yields an independent set of $4$ indices, which we
relabel $\{1, 2, 3, 4\}$.

For all $i, j \in \{1, 2, 3, 4\}$, $U_i$ misses $x_i$ and hits $x_j$ whenever
$j \ne i$. In particular, $x_1, x_2, x_3, x_4$ are distinct (if $x_i = x_j$
with $i \ne j$, then $U_i$ would both miss and hit $x_i$), and no triple of
$\{x_1, x_2, x_3, x_4\}$ is marked (by \cref{lem:triple}(a), since $U_i$ hits
the other two sites and misses $x_i$). Because $U_1, U_2, U_3, U_4$ intersect
pairwise at $p_1$, simultaneously minimizing them on the four joint lifts
(\cref{clm:simultaneous,lem:multi}) yields the matrix
$\mathbf{J}_4 - I_4 - \frac13 \mathbf{J}_4 = \frac23 \mathbf{J}_4 - I_4$,
whose determinant is $(-1)^3(\frac83 - 1) = -5/3$, contradicting the minor
bound.

\emph{Case 2: $a \ne b$.} For each $i \in \{1, \dots, m\}$, relabel the rows
of $\mathcal{A}_{p_i}$ as $(A_i, B_i, C_i)$, where $A_i = R_{p_i, b}$ hits
$p_i$ and all earlier centers ($r < i$), $C_i = R_{p_i, a}$ hits $p_i$ and all
later centers ($r > i$), and $B_i$ is the unused row (hitting $p_i$ and
missing every other center). Fix any middle index $i \in \{2, \dots, m - 1\}$.
Every one of the $m$ centers $p_1, \dots, p_m$ is universally hit by at least
two of the three rows $A_i, C_i, C_1$: $p_1$ lies in $A_i \cap C_1$, every
$p_r$ with $1 < r < i$ lies in $A_i \cap C_1$, $p_i$ lies in
$A_i \cap C_i \cap C_1$, and every $p_r$ with $i < r \le m$ lies in
$C_i \cap C_1$. Since $m > D_*$, \cref{lem:three} implies that
$A_i, C_i, C_1$ cannot together universally hit all of $I$.

Choose a site $x \in I$ missed by all three of $A_i, C_i, C_1$. Because $C_1$
hits all $m$ centers, $x$ is distinct from $p_1, p_i, p_m$. Since
$\mathcal{A}_{p_i}$ covers $I$ and $x \notin A_i \cup C_i$, we have
$x \in B_i$. Since $\mathcal{A}_{p_1}$ covers $I$ and $x \notin C_1$, some
row $R \in \{A_1, B_1\}$ hits $x$; note that $R$ hits $p_1$ and $x$ and misses
$p_i$ and $p_m$ (as $C_1$ is the unique row of $\mathcal{A}_{p_1}$ hitting
later centers). At the last center $p_m$, either $x \in A_m$, or else some row
$R' \in \{B_m, C_m\}$ hits $x$ (and misses $p_1$ and $p_i$, as $A_m$ is the
unique row of $\mathcal{A}_{p_m}$ hitting earlier centers):
\begin{itemize}
\item If $x \in A_m$, take the four rows $(R, A_i, A_m, B_i)$. They intersect
  pairwise ($R, A_i, A_m$ meet at $p_1$; $B_i$ meets $R, A_m$ at $x$ and $A_i$
  at $p_i$).
\item If $x \notin A_m$, take the four rows $(R, C_1, R', B_i)$. They intersect
  pairwise ($R, C_1$ meet at $p_1$; $C_1, B_i$ meet at $p_i$; $C_1, R'$ meet
  at $p_m$; and $R, R', B_i$ meet at $x$).
\end{itemize}
In both subcases, the four sites $(p_1, p_i, p_m, x)$ are triple-free:
$\{p_1, p_i, p_m\} \subseteq S_0$ is unmarked, and every triple containing $x$
has one of our rows hitting two of its sites and missing the third (in the
first subcase $A_i, R, B_i$ separate $\{p_1, p_i, x\}$, $\{p_1, p_m, x\}$, and
$\{p_i, p_m, x\}$, respectively; in the second subcase $C_1$ hits every pair
in $\{p_1, p_i, p_m\}$ and misses $x$), so \cref{lem:triple}(a) rules out all
marked triples. Simultaneously minimizing the four chosen rows on the four
joint lifts (\cref{clm:simultaneous,lem:multi}) gives the respective binary
hit matrices
\[
  \begin{pmatrix}
    1 & 0 & 0 & 1\\
    1 & 1 & 0 & 0\\
    1 & 1 & 1 & 1\\
    0 & 1 & 0 & 1
  \end{pmatrix}
  \qquad\text{and}\qquad
  \begin{pmatrix}
    1 & 0 & 0 & 1\\
    1 & 1 & 1 & 0\\
    0 & 0 & 1 & 1\\
    0 & 1 & 0 & 1
  \end{pmatrix}.
\]
In both cases, subtracting $\frac13 \mathbf{J}_4$ yields a determinant of
magnitude $4/3 > 1$, a contradiction.
\end{proof}

\subsection{Maximum ordinary caps, site labels, and averaging over triples}\label{sub:averaging}

Choose a cap of maximum size $c$; by \cref{clm:capbound,clm:existcap},
$5 \le c \le 7$. We first make this cap ordinary by repeated applications of
\cref{clm:remove}. If the cap contains a marked triple $T$, choose a free
witness $P$ of a pair in $T$ and let $B$ be the set of cap sites universally
hit by $P$. Because no triple of the cap lies in a hit set, every triple of
$B$ must be marked (\cref{sub:projection}), so $|B| \le 4$ by \cref{clm:five}.
Any free witness of a pair in $B$ universally hits all of $B$ (by
\cref{lem:triple}(a)) and cannot universally hit any cap site $p \notin B$
(otherwise all triples of $p$ with two sites of $B$ would be marked, forcing
$P$ to universally hit $p$ too). Thus any cap site $p \notin B$ has three free pair witnesses to $T$ that act
as private spokes at simultaneous minima (no witness of $\{p, i\}$ with
$i \in T$ can also universally hit $j \in T \setminus \{i\}$, since otherwise
$\{p, i, j\}$ would be marked and \cref{lem:triple}(a) would force $P$ to
universally hit $p$, contradicting $p \notin B$). Apply \cref{clm:remove} to unmark $T$. Every free witness of a pair not
contained in $B$ does not universally hit all of $T$ and therefore persists
with unchanged coverage; hence no new marked triple can arise outside $B$,
while every triple inside $B$ was already marked and $T$ is now unmarked.
Iterating reduces the number of marked triples strictly to zero, yielding an
ordinary maximum cap $C_0$ of size $c \in \{5, 6, 7\}$.

By \cref{clm:fourleaves} applied to $5$-site subsets of $C_0$, every free
witness of a pair in $C_0$ hits its pair and misses all other sites of $C_0$
on \emph{every} choice of lifts.

\paragraph{Labeling all sites by $C_0$.}
For every site $x \notin C_0$, let $H_x$ be the graph on $C_0$ whose edges are
the pairs $\{i, j\} \subset C_0$ that belong to a hit set together with $x$.
By maximality of $C_0$, $H_x$ is nonempty. By the four-site rule
(\cref{clm:capbound}), no triple of $C_0$ induces a single edge of $H_x$, so
$H_x$ is a complete multipartite graph without isolated vertices. Moreover,
no triple $\{i, j, x\}$ with $i, j \in C_0$ is marked: otherwise, for every
$k \in C_0 \setminus \{i, j\}$, any free witness of $\{i, k\}$ misses $j$ on
all lifts and therefore misses $x$ (\cref{clm:gap}), while $\{i, j\}$ itself
has no hit set with $x$ (since $\{i, j, x\}$ is marked), leaving $i$ isolated
in $H_x$, a contradiction.

Consequently, $C_0 \cup \{x\}$ is triple-free, so its lifts are joint at any
lift selection. At any lift selection on $C_0 \cup \{x\}$, let $G_x$ be the
graph on $C_0$ whose edges are the pairs $\{i, j\}$ for which some centered
row with exact $C_0$-trace $\{i, j\}$ hits $u_x$. Since $H_x \subseteq G_x$,
$G_x$ has no isolated vertices; applying \cref{clm:stars} ($k = c \ge 5$)
shows that $G_x$ is either a full star or a double star. If $G_x$ is a double
star, then \emph{every} free witness of an edge of $G_x$ must hit $u_x$
(omitting even one edge of a double star leaves no isolates but a graph that is
neither a full star nor a double star). If $H_x$ is not a full star, then
the double star containing $H_x$ is unique (the $c - 2$ mutually nonadjacent
vertices of a double star must form a full part of $H_x$, since a larger part
would make $H_x$ a star); hence $G_x$ is the exact same double star at every
lift selection, so every free witness of its edges universally hits $x$ and
$H_x = G_x$.

Therefore, for every $x \notin C_0$, $H_x$ is either a full star (centered at
one vertex $i \in C_0$) or a double star (centered at two vertices
$\{i, j\} \subset C_0$). Define the \emph{label} $\lambda(x) \subseteq C_0$
of $x$ to be this set of one or two centers, and set $\lambda(i) = \{i\}$ for
each $i \in C_0$.

\paragraph{Joint witnesses for label pairs.}
For each $i \in C_0$, let $I_i = \{x \in I : \lambda(x) = \{i\}\}$ be the set
of sites with singleton label $\{i\}$ (including $i$). Replacing $i$ by any
$x \in I_i$ produces another maximum ordinary cap
$C'_0 = (C_0 \setminus \{i\}) \cup \{x\}$ (since $x$ lies in no hit set with
any pair of $C_0 \setminus \{i\}$ and creates no marked triples with $C_0$).
We claim that all other singleton labels persist in $C'_0$: for another
$x' \in I_i$, every edge of $H_{x'}$ on $C'_0$ must use $x$ (as no pair of
$C_0 \setminus \{i\}$ lies in a hit set with $x'$), forcing
$\lambda'(x') = \{x\}$; for $y \in I_j$ ($j \ne i$), all edges $jk$
($k \in C_0 \setminus \{i, j\}$) persist, so the only possible new center is
$x$, which would require $xk$ to be an edge of $H_y$ for every
$k \in C_0 \setminus \{i, j\}$---yet a free witness of $\{i, k, x\}$ must
miss some lift of $y$ (since $ik \notin H_y$), contradicting the mandatory
double-star edge $xk$.

It follows immediately that for distinct $x, x' \in I_i$ and any $y \in I_j$
($j \ne i$), the triple $\{x, x', y\}$ belongs to a hit set (replace $i$ by
$x$ and $j$ by $y$; then $x'$ has singleton label $\{x\}$, so $xy$ is an edge
of $H_{x'}$). Now fix distinct $i, j, k \in C_0$. Any free witness of
$\{j, k\}$ misses every site in $I_i$ (as $jk \notin H_x$ for $x \in I_i$).
Since every pair of $I_i$ lies in a hit set with $j$, the exact same minimal
failure + $4 \times 4$ determinant argument used in Step~1 of
\cref{clm:existcap} (using the $\{j, k\}$-witness in place of $R_a$) yields a
single free row universally hitting $I_i \cup \{j\}$. Thus every triple of
$I_i \cup I_j$ is universally hit by a free row. We claim that all of
$I_i \cup I_j$ is universally hit by a single free row $P_{ij}$: otherwise an
inclusion-minimal uncovered subset $S \subseteq I_i \cup I_j$ has size at
least $4$; taking four sites of $S$, their four deletion witnesses intersect
pairwise and have missing-singleton traces on the four joint lifts (no triple
of the four is marked by \cref{lem:triple}(a)), giving the matrix
$\frac23 \mathbf{J}_4 - I_4$ of determinant $-5/3$, a contradiction. By the definition
of labels and the double-star property, $P_{ij}$ universally hits
\emph{precisely} the set of sites $x \in I$ with $\lambda(x) \cap \{i, j\}
\ne \varnothing$.

\statementspace[6]
\begin{stepclaim}[Absence of marked triples]\label{clm:nomarks}
With the ordinary maximum cap $C_0$ and free witnesses $P_{ij}$ just
constructed, no triple of sites in $I$ is marked.
\end{stepclaim}

\begin{proof}
Suppose for contradiction that $T \subseteq I$ is a marked triple. For any
core pair $\{i, j\} \subset C_0$ meeting two of the three labels of $T$, the
free row $P_{ij}$ universally hits those two sites of $T$ and must therefore
universally hit the third (\cref{lem:triple}(a)), so $\{i, j\}$ meets the
third label as well. Thus all three pairwise intersections of the labels of
$T$ equal their common intersection $L = \bigcap_{x \in T} \lambda(x)$, and
at most one site of $T$ can have a label strictly larger than $L$ (if two
sites had distinct elements $a, b \notin L$, then $\{a, b\}$ would meet those
two labels and miss the third). Since all labels are nonempty,
$L \ne \varnothing$ and $\bigl|\bigcup_{x \in T} \lambda(x)\bigr| \le 2$.
Because $|C_0| \ge 5$, we can choose $i \in L$ and two distinct core sites
$k, l \in C_0 \setminus \bigcup_{x \in T} \lambda(x)$. Then $P_{ik}$
universally hits $T \cup \{k\}$, $P_{kl}$ universally hits $k$ and misses all
of $T$, and no pair of $T$ is marked with $k$ (since $P_{il}$ universally hits
$T$ and misses $k$).

Now prescribe $X_r = 1$ for $r \in T$, $X_k = 4$, and all other sites $0$,
and recall the fiber minimum formula \eqref{eq:freevalue} of
\cref{clm:freevalue}. We claim that $P_{ik}$ and $P_{kl}$ can be minimized
simultaneously on this cone fiber. Choose a vertex $V$ of the fiber minimizing $P_{ik} + P_{kl}$.
Decomposing $V$ integrally into rays, at most three rays can use sites of $T$
(since $\sum_{r \in T} X_r = 3$), so at least one summand must be a unit lift
$u_k$ at $k$ (since $X_k = 4$). Because $u_k$ vanishes on all positions zero
at $V$, any basis formed from linearly independent active zero positions at
$V$ vanishing on an incident edge direction $d$, one active zero position
reading $\pm 1$ on $d$, and the sites $T \cup \{k\}$ has $u_k$ as its
$X_k$-column and $\pm d$ as another column; hence $u_k$ and $d$ are joint
columns. If one of $P_{ik}, P_{kl}$ could decrease at $V$, some incident
direction $d$ would give opposite unit derivatives $\pm 1$ on $P_{ik}, P_{kl}$;
since both rows hit $u_k$, evaluating $P_{ik}, P_{kl}$ on $u_k, d$ yields
determinant $4/3 > 1$, a contradiction.

Restrict to the face $F_0$ of $K$ obtained by setting all sites outside
$T \cup \{k\}$ to zero and requiring equality in \eqref{eq:freevalue} for
both $P_{ik}$ and $P_{kl}$ at their maximizing triple-free sets on $T \cup \{k\}$:
for $P_{ik}$ (which hits $T \cup \{k\}$ with $T$ marked and no pair of $T$
marked with $k$), the maximizing subsets are $\{k\} \cup (T \setminus \{r\})$
for all three $r \in T$; for $P_{kl}$ (which hits only $k$), the maximizing
subset is $\{k\}$. Both the common minimizer $V$ and any $k$-lift lie in
$F_0$. The three equalities for $P_{ik}$ force the three site coordinates in
$T$ to be equal on $F_0$; denoting their common value by $\tau$, we obtain on
$F_0$:
\[
  H = X_k + 3\tau, \qquad
  P_{ik} = X_k + 2\tau - \frac{X_k + 3\tau}{3} = \frac23 X_k + \tau, \qquad
  P_{kl} = X_k - \frac{X_k + 3\tau}{3} = \frac23 X_k - \tau.
\]
The points $(X_k, \tau) = (1, 0)$ (a $k$-lift) and $(4, 1)$ (the common
minimizer $V$) show that $X_k$ and $\tau$ are linearly independent on $F_0$.
Choose a maximal linearly independent set of positions vanishing identically
on $F_0$ (which cuts out $\operatorname{span}(F_0)$), and extend it by $X_k$,
one site of $T$ (equal to $\tau$ on $F_0$), and additional positions to form a
row basis of $D$. Because the inverse columns corresponding to $X_k$ and that
site of $T$ vanish on all positions zero on $F_0$, both lie in
$\operatorname{span}(F_0)$, so the $2 \times 2$ submatrix of $P_{ik}, P_{kl}$
on these two inverse columns is
\[
  \begin{pmatrix}
    2/3 & 1\\
    2/3 & -1
  \end{pmatrix},
\]
which has determinant $-4/3$, contradicting the minor bound on $M_0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cap}]
By \cref{clm:nomarks}, the entire universally hit set $A_{ij} = \{x \in I :
\lambda(x) \cap \{i, j\} \ne \varnothing\}$ of each $P_{ij}$ is triple-free.
By \eqref{eq:freevalue}, each $A_{ij}$ is a hit set, with physical slack
\[
  \sigma_{ij} = \frac{1 + H}{3} - X(A_{ij})
\]
equal to a nonnegative integral sum of physical slacks.

Fix any triple $\{i, j, k\} \subseteq C_0$. Consider the site vector
$x_0 = \frac13(e_i + e_j + e_k)$. Since $x_0$ has coordinate sum $1$ and no
hit set contains all three of $i, j, k$ (as $C_0$ is a cap), every minimal
projected inequality of \cref{lem:projection}(a) is satisfied at $x_0$, so
$x_0 \in \Pi$. Moreover, the three hit inequalities for $A_{ij}, A_{jk}, A_{ki}$
are tight at $x_0$ (each contains two of $\{i, j, k\}$, evaluating to
$\frac23 \cdot \frac23 - \frac13 \cdot \frac13 = \frac13$), and adding their
three equations forces $X_i + X_j + X_k = 1$; together with $X_r = 0$ for
$r \notin \{i, j, k\}$, this forces $x = x_0$, so $x_0$ is a vertex of $\Pi$.

Lift $x_0$ to a denominator-$3$ vertex $v$ of $Q_3$ (since $H(v) = 1$). For
each site $x \in I$, let $m_x \in \{0, 2, 3\}$ be the number of hit sets among
$A_{ij}, A_{jk}, A_{ki}$ that contain $x$, and let
$M_{ijk} = \{x \in I : m_x \ge 2\} = \{x \in I : \lambda(x) \cap \{i, j, k\}
\ne \varnothing\}$. Note that $m_i = m_j = m_k = 2$, so every site $x$ with
$m_x \ne 2$ vanishes at $v$. Writing $[r]_3 \in \{0, 1, 2\}$ for the least
nonnegative residue of $r$ modulo $3$, every term on the left-hand side of
\[
  \sigma_{ij} + \sigma_{jk} + \sigma_{ki} + \sum_{x \in I} [m_x - 2]_3 X_x
  = 1 + 2H - 3X(M_{ijk})
\]
is a nonnegative integral sum of physical slacks tight at $v$. Indeed, at a
site $x$ with $m_x = 0$ (so $x \notin M_{ijk}$), the coefficient of $X_x$ on
the left is $1 + 1 = 2$; at $m_x = 2$ (so $x \in M_{ijk}$), it is
$1 - 2 + 0 = -1 = 2 - 3$; and at $m_x = 3$ (so $x \in M_{ijk}$), it is
$1 - 3 + 1 = -1 = 2 - 3$. On the physical lattice ($H \equiv 2 \pmod 3$), the
right-hand side has residue $1 + 4 \equiv 2 \pmod 3$. By global minimality at
$\mu$,
\[
  1 + 2W_* - 3\mu(M_{ijk}) \ge W_*, \qquad \text{so} \qquad
  \mu(M_{ijk}) \le \frac{W_* + 1}{3}.
\]
Because every site $x \in I$ has $|\lambda(x)| \ge 1$, it belongs to
$M_{ijk}$ for at least $\binom{c - 1}{2}$ of the $\binom{c}{3}$ triples of
$C_0$, a fraction at least $3/c$. Averaging $\mu(M_{ijk}) \le (W_* + 1)/3$
over all $\binom{c}{3}$ triples of $C_0$ gives
\[
  \frac{3}{c}\, W_* \le \frac{W_* + 1}{3}.
\]
Since $c \le 7$, we have $3/c \ge 3/7 > 1/3$, contradicting $W_* \to \infty$.
\end{proof}

\begin{proof}[Proof of \cref{thm:integral}]
Suppose the number of charged summands is unbounded along a sequence of
instances. Passing to support faces (\cref{lem:support}), choosing minimizing
sites (\cref{lem:sites}), and passing to a global minimum at the common
interior point $\mu$ (\cref{sub:origin}) yields a sequence of globally
minimizing systems with $W_* \to \infty$. By \cref{thm:linked}, every pair of
sites is linked for all sufficiently large indices, contradicting
\cref{thm:cap}.
\end{proof}

\section{Rounding real packings and dyadic batching}\label{sec:round}

With \cref{thm:integral} established, we now bridge from integral ray
decompositions to real packings in \cref{thm:mass}. This section develops the
shared tools used for both negative and positive gains in
\cref{sec:negative,sec:positive}: a rounding lemma converting
\cref{thm:integral} into an upper bound on bounded-coefficient linear forms
(\cref{lem:round}), a finite-form position-deletion lemma (\cref{lem:delete}),
a color-class selection lemma built from rainbow coloring and locally
bipartite pair graphs (\cref{lem:color-select}), and a single qualitative
dyadic batching lemma (\cref{lem:dyadic}).

Retain $D$, $F$, $M_0 = \binom{D}{F}$, $K$, $Q_3$, and $\gamma$ from
\cref{thm:mass}. Fix the first loose row and set $h = 3 F_1 \in \Z^{1 \times n}$.
The \emph{gain} of a ray $r$ of $K$ is $hr \in \{-3, -2, -1, 0, 1, 2, 3\}$
(since $|F_1 r| \le 1$). Because $h \equiv \gamma \pmod 3$, every charged ray
of residue $1$ has gain either $1$ or $-2$. A \emph{packing below $z$} is a
nonnegative real combination $u = \sum_r \lambda_r r$ of specified rays of $K$
satisfying $Du \le Dz$; its \emph{weight} is $\sum_r \lambda_r$.

\subsection{Random rounding, linear-form bounds, and position deletion}\label{sub:rounding}

We first isolate the random rounding step, which will be applied both in
\cref{lem:round} and in the dyadic batching of \cref{lem:dyadic}.

\statementspace[6]
\begin{lemma}[Six-fold random rounding]\label{lem:random-round}
Under the matrix hypotheses of \cref{thm:mass}, for every vector $u \in K$
there exists a finite-support random integral vector $V \in K \cap \Z^n$ lying
in the support face of $u$ such that
\[
  \mathbb{E}[V] = 6u \qquad \text{and} \qquad
  \|M_0(V - 6u)\|_\infty \le 6 \quad \text{almost surely.}
\]
\end{lemma}

\begin{proof}
Consider the bounded polytope
\[
  P_u = \bigl\{w \in \R^n : \lfloor M_0 u \rfloor \le M_0 w \le \lceil M_0 u \rceil\bigr\}.
\]
Because $u \in P_u$, Carath\'eodory's theorem expresses $u$ as a convex
combination $u = \sum_t p_t w^{(t)}$ of vertices $w^{(t)}$ of $P_u$. In a
lattice basis $B_0$ of $\{y \in \Z^n : \gamma y \equiv 0 \pmod 3\}$ (as in
\cref{sub:origin}, with $|\det B_0| = 3$), the matrix $M_0 B_0$ is integral
with all maximal minors of absolute value at most $3$ (as every maximal minor
of $M_0$ has magnitude at most $1$). Therefore every vertex $w^{(t)}$ of $P_u$
satisfies $6 w^{(t)} \in \Z^n$ (each basis determinant of $M_0 B_0$ lies in
$\{\pm 1, \pm 2, \pm 3\}$ and hence divides $6$).
Define $V = 6 w^{(t)}$ with probability $p_t$. Then $\mathbb{E}[V] = 6u$. For
every row $f$ of $M_0$, $f w^{(t)}$ and $f u$ lie in the same unit interval
$[\lfloor fu \rfloor, \lceil fu \rceil]$, so $|f(V - 6u)| = 6|f(w^{(t)} - u)| \le 6$.
Finally, whenever $D_i u = 0$, the interval $[\lfloor 0 \rfloor, \lceil 0 \rceil]$
forces $D_i w^{(t)} = 0$, and whenever $D_i u > 0$, $\lfloor D_i u \rfloor \ge 0$
gives $D_i w^{(t)} \ge 0$; thus $V$ always lies in the support face of $u$
inside $K$.
\end{proof}

\statementspace[6]
\begin{lemma}[Bounding a linear form on a real packing]\label{lem:round}
Assume the hypotheses of \cref{thm:mass}, allowing the slightly more general
query condition $z \in K$, $\|M_0 z\|_\infty \le 2$, and $Lz \le 2$. Let
$s \in K$ satisfy $Ds \le Dz$. Suppose that on the support face of $s$, a
nonnegative linear form $h'$ satisfies $h' r = 0$ on every neutral ray $r$,
$h' r \le b$ on every charged ray $r$, and coincides on that face with a
linear combination of rows of $M_0$ whose absolute coefficients sum to at most
$a$ (for fixed constants $a, b > 0$). Then
\[
  h' s \le \frac{100}{6}\,(b R_I + 6a),
\]
where $R_I$ is the absolute constant from \cref{thm:integral}.
\end{lemma}

\begin{proof}
First note that every ray $r$ of $K$ with $\gamma r \equiv 2 \pmod 3$
automatically belongs to $Q_3$ (as $Dr$ is binary and every entry of $Fr$
lies in $\{-1/3, 2/3\}$), so by the hypothesis of \cref{thm:mass} it must
satisfy $Lr > 1$.

Apply \cref{lem:random-round} separately to $s/100$ and to $(z - s)/100$
(both lie in $K$ since $Ds \le Dz$). In each case choose a deterministic
realization $V \in K \cap \Z^n$ (in the support face of $s$) and
$T \in K \cap \Z^n$ (in the support face of $z - s$) whose loss does not
exceed its expectation:
\[
  LV \le \frac{6}{100} Ls, \qquad LT \le \frac{6}{100} L(z - s).
\]
Consider the integral vector $W = V + T \in K \cap \Z^n$. Its loss satisfies
\[
  LW \le \frac{6}{100} Lz \le \frac{12}{100} < 1,
\]
and by the triangle inequality,
\[
  \|M_0 W\|_\infty \le \|M_0(V - \tfrac{6}{100}s)\|_\infty
    + \|M_0(T - \tfrac{6}{100}(z - s))\|_\infty
    + \frac{6}{100} \|M_0 z\|_\infty
    \le 6 + 6 + \frac{12}{100} < 13.
\]
We claim that the support face of $W$ contains no integral point
$w \in Q_3 \cap \Z^n$ with $\gamma w \equiv 2 \pmod 3$. Indeed, for every
position $D_i$, if $D_i W = 0$ then $D_i w = 0$ (as $w$ lies in the support
face of $W$), while if $D_i W > 0$ then $D_i W \ge 1 \ge D_i w$ (by
integrality of $DW$ and $w \in Q_3$). Thus $Dw \le DW$, and because $L$ is
nonnegative on $K$ (hence a nonnegative combination of rows of $D$), we get
$Lw \le LW < 1$, which contradicts the hypothesis of \cref{thm:mass}.

Concatenating integral ray decompositions of $V$ and $T$ yields an integral
ray decomposition of $W$. By \cref{thm:integral}, at most $R_I$ summands in
this decomposition are charged; in particular, the decomposition of $V$ uses
at most $R_I$ charged rays (all in the support face of $s$), so
$h' V \le b R_I$. On the other hand, expressing $h'$ on the support face of
$s$ as a combination of rows of $M_0$ with $\ell_1$-norm at most $a$ gives
\[
  \Bigl|h' V - \frac{6}{100}\, h' s\Bigr|
  \le a\, \|M_0(V - \tfrac{6}{100} s)\|_\infty \le 6a.
\]
Therefore $\frac{6}{100} h' s \le h' V + 6a \le b R_I + 6a$, which gives the
stated bound.
\end{proof}

We also record an LP-rounding deletion tool on TU cones that turns a
relaxed linear lower bound into exact nonnegativity at controlled cost on a
test vector $V$ (which need not belong to the cone).

\statementspace[6]
\begin{lemma}[Finite-form position deletion]\label{lem:delete}
Let $D' \in \Z^{m' \times n'}$ be a TU matrix containing $I_{n'}$, with
pointed cone $K' = \{y \in \R^{n'} : D' y \ge 0\}$, and let
$Z_{\mathrm{old}} \subseteq \{1, \dots, m'\}$ be a distinguished set of rows.
Let $V \in \R^{n'}$ satisfy $D'_i V \ge 0$ for every $i \in Z_{\mathrm{old}}$
($V$ need not lie in $K'$). Suppose $\varphi \in \Z^{1 \times n'}$ is an
integral linear form satisfying
\[
  \varphi + \psi \ge 0 \qquad \text{on } K'
\]
for some nonnegative linear combination $\psi = \sum_{i \in Z_{\mathrm{old}}}
\beta_i D'_i$ ($\beta_i \ge 0$). Then there exists a subset
$S_{\mathrm{del}} \subseteq Z_{\mathrm{old}}$ such that
\[
  \varphi \ge 0 \quad \text{on } K' \cap \{y : D'_i y = 0 \text{ for all } i \in S_{\mathrm{del}}\},
  \qquad \text{and} \qquad
  \sum_{i \in S_{\mathrm{del}}} D'_i V \le \psi V.
\]
\end{lemma}

\begin{proof}
Consider the linear program in variables $\alpha^+ \in \R_{\ge 0}^{m'}$ and
$\alpha^- \in \R_{\ge 0}^{Z_{\mathrm{old}}}$:
\[
  \min\Biggl\{\sum_{i \in Z_{\mathrm{old}}} (D'_i V)\, \alpha^-_i :
              (\alpha^+)^\top D' - \sum_{i \in Z_{\mathrm{old}}} \alpha^-_i D'_i = \varphi,\
              \alpha^+ \ge 0,\ \alpha^- \ge 0\Biggr\}.
\]
Because $\varphi + \psi \ge 0$ on $K'$, Farkas' lemma provides
$\alpha^+ \in \R_{\ge 0}^{m'}$ with $(\alpha^+)^\top D' = \varphi + \psi$;
taking $\alpha^- = \beta \ge 0$ gives a feasible solution of objective value
$\psi V$. Since all weights $D'_i V$ ($i \in Z_{\mathrm{old}}$) are
nonnegative and all variables are nonnegative, the feasible polyhedron is
pointed and the objective is bounded below by $0$, so an optimal vertex
$(\alpha^+, \alpha^-)$ exists. The constraint matrix
$[(D')^\top\ -(D'_{Z_{\mathrm{old}}})^\top]$ is TU (obtained by duplicating
and negating columns of $(D')^\top$) and the right-hand side $\varphi^\top$ is
integral, so by \cite[Theorem~19.1]{Schrijver} the optimal vertex
$(\alpha^+, \alpha^-)$ is integral.

Set $S_{\mathrm{del}} = \{i \in Z_{\mathrm{old}} : \alpha^-_i \ge 1\}$. On the
face where $D'_i y = 0$ for all $i \in S_{\mathrm{del}}$, every term carrying
$\alpha^-_i > 0$ vanishes, leaving $\varphi y = (\alpha^+)^\top D' y \ge 0$.
Because $\alpha^-_i \ge 1$ on $S_{\mathrm{del}}$ and $D'_i V \ge 0$ throughout
$Z_{\mathrm{old}}$,
\[
  \sum_{i \in S_{\mathrm{del}}} D'_i V
  \le \sum_{i \in Z_{\mathrm{old}}} (D'_i V)\, \alpha^-_i
  \le \psi V,
\]
completing the proof.
\end{proof}

\subsection{Rainbow coloring of marked coordinates}\label{sub:rainbow}

In the remainder of this section we work inside a general TU kernel $V$ (with
nonnegative cone $C = V_{\ge 0}$). A \emph{price} is a linear form nonnegative
on $C$; by duality it admits a nonnegative representation in the coordinates
of $V$. Write $X$ for a chosen collection of \emph{marked positions} (allowing
copies of the same position as separate equal coordinates) and $s = \sum X_i$
for their sum. Throughout \cref{sub:rainbow,sub:select}, we assume $|sq| \le 3$
for every signed circuit $q$ of $V$. In position coordinates, a positive
circuit of $V$ is the same as a primitive integral extreme ray of $C$.

\statementspace[6]
\begin{lemma}[Rainbow coloring of marked coordinates]\label{lem:rainbow}
Fix $p \in \{2, 3\}$ and let $V$ be a TU kernel with marked positions summing
to $s$ such that $|sq| \le 3$ on every circuit $q$ of $V$. Set
$\delta = 10^{-7}$. If a price $c$ satisfies $cq \ge 1$ for every positive
circuit $q$ of $V$ with $sq \not\equiv 0 \pmod p$, then the marked positions
can be colored with $p$ colors so that every positive circuit $q$ of $V$ with
$sq = p$ and $cq < \delta$ uses all $p$ colors.
\end{lemma}

\begin{proof}
Fix to zero and discard every coordinate that vanishes identically on
$C = V_{\ge 0}$. The surviving coordinates admit a strictly positive vector in
$C$ (obtained by summing one nonnegative witness per coordinate); we repeat
this convention whenever further coordinates are fixed to zero.

Set $M_1 = 10^6$. Choose multipliers $\lambda_i \in [0, 1]$ on the marked
positions minimizing $\sum_i \lambda_i$ subject to the condition that
\[
  d = c + \frac{\lambda X - s}{M_1} \ge 0 \qquad \text{on } C.
\]
The choice $\lambda = \mathbf{1}$ is feasible (giving $d = c \ge 0$), so a
minimizer exists. Let $U$ be the support of the face $\{v \in C : dv = 0\}$.
Every positive circuit $q$ supported in $U$ satisfies $dq = 0$, hence
$sq \equiv 0 \pmod p$ (otherwise $cq \ge 1$ while $sq \le 3$ would give
$dq \ge 1 - 3/M_1 > 0$). Moreover, every marked position $i \notin U$ has
$\lambda_i = 0$: otherwise decreasing $\lambda_i$ slightly would preserve
$dq \ge 0$ on all finitely many positive circuits of $C$ (every positive
circuit using $i$ has $dq > 0$). Consequently, any positive circuit $q$ using
at least one marked position outside $U$ satisfies
\[
  0 \le dq \le cq - \frac{1}{M_1} \implies cq \ge \frac{1}{M_1} > \delta.
\]
Thus we only need to color the marked positions inside $U$ (coloring outside
marks arbitrarily).

Fix all outside marks to zero, discard coordinates forced to zero on $C$, and
project $V$ away from $U$ to $V_1 = V|_{U^c}$. Because $U$ is the support of a
nonnegative vector in $C$ (the sum of witnesses on the face $d = 0$) on which
$d = 0$ and $s \equiv 0 \pmod p$, both the price $d$ and the character
$s \bmod p$ descend to $V_1$ by \cref{lem:tu-basics}(c). Every charged
positive circuit $q_1$ of $V_1$ lifts to a positive circuit $q$ of $V$
(\cref{lem:tu-basics}(d)), which is charged and satisfies
$d q_1 = d q = cq + (\lambda X - s)q / M_1 \ge 1 - 3/M_1$.

Decompose $V_1$ into connected components (\cref{lem:tu-basics}(e)) and absorb
every component of $V_1$ with trivial character into the internal coordinates
(deleting its coordinates from the exterior set $E'$). The enlarged internal
space still has character $0$ modulo $p$ and still admits a strictly positive
vector (take the projection of a strictly positive vector of $C$ onto the
absorbed components, lift it through $U$, and add a sufficiently large
strictly positive vector supported on $U$). On the surviving exterior space
$V_{E'}$, every connected component is working, and the restriction $b_{E'}$
of $d$ to $V_{E'}$ is a nonnegative price paying at least
$\beta_0 = 1 - 3/M_1$ on every charged positive circuit.

Finally, project away all unmarked internal positions (each has coefficient
$0$ in $s$, preserving $|sq| \le 3$ on all circuits). The surviving internal
positions $I$ are precisely the marked positions inside $U$, and the gain is
$\ell(v) = \mathbf{1}^\top v_I$ (with $r_{E'} = 0$ and $J = \varnothing$).
Since $216 \delta = 2.16 \cdot 10^{-5} < 1 - 3 \cdot 10^{-6} = \beta_0$, all
four conditions (C1)--(C4) of \cref{sub:rep-coloring} hold with
$\delta_0 = \delta$. Applying \cref{prop:coloring-switch}(a) produces a valid
$p$-coloring of $I$ whose color forms $G_1, \dots, G_p$ vanish on every
positive circuit of $V_{E'}$ costing less than $\delta$ under $b_{E'}$.

Now let $q$ be any positive circuit of $V$ with $sq = p$ and $cq < \delta$.
Then $q$ uses only marks in $I$. Its projection $q_{E'}$ to $V_{E'}$ satisfies
$b_{E'} q_{E'} \le d q \le c q < \delta$ (since $\lambda_i \le 1$ implies
$d \le c$ on $C$, and the dropped components had nonnegative $d$-price).
Decomposing $q_{E'}$ integrally into positive circuits of $V_{E'}$, every
summand costs less than $\delta$ and is therefore annihilated by every $G_i$.
Hence $G_i(q) = 0$ for all $i = 1, \dots, p$ (including when $q_{E'} = 0$). By
\eqref{eq:color-forms}, $p \sum_{e \in I_i} q_e = sq = p$, so $q$ uses each
of the $p$ colors once.
\end{proof}

\subsection{Locally bipartite pair graphs and color-class selection}\label{sub:select}

To extract large batches whose marked circuits are all expensive inside a
single color class, we combine \cref{lem:rainbow} with a local bipartiteness
property of cheap pair graphs and Alon's independence-number bound.

\statementspace[6]
\begin{lemma}[No triple of neighbors of one mark]\label{lem:neighbors}
Let $V$ be a TU kernel with marked positions summing to $s$ such that
$|sq| \le 3$ on all circuits of $V$, and suppose no positive circuit of $V$
meets exactly $1$ mark. Form a graph on the marks by joining two marks
whenever some positive circuit of $V$ has those two marks as its exact mark
support. Then no positive circuit of $V$ has as its $3$ marks three neighbors
of a single mark $i$.
\end{lemma}

The proof of \cref{lem:neighbors} reduces to \cref{lem:clique} on a projected
TU cone and is given in \cref{app:neighbors}.

\statementspace[6]
\begin{corollary}[Bipartite neighborhoods]\label{cor:neighbors}
Let $V$ be a TU kernel with marked positions summing to $s$ ($|sq| \le 3$ on
circuits), and let $\pi$ be a price paying at least $10^{30}$ on every
$1$-mark positive circuit. Form the graph on the marks joining two marks
whenever some positive circuit on that pair has $\pi q < 10^{17}$. Then the
neighborhood of every mark is bipartite.
\end{corollary}

\begin{proof}
Fix a mark $i$, and let $N(i)$ be its neighborhood. No positive circuit with
$3$ marks all in $N(i)$ can have price below $10^{25}$: otherwise, restricting
to the coordinate support of that $3$-mark circuit together with the three
witnessing pair circuits (each costing $< 10^{17}$), every positive circuit
on this support costs at most the sum of their prices
($< 10^{25} + 3 \cdot 10^{17} < 10^{30}$), so no $1$-mark positive circuit
exists on this support, contradicting \cref{lem:neighbors}.

Now fix all marks outside $N(i)$ to zero, and apply \cref{lem:rainbow} with
$p = 2$ and rescaled price $c = \pi / 10^{25}$ (every odd-mark positive
circuit has $1$ or $3$ marks, hence pays at least $10^{25}$ under $\pi$ and at
least $1$ under $c$). Since $10^{17} / 10^{25} = 10^{-8} < 10^{-7} = \delta$,
\cref{lem:rainbow} $2$-colors $N(i)$ so that every edge of $N(i)$ uses both
colors, proving that $N(i)$ is bipartite.
\end{proof}

To extract large independent sets from graphs with bipartite neighborhoods,
we apply Alon's bound for locally $r$-colorable graphs~\cite{Alon1996}.

\statementspace[6]
\begin{lemma}[Independent sets in locally bipartite graphs]\label{lem:count}
Every $m$-vertex graph in which the neighborhood of each vertex is bipartite
contains an independent set of size $\Omega\bigl(\sqrt{m \log(2m)}\bigr)$.
\end{lemma}

\begin{proof}
Let $G$ be an $m$-vertex graph whose open neighborhoods $N(v)$ are all
bipartite (hence $2$-colorable), with average degree $t$ and independence
number $\alpha = \alpha(G)$. Because each $N(v)$ contains an independent set
of size at least $\deg(v)/2$, we have $t \le \max_v \deg(v) \le 2\alpha$. If
$t \le m^{1/3}$, Tur\'an's bound gives
$\alpha \ge m/(t + 1) \ge m/(m^{1/3} + 1) = \Omega(m^{2/3})$. Otherwise
$t > m^{1/3} \ge 1$, so Alon \cite[Theorem~1.1]{Alon1996} (with $r = 2$)
yields an absolute constant $c > 0$ such that
\[
  \alpha \ge c\,\frac{m \log t}{t} \ge c\,\frac{m \cdot \tfrac13 \log m}{2\alpha},
\]
and hence $\alpha \ge \sqrt{\frac{c}{6}\, m \log m} = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$.
\end{proof}

\statementspace[6]
\begin{lemma}[Color-class selection for marked circuits]\label{lem:color-select}
Let $V$ be a TU kernel with marked positions summing to $s$ such that
$|sq| \le 3$ on every signed circuit $q$ of $V$, and let $c$ be a price on
$C = V_{\ge 0}$ satisfying $cq > 1$ for every $1$-mark positive circuit $q$ of
$V$. Set $\eta = 10^{-20}$. Given any nonempty multiset $\mathcal{L}$ of $m$
entries (allowing repetitions), each equipped with a designated mark $i(e)$
among the marked positions, one can extract a sublist
$\mathcal{A} \subseteq \mathcal{L}$ of size
$a = |\mathcal{A}| = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$ (at least $1$) and a
set $J$ of marked positions containing $\{i(e) : e \in \mathcal{A}\}$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item no $2$-mark positive circuit $q$ of $V$ with $cq < 10^{-13}$ has both of
  its marks in $J$; and
\item every positive circuit $q$ of $V$ whose mark support is nonempty and
  contained in $J$ satisfies $cq \ge \eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Form the graph $G$ on the marked positions joining two marks whenever some
$2$-mark positive circuit $q$ of $V$ with those two marks as its exact mark
support satisfies $cq < 10^{-13}$. Setting $\pi = 10^{30} c$, every $1$-mark
positive circuit satisfies $\pi q > 10^{30}$, and the edge condition in $G$ is
precisely $\pi q < 10^{17}$. By \cref{cor:neighbors}, the neighborhood of
every mark in $G$ is bipartite.

Build a graph $G_{\mathcal{L}}$ on the $m$ entries of $\mathcal{L}$ by joining
two entries $e, e'$ whenever their designated marks $i(e), i(e')$ are adjacent
in $G$ (entries sharing the same designated mark are not joined). Copying a
$2$-coloring of any mark neighborhood in $G$ onto duplicate entries shows that
every vertex neighborhood in $G_{\mathcal{L}}$ is bipartite. By
\cref{lem:count}, $G_{\mathcal{L}}$ contains an independent sublist
$\mathcal{L}_0 \subseteq \mathcal{L}$ of size
$\Omega\bigl(\sqrt{m \log(2m)}\bigr)$. Let $J_0 = \{i(e) : e \in \mathcal{L}_0\}$
be the set of designated mark identities occurring in $\mathcal{L}_0$; then
$J_0$ is independent in $G$, so every $2$-mark positive circuit of $V$ with
both marks in $J_0$ satisfies $cq \ge 10^{-13}$.

Temporarily fix all marks outside $J_0$ to zero, obtaining a restricted TU
kernel on which the remaining mark sum still equals $s$ and hence obeys
$|sq| \le 3$ on all signed circuits. Every positive circuit $q$ of this
restricted kernel with $sq \not\equiv 0 \pmod 3$ has $sq \in \{1, 2\}$ and
therefore satisfies $10^{13} cq \ge 1$. Applying \cref{lem:rainbow} with
$p = 3$ and rescaled price $c_1 = 10^{13} c$ yields a $3$-coloring of $J_0$
such that every $3$-mark positive circuit $q$ supported on $J_0$ with
$c_1 q < \delta = 10^{-7}$ (that is, $cq < 10^{-20} = \eta$) uses all $3$
colors.

Partition $\mathcal{L}_0$ according to the color of $i(e)$, let
$\mathcal{A} \subseteq \mathcal{L}_0$ be a largest color class, and let
$J \subseteq J_0$ be its set of designated marks. Then
$a = |\mathcal{A}| \ge |\mathcal{L}_0|/3 = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$
(and $a \ge 1$ whenever $m \ge 1$). Property~(a) holds because
$J \subseteq J_0$ is independent in $G$. For~(b), let $q$ be any positive
circuit of $V$ with $1 \le sq \le 3$ and mark support contained in $J$: if
$sq = 1$, then $cq > 1 > \eta$; if $sq = 2$, then $cq \ge 10^{-13} > \eta$ by
part~(a); and if $sq = 3$, then $q$ lies in the $J_0$-restricted kernel and is
monochromatic in the $3$-coloring, so $cq \ge \eta$.
\end{proof}

\subsection{Dyadic batched rounding from good batches}\label{sub:dyadic}

We now return to the matrix setting of \cref{thm:mass} and prove a single
qualitative dyadic rounding bound that handles both negative gains
(\cref{thm:negative}) and inexpensive height-$1$ vertices
(\cref{lem:heightone}).

\statementspace[6]
\begin{lemma}[Dyadic batched rounding]\label{lem:dyadic}
Under the hypotheses of \cref{thm:mass}, let $\eps_0 \in (0, 1]$, let $K_0$ be
a position face of $K$, and let $h' = \pm 3 F_1$ be nonnegative on $K_0$, with
target entry height $q_0 = 2$ if $h' = -3 F_1$ and $q_0 = 1$ if $h' = 3 F_1$.
Call a nonempty multiset $\mathcal{B}$ of rays $r$ of $K_0$ with $h' r = q_0$
and $Lr \le \eps_0$ a \emph{good batch} if every ray $r$ on the support face
of $\mathcal{B}$ inside $K$ satisfies $h' r \in \{0, q_0\}$.

Suppose there exists an absolute constant $c_0 > 0$ such that from every
nonempty multiset $\mathcal{L}$ of $m$ rays $r$ of $K_0$ with $h' r = q_0$ and
$Lr \le \eps_0$ (allowing repetitions), one can extract a good batch
$\mathcal{B} \subseteq \mathcal{L}$ of size
$|\mathcal{B}| \ge c_0 \sqrt{m \log(2m)}$. Then every packing $Y$ below $z$
consisting of rays of $K_0$ with $h' r = q_0$ has weight bounded by a constant
depending only on $c_0$, $\eps_0$, and $R_I$.
\end{lemma}

\begin{proof}
Let $Y$ be a packing below $z$ consisting of rays of $K_0$ with $h' r = q_0$.
Because $LY \le Lz \le 2$, discarding all rays in $Y$ with $Lr > \eps_0$ loses
weight at most $2/\eps_0$. It therefore suffices to bound the weight of the
remaining packing $Y_0$, whose rays all satisfy $Lr \le \eps_0$.

Let $T = 2^a$ be any power of two smaller than the weight of $Y_0$; we show
that $T$ is bounded by a constant depending only on $c_0$, $\eps_0$, and $R_I$.
Select a sub-packing of $Y_0$ of total weight exactly $T$ (splitting one
coefficient if needed), and pick a dyadic scale $d_0 = 2^{-k_0} < 1/T$ small
enough that rounding every coefficient in this sub-packing down to an integer
multiple of $d_0$ loses total weight at most $1$. Represent the rounded
sub-packing as a multiset $\mathcal{L}$ of copies of rays of $K_0$ with
$h' r = q_0$ and $Lr \le \eps_0$, each carrying weight $d = d_0$, and place
the remainder
\[
  r_{\mathrm{res}} = z - d \sum_{q \in \mathcal{L}} q \in K
\]
into a \emph{reserve}. Initially the current total vector
$z_{\mathrm{curr}} = d \sum_{q \in \mathcal{L}} q + r_{\mathrm{res}}$ equals
$z$ (so $\|M_0 z_{\mathrm{curr}}\|_\infty \le 1$ and $L z_{\mathrm{curr}} \le 2$),
and the list weight $d|\mathcal{L}|$ lies in $[T - 1, T]$.

We iteratively double the per-entry weight across the dyadic scales
$d = d_0, 2d_0, \dots, 1/T$, maintaining a multiset $\mathcal{L}$ of rays of
$K_0$ with $h' r = q_0$ and $Lr \le \eps_0$ (of weight $d|\mathcal{L}| \le T$)
and a reserve $r_{\mathrm{res}} \in K$. At each scale $d < 1/T$, initialize an
empty next-scale list $\mathcal{L}_{\mathrm{next}}$ (whose entries carry
weight $2d$) and repeat until $\mathcal{L}$ is empty:
\begin{enumerate}
\item Let $m = |\mathcal{L}| \ge 1$. Extract a good batch
  $\mathcal{B} \subseteq \mathcal{L}$ of size
  $k = |\mathcal{B}| \ge c_0 \sqrt{m \log(2m)}$ (at least $1$), and remove
  $\mathcal{B}$ from $\mathcal{L}$.
\item Let $U = \sum_{q \in \mathcal{B}} q \in K_0$ be the unweighted sum of
  the removed batch. Apply \cref{lem:random-round} to $U/12$ (giving
  expectation $U/2$), and choose a deterministic integral vector
  $w \in K \cap \Z^n$ in the support face of $U$ inside $K$ with
  $Lw \le \frac12 LU$ and $\|M_0(w - U/2)\|_\infty \le 6$.
\item Decompose $w$ integrally into rays on the support face of $U$ (which is
  contained in $K_0$). Because $\mathcal{B}$ is a good batch, every summand
  ray $r'$ satisfies $h' r' \in \{0, q_0\}$. Permanently add $2d$ times the
  sum of all neutral summands ($h' r' = 0$) and all newly expensive summands
  ($h' r' = q_0$ with $Lr' > \eps_0$) to the reserve $r_{\mathrm{res}}$, and
  append every remaining cheap summand ($h' r' = q_0$ and $Lr' \le \eps_0$) to
  $\mathcal{L}_{\mathrm{next}}$ (with weight $2d$).
\end{enumerate}

Track the changes during a single batch step:
\begin{itemize}
\item The total vector
  $z_{\mathrm{curr}} = d \sum_{q \in \mathcal{L}} q
    + 2d \sum_{q \in \mathcal{L}_{\mathrm{next}}} q + r_{\mathrm{res}}$
  changes by $2dw - dU = 2d(w - U/2)$, so its row values change by at most
  $12d$ in maximum norm, while its loss changes by $2d Lw - d LU \le 0$. In
  particular, $L z_{\mathrm{curr}} \le Lz \le 2$ holds throughout.
\item Let $k_{\mathrm{out}}$ be the number of summands of $w$ with
  $h' r' = q_0$, and let $k_{\mathrm{exp}}$ be the number among them with
  $Lr' > \eps_0$. Then $h' w = q_0 k_{\mathrm{out}}$ and $h' U = q_0 k$.
  Because $h' = \pm 3 F_1$ is three times a row of $M_0$,
  \[
    \bigl|2d k_{\mathrm{out}} - dk\bigr|
    = \frac{2d}{q_0}\bigl|h'(w - U/2)\bigr|
    = \frac{6d}{q_0}\bigl|F_1(w - U/2)\bigr|
    \le \frac{36d}{q_0} \le 36d.
  \]
  Hence the combined list weight
  $W = d|\mathcal{L}| + 2d|\mathcal{L}_{\mathrm{next}}|$ decreases by
  $dk - 2d(k_{\mathrm{out}} - k_{\mathrm{exp}}) \le 36d + 2d k_{\mathrm{exp}}$.
  Therefore the weight deficit $\operatorname{def} = \max(0, T - W)$ below $T$
  increases by at most $36d + 2d k_{\mathrm{exp}}$.
\end{itemize}
Once $\mathcal{L}$ becomes empty, if $2d|\mathcal{L}_{\mathrm{next}}| > T$,
move excess entries from $\mathcal{L}_{\mathrm{next}}$ permanently into
$r_{\mathrm{res}}$ until the list weight equals $T$ (possible because $2d$
divides $1/T$ and hence divides $T$); this leaves $z_{\mathrm{curr}}$
unchanged and keeps $\operatorname{def} = 0$. Replace $\mathcal{L}$ by
$\mathcal{L}_{\mathrm{next}}$, set $d \leftarrow 2d$, and continue until
$d = 1/T$.

Because newly expensive rays are moved permanently into $r_{\mathrm{res}}$ and
every term added to $r_{\mathrm{res}}$ lies in $K$ (where $L \ge 0$), the
total weight $\sum 2d k_{\mathrm{exp}}$ of newly expensive rays discarded
across all scales and batches satisfies
\[
  \eps_0 \sum_{\text{all batches}} 2d k_{\mathrm{exp}}
  \le L r_{\mathrm{res}}^{\mathrm{final}}
  \le L z_{\mathrm{curr}}^{\mathrm{final}}
  \le 2,
\]
so the cumulative discarded expensive weight is at most $2/\eps_0$.

Next count the batch steps at a single scale $d < 1/T$, where initially
$m = |\mathcal{L}| \le T/d$. While $m \ge T$, each step removes at least
$c_0 \sqrt{m \log(2T)}$ entries, decreasing $\sqrt{m}$ by at least
$\frac{k}{2\sqrt{m}} \ge \frac{c_0}{2}\sqrt{\log(2T)}$; hence at most
$O\bigl(\sqrt{T/d}/\sqrt{\log(2T)}\bigr)$ steps bring $m$ below $T$. Once
$m < T$, each step decreases $\sqrt{m}$ by at least
$\frac{c_0}{2}\sqrt{\log 2}$, taking at most $O(\sqrt{T})$ further steps.
Because $d \le 1/(2T)$ implies $\sqrt{T/d} \ge \sqrt{2}\, T$, the second
phase is absorbed into $O\bigl(\sqrt{T/d}/\sqrt{\log(2T)}\bigr)$ (with
implied constant depending only on $c_0$).

Summing the per-step row error $12d$ and pre-discard weight error $36d$ over
all dyadic scales $d = 2^{-k} \le 1/(2T)$ gives
\[
  O\Biggl(\sum_{d = 2^{-k} \le 1/(2T)} d \cdot \frac{\sqrt{T/d}}{\sqrt{\log(2T)}}\Biggr)
  = O\Biggl(\sum_{d = 2^{-k} \le 1/(2T)} \frac{\sqrt{Td}}{\sqrt{\log(2T)}}\Biggr)
  = O\biggl(\frac{1}{\sqrt{\log(2T)}}\biggr).
\]
Consequently, upon reaching scale $d = 1/T$, the final vector
$z_{\mathrm{final}} = z_{\mathrm{curr}} \in K$ satisfies
$\|M_0 z_{\mathrm{final}}\|_\infty \le 1 + O(1/\sqrt{\log(2T)})$ and
$L z_{\mathrm{final}} \le 2$, while the final list weight satisfies
\[
  \frac{|\mathcal{L}_{\mathrm{final}}|}{T}
  \ge T - 1 - \frac{2}{\eps_0} - O\biggl(\frac{1}{\sqrt{\log(2T)}}\biggr).
\]
If $T$ exceeds a sufficiently large constant depending only on $c_0$ and
$\eps_0$, then $\|M_0 z_{\mathrm{final}}\|_\infty \le 2$ and
$|\mathcal{L}_{\mathrm{final}}| \ge T^2/2$. Extracting one final good batch
$\mathcal{B}_{\mathrm{final}} \subseteq \mathcal{L}_{\mathrm{final}}$ yields
at least $c_0 \sqrt{(T^2/2)\log(T^2)} = c_0 T \sqrt{\log T}$ entries. Let
$s^* = \frac{1}{T} \sum_{q \in \mathcal{B}_{\mathrm{final}}} q \in K_0$ be
their weighted sum. Then $D s^* \le D z_{\mathrm{final}}$, and on the support
face of $s^*$ inside $K$ every ray $r$ has $h' r \in \{0, q_0\}$: every
neutral ray satisfies $h' r \equiv \pm \gamma r \equiv 0 \pmod 3$, hence
$h' r = 0$ (as $q_0 \in \{1, 2\}$), and every charged ray satisfies
$h' r \le q_0$. Because $h' = \pm 3 F_1$ has $\ell_1$-norm $3$ in rows of
$M_0$, \cref{lem:round} (with $z_{\mathrm{final}}$, $s^*$, $a = 3$, and
$b = q_0$) gives
\[
  q_0 c_0 \sqrt{\log T} \le h' s^* \le \frac{100}{6}\,(q_0 R_I + 18),
\]
bounding $T$ by a constant depending only on $c_0$, $\eps_0$, and $R_I$.
\end{proof}

\section{Negative gains and reduction to one sign}\label{sec:negative}

Fix $h = 3F_1$ as in \cref{sec:round}. Recall that every ray $r$ of residue
$2$ lies in $Q_3$ and hence satisfies $Lr > 1$; consequently, in any packing
below $z$, the total weight on rays of residue $2$ is at most $2$ (since
$Lz \le 2$). The remaining charged rays have residue $1$, hence gain either
$-2$ or $1$.

In this section we first bound packings of gain-$-2$ rays when $h \le 0$ on
their support face by combining \cref{lem:color-select,lem:delete} with the
dyadic batching of \cref{lem:dyadic} (\cref{thm:negative}). We then combine
\cref{thm:negative}, \cref{lem:rainbow}, and \cref{prop:rep-from-split} to
reduce bounding general charged packings to bounding gain-$1$ packings on
faces where $h \ge 0$ (\cref{lem:onesign}).

\subsection{Negative gains via dyadic batching}\label{sub:negative}

\statementspace[6]
\begin{theorem}[Negative gains]\label{thm:negative}
Under the hypotheses of \cref{thm:mass}, let $Y$ be a packing below $z$ in
which every ray has gain $-2$ under $h = 3F_1$, and suppose that $h \le 0$ on
the support face of $Y$. Then the weight of $Y$ is bounded by an absolute
constant. (Rays of residue $2$ are permitted on the support face of $Y$.)
\end{theorem}

\begin{proof}
Let $K_0$ be the support face of $Y$, and set $h' = -h = -3 F_1 \ge 0$ on
$K_0$. Eliminating positions that vanish identically on $K_0$ (via a row basis
of $D$ as in \cref{lem:support}) identifies $K_0$ with a pointed cone
$\{y \in \R^{n'} : D' y \ge 0\}$ where $D'$ is TU and contains $I_{n'}$.
Because $s = h'$ is integral and nonnegative on $K_0$, Farkas' lemma and total
unimodularity represent $s$ as a nonnegative integral combination of rows of
$D'$. Repeating each row by its multiplicity gives a set of marked positions
summing to $s$ on the TU kernel $V = \operatorname{col}(D')$ (with duplicated
mark coordinates), obeying $|sq| = |3 F_1 q| \le 3$ on every signed circuit
$q$ of $V$. Every $1$-mark positive circuit $q$ has gain $-1$ (residue $2$),
hence lies in $Q_3$ and satisfies $Lq > 1$.

Set $\eps_0 = 10^{-24}$ and $\eta = 10^{-20}$. By \cref{lem:dyadic} (with
$q_0 = 2$), it suffices to extract from every nonempty multiset $\mathcal{L}$
of $m$ rays $r$ of $K_0$ with $sr = 2$ and $Lr \le \eps_0$ a good batch
$\mathcal{B} \subseteq \mathcal{L}$ of size $\Omega\bigl(\sqrt{m \log(2m)}\bigr)$
whose support face inside $K$ contains only rays with $sr \in \{0, 2\}$.

Designate one of the two marks of each entry $r \in \mathcal{L}$ as its
distinguished mark, and apply \cref{lem:color-select} on $(V, V_{\ge 0})$ with
price $c = L$. This extracts a sublist $\mathcal{A} \subseteq \mathcal{L}$ of
size $a = |\mathcal{A}| = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$ and a mark set
$J$ such that no $2$-mark positive circuit with $Lq < 10^{-13}$ has both marks
in $J$, and every positive circuit with nonempty mark support contained in $J$
satisfies $Lq \ge \eta$.

Restore all outside marks on the fixed face $K_0$, set $u = X(J)$ (a
nonnegative integral combination of rows of $D'$), and let
$V_{\mathcal{A}} = \sum_{r \in \mathcal{A}} r \in K_0$ be the unweighted sum
of the retained entries. Every $r \in \mathcal{A}$ has $sr = 2$ and
$Lr \le \eps_0 < 10^{-13}$, so its two marks cannot both lie in $J$; since its
distinguished mark lies in $J$, we have $ur = 1$ for every $r \in \mathcal{A}$,
and thus $u V_{\mathcal{A}} = a$ and $L V_{\mathcal{A}} \le a \eps_0$.

We claim that every ray $r$ of $K_0$ satisfies
\[
  sr + \frac{3}{2\eta} Lr \ge \frac{3}{2} ur.
\]
Indeed, this is trivial if $ur = 0$. If $ur > 0$ and $r$ uses at least one
mark outside $J$, then $1 \le ur \le sr - 1$ with $sr \le 3$, which forces
$ur \le \frac23 sr$ and hence $sr \ge \frac32 ur$. If $ur > 0$ and all marks
of $r$ lie in $J$, then $Lr \ge \eta$ and $ur = sr \le 3$, so
$\frac32 ur - sr = \frac12 sr \le \frac32 \le \frac{3}{2\eta} Lr$.

Rewriting this inequality on $K_0$ as
\[
  (s - 2u) + \Bigl(\frac12 u + \frac{3}{2\eta} L\Bigr) \ge 0,
\]
apply \cref{lem:delete} on $K_0$ with all rows of $D'$ in $Z_{\mathrm{old}}$,
test vector $V_{\mathcal{A}}$, integral form $\varphi = s - 2u$, and
$\psi = \frac12 u + \frac{3}{2\eta} L$. We obtain a set $S_{\mathrm{del}}$ of
positions of $K_0$ such that $s - 2u \ge 0$ on
$K'_0 = K_0 \cap \{y : D'_i y = 0 \text{ for all } i \in S_{\mathrm{del}}\}$
and
\[
  \sum_{i \in S_{\mathrm{del}}} D'_i V_{\mathcal{A}}
  \le \frac12 u V_{\mathcal{A}} + \frac{3}{2\eta} L V_{\mathcal{A}}
  \le \Bigl(\frac12 + \frac{3 \eps_0}{2\eta}\Bigr) a
  = \bigl(0.5 + 1.5 \cdot 10^{-4}\bigr) a
  < \frac35 a.
\]
Let $\mathcal{B} \subseteq \mathcal{A}$ consist of the surviving entries
satisfying $D'_i r = 0$ for all $i \in S_{\mathrm{del}}$. Because every
eliminated entry uses at least one row of $S_{\mathrm{del}}$, we lose at most
$\sum_{i \in S_{\mathrm{del}}} D'_i V_{\mathcal{A}} < \frac35 a$ entries, so
$|\mathcal{B}| > \frac25 a = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$.

Every surviving entry $r \in \mathcal{B}$ satisfies $(s - 2u) r = 2 - 2 = 0$,
while $s - 2u \ge 0$ holds throughout $K'_0$. Hence $s - 2u$ vanishes
identically on the support face of $\mathcal{B}$ inside $K$ (which is
contained in $K'_0$). Every ray $r$ on that support face therefore obeys
$sr = 2 ur$; since $0 \le sr \le 3$ and $ur \in \Z_{\ge 0}$, this forces
$sr \in \{0, 2\}$, excluding heights $1$ and $3$. Thus $\mathcal{B}$ is a good
batch, and \cref{lem:dyadic} bounds the weight of $Y$ by an absolute constant.
\end{proof}

\subsection{Reducing general charged packings to nonnegative gains}\label{sub:onesign}

\statementspace[6]
\begin{lemma}[Reduction to nonnegative gains]\label{lem:onesign}
Assume the hypotheses of \cref{thm:mass} and fix $h = 3F_1$. Suppose there is
an absolute constant bounding the weight of every gain-$1$ packing below $z$
whose support face satisfies $h \ge 0$. Then the weight of \emph{every}
charged packing below $z$ is bounded by an absolute constant.
\end{lemma}

\begin{proof}
Restrict to the support face of $z$ (discarding positions vanishing on $z$),
and work in position coordinates $V = \operatorname{col}(D)$ with $x = Dz > 0$
and $C = V_{\ge 0}$. Because rays of residue $2$ have $L > 1$, their total
weight in any packing below $z$ is at most $2$. By \cref{thm:negative} and our
hypothesis, both gain-$-2$ packings on faces where $h \le 0$ and gain-$1$
packings on faces where $h \ge 0$ have uniformly bounded weight (uniformly
over all position faces of $K$). By LP duality, whenever a class of positive
circuits has uniformly bounded packing weight below $x$, there exists a
nonnegative price on $C$ paying at least $1$ on every member of that class
with total cost on $x$ uniformly bounded.

\paragraph{Step 1: Bounding packings with bounded smaller position count.}
Let $h = P - Q$ be \emph{any} representation of $h$ on $V$ as the difference
of two nonnegative integral combinations $P, Q$ of positions (equivalently,
two disjoint sums of position copies). We prove by induction on $k \ge 0$ that
the weight of any charged packing below $z$ all of whose rays $r$ satisfy
$\min(Pr, Qr) \le k$ is bounded by a constant $C_k$ depending only on $k$ (and
uniform over all representations $h = P - Q$).

For $k = 0$, discard rays of residue $2$ (losing weight at most $2$). Every
remaining ray has either $Qr = 0$ (so it lies in the face $Q = 0$, where
$h = P \ge 0$ and it has gain $1$) or $Pr = 0$ (so it lies in the face $P = 0$,
where $h = -Q \le 0$ and it has gain $-2$). Applying the positive-gain
hypothesis on $Q = 0$ and \cref{thm:negative} on $P = 0$ bounds both parts,
settling $k = 0$.

For the inductive step $k \ge 1$, discard rays of residue $2$ and split the
packing into two sub-packings according to whether $hr = 1$ or $hr = -2$;
further split by the exact value of $\min(Pr, Qr) \in \{0, \dots, k\}$. We may
therefore assume that every ray $r$ in the packing has $\min(Pr, Qr) = k$ and
the same fixed gain $g \in \{1, -2\}$, hence fixed values $Pr = m_P$ and
$Qr = m_Q$ with $m_P - m_Q = g \not\equiv 0 \pmod 3$. At least one of
$m_P, m_Q$ is nonzero modulo $3$; without loss of generality, suppose
$m = m_P \not\equiv 0 \pmod 3$ (the case $m_Q \not\equiv 0 \pmod 3$ is
symmetric, swapping $P$ and $Q$ and reversing the sign of $h$).

On the pure face $Q = 0$, we have $h = P \ge 0$, so dualizing the packing LP
$\max\{\sum \lambda_r : \sum \lambda_r r \le x,\ \lambda \ge 0\}$ over charged
rays $r$ lying in $Q = 0$ yields a nonnegative coordinate price
$c_P \in \R_{\ge 0}^{1 \times N}$ on all of $C$ paying at least $1$ on every
charged ray on $Q = 0$ (every positive circuit with $Qr = 0$ and
$Pr \not\equiv 0 \pmod 3$) at bounded cost $c_P x \le B_0$. Because $P$ is a sum of marked positions with
$|Pq| = |hq| \le 3$ on the face $Q = 0$, \cref{lem:rainbow} with $p = 3$ and
price $c_P$ colors the marks of $P$ appearing on $Q = 0$ with $3$ colors so
that every $3$-mark positive circuit on $Q = 0$ with $c_P q < \delta = 10^{-7}$
uses all $3$ colors; color all remaining marks of $P$ arbitrarily. For every ray $r$
in our packing, $Pr = m$, so the average count of the $3$ colors on $r$ is
$m/3$, and hence at least one color occurs at most $\lfloor m/3 \rfloor$ times
on $r$. Passing to the heaviest of the three color classes retains at least
one third of the packing weight, yielding a sub-packing $Y_1$ of total weight
$M$ on which one fixed color $I_1$ of $P$-marks occurs at most
$\lfloor m/3 \rfloor$ times per ray.

Now solve the LP
\[
  \max\bigl\{h v : v, u \in C,\ v + u = Y_1\bigr\},
\]
let $(v, u)$ be an optimal pair, and set $\Delta' = P u + Q v \ge 0$.
Decompose $v$ into positive circuits of $C$:
\begin{itemize}
\item Every summand ray $r$ of $v$ with $Qr \ge 1$ has $Pr = Qr + hr \le
  Qr + 3 \le 4 Qr$, contributing at most $4 Qr$ to $Pv$.
\item Every summand ray $r$ of $v$ with $Qr = 0$ lies in the face $Q = 0$.
  Among these, charged rays and $3$-mark rays with $c_P r \ge \delta$ together
  contribute at most $(3/\delta)\, c_P v \le (3/\delta)\, c_P x = O(1)$ to
  $Pv$. Every remaining $3$-mark ray on $Q = 0$ has $c_P r < \delta$, hence
  uses the fixed color $I_1$ once, so its $P$-value is $3 X(I_1) r$. Summing
  over all such rays gives at most $3 X(I_1) v \le 3 X(I_1) Y_1 \le
  3 \lfloor m/3 \rfloor M$.
\end{itemize}
Adding $Pu$ to $Pv$ and using $\Delta' = Pu + Qv$ gives
\[
  m M = P Y_1 = P u + P v \le P u + 4 Q v + 3 \lfloor m/3 \rfloor M + O(1)
  \le 4 \Delta' + 3 \lfloor m/3 \rfloor M + O(1).
\]
Because $m \not\equiv 0 \pmod 3$, we have $m - 3\lfloor m/3 \rfloor \ge 1$, so
$M \le 4 \Delta' + O(1)$. (If instead $m_Q \not\equiv 0 \pmod 3$, decompose
$u$ and use $Qu \le 4Pu + 3\lfloor m_Q/3 \rfloor M + O(1)$ in the exact same
way.)

Finally, rewrite the maximization above as a box LP: setting
$w = 2v - Y_1 = v - u \in V$ gives $|w| \le Y_1$ and
\[
  hw = h(v - u) = (P - Q)(v - u) = (P + Q) Y_1 - 2(Pu + Qv) = (P + Q) Y_1 - 2\Delta'.
\]
By \eqref{eq:box-dual} and \cref{lem:tu-basics}(a), there is an integral row
$a' = P' - Q'$ (with $P', Q'$ disjoint nonnegative integral combinations of
positions) representing $h$ on $V$ such that
$(P' + Q') Y_1 = |a'| Y_1 = hw = (P + Q) Y_1 - 2\Delta'$.
Because $P' - Q' = P - Q = h$ on $V$, we also have
$(P' - Q') Y_1 = (P - Q) Y_1$; adding and subtracting yields
\[
  P' Y_1 = P Y_1 - \Delta' \qquad \text{and} \qquad Q' Y_1 = Q Y_1 - \Delta'.
\]
Both position counts on $Y_1$ decrease by $\Delta'$. In particular, writing
$Y_1 = \sum \lambda_r r$, let $S_< = \{r : \min(P' r, Q' r) < k\}$. For every
ray $r \notin S_<$, we have $\min(P' r, Q' r) \ge k = \min(Pr, Qr)$; since
$P' r - Q' r = Pr - Qr$, both $P' r \ge Pr$ and $Q' r \ge Qr$ hold for
$r \notin S_<$, while for $r \in S_<$ we have $Pr - P' r \le k$ (if
$Pr = k$) or $Qr - Q' r \le k$ (if $Qr = k$). Therefore
\[
  \Delta' = \min(P Y_1 - P' Y_1,\ Q Y_1 - Q' Y_1) \le k \sum_{r \in S_<} \lambda_r.
\]
By the inductive hypothesis applied to the new representation $h = P' - Q'$,
$\sum_{r \in S_<} \lambda_r \le C_{k-1}$. Hence $\Delta' \le k C_{k-1}$,
which gives $M \le 4 k C_{k-1} + O(1)$, completing the induction.

\paragraph{Step 2: Passing to \cref{prop:rep-from-split}.}
Consider the auxiliary LP
\[
  \max\Biggl\{h(y - u) + 30 \sum_q \lambda_q : y, u \in C,\ \lambda_q \ge 0,\
              y + u + \sum_q \lambda_q q = x\Biggr\},
\]
where $q$ ranges over all charged positive circuits of $V$. The feasible
region is nonempty ($y = x, u = 0, \lambda = 0$) and compact, so an optimal
solution $(y, u, \lambda)$ exists. Its dual minimizes $b_0 x$ over
unrestricted rows $b_0 \in \R^{1 \times N}$ satisfying $b_0 q \ge 30$ on all
charged positive circuits $q$ and $b_0 \ge \pm h$ on $C$. Representing
$b_0 - h$ and $b_0 + h$ on $C$ by nonnegative coordinate rows $\alpha, \beta$
and setting
\[
  b = \frac{\alpha + \beta}{2} \in \R_{\ge 0}^{1 \times N}, \qquad
  a = \frac{\beta - \alpha}{2} \in \R^{1 \times N},
\]
we obtain $|a| \le b$ entrywise, $b|_V = b_0|_V$ (so $bq \ge 30$ on every
charged positive circuit), and $a|_V = h|_V$. By complementary slackness at
the optimal $(y, u, \lambda)$,
\[
  a_i = b_i \ \text{on } \supp(y), \qquad
  a_i = -b_i \ \text{on } \supp(u), \qquad
  bq = 30 \ \text{whenever } \lambda_q > 0.
\]
Let $M = \sum_q \lambda_q$. We claim that $M$ is bounded by an absolute
constant. Consider the polyhedron $P_a$ of all rows $r \in \R^{1 \times N}$
representing $h$ on $V$ whose coordinates weakly match the signs of $a$
($r_i = 0$ if $a_i = 0$, $r_i \ge 0$ if $a_i > 0$, $r_i \le 0$ if $a_i < 0$).
Because $P_a$ lies in a single orthant, it is pointed; by the Minkowski--Weyl
theorem, $a = \sum_t p_t r^{(t)} + d$ for a convex combination of vertices
$r^{(t)}$ of $P_a$ and a recession vector $d$ sharing the weak signs of $a$.
Every vertex $r^{(t)}$ has linearly independent support on $V$ and is therefore
integral by \cref{lem:tu-basics}(a). Defining a random integral row $r$ equal
to $r^{(t)}$ with probability $p_t$, the common weak signs yield
$\mathbb{E}[|r|] = \sum_t p_t |r^{(t)}| = |a| - |d| \le |a| \le b$
coordinatewise.

For every charged ray $q$ with $\lambda_q > 0$,
$\mathbb{E}[|r| q] \le bq = 30$. By linearity of expectation and Markov's
inequality,
\[
  \mathbb{E}\Biggl[\sum_{q:\, |r|q > 60} \lambda_q\Biggr]
  \le \frac{1}{60}\, \mathbb{E}\Biggl[\sum_q \lambda_q |r| q\Biggr]
  \le \frac{30 M}{60} = \frac{M}{2}.
\]
Hence there exists a deterministic integral row $r = P - Q$ representing $h$
on $V$ for which the sub-packing of rays $q$ with $(P + Q)q = |r|q \le 60$
(in particular, $\min(Pq, Qq) \le 30$) has total weight at least $M/2$. By
Step~1 with $k = 30$, $M/2 \le C_{30}$, so $M \le 2 C_{30}$ is bounded by an
absolute constant.

Finally, on the exterior set $E = (\supp(y) \cup \supp(u))^c$, we have
\[
  b_E x_E \le b(x - y - u) = b\Bigl(\sum_q \lambda_q q\Bigr) = 30 M.
\]
All hypotheses of \cref{prop:rep-from-split} hold with $z_{\text{split}} = u$
and $W_0 = M$, yielding an integral row $a^* \in \Z^{1 \times N}$ congruent
to $h \bmod 3$ on $V \cap \Z^N$ with $|a^*| x \le 1170 M$. Because every
charged positive circuit $q$ satisfies $a^* q \not\equiv 0 \pmod 3$, it
satisfies $|a^*| q \ge 1$. Therefore the weight of \emph{every} charged
packing below $z$ is at most $|a^*| x \le 1170 M \le 2340 C_{30}$.
\end{proof}

\section{Positive gains and completion of the proof}\label{sec:positive}

By \cref{lem:onesign}, to complete the proof of \cref{thm:mass} it remains to
bound the weight of any packing $Y$ below $z$ consisting of rays of gain $1$
under $h = 3F_1$ when $h \ge 0$ on the support face of $Y$.

\statementspace[6]
\begin{theorem}[Positive gains]\label{thm:positive}
Under the hypotheses of \cref{thm:mass}, let $Y$ be a packing below $z$ such
that every ray $r$ in $Y$ satisfies $hr = 1$ (where $h = 3F_1$), and suppose
that $h \ge 0$ on the support face of $Y$. Then the weight of $Y$ is bounded
by an absolute constant.
\end{theorem}

The main challenge is that changing the origin to a new vertex $v$ can
introduce tight inequalities that were slack at the old origin, while $h$ need
only be nonnegative on the support face of $Y$ (not on all of $K$). We
overcome this by working on localized \emph{patches} of bounded total loss,
rounding dual price inequalities at new vertices (\cref{lem:tangent}), ruling
out inexpensive vertices of height $1$ via the dyadic batching of
\cref{lem:dyadic} (\cref{lem:heightone}), and using probabilistic sampling on
one, two, and three sites to construct a patch that violates the local finite
obstruction of \cref{lem:finite}.

\subsection{Setup, patches, and rounding prices at a new vertex}\label{sub:pos-setup}

Suppose for contradiction that \cref{thm:positive} fails, and fix a sequence
of gain-$1$ packings $Y$ below $z$ of total weight $N \to \infty$, with
$h = 3F_1 \ge 0$ on the support face of $Y$. Because $L$ is nonnegative on
$K$, write $L = \ell D$ with $\ell \ge 0$. Since $LY \le Lz \le 2$, the total
weight of rays in $Y$ with $Lr > N^{-1/2}$ is at most $2\sqrt{N}$; discard all
such rays, leaving a packing (still denoted $Y$) of weight at least $N - 2\sqrt{N} \to
\infty$ in which every listed ray $r$ satisfies $Lr \le N^{-1/2}$.

Restrict to the support face of this retained packing $Y$ (we call this
position face \emph{our face}). Because $h \ge 0$ on our face and $h$ is
integral, duality and total unimodularity represent $h = \sum_i \alpha_i X_i$
as a nonnegative integral combination of linearly independent positions on our
face. Every used position $X_i$ appears on some listed ray $r$ (which has
$hr = 1$), forcing $\alpha_i = 1$; thus
\[
  h = H = \sum_{i \in I} X_i
\]
is a sum of linearly independent sites $X_i$, each admitting a listed unit
lift (fix one chosen listed unit lift $u_i$ per site $i \in I$, with
$L u_i \le N^{-1/2}$). For each site $i \in I$, set $\mu_i = X_i Y \in (0, 1]$
(since $X_i Y \le X_i z \le 1$), so $\sum_{i \in I} \mu_i = HY \to \infty$.
Whenever we restrict attention to a subset of sites or delete positions, we
retain only the listed terms supported on the surviving face and continue to
denote their weighted sum by $Y$.

View the slab box $Q_3$ as an affine unit box in physical coordinates on the
lattice $\gamma y \equiv 2 \pmod 3$, as in \cref{sub:origin}. At the original
origin $0$, every old position reads $0$ and every loose physical reading
starts at $1/3$. For any fractional vertex $v$ of denominator $2$ or $3$ lying
on our face (possibly with further old positions fixed to zero), write $D'$
for the inward tight readings at $v$ in its tight-basis chart
(\cref{lem:chart}). We call the old positions $D_i$ satisfying $D_i v = 0$
the \emph{old zeros} at $v$, and define the old-zero portion of the loss by
\[
  L_\circ = \sum_{i:\, D_i v = 0} \ell_i D_i.
\]
Notice that on every tight inequality at $v$ that is \emph{not} an old zero,
its physical slack at the old origin $0$ is at least $1/3$ (either $1$ for an
old upper position $1 - D_i$, or $1/3$ or $2/3$ for a loose slack), so its
inward derivative along $-v$ is at least $1/3$.

Hold fixed as \emph{anchors} the sites positive at $v$, and call the remaining
unpinned sites \emph{leaves}, writing $s$ for the sum of the leaf sites.
\emph{Deleting old zeros} means fixing a set of old zeros to zero globally on
our face and discarding every listed term of $Y$ that uses any deleted old
zero; the total weight lost from $Y$ is at most the sum of their $Y$-readings,
and because every deleted old zero vanishes at $v$, the vertex $v$ remains
feasible. (Anchors stay available in the cone even if their chosen listed
units are discarded.)

\paragraph{Localized patches.}
A \emph{patch} is the position face of our face supported by a specified
finite collection of nonnegative vectors in $K$ together with the chosen
listed unit $u_i$ for every site $i$ used by those vectors. Scale each vector
in the collection so that every positive old-position reading on it is at
least $1$. Then for every point $w$ of the slab box $Q_3$ lying on the patch,
every positive old-position reading of $w$ is at most $1$ and hence is bounded
above by the corresponding reading of the sum of the scaled witnesses; thus
$Lw$ is bounded above by the sum of the $L$-prices of the scaled witnesses.
Whenever that total $L$-price is strictly below $1$, \emph{no} integral point
of residue $2$ can lie in $Q_3$ on the patch (since every such point has
$L > 1$ by hypothesis). On any such patch containing at least one site,
the character remains nonzero on the chosen unit at that site. Restricting
coordinates as in \cref{lem:support} then yields a system satisfying both~(H1)
and~(H2) of \cref{sub:projection}, so all local results of
\cref{sec:sites,sec:linkage} that do not require global minimality apply
directly.

\statementspace[6]
\begin{corollary}[Rounding prices at a new vertex]\label{lem:tangent}
At a fractional vertex $v$ on our face, consider the tangent cone on our face.
Let $\varphi$ be a linear form integral on the tight lattice at $v$ satisfying
\[
  \varphi + C L_\circ \ge -(1 - \eps) s
\]
on that tangent cone, for fixed constants $C \ge 0$ and $0 < \eps \le 1$.
Then by deleting a set of old zeros globally, we can ensure that
$\varphi \ge 0$ holds on the restricted tangent cone while retaining diverging
leaf weight. In particular, if $t-s$ is integral on the tight lattice at
$v$, we can enforce $t \ge s$ from $t + C L_\circ \ge \eps s$ by taking
$\varphi = t - s$.
\end{corollary}

\begin{proof}
Let $Y_{\mathrm{leaf}}$ be the weighted sum of all currently listed leaf terms
in $Y$, of total weight $N_0 \to \infty$, viewed as a displacement vector on
our face (all fixed positions defining our face vanish on $Y_{\mathrm{leaf}}$).
Eliminate the fixed positions defining our face via a row basis of $D'$, and
apply \cref{lem:delete} on the tangent cone at $v$ with $Z_{\mathrm{old}}$
the set of old zeros at $v$, test vector $V = Y_{\mathrm{leaf}}$ (satisfying
$D_i Y_{\mathrm{leaf}} \ge 0$ for every old zero $D_i$), and
$\psi = (1 - \eps) s + C L_\circ$. Since $s Y_{\mathrm{leaf}} = N_0$ and
$L_\circ Y_{\mathrm{leaf}} \le Lz \le 2$, deleting the resulting set
$S_{\mathrm{del}}$ of old zeros enforces $\varphi \ge 0$ on the restricted
tangent cone while retaining leaf weight at least
$N_0 - \psi Y_{\mathrm{leaf}} \ge \eps N_0 - 2C \to \infty$.
\end{proof}

\subsection{Excluding an inexpensive vertex of height one}\label{sub:heightone}

Suppose $v$ is a denominator-$3$ vertex on our face satisfying $H(v) = 1$,
supported on one or two anchor sites (meaning all other sites vanish at $v$),
with $Lv < 1/12$. Let $t$ denote minus the sum of the changes of the anchor
sites at $v$. Then $t$ is integral on the tight lattice at $v$: with one
anchor ($X_p(v) = 1$), $t = -dX_p$ is itself a tight upper position; with two
anchors ($X_p(v) + X_j(v) = 1$), their physical values sum to $1$, so their
sum of changes is integral on the tight lattice by \cref{lem:chart}. In either
case $|t| \le 2$ on signed primitives. On displacements on our face,
$h = s - t$; complementing the original first loose row $F_1$ gives a loose
row in the new chart at $v$ with gain $-h = t - s$ (and $|t - s| \le 3$ on
signed primitives, so $|s| \le 5$).

\statementspace[6]
\begin{lemma}[Excluding a cheap vertex of height one]\label{lem:heightone}
Under the denominator-$3$, height-$1$ hypotheses above (with $Lv < 1/12$),
it is impossible for $t \ge 0$ to hold throughout the tangent cone at $v$ on
our face while the listed leaf weight diverges.
\end{lemma}

\begin{proof}
Suppose for contradiction that $t \ge 0$ on the tangent cone $K_{\mathrm{tan}}$
at $v$ on our face while the listed leaf weight diverges. Let $A_v \subseteq I$
be the anchor sites (positive at $v$), and let $K_0$ be the position face of
our face obtained by fixing all anchor sites in $A_v$ to zero. On $K_0$, the
form $h' = 3 F_1 = H = s$ is nonnegative, every listed leaf term is a ray of
$K_0$ with $h' r = 1$, and conversely every ray $r$ of $K_0$ with $h' r = 1$
is an old leaf unit on our face (meeting one leaf site and zero anchors).

Set $\eps_0 = 10^{-24}$ and $\eta = 10^{-20}$. By \cref{lem:dyadic} (with
$q_0 = 1$), to bound the listed leaf weight and reach a contradiction it
suffices to extract from every nonempty multiset $\mathcal{L}$ of $m$ old leaf
units $r \in K_0$ with $Lr \le \eps_0$ a good batch
$\mathcal{B} \subseteq \mathcal{L}$ of size $\Omega\bigl(\sqrt{m \log(2m)}\bigr)$
whose old support face inside $K$ contains only rays with $Hr \in \{0, 1\}$.
All restrictions made during the extraction below are temporary.

\paragraph{Step 1: Color-class selection on the tangent face $t = 0$.}
Work in the tight-basis chart at $v$ (\cref{lem:chart}) restricted to our
face, writing $K_{\mathrm{tan}}$ for the tangent cone at $v$ on our face.
Because $t \ge 0$ on $K_{\mathrm{tan}}$, the subset
$F_0 = \{y' \in K_{\mathrm{tan}} : t y' = 0\}$ is a coordinate face of
$K_{\mathrm{tan}}$, corresponding in inward tight position coordinates to the
nonnegative cone $C_0 = V_0 \cap \R_{\ge 0}^{N'}$ of a TU kernel $V_0$ (retain
all leaf sites as marked coordinates, keeping any leaf vanishing identically on
$F_0$ as a zero coordinate). Because $F_0$ generates the integral lattice $V_0 \cap \Z^{N'}$
(\cref{lem:tu-basics}(c)), $t = 0$ holds identically on $V_0$, so the leaf sum
$s = s - t$ obeys $|sq| = |(t - s)q| \le 3$ on every signed circuit $q$ of
$V_0$.

Set the price $c = 2 L_\circ$ on $C_0$. We check that every $1$-mark positive
circuit $r$ of $V_0$ satisfies $cr > 1$. Such a circuit is a primitive tangent
ray at $v$ on our face with $tr = 0$ and $sr = 1$, so $dH(r) = sr - tr = 1$.
Because $H(v) = 1$ and $H \equiv 2 \pmod 3$ on physical integers, $v + r$ lies
on the physical integer lattice; since every tight physical slack changes by
$0$ or $1$ and every loose physical slack starts at $1/3$ or $2/3$, changes by
at most $1$, and lands on an integer, $x_{\mathrm{pt}} = v + r$ lies in $Q_3$.
Every old position $D_i$ with $D_i v > 0$ satisfies $D_i v \ge 1/3$ (as $v$
has denominator $3$) and $D_i x_{\mathrm{pt}} \le 1 \le 3 D_i v$, so the old
loss of $x_{\mathrm{pt}}$ obeys
\[
  L x_{\mathrm{pt}}
  = \sum_{D_i v = 0} \ell_i (D_i r) + \sum_{D_i v > 0} \ell_i (D_i x_{\mathrm{pt}})
  \le L_\circ r + 3 Lv
  < L_\circ r + \frac{1}{4}.
\]
By the hypothesis of \cref{thm:mass}, $L x_{\mathrm{pt}} > 1$, forcing
$L_\circ r > 3/4$ and hence $cr = 2 L_\circ r > 1$.

Equip each old leaf unit $r \in \mathcal{L}$ with its unique leaf site as its
designated mark, and apply \cref{lem:color-select} on $(V_0, C_0)$ with price
$c = 2 L_\circ$. This yields a sublist $\mathcal{A} \subseteq \mathcal{L}$ of
size $a = |\mathcal{A}| = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$ and a set $J$
of leaf sites containing the leaves of $\mathcal{A}$ such that every positive
circuit $q$ of $V_0$ with nonempty leaf support contained in $J$ satisfies
$2 L_\circ q \ge \eta$.

\paragraph{Step 2: Position deletion on the full leaf-restricted tangent cone.}
Drop the constraint $t = 0$ and temporarily restrict $K_{\mathrm{tan}}$ by
fixing all leaves outside $J$ to zero, obtaining the tangent cone
$K_{\mathrm{tan}, J}$ with leaf sum $s_J = X(J)$. On every primitive ray $r$
of $K_{\mathrm{tan}, J}$, we verify that
\[
  tr + \frac{2}{\eta} L_\circ r \ge \frac{1}{5} s_J r:
\]
\begin{itemize}
\item if $s_J r = 0$, the inequality is trivial (since $t, L_\circ \ge 0$);
\item if $tr \ge 1$, then $s_J r \le sr \le 5$ gives $tr \ge \frac15 s_J r$;
\item if $tr = 0$ and $s_J r \ge 1$, then $r$ lies in $F_0$ with nonempty leaf
  support contained in $J$, so $2 L_\circ r \ge \eta$ and $s_J r \le 3$,
  giving $\frac{2}{\eta} L_\circ r \ge 1 \ge \frac13 s_J r > \frac15 s_J r$.
\end{itemize}
Let $V_{\mathcal{A}} = \sum_{r \in \mathcal{A}} r$ be the unweighted sum of
the $a$ retained old leaf units, viewed as a displacement vector in the
tangent space at $v$. Every position defining our face and every leaf outside
$J$ vanishes on $V_{\mathcal{A}}$, every old zero $D_i$ satisfies
$D_i V_{\mathcal{A}} \ge 0$, $s_J V_{\mathcal{A}} = a$, and
$L_\circ V_{\mathcal{A}} \le L V_{\mathcal{A}} \le a \eps_0$. Rewriting our
bound as $(t - s_J) + (\frac45 s_J + \frac{2}{\eta} L_\circ) \ge 0$ and
applying \cref{lem:delete} on $K_{\mathrm{tan}, J}$ (after eliminating the
fixed positions defining our face and leaves outside $J$) with
$Z_{\mathrm{old}}$ the remaining old zeros at $v$, test vector
$V_{\mathcal{A}}$, $\varphi = t - s_J$, and
$\psi = \frac45 s_J + \frac{2}{\eta} L_\circ$ yields a set $S_{\mathrm{del}}$
of old zeros such that $t \ge s_J$ on
$K'_{\mathrm{tan}, J} = K_{\mathrm{tan}, J} \cap \{D_i = 0 : i \in S_{\mathrm{del}}\}$
and
\[
  \sum_{i \in S_{\mathrm{del}}} D_i V_{\mathcal{A}}
  \le \frac45 s_J V_{\mathcal{A}} + \frac{2}{\eta} L_\circ V_{\mathcal{A}}
  \le \Bigl(\frac45 + \frac{2\eps_0}{\eta}\Bigr) a
  = \bigl(0.8 + 2 \cdot 10^{-4}\bigr) a
  < \frac56 a.
\]
Let $\mathcal{A}_1 \subseteq \mathcal{A}$ consist of the surviving entries
satisfying $D_i r = 0$ for all $i \in S_{\mathrm{del}}$. Each eliminated entry
uses at least one row of $S_{\mathrm{del}}$, so $a_1 = |\mathcal{A}_1| > a/6$
(and $a_1 \ge 1$).

\paragraph{Step 3: Extracting a good batch from $H \le 1$.}
Let $Q_{\mathrm{rem}}$ be the face of $Q_3$ obtained from our face by fixing
all leaves outside $J$ and all positions in $S_{\mathrm{del}}$ to zero, and
let $K_{\mathrm{rem}}$ be its cone at $0$. Because every fixed position
defining $Q_{\mathrm{rem}}$ is an old zero vanishing at both $0$ and $v$, both
$0$ and $v$ lie in $Q_{\mathrm{rem}}$, and the tangent cone of
$Q_{\mathrm{rem}}$ at $v$ is $K'_{\mathrm{tan}, J}$. Since $H(v) = 1$ and
$dH = s_J - t \le 0$ on $K'_{\mathrm{tan}, J}$, we have $1 - H \ge 0$
throughout $Q_{\mathrm{rem}}$. Expressing $1 - H = t - s_J$ as a nonnegative
integral combination of tight physical slacks at $v$ on the affine span of
$Q_{\mathrm{rem}}$ and evaluating at $0 \in Q_{\mathrm{rem}}$ (where the
constant $1$ splits into either one old upper position, two loose slacks of
values $1/3$ and $2/3$, or three loose slacks of value $1/3$) shows that on
$K_{\mathrm{rem}}$, $H$ is dominated by a position $d$, a difference $P - Q$,
or a triple sum $\Phi = P_1 + P_2 + P_3$ of centered rows.

Now pin the anchor sites $A_v$ and all leaves in $J$ without a surviving entry
in $\mathcal{A}_1$ to zero, obtaining a face $K_{\mathrm{surv}} \subseteq
K_{\mathrm{rem}}$ with surviving site set $I_{\mathrm{surv}} \subseteq J$.
Every entry of $\mathcal{A}_1$ lies in $K_{\mathrm{surv}}$ and provides a
unit lift for its leaf site, so on $K_{\mathrm{surv}}$ the local
hypotheses~(H1) hold with $H = \sum_{j \in I_{\mathrm{surv}}} X_j = h'$ (and
every ray has height at most $3$):
\begin{itemize}
\item If $H$ is dominated by a position $d$ or a difference $P - Q$, then no
  ray of $K_{\mathrm{surv}}$ has height $2$ or $3$ (a position reads at most
  $1$; a difference reads at most $1$ at height $2$ by congruence and at most
  $2$ at height $3$). Taking $\mathcal{B} = \mathcal{A}_1$ (whose old support
  face lies in $K_{\mathrm{surv}}$) gives a good batch of size $a_1 > a/6$.
\item If $H$ is dominated by a triple sum $\Phi = P_1 + P_2 + P_3$, then no
  ray of $K_{\mathrm{surv}}$ has height $2$ (at height $2$, each centered row
  reads at most $1/3$, so $\Phi \le 1 < 2$). Thus~(H1) holds and no ray meets
  exactly two sites on $K_{\mathrm{surv}}$. If only one site survives, every
  ray has height at most $1$, so $\mathcal{B} = \mathcal{A}_1$ is a good
  batch. We may therefore assume that at least two sites survive.
  \begin{itemize}
  \item If every pair of sites in $I_{\mathrm{surv}}$ has a single-row
    certificate on $K_{\mathrm{surv}}$, then by \cref{clm:fibers} and
    \cref{sub:projection} every pair lies in a hit set; picking any
    $p \in I_{\mathrm{surv}}$, \cref{clm:six} covers $I_{\mathrm{surv}}$ by at
    most six hit sets $S_1, \dots, S_6$ through $p$. Choose a hit set $S_\nu$
    containing the leaf sites of the largest number of entries in
    $\mathcal{A}_1$, and let $\mathcal{B} \subseteq \mathcal{A}_1$ be those
    entries, so $|\mathcal{B}| \ge a_1/6 > a/36$. On the face of
    $K_{\mathrm{surv}}$ where all sites outside $S_\nu$ are zero (which
    contains the old support face of $\mathcal{B}$), the hit-inequality
    centered row $P_\nu$ satisfies $P_\nu \ge X(S_\nu) - H/3 = \frac23 H$,
    ruling out height-$3$ rays (since $P_\nu \le 1 < 2$ on rays). Hence
    $\mathcal{B}$ is a good batch.
  \item Otherwise, $\Phi$ certifies some pair without a single-row
    certificate. Because $\Phi \ge H$, every site of $I_{\mathrm{surv}}$ has
    $\Phi$-unit minimum at least $1$, hence equal to $1$ by
    \cref{lem:masks}(c). If any marked triple $T$ existed on
    $K_{\mathrm{surv}}$, \cref{clm:gap} would give $\phi_T(\Phi) \ge 1$, so a
    height-$3$ ray $r$ on $T$ would satisfy $\Phi(r) \le 3 - 1 = 2$,
    contradicting $\Phi(r) \ge Hr = 3$. Thus $K_{\mathrm{surv}}$ has no
    height-$3$ ray either, and $\mathcal{B} = \mathcal{A}_1$ is a good batch
    of size $a_1 > a/6$.
  \end{itemize}
\end{itemize}
In every case we extract a good batch $\mathcal{B} \subseteq \mathcal{L}$ of
size at least $a/36 = \Omega\bigl(\sqrt{m \log(2m)}\bigr)$. Applying
\cref{lem:dyadic} bounds the listed leaf weight by an absolute constant,
contradicting its divergence.
\end{proof}

\subsection{Probabilistic sampling on one, two, and three sites}\label{sub:sampling}

\begin{proof}[Proof of \cref{thm:positive}]
Continue with the sequence of packings $Y$ fixed in \cref{sub:pos-setup}
(where every chosen listed unit $u_i$ has $L u_i \le N^{-1/2} \to 0$). Sample
sites independently from $I$ with probabilities proportional to $\mu_i = X_i Y$.
Because $\mu_i \le 1$ and $\sum_{i \in I} \mu_i \to \infty$, any fixed number
of independent samples are pairwise distinct with probability $1 - o(1)$.

For distinct sites $p, j, k \in I$, define $\rho_p$, $\rho_{pj}$, and
$\rho_{pjk}$ to be the minimum $L$-price of a point in the old slab box $Q_3$
on our face whose site values on $\{p\}$, $\{p, j\}$, and $\{p, j, k\}$ are
respectively
\[
  (1), \qquad \bigl(\tfrac23,\ \tfrac13\bigr), \qquad
  \bigl(1,\ \tfrac12,\ \tfrac12\bigr),
\]
with all other sites fixed to zero (setting the minimum to $+\infty$ if the
fiber is empty). Call a sequence of points or prices \emph{cheap} if the
corresponding nonnegative $L$-prices tend to $0$ along our sequence.

We first record a simple construction for producing cheap patches: suppose $v$
is a cheap vertex of $Q_3$ on our face of denominator $2$ or $3$, and $d$ is a
primitive tangent ray at $v$ with cheap $L_\circ$-price, such that $v$ and $d$
together use only boundedly many sites. Then $v$ and $d$ lie as a vertex and
tangent ray in a cheap patch. Indeed, by \cref{lem:chart}, stepping by $d/3$
stays inside $Q_3$ (at denominator $3$ changes are at most $1$; at denominator
$2$ loose changes are at most $3/2$, so a third-step moves at most $1/2$).
Moreover, $Ld \le L_\circ d + 3 Lv$: every positive old position at $v$ starts
at least at $1/3$ (at denominator $3$, changing by at most $1$) or at least at
$1/2$ (at denominator $2$, changing by at most $3/2$, so $3/2 = 3 \cdot 1/2$).
Since all old-position values of $v$ and $v + d/3$ are multiples of $1/18$,
scaling $v$ and $v + d/3$ by $18$ and adjoining the chosen listed units for
their boundedly many sites yields a patch whose total $L$-price is
$O(Lv + L_\circ d + N^{-1/2}) \to 0$.

\paragraph{Step 1: One site ($\rho_p$ is uniformly bounded away from $0$).}
We claim that there is a constant $\eta_1 > 0$ such that $\rho_p \ge \eta_1$
for all $p \in I$ along sufficiently large instances. Otherwise, pass to a
subsequence admitting a site $p$ with $\rho_p \to 0$, and let $v$ be a
cheapest vertex of the slab fiber over $e_p$. Since $X_p(v) = 1$ and all other
sites vanish at $v$, $v$ is a vertex of $Q_3$ on our face with $H(v) = 1$,
hence has physical denominator $3$ (as $1/3 + F_1 v = 1/3 + H(v)/3 = 2/3$).
Because $X_p \le 1$ is tight at $v$, the anchor change $t = -dX_p$ satisfies
$t \ge 0$ on the tangent cone at $v$, contradicting \cref{lem:heightone}.

As an immediate consequence, on every cheap patch (for large indices), no unit
indicator $e_p$ belongs to the patch projection $\Pi$; by \cref{lem:anchor}(a),
\emph{every site on a cheap patch is hit}.

\paragraph{Step 2: Two sites ($\rho_{pj} \to 0$ in probability).}
Suppose to the contrary that there exists $\eta > 0$ such that
$\Pr[\rho_{pj} \ge \eta]$ does not tend to $0$. Passing to a subsequence and
conditioning on the first sampled site $p$, we obtain a site $p$ together with
a set of leaves $j \ne p$ of diverging total weight satisfying
$\rho_{pj} \ge \eta$. Retain only $p$ and these leaves (fixing all other sites
to zero). Let $u_p$ be the chosen listed unit at $p$, and set $v = u_p / 2$.
On the cheap patch supported by $u_p$, site $p$ is hit (by Step~1), so some
centered row $P$ hits $u_p$ ($P u_p = 2/3$). At $v = u_p / 2$, $P v = 1/3$ is
tight alongside all zero positions of $u_p$, which have rank $n - 1$; hence
$v$ is a vertex of $Q_3$ on our face of denominator $2$, with
$Lv = \frac12 L u_p \to 0$.

At $v$, let $a = dX_p$ and $t = (s - 2a)/3 = h/3 - a$, where $s$ is the sum of
the surviving leaves. Because both physical readings $X_p$ and $\frac13 + F_1$
equal $1/2$ at $v$, their difference $t$ is integral on the tight lattice at
$v$. On every primitive tangent ray $d$ at $v$, \cref{lem:chart} gives
$|a| \le 3/2$, $|h/3| \le 3/2$, and $d_j \in \{0, 1\}$ on the leaves.

We claim that $t + C_1 L_\circ \ge s/6$ holds on the tangent cone at $v$ for
some fixed constant $C_1 \ge 0$. For any primitive ray $d$ with $t(d) \ge 1$,
we have $s(d) = 3 t(d) + 2a(d) \le 3 t(d) + 3 \le 6 t(d)$, so $t(d) \ge s(d)/6$
already holds. If $t(d) \le 0$, then $s(d) = 3 t(d) + 2a(d) \le 3$, so $d$
uses at most $3$ leaves. If no fixed $C_1$ worked, there would be a sequence
of primitive rays $d$ violating $t(d) \ge s(d)/6$ (hence having $t(d) \le 0$
and $s(d) \le 3$) with $L_\circ d \to 0$. Since $v$ and $d$ use at most
$4$ sites together, they lie in a cheap patch. By Step~1, some hit set
contains $p$. For every such set $S$, differentiating its hit inequality gives
$t(d) \ge \sum_{j \in S \setminus \{p\}} d_j \ge 0$ as in \eqref{eq:halftangent}. Hence
$t(d) = 0$ and $s(d) \ge 1$, so any leaf $j$ with $d_j = 1$ shares no hit set
with $p$ on the cheap patch. By \cref{lem:anchor}(a),
$\frac23 e_p + \frac13 e_j$ belongs to the
projection of the cheap patch, giving a cheap point for $\rho_{pj}$ and
contradicting $\rho_{pj} \ge \eta$.

Now apply \cref{lem:tangent} to $t + C_1 L_\circ \ge s/6$ (with
$\varphi = t - s$, $\eps = 1/6$) to obtain $t \ge s$ on the remaining tangent
cone at $v$, while retaining diverging leaf weight. Let $w$ be any remaining
ray of the old cone $K$ that does not use the anchor $p$ (so $X_p w = 0$ and
$Hw = s(w)$). We claim that $w - 3v$ lies in the tangent cone at $v$: on every
old zero, $D_i(w - 3v) = D_i w \ge 0$; on every other tight physical slack at
$v$, its inward derivative along $-v$ is at least $1/3$, so $-3v$ gives inward
gain at least $1$, which offsets any change of at most $1$ along $w$. Evaluating $t \ge s$ on $w - 3v$ (where $a = -3/2$ and
$s = s(w)$) gives
\[
  \frac{s(w) + 3}{3} = t(w - 3v) \ge s(w - 3v) = s(w),
\]
so $s(w) \le 3/2$, and hence $s(w) \le 1$. Fixing $X_p = 0$ therefore leaves no
ray of height $2$ or $3$, so \cref{lem:round} with $h' = H = h$ bounds the
surviving leaf weight, a contradiction. Thus $\rho_{pj} \to 0$ in probability.

\paragraph{Step 3: Three sites ($\rho_{pjk} \to 0$ in probability).}
Suppose to the contrary that there exists $\eta > 0$ such that
$\Pr[\rho_{pjk} \ge \eta]$ does not tend to $0$. Because $\rho_{pj} \to 0$ in
probability (Step~2), conditioning on the first two sampled sites $(p, j)$
along a subsequence yields a pair $(p, j)$ with $\rho_{pj} \to 0$ together
with a set of leaves $k \notin \{p, j\}$ of diverging total weight satisfying
$\rho_{pjk} \ge \eta$. Retain only $p, j$ and these leaves.

Let $v$ be a cheapest vertex of the slab fiber over $\frac23 e_p + \frac13 e_j$.
In the site-plus-free-column coordinates of \cref{sub:projection}, because
$g_p$ and $g_j$ share the same fractional part $r/3$ in every defining
inequality $gx + qw \le \beta$, the site evaluation $\frac23 g_p + \frac13 g_j$
is congruent to $r/3$ modulo $1/3$ and hence lies in $\frac13\Z$; since
$\beta \in \frac13\Z$ as well, every residual $\beta - gx$ lies in
$\frac13\Z$, so by total unimodularity of the free columns every old position
reading of $v$ is a multiple of $1/3$. Scaling $3v$ together with the chosen
units $u_p, u_j$ gives a cheap patch on which $\frac23 e_p + \frac13 e_j$
belongs to the patch projection $\Pi_{\mathrm{patch}}$; this point itself
rules out any hit set containing $\{p, j\}$ (since
$\frac23 \cdot \frac23 + \frac23 \cdot \frac13 = \frac23 > \frac13$). Since
$p$ is hit on this cheap patch (Step~1), \cref{lem:anchor}(a) shows that
$\frac23 e_p + \frac13 e_j$ is a vertex of $\Pi_{\mathrm{patch}}$. It follows
that $v$ is a vertex of $Q_3$ on our entire face: if $v = \frac12(v_1 + v_2)$
with $v_1, v_2 \in Q_3$ on our face, then every old position vanishing at $v$
(which includes all leaves and all old positions zero on the patch, since $3v$
is a patch generator) vanishes at $v_1$ and $v_2$, so $v_1, v_2$ lie in $Q_3$
on the patch; their projections $X(v_1), X(v_2) \in \Pi_{\mathrm{patch}}$
average to the vertex $\frac23 e_p + \frac13 e_j$, forcing
$X(v_1) = X(v_2) = \frac23 e_p + \frac13 e_j$, and extremality of $v$ on that
slab fiber gives $v_1 = v_2 = v$. Thus $v$ is a vertex of $Q_3$ on our face of
denominator $3$, height $1$, and cheap loss $Lv = \rho_{pj} \to 0$.

Define $t = -(dX_p + dX_j)$ as in \cref{sub:heightone} (so $|t| \le 2$ and
$s \le 5$ on primitive tangent rays at $v$). We claim that
$t + C_2 L_\circ \ge -s/2$ holds on the tangent cone at $v$ for a fixed
constant $C_2 \ge 0$. If not, there is a sequence of primitive tangent rays
$d$ with $t(d) < -s(d)/2$ and $L_\circ d \to 0$ (using at most $5$ leaves).
Pass to the cheap patch containing $v$ and $d$. On that cheap patch, $\{p, j\}$
are unlinked and hence lie in a unit cover whose coefficients on the leaves
are at least $-1$; differentiating that unit cover at $v$ gives
$t(d) \ge -s(d)$. We also have $s(d) - t(d) = h(d) \le 3$ and $t(d) \in \Z$
with $t(d) < -s(d)/2$. Checking the finitely many integers satisfying
$-s \le t < -s/2$ and $s - t \le 3$ leaves the unique solution
\[
  s(d) = 1, \qquad t(d) = -1.
\]
Thus $d$ uses a unique leaf $k$ ($dX_k = 1$), has $dH = s(d) - t(d) = 2$ (so
the new gain is $-h(d) = -2$, meaning every loose row oriented from $1/3$
changes by $1/3$ or $-2/3$ along $d$), and changes the two anchors by
$dX_p + dX_j = -t(d) = 1$. Since $X_p(v) = 2/3$, its complement $1 - X_p$ starts at $1/3$ and changes by
$-2/3$ or $+1/3$, so $dX_p \in \{2/3, -1/3\}$, while $X_j(v) = 1/3$ gives
$dX_j \in \{1/3, -2/3\}$; the unique pair summing to $1$ is $dX_p = 2/3$ and
$dX_j = 1/3$. Now take the half-step $v' = v + \frac12 d$:
every tight position changes by $0$ or $1/2$, every loose row starting at
$1/3$ changes by $+1/6$ or $-1/3$ (staying in $[0, 1]$), so $v' \in Q_3$ is
feasible with site values $X_p(v') = 2/3 + 1/3 = 1$,
$X_j(v') = 1/3 + 1/6 = 1/2$, and $X_k(v') = 1/2$, and cheap loss
$Lv' \le Lv + \frac12 Ld \to 0$, contradicting $\rho_{pjk} \ge \eta$.

Therefore $t + C_2 L_\circ \ge -s/2$ holds on the tangent cone at $v$.
Applying \cref{lem:tangent} with $\varphi = t$ and $\eps = 1/2$ enforces
$t \ge 0$ while retaining diverging leaf weight, which contradicts
\cref{lem:heightone}. Thus $\rho_{pjk} \to 0$ in probability.

\paragraph{Step 4: Conclusion via the local finite obstruction.}
Let $M_0^*$ be an integer strictly exceeding the absolute bound in
\cref{lem:finite}. Sample $M_0^*$ sites independently from $I$. By Step~3 and
the union bound, for sufficiently large instances there exist
$M_0^*$ distinct sites $S^*$ such that $\rho_{pjk} \to 0$ for every ordered
triple $(p, j, k)$ of distinct sites in $S^*$. For each ordered triple, choose
a cheapest vertex $v_{pjk}$ of the slab fiber over $e_p + \frac12 e_j + \frac12 e_k$.
Because the site sum is $H(v_{pjk}) = 2$, every defining inequality has an
integral residual on the free columns after doubling (the site coefficients
share a common fractional part in thirds, and at integral site vectors of
total $2$ every residual is integral, so at half-integral site vectors of
total $2$ every residual is a half-integer); by total unimodularity of the
free columns, $2 v_{pjk}$ has integral old-position readings.

Form the single cheap patch generated by all doubled vertices $2 v_{pjk}$
together with the chosen listed units $u_i$ for $i \in S^*$ (finitely many
vectors, total $L$-price tending to $0$). On this patch, both~(H1) and~(H2)
hold. Every site in $S^*$ is hit (Step~1). No two sites $p, j \in S^*$ can be
linked (choosing any third $k \in S^*$, the midpoint $e_p + \frac12 e_j + \frac12 e_k$
violates any hit inequality containing $\{p, j\}$, since
$\frac23(1) + \frac23(\frac12) - \frac13(\frac12) = \frac56 > \frac13$). And
no three sites $p, j, k \in S^*$ can lie in a single unit cover (since
$1 + \frac12 + \frac12 = 2 > 1$ at $v_{pjk}$). Thus $S^*$ consists of $M_0^*$
pairwise unlinked hit sites with no three jointly covered, contradicting
\cref{lem:finite}.
\end{proof}

\begin{proof}[Proof of \cref{thm:mass}]
Given any nonnegative decomposition of $z \in Q_3$ into rays of $K$, the
charged summands form a charged packing below $z$. By \cref{thm:positive} and
\cref{lem:onesign}, its total weight is bounded by an absolute constant $R \ge 2$.
\end{proof}

\clearpage
\appendix
\section{Deferred TU-kernel and combinatorial proofs}\label{app:tu}

This appendix supplies the non-textbook parts of the TU-kernel toolkit
(\cref{lem:tu-basics}, in \cref{app:tu-basics}), the TU mark-rounding and
splitting tools (\cref{lem:tu-round}, in \cref{app:tu-round}), and the two
combinatorial TU-cone exclusions (\cref{lem:clique,lem:neighbors}, in
\cref{app:clique,app:neighbors}).

\subsection{Proof of \texorpdfstring{\cref{lem:tu-basics}}{Lemma 2.1}}\label{app:tu-basics}

\begin{proof}[Proof of \cref{lem:tu-basics}]
Let $V = \ker(T) \subseteq \R^N$ where $T$ is a TU matrix.

\emph{Part~(a).} Parametrizing $V$ by a coordinate basis $B_V$ produces a TU
matrix $D$ containing $I_{B_V}$ (by pivoting on a maximal linearly independent
set of rows of $T$, which preserves total unimodularity
\cite[Chapter~19]{Schrijver}). Every circuit $q$ of $V$ has its zero
coordinates cutting out the line $\R q$, so completing $\dim V - 1$ linearly
independent zero coordinates by one nonzero coordinate $e_j^\top$ exhibits
$\pm q$ as a column of the corresponding parametrization $D$, with entries in
$\{0, 1, -1\}$ (see also \cite[Lemma~2.2]{Companion}). For any linear form $g$
integral on $V \cap \Z^N$ and any $x \in \R_{\ge 0}^N$, write a coordinate
representation as $a = a^+ - a^-$ with $a^+, a^- \in \R_{\ge 0}^N$ (fixing
$a^-_i = 0$ where a prescribed representation $a^{(0)}$ has $a^{(0)}_i \ge 0$
and $a^+_i = 0$ where $a^{(0)}_i \le 0$ when weak sign constraints are
imposed). The LP minimizing $\sum_i (a^+_i + a^-_i) x_i$ over
$(a^+ - a^-)|_V = g$ and $a^+, a^- \ge 0$ (plus any imposed zero constraints)
is feasible, pointed, and bounded below by $0$, so it admits an optimal vertex
$(a^+, a^-)$. Linear independence of the active columns on $V$ ensures
$\supp(a^+) \cap \supp(a^-) = \varnothing$ (so the objective equals $|a|x$ for
$a = a^+ - a^-$) and linear independence of $\supp(a)$ on $V$; extending
$\supp(a)$ to a coordinate basis of $V$ and evaluating $g$ on its integral
parametrization columns shows that $a$ is integral.

\emph{Part~(b).} Closure of TU kernels under setting coordinates to zero
(column deletion) and coordinate projection (contraction / pivoting) is
standard \cite[Chapter~19]{Schrijver}. For a coordinate projection
$V \to V|_E$, extend a coordinate basis $B_1 \subseteq E^c$ of the projection
kernel $K_0 = \{v \in V : v_E = 0\}$ to a coordinate basis $B_1 \sqcup B_2$ of
$V$ with $B_2 \subseteq E$, and let $D$ be the integral TU parametrization of
$V$ on $B_1 \sqcup B_2$. Setting the $B_1$ coordinates to zero defines an
integral linear section $\sigma : V|_E \to V$ ($v_{B_2} \mapsto D\binom{0}{v_{B_2}}$).
For any circuit $q$ of $V|_E$, $\sigma(q)$ is nonzero and integral, and its
zero coordinates include $B_1$ plus $\dim(V|_E) - 1$ linearly independent
coordinates of $E$ cutting out $\R q$, which together cut out a line in $V$;
hence $\sigma(q)$ is a circuit of $V$.

\emph{Part~(c).} Existence of a conformal circuit decomposition (with positive
integer coefficients when $v \in \Z^N$) is \cite[Lemma~2.2]{Companion} (see
also Rockafellar~\cite{Rockafellar}). To compute one in polynomial binary time
from $T$ and rational $v \in V$, negate coordinates where $v_i < 0$ so
$v \in V_{\ge 0}$. While $v \ne 0$, solve an exact rational LP to compute a
vertex $w^*$ of $\{w \in V_{\ge 0} : \supp(w) \subseteq \supp(v),\
\mathbf{1}^\top w = 1\}$ (whose description depends only on $T$ and
$\supp(v)$). Any vertex $w^*$ has inclusion-minimal support in $V_{\ge 0}$, so
$q = \mathbf{1}_{\supp(w^*)} \in \{0, 1\}^N$ is a positive circuit of $V$;
subtract $\lambda q$ where $\lambda = \min_{i \in \supp(q)} v_i > 0$. This
terminates in at most $|\supp(v)| \le N$ iterations, and clearing a common
denominator $D_0$ of the initial $v$ keeps every iterate in
$\frac{1}{D_0}\Z_{\ge 0}^N$ with entries bounded by $\|v\|_\infty$, giving
polynomial binary time. Finally, if $U = \supp(x)$ for $x \in V_{\ge 0}$, we
may assume $x \in V_{\ge 0} \cap \Z^N$ (summing positive circuits covering
$U$); for any $w \in V \cap \Z^N$ with $\supp(w) \subseteq U$, choosing an
integer $M \ge 1$ with $w + Mx \ge 0$ and decomposing $w + Mx$ and $Mx$
integrally expresses $w$ as an integer combination of positive circuits
supported in $U$.

\emph{Part~(d).} We induct on $|U|$. If $U = \varnothing$, then $V|_{U^c} = V$
and we take $q^+ = q^- = q$. Otherwise $x \in V_{\ge 0}$ is nonzero, so by
part~(c) there is a positive circuit $C_1$ of $V$ with
$S_1 = \supp(C_1) \subseteq U$ (and $(C_1)_i = 1$ for all $i \in S_1$). Pass to
$V' = V|_{S_1^c}$ with $U' = U \setminus S_1 \subsetneq U$ and
$x' = x|_{S_1^c} \in V'_{\ge 0}$; by the induction hypothesis, $q$ lifts to
circuits $q'^+, q'^-$ of $V'$ with $q'^+_{U'} \ge 0$ and $q'^-_{U'} \le 0$.
Because $C_1$ is a circuit, the kernel of $V \to V|_{S_1^c}$ is the
$1$-dimensional line $\R C_1$. Pick any $i_0 \in S_1$ and lift $q'^+$ via the
section setting coordinate $i_0$ to zero (part~(b)) to a circuit $\tilde q^+$
of $V$. Letting $m = \min_{i \in S_1} \tilde q^+_i \in \Z$ be attained at
$i_+ \in S_1$, the translate $q^+ = \tilde q^+ - m C_1$ satisfies
$q^+|_{S_1^c} = q'^+$, $q^+_U \ge 0$, and $q^+_{i_+} = 0$, so $q^+$ is the
image of $q'^+$ under the section setting coordinate $i_+$ to zero and is
therefore a circuit of $V$ by part~(b). Symmetrically, translating a lift
$\tilde q^-$ of $q'^-$ by $M C_1$, where $M = \max_{i \in S_1} \tilde q^-_i$,
produces a circuit $q^-$ lifting $q$ with $q^-_U \le 0$.

\emph{Part~(e).} Because the column matroid of $T$ decomposes into connected
components coinciding with the connected components of the fundamental-circuit
bipartite graph $G_T$ \cite[Proposition~4.3.2]{Oxley}, $V = \ker(T)$ splits as
the direct sum of the TU kernels on these components, and within each
component any two positions lie in a common circuit
\cite[Proposition~4.1.3]{Oxley}. If $f_1, f_2$ are nonzero linear forms on a
connected component, then since the fundamental circuits $q^{(e)}$
($e \in B_T^c$) span the component, the sets
$S_i = \{e \in B_T^c : f_i(q^{(e)}) \ne 0\}$ ($i = 1, 2$) are nonempty. Take a
shortest path $P$ in $G_T$ between $S_1$ and $S_2$; if $S_1 \cap S_2 \ne \varnothing$,
a length-$0$ path already yields a fundamental circuit seeing both $f_1$ and
$f_2$. Otherwise $P$ is chordless, its endpoints $e_1 \in S_1 \setminus S_2$
and $e_2 \in S_2 \setminus S_1$ satisfy $f_2(q^{(e_1)}) = f_1(q^{(e_2)}) = 0$,
and every interior nonbasis vertex annihilates both $f_1$ and $f_2$. Combining
the fundamental circuits $q^{(e)}$ along $P$ with signs canceling every
interior basis vertex yields a nonzero vector $q$ whose support inside
$\bigcup_{e \in P \cap B_T^c} \supp(q^{(e)})$ is uniquely determined up to
scaling by the vanishing of the interior basis vertices of $P$; hence $q$ is a
circuit seeing both $f_1$ and $f_2$.

Finally, let $f$ be a nonzero linear form on a connected TU kernel $V$, and
let $C$ be a circuit with $f(C) = 0$. Pick $u \in \supp(C)$; by the preceding
argument applied to $e_u^\top$ and $f$, some circuit $D$ meets $\supp(C)$ and
satisfies $f(D) \ne 0$. Choose such a circuit $D$ minimizing
$S_{\mathrm{out}} = \supp(D) \setminus \supp(C)$ under inclusion (note
$S_{\mathrm{out}} \ne \varnothing$ since $f(C) = 0 \ne f(D)$). Set
$W = \{w \in V : \supp(w) \subseteq \supp(C) \cup \supp(D)\}$. If
$\dim W \ge 3$, then $W$ contains a vector $z$ with $f(z) = 0$ independent of
$C$, so $\supp(z)$ meets $S_{\mathrm{out}}$; eliminating one coordinate of
$S_{\mathrm{out}}$ from $D$ via $D' = D - \alpha z$ and decomposing $D'$
conformally into circuits (part~(c)) produces a circuit $D_1$ with
$f(D_1) \ne 0$, which must meet $\supp(C)$ (otherwise
$\supp(D_1) \subsetneq \supp(D)$) yet has strictly smaller outside support
than $D$, a contradiction. Thus $\dim W = 2$. Picking
$i \in \supp(C) \cap \supp(D)$ and signing $C$ so that $C_i = D_i$, the vector
$D^* = D - C$ lies in the $1$-dimensional space $\{w \in W : w_i = 0\}$ and
agrees with $D$ on $S_{\mathrm{out}}$ (hence is primitive), so $D^*$ is a
circuit with $f(D^*) = f(D) \ne 0$ and $C = D - D^*$. Applying this to every
fundamental circuit shows that circuits seeing $f$ generate $V \cap \Z^N$.
\end{proof}

\subsection{TU mark rounding and exact splitting (Proof of \texorpdfstring{\cref{lem:tu-round}}{Lemma 2.2})}\label{app:tu-round}

\begin{proof}[Proof of \cref{lem:tu-round}]
Let $D \in \Z^{N \times r}$ be a TU parametrization of $V$
(\cref{lem:tu-basics}(a), computed in polynomial time from a TU equation matrix
by pivoting on a basis), and let $D_S$ be the submatrix of rows indexed by $S$.

For~(a), integrality of $a$ on $V \cap \Z^N$ gives an integral vector
$b_a = (aD)^\top \in \Z^r$. By Farkas' lemma, a weight vector
$w \in [0, 1]^S$ satisfies $a \ge \sum_{i \in S} w_i e_i^\top$ on
$C = \{Dy : Dy \ge 0\}$ if and only if there exists $u \in \R_{\ge 0}^N$ with
$D^\top u + D_S^\top w = b_a$. Maximize $\sum_{i \in S} w_i$ over
\[
  \bigl\{(u, w) \in \R_{\ge 0}^N \times [0, 1]^S :
         D^\top u + D_S^\top w = b_a\bigr\}.
\]
The hypothesis $a \ge \lambda X(S)$ shows that $w = \lambda \mathbf{1}_S$ is
feasible (with objective value $\lambda |S|$), and the feasible polyhedron is
pointed and has objective bounded above by $|S|$, so it attains its maximum at
a vertex $(u^*, w^*)$. Because the constraint matrix $[D^\top\ D_S^\top]$ is
obtained by duplicating columns of the TU matrix $D^\top$, it is TU, and the
right-hand side $b_a$ and variable bounds are integral. By
\cite[Theorem~19.1]{Schrijver}, $w^* \in \{0, 1\}^S$ is integral. Setting
$S' = \supp(w^*)$ gives $|S'| \ge \lambda |S|$ and $a \ge X(S')$ on $C$.

For~(b), the vector $b_0 = \frac{1}{p} D_S^\top \mathbf{1}_S$ is integral by
hypothesis. The polytope $\{w \in [0, 1]^S : D_S^\top w = b_0\}$ contains
$\frac{1}{p} \mathbf{1}_S$ and has TU constraint matrix $D_S^\top$, so every
vertex is integral by \cite[Theorem~19.1]{Schrijver}; exact rational LP
\cite[Theorem~6.6.3]{GLS} computes a binary vertex $w^{(1)} \in \{0, 1\}^S$ in
polynomial binary time. Set $S_1 = \supp(w^{(1)})$ and $R = S \setminus S_1$.
If $p = 2$, taking $S_2 = R$ finishes the partition. If $p = 3$, the polytope
$\{w \in [0, 1]^R : D_R^\top w = b_0\}$ contains $\frac12 \mathbf{1}_R$ (since
$D_S^\top \mathbf{1}_S = 3 b_0$ and $D_S^\top w^{(1)} = b_0$), so a second
exact rational LP finds a binary vertex $w^{(2)} \in \{0, 1\}^R$. Taking
$S_2 = \supp(w^{(2)})$ and $S_3 = R \setminus S_2$ yields
$X(S_1) = X(S_2) = X(S_3) = X(S)/3$ on $V$.
\end{proof}

\subsection{Four mutually adjacent marks (Proof of \texorpdfstring{\cref{lem:clique}}{Lemma 5.4})}\label{app:clique}

\begin{proof}[Proof of \cref{lem:clique}]
Suppose for contradiction that four marks $1, 2, 3, 4$ are pairwise adjacent
in the graph. Fix all other marks to zero. For each of the six pairs
$\{i, j\} \subset \{1, 2, 3, 4\}$, decomposing a realizing vector in $C$ into
rays (\cref{lem:tu-basics}(c)) shows that the pair is realized by a binary
primitive ray (no $1$-mark ray exists). Restrict to an inclusion-minimal set
of coordinates (setting unused coordinates to zero) on which all six pairs
remain realized by rays of $C$; the absence of $1$-mark and $4$-mark rays
persists on this coordinate face. By minimality, every surviving coordinate is
\emph{mandatory} for at least one of the six pairs, meaning every ray
realizing that pair uses that coordinate (otherwise, taking one avoiding ray
for each pair and restricting to the union of their supports would drop that
coordinate).

Write $X_1, X_2, X_3, X_4$ for the four marked coordinates. Call a vector
$w \in C \cap \Z^N$ a \emph{triangle vector} on $\{i, j, k\}$ if
$X_i w = X_j w = X_k w = 1$ and the fourth mark vanishes.

\paragraph{Step 1: Two-way and three-way TU roundings.}
For any triple $\{i, j, k\}$, let $r_{ij}, r_{jk}, r_{ki}$ be rays realizing
its three pairs, and set $S = r_{ij} + r_{jk} + r_{ki}$. By the integer
decomposition property of TU cones \cite{BaumTrotter} (or
\cite[Theorem~19.1]{Schrijver}), splitting $S = w_1 + w_2$ with
$w_1, w_2 \in C \cap \Z^N$ lying between $\lfloor S/2 \rfloor$ and
$\lceil S/2 \rceil$ produces \emph{two} triangle vectors on $\{i, j, k\}$.

Similarly, given one triangle vector $t_r$ for each of the four triples
$r \in \{1, 2, 3, 4\}$ (omitting mark $r$), set $S_4 = t_1 + t_2 + t_3 + t_4$,
which has value $3$ on every mark. By the same TU box rounding applied to
$S_4 / 3$ and then to $(S_4 - q_1)/2$, we write $S_4 = q_1 + q_2 + q_3$ as the
sum of \emph{three} integral vectors in $C$, each having all four marks equal
to $1$. Because no $1$-mark or $4$-mark ray exists, decomposing any such
four-unit-mark vector integrally into rays expresses it as the sum of two
disjoint pair rays (a perfect matching of $\{1, 2, 3, 4\}$) plus unmarked
rays.

An immediate consequence is that any linear form $\psi$ vanishing on all pair
rays and all unmarked rays vanishes on \emph{every} triangle vector: summing
$\psi$ over the three-way split $t_1 + t_2 + t_3 + t_4 = q_1 + q_2 + q_3$
gives $\psi(t_1) + \psi(t_2) + \psi(t_3) + \psi(t_4) = 0$ for every choice of
the four triangle vectors, so $\psi(t_r)$ depends only on $r$; then the
two-way split $r_{ij} + r_{jk} + r_{ki} = w_1 + w_2$ gives
$2\psi(t_r) = 0$, hence $\psi(t_r) = 0$.

\paragraph{Step 2: Auxiliary $3$-colored graphs on $S_i$.}
Fix $i \in \{1, 2, 3, 4\}$, and define
\[
  d_i = \sum_{j=1}^4 X_j - 2 X_i.
\]
Because no $1$-mark ray exists, $d_i \ge 0$ on $C$ (every ray using $X_i$ uses
at least one other mark, giving $d_i \ge 0$). By duality and total
unimodularity, express $d_i$ as a nonnegative integral combination of
coordinates of $C$. Every coordinate used with positive coefficient vanishes
on every pair ray containing $i$ (since $d_i = 0$ on such pairs), so by the
mandatory property it must belong to some pair ray avoiding $i$. On any
triangle vector $w_1$ through $i$ obtained from the two-way split of a pair
ray avoiding $i$ together with two pair rays through $i$, we have
$d_i(w_1) = 1$, while that coordinate appears at least once in $w_1 + w_2$
and hence has value $1$ on at least one of $w_1, w_2$; thus its coefficient
in $d_i$ must be $1$. Let $S_i$ be the set of coordinates appearing in this
sum, so $d_i = \sum_{e \in S_i} e$.

Form a $3$-colored multigraph $G_i$ with vertex set $S_i$ as follows: every
pair ray on a pair $\{j, k\} \subset \{1, 2, 3, 4\} \setminus \{i\}$ has
$d_i = 2$, hence uses \emph{exactly two} coordinates of $S_i$ (by binarity);
join those two vertices in $G_i$ by an edge colored by the pair $\{j, k\}$
(keeping parallel edges of different colors, or identifying duplicate edges of
the same color). Note that each of the three colors appears in $G_i$.

We establish two structural properties of $G_i$:
\begin{enumerate}
\item \emph{$G_i$ is not bipartite.} If $G_i$ had a bipartition $A \sqcup B$,
  then the signed form $\psi = \sum_{e \in A} e - \sum_{e \in B} e$ would
  vanish on every pair ray avoiding $i$ (each edge joins $A$ to $B$), on every
  pair ray through $i$ (which vanishes on $S_i$), and on every unmarked ray
  (which vanishes on $S_i$ since $d_i = 0$). By Step~1, $\psi$ would vanish on
  every triangle vector through $i$, contradicting that on such a triangle
  vector $d_i = 1$, so exactly one coordinate of $S_i$ equals $1$ and
  $\psi = \pm 1$.
\item \emph{The union of any two color classes in $G_i$ is bipartite.} Any two
  pairs avoiding $i$ share a common mark $j \ne i$. Suppose those two colors
  formed an odd cycle $e_1, \dots, e_{2k+1}$ in $G_i$. Sum one realizing pair
  ray per edge of the cycle, obtaining $S_{\mathrm{cyc}} \in C \cap \Z^N$
  whose value on every vertex of the cycle is $2$ and on every other vertex of
  $S_i$ is $0$. Applying a two-way TU rounding to $S_{\mathrm{cyc}}/2$ yields
  an integral vector $w \in C \cap \Z^N$ with $e(w) = 1$ on every vertex of
  the odd cycle and $e(w) = 0$ on the rest of $S_i$, so $d_i(w) = 2k + 1$ is
  odd. On the other hand, every contributing ray has $X_i = 0$ and uses $j$
  (hence $d_j = 0$ on $S_{\mathrm{cyc}}$ and by nonnegativity $d_j(w) = 0$ as
  well). Since $X_i(w) = 0$ and $d_j(w) = 0$, subtracting
  $d_i - d_j = 2 X_j - 2 X_i$ gives $d_i(w) = 2 X_j(w)$, which is even, a
  contradiction.
\end{enumerate}

\paragraph{Step 3: $G_i$ is a $3$-colored triangle, yielding a contradiction.}
Choose a shortest odd cycle $C_{\mathrm{odd}}$ in $G_i$. By the mandatory
property (and because no coordinate of $S_i$ is used on any pair through $i$),
every vertex of $S_i$ can be assigned to a color $c \in \{1, 2, 3\}$ (one of
the three pairs avoiding $i$) such that \emph{every} edge of color $c$ is
incident to that vertex. By property~(2), all three colors must appear on
$C_{\mathrm{odd}}$. Since every edge of color $c$ touches every vertex
assigned to color $c$, all vertices of $S_i$ must lie on $C_{\mathrm{odd}}$
(otherwise no edge of its assigned color could lie on $C_{\mathrm{odd}}$), and
at most $2$ vertices can be assigned to any single color (an edge has only two
endpoints). Thus $|S_i| = |C_{\mathrm{odd}}| \le 6$, so the odd cycle has
length $3$ or $5$. Length $5$ is impossible: the assignment sizes across the
three colors would have to be $(2, 2, 1)$, so each of the first two colors
could contribute at most $1$ edge (the unique edge between its two assigned
vertices) and the third color at most $2$ edges (incident to its single
assigned vertex), giving at most $4$ edges on a $5$-cycle.

Therefore $|S_i| = 3$, and $G_i$ is a triangle whose three edges each carry a
unique color (by property~(2), no color can appear on two edges of the
triangle). For each $j \in \{1, 2, 3, 4\} \setminus \{i\}$, let $Z_{ij} \in S_i$
be the unique vertex incident to the two edges of $G_i$ whose colors contain
$j$. Then on every pair ray $r$, $Z_{ij}(r) = 1$ if the pair contains $j$ and
omits $i$, and $Z_{ij}(r) = 0$ otherwise. Consequently, on every four-unit-mark
vector $q$ (which splits into a perfect matching of two pair rays plus
unmarked rays), the matching pairs $i$ with $j$ if and only if neither pair
contains $j$ while omitting $i$, which is symmetric in $i$ and $j$; hence
$Z_{ij}(q) = Z_{ji}(q)$ on every four-unit-mark vector $q$.

Applying the three-way split of Step~1 shows that $Z_{ij} - Z_{ji}$ is
constant on triangle vectors for each fixed triangle. On any triangle
containing both $i$ and $j$ (say $\{i, j, k\}$), take a two-way split
$r_{ij} + r_{jk} + r_{ki} = w_1 + w_2$: here $Z_{ij}(r_{ij} + r_{jk} + r_{ki})
= 0 + 1 + 0 = 1$ and $Z_{ji}(r_{ij} + r_{jk} + r_{ki}) = 0 + 0 + 1 = 1$, so
$(Z_{ij} - Z_{ji})(w_1 + w_2) = 0$, forcing $Z_{ij}(w) = Z_{ji}(w)$ on every
triangle vector $w$ supported on $\{i, j, k\}$.

Finally, take any triangle vector $w$ supported on $\{1, 2, 3\}$ (obtained from
a two-way split of $r_{12} + r_{23} + r_{31}$). For each $i \in \{1, 2, 3\}$,
the coordinate $Z_{i4} \in S_i$ vanishes on all three rays
$r_{12}, r_{23}, r_{31}$ and hence vanishes on $w$; since $d_i(w) = 1$, the
remaining two coordinates of $S_i$ sum to $1$:
\[
  Z_{ij}(w) + Z_{ik}(w) = 1 \qquad (\{i, j, k\} = \{1, 2, 3\}).
\]
Because $Z_{ij}(w) = Z_{ji}(w) \in \{0, 1\}$ for all distinct
$i, j \in \{1, 2, 3\}$, summing the three equations gives
$2\bigl(Z_{12}(w) + Z_{23}(w) + Z_{31}(w)\bigr) = 3$, which is impossible for
integers.
\end{proof}

\subsection{No triple of neighbors of one mark (Proof of \texorpdfstring{\cref{lem:neighbors}}{Lemma 8.5})}\label{app:neighbors}

\begin{proof}[Proof of \cref{lem:neighbors}]
Suppose for contradiction that a mark $i$ has three neighbors $a, b, c$ and
a positive circuit $v$ has mark support $\{a, b, c\}$. Fix all marks outside
$\{i, a, b, c\}$ to zero, and define
\[
  H = s - 2X_i = X_a + X_b + X_c - X_i.
\]
Because there is no $1$-mark positive circuit, $H \ge 0$ on $C = V_{\ge 0}$
(on a ray with $X_i = 1$, $s \ge 2$ gives $H \ge 0$). The zero face
$\{y \in C : Hy = 0\}$ is generated by $0$-mark rays and pair rays on
$\{i, a\}, \{i, b\}, \{i, c\}$. Let $U$ be its coordinate support and project
$V$ away from $U$ to $V_1 = V|_{U^c}$.

We claim that $H$ descends to $V_1$ as a TU coordinate (meaning the appended
graph of $H$ on $V_1$ is TU). First project away only the unmarked coordinates
in $U$. In the remaining kernel of the projection onto $V_1$, the three
witnessing pair rays on $\{i, a\}, \{i, b\}, \{i, c\}$ span the entire
hyperplane $\{X_a + X_b + X_c - X_i = 0\}$ in the four mark coordinates.
Setting any three of those four marks to zero therefore gives a section on
which the fourth mark evaluates to $\pm H$, proving that appending $H$
preserves total unimodularity.

Every positive circuit $q_1$ of $V_1$ has $H(q_1) = 1$: lifting $q_1$ to a
positive circuit $q$ of $V$ (\cref{lem:tu-basics}(d)) gives $H(q) \in \{1, 2, 3\}$,
while the TU bound on $H$ as a single coordinate of the appended graph gives
$|H(q_1)| \le 1$. By duality and TU, $H$ is a nonnegative integral combination
of retained positions of $V_1$ (discarding forced zeros); since every positive
circuit of $V_1$ has $H = 1$, every used position has coefficient $1$ and
admits a unit lift in $V_1$. Call these used positions \emph{sites}.

The projection of $v$ has $H(v) = 3$, so it uses $3$ distinct sites
$S_1, S_2, S_3$. For each pair of these sites, say $\{S_1, S_2\}$, minimize
$X_i$ on the original cone $C$ subject to $S_1 = S_2 = 1$ and all other sites
$0$ (feasible by summing lifts of $S_1$ and $S_2$). By total unimodularity,
the minimum is an integer $m \ge 0$. We claim $m \le 1$: expressing the
minimum of $X_i$ by a TU dual lower bound in terms of the sites gives site
coefficients in $\{-1, 0, 1\}$, and adding $S_3 = 1$ admits the feasible
vector $v$ with $X_i v = 0$, so $m - 1 \le 0$.

If $m = 1$, let $w$ be an integral optimizer on $C$ with $S_1 w = S_2 w = 1$,
all other sites $0$, and $X_i w = 1$. Then $H(w) = 2$ and $X_i w = 1$, so
$s(w) = H(w) + 2 X_i w = 4$. Decomposing $w$ into positive circuits of $C$
(which have $s \in \{0, 2, 3\}$ since $1$-mark circuits are absent and
$|s| \le 3$), the only way to sum to $4$ is two $2$-mark circuits plus
unmarked circuits. Because $X_i w = 1$, one of those two $2$-mark circuits
uses $i$ (hence has $H = 0$ and vanishes on all sites) and can be subtracted
from $w$, leaving a vector with $S_1 = S_2 = 1$, all other sites $0$, and
$X_i = 0$, contradicting $m = 1$.

Therefore $m = 0$ for every pair of $\{S_1, S_2, S_3\}$: each pair is
realized by a positive circuit $r_{12}, r_{23}, r_{31}$ with $X_i = 0$ and
$s = H = 2$ (a pair circuit on $\{a, b, c\}$). By the integer decomposition
property of TU cones \cite{BaumTrotter} (or \cite[Theorem~19.1]{Schrijver}),
split $r_{12} + r_{23} + r_{31} = y + y'$ into two integral vectors
$y, y' \in C$ lying between $\lfloor \cdot \rfloor$ and $\lceil \cdot \rceil$
of $\frac12(r_{12} + r_{23} + r_{31})$ in every coordinate. Both $y$ and $y'$ have $S_1 = S_2 = S_3 = 1$, $X_i = 0$, and $s = 3$. Because
$s(y) = 3$ and no $1$-mark positive circuit exists, any integral positive
circuit decomposition of $y$ must consist of a single $3$-mark positive
circuit (whose entries are binary by total unimodularity) plus $0$-mark
circuits; the same holds for $y'$. Hence both $y$ and $y'$ have binary entries
on $\{a, b, c\}$ summing to $3$, forcing both to have mark support
$\{a, b, c\}$ and therefore forcing each of $a, b, c$ to occur twice across
the three pair circuits $r_{12}, r_{23}, r_{31}$. Thus all three pairs
$\{a, b\}, \{b, c\}, \{c, a\}$ are edges. Together with $i$, the four marks $\{i, a, b, c\}$ form a $K_4$ clique with no $1$-mark or
$4$-mark ray (since $|s| \le 3$), contradicting \cref{lem:clique}.
\end{proof}

\section{Deferred sign-ratio proofs for \texorpdfstring{\cref{sec:rep}}{Section 4}}\label{app:rep}

This appendix provides the coordinate-algebra proofs of \cref{lem:k4,lem:cancel}
from \cref{sub:rep-signs}, using the standing setup and notation introduced
there.

\subsection{Opposite sign ratios in a TU kernel (Proof of \texorpdfstring{\cref{lem:k4}}{Lemma 4.4})}\label{app:k4}

\begin{proof}[Proof of \cref{lem:k4}]
Let $T$ be a TU equation matrix for $\widehat W = \ker(T)$, and let
$\mathcal{M}$ be the regular oriented matroid of columns of $T$. Because
$q^{(1)}$ and $q^{(2)}$ are signed circuits of $\mathcal{M}$ with opposite
sign products on $\{a, b\}$, the elements $a$ and $b$ are not inseparable in
$\mathcal{M}$. By Keijsper, Pendavingh, and Schrijver~\cite{KPS}, two
elements of an oriented matroid are inseparable if and only if they are
inseparable in every $M(K_4)$- or $U_{2,4}$-minor containing them. Since
$\mathcal{M}$ is regular (hence binary, having no $U_{2,4}$-minor),
$\mathcal{M}$ admits an $M(K_4)$-minor $\mathcal{M} \setminus D / C$ in which
$a$ and $b$ are opposite edges (a matching of $K_4$). Replacing $C$ by a basis
of $C$ in $\mathcal{M} \setminus D$ and moving the remaining elements of $C$
into $D$ preserves the minor while making $C$ independent in
$\mathcal{M} \setminus D$.

Set all coordinates in $D$ to zero (without contracting $C$), obtaining the
coordinate restriction $\widehat W' = \ker(T \setminus D)$. Because the
columns of $C$ are linearly independent in $T \setminus D$, projecting
$\widehat W'$ away from $C$ is a linear isomorphism onto
$\ker((T \setminus D)/C)$, which has dimension $3$. Label the columns of $M(K_4)$ as $v_a, v_b, x, y, e_1, e_2$ so that
$\{x, v_b, e_1\}$ and $\{y, v_b, e_2\}$ are triangles and $\{v_a, v_b, x, y\}$
is a $4$-cycle. In the column basis $(x, y, v_b)$ of $(T \setminus D)/C$, total
unimodularity gives $e_1 = \sigma_1 x + \tau_1 v_b$,
$e_2 = \sigma_2 y + \tau_2 v_b$, and
$v_a = \alpha_1 x + \alpha_2 y + \alpha_3 v_b$ with all coefficients in
$\{\pm 1\}$. Negating columns $x, y, e_1, e_2$ (which only flips signs of
coordinates outside $\{a, b\}$), arrange that $v_a = \epsilon(x + y + v_b)$ for
$\epsilon \in \{\pm 1\}$ and $\sigma_1 = \sigma_2 = 1$. Evaluating the
$3 \times 3$ determinants of $(e_1, y, v_a)$ and $(x, e_2, v_a)$ in basis
$(x, y, v_b)$ gives $\epsilon(1 - \tau_1)$ and $\epsilon(1 - \tau_2)$, so total
unimodularity forces $\tau_1 = \tau_2 = 1$. Writing $a, b, c, u_1, u_2, u_3$
for the coordinates on columns $v_a, v_b, e_1, x, y, e_2$ in the quotient, the
linear dependence
$u_1 x + u_2 y + b v_b + c(x + v_b) + u_3(y + v_b) + \epsilon a(x + y + v_b) = 0$
solves to $u_1 = -(c + \epsilon a)$, $u_3 = -(c + \epsilon a + b)$, and
$u_2 = c + b$.
Replacing $c$ by $c' = c - a$ (equal to $-u_1$) if $\epsilon = -1$ puts the
four coordinates outside $\{a, b\}$ in the form
$\pm c, \pm(c + a), \pm(c + b), \pm(c + a + b)$.

Finally, in the coordinate basis $(a, b, c)$ of $\widehat W'$, the
parametrization matrix is a rank-$3$ TU matrix (\cref{lem:tu-basics}(a)) that
already contains six pairwise non-proportional rows ($a$, $b$, and the four
corner forms). By Heller's theorem~\cite{Heller} (a rank-$r$ TU matrix has at
most $\binom{r+1}{2}$ pairwise non-proportional nonzero rows; here
$\binom{4}{2} = 6$), every nonzero coordinate in $C$ is a signed copy of one
of these six forms.
\end{proof}

\subsection{Unambiguous sign ratio on a balanced set (Proof of \texorpdfstring{\cref{lem:cancel}}{Lemma 4.5})}\label{app:cancel}

\begin{proof}[Proof of \cref{lem:cancel}]
Suppose for contradiction that two base circuits $q^{(1)}, q^{(2)}$ supported
in $B$ satisfy $f_1(q^{(1)}) f_2(q^{(1)}) = 1$ and
$f_1(q^{(2)}) f_2(q^{(2)}) = -1$. Restrict the appended graph $\widehat V$ to
the ordinary positions in $B$ (setting all other ordinary positions to zero)
and project to the two exchange coordinates $a = f_1$ and $b = f_2$. The
resulting subspace $\widehat W$ is a TU kernel by \cref{lem:tu-basics}(b), and
$q^{(1)}, q^{(2)}$ remain circuits of $\widehat W$.

Apply \cref{lem:k4} to $\widehat W$ to obtain a $3$-dimensional restriction
parametrized by $(a, b, c)$, whose ordinary coordinates (after discarding
zeros and choosing signs) are copies of $a$, $b$, and the four corner forms
$c$, $c + a$, $c + b$, $c + a + b$ (with each corner occurring at least once).
Let $D_0 \subseteq B$ be the set of ordinary positions surviving in this
restriction.

\paragraph{Step 1: Evaluating all forms on the restriction.}
Consider the two vectors $(a, b, c) = (1, 1, -1)$ and $(1, -1, 0)$ in this
$3$-dimensional space. Each vanishes on two of the four corner forms and is
nonzero on the other two; because the four corner forms are pairwise linearly
independent in $(a, b, c)$ and setting two of them to zero cuts out a line,
both vectors are base circuits supported in $D_0 \subseteq B$. Each sees both
$a$ and $b$ ($m \ge 2$), so by \eqref{eq:marks} and balance both circuits
annihilate every other exchange form $f_j$ ($j \notin \{1, 2\}$) and, when
$p = 3$, also annihilate $G_3$.

The orthogonal complement of $\{(1, 1, -1), (1, -1, 0)\}$ in the $(a, b, c)$
space is spanned by $2c + a + b$. Since every $f_j$ ($j \notin \{1, 2\}$) and
$G_3$ is integral on $(a, b, c) \in \Z^3$, each is an integer multiple of
$2c + a + b$ on this restriction. However, the vector $(a, b, c) = (0, 0, 1)$ is a circuit of $\widehat V$
(setting $a = b = 0$ and all ordinary coordinates outside $D_0$ to zero cuts
out the $1$-dimensional line $\R(0, 0, 1)$ inside $\widehat V$), on which
$2c + a + b$ evaluates to $2$. Because every $f_j$ takes values in
$\{-1, 0, 1\}$ on circuits of $\widehat V$, every other exchange form $f_j$
must vanish identically on the restriction.

Now consider $(a, b, c) = (1, 0, 0)$, which vanishes on the corners $c$ and
$c + b$ (and on $b$), hence is a base circuit supported in $D_0 \subseteq B$
seeing \emph{exactly one} exchange form ($m = 1$). When $p = 2$, $m = 1$ is
impossible on a balanced set, immediately giving a contradiction. When
$p = 3$, \eqref{eq:marks} and balance require $|G_3(1, 0, 0)| = 3$, so on the
restriction
\[
  G_3 = \pm 3(2c + a + b).
\]

\paragraph{Step 2: Extending to the working component $L$ ($p = 3$).}
Project $L$ away from $D_0$, obtaining $L' = L|_{D_0^c}$. Since $D_0 \subseteq B$
is balanced, $\chi_{E'}$ vanishes on $\ker(L \to L') \cap \Z^{E'}$ and
descends to $L'$. Choose an integral section $\sigma : L' \to L$ by setting an ordinary
coordinate basis $B_0$ of $\ker(L \to L')$ to zero (\cref{lem:tu-basics}(b)).
Because any lift of $w \in L'$ with $D_0 = 0$ vanishes on $B_0$ and therefore
equals $\sigma(w)$, a vector $w \in L'$ lifts with $D_0 = 0$ if and only if
$\sigma(w)|_{D_0} = 0$. On each connected component $L'_1$ of $L'$, at least
one coordinate $e \in D_0$ does not vanish identically on $\sigma(L'_1)$
(otherwise $L'_1$ would split off from $L$ in the ordinary space,
contradicting connectivity of $L$). Applying the splitting rule of
\cref{lem:tu-basics}(e) to that linear form $w \mapsto (\sigma(w))_e$ on each
component shows that $L' \cap \Z^{D_0^c}$ is generated by circuits of $L'$
that admit \emph{no} lift to $L$ vanishing identically on $D_0$. We show that
every such circuit $q_0$ of $L'$ is neutral, contradicting that $L$ is a
working component.

Consider the $4$-dimensional subspace of $L$ lying over $\R q_0$,
parametrized by $(a, b, c, t)$ where $t$ is the scalar along $q_0$ and
$a = f_1$, $b = f_2$ are the actual exchange forms. Because the coordinates in
$D_0$ restrict at $t = 0$ to $a$, $b$, and the four corner forms and are
integral on the $4$-dimensional lattice parametrized by $(a, b, c, t)$, the
ordinary coordinates in $D_0$ (with the signs fixed above) take the form
\[
  a + \rho t, \qquad b + \sigma t, \qquad
  c + ia + jb + \lambda_{ij} t \quad (i, j \in \{0, 1\}),
\]
where the integer shifts $\rho, \sigma, \lambda_{ij}$ may depend on the copy.
For any choice of three ordinary coordinates whose $(a, b, c)$-parts are
linearly independent, setting those three coordinates to zero at $t = 1$ cuts
out a unique integral vector in the $4$-dimensional space whose projection to
$L'$ is $q_0$; because $q_0$ is a circuit of $L'$, this vector is a base
circuit of $L$ lifting $q_0$.

If any such lift has both $a \ne 0$ and $b \ne 0$ (so $m \ge 2$), then
\eqref{eq:marks} gives $G_3 = 0$ on that lift, so $q_0$ is neutral and we are
done. Assume therefore that \emph{every} such base-circuit lift has $a = 0$ or
$b = 0$. Pick one copy of each of the four corners $(i, j) \in \{0, 1\}^2$.
For any corner $(i, j)$, setting that corner and its two adjacent corners
$(1-i, j)$ and $(i, 1-j)$ to zero at $t = 1$ yields a lift with
$a = \pm(\lambda_{1-i,j} - \lambda_{ij})$ and
$b = \pm(\lambda_{i,1-j} - \lambda_{ij})$. Since $a = 0$ or $b = 0$, every
corner $\lambda_{ij}$ equals at least one of its two adjacent values. On a
$4$-cycle, this forces either all four values equal or two parallel equal
pairs; in either case
\[
  \lambda_{00} + \lambda_{11} = \lambda_{01} + \lambda_{10}.
\]
Because this identity holds for every choice of one copy per corner, all
copies at a fixed corner $(i, j)$ must have the same value $\lambda_{ij}$.
Shifting the integer parameters $(a, b, c)$ by integer multiples of $t$ to
\[
  A = a + (\lambda_{10} - \lambda_{00}) t, \qquad
  B = b + (\lambda_{01} - \lambda_{00}) t, \qquad
  C = c + \lambda_{00} t
\]
reduces all corner coordinates to $C$, $C + A$, $C + B$, $C + A + B$ (with no
$t$-term).

Because $q_0$ admits no lift with $D_0 = 0$, some surviving ordinary coordinate
in $D_0$ must now be $A + r t$ or $B + r t$ with $r \in \Z \setminus \{0\}$;
without loss of generality, suppose $A + r t$ occurs. At $t = 1$, solve the
two systems:
\begin{enumerate}
\item $A + r = 0$, $B = 0$, $C = 0$ (vanishing on $A + r t$, $C$, and $C + B$);
\item $A + r = 0$, $B = 0$, $C = r$ (vanishing on $A + r t$, $C + A$, and
  $C + A + B$).
\end{enumerate}
Both systems zero three ordinary coordinates whose $(a, b, c)$-parts are
linearly independent, so both define base circuits of $L$ lifting $q_0$. Their
difference is $(A, B, C, t) = (0, 0, r, 0)$, on which $G_3 = \pm 3(2c + a + b)$
evaluates to $\pm 6r$. Since $|G_3| \le 3$ on both circuits and $|6r| \ge 6$,
the two $G_3$-values must be $+3$ and $-3$ (with $|r| = 1$). Both are
multiples of $3$, so $q_0$ is neutral. This contradiction completes the proof.
\end{proof}

\section{Deferred local lift-geometry and cap-shifting proofs}\label{app:geom}

This appendix collects the technical determinant and basis-change proofs from
\cref{sec:linkage,sec:caps}: \cref{lem:border,lem:adjacent,lem:same}
(\cref{app:border,app:adjacent,app:same}) and \cref{clm:stars,clm:remove}
(\cref{app:stars,app:remove}).

\subsection{Bordered minors (Proof of \texorpdfstring{\cref{lem:border}}{Lemma 6.1})}\label{app:border}

\begin{proof}[Proof of \cref{lem:border}]
We analyze the cases $L_0 = \{0\}$ and $l = \dim L_0 > 0$ separately.

\emph{Case 1: $L_0 = \{0\}$.} Then $V$ is a vertex of the full indicator cone
fiber. Since $V$ is not optimal for $c$, there is a primitive descending
incident edge direction $-d$ at $V$, with $d \in \ker X$ and $cd > 0$. Every
zero position at $V$ has nonnegative change along $-d$, and every positive
position at $V$ starts at least at $1$ and changes by at most $1$ along $-d$
(since $-d$ is an inverse column of a TU basis), so $V - d \in K$. For each
tested site $i \in \{1, \dots, k\}$, some $i$-exclusive position $e_i$ must
satisfy $e_i d = 1$ (equivalently $e_i(-d) = -1$): otherwise every position
vanishing on $V - u_i$ (namely the zeros at $V$ and the $i$-exclusive
positions) would be nonnegative on $-d$, so $(V - u_i) - d$ would lie in the
deletion fiber with strictly lower cost, contradicting optimality of $V - u_i$.
Because $u_1, \dots, u_r, d$ are joint columns, evaluating the rows
$\{e_i : i \in J\} \cup \{f\}$ on the columns $\{u_i : i \in J\} \cup \{d\}$
gives the bordered matrix
\[
  \begin{pmatrix}
    I_{|J|} & \mathbf{1}\\
    (f u_i)_{i \in J} & f d
  \end{pmatrix},
\]
whose determinant is $f d - \sum_{i \in J} f u_i$. By the minor bound on
$M_0$, its magnitude is at most $1$, proving \eqref{eq:border}.

\emph{Case 2: $l = \dim L_0 > 0$.} We first observe that for \emph{any} choice
of omitted tested site $i \in \{1, \dots, k\}$, the deletion $V - u_i$ is
uniquely optimal for $c$ on its cone fiber, so on $L_0$ the feasible
directions at $V - u_i$ are cut out precisely by $e w \ge 0$ for all
$i$-exclusive positions $e$, and $cw > 0$ for every nonzero $w \in L_0$
satisfying those inequalities. By LP duality and genericity of $c$ (avoiding
inverse images of proper spans on $L_0^*$), $c|_{L_0}$ is a strictly positive
combination of $l$ $i$-exclusive positions $e^{(1)}, \dots, e^{(l)}$ whose
restrictions form a basis of $L_0^*$. Forming a row basis $B$ of $D$ from
$n - r - l$ linearly independent zero positions at $V$ defining $L_0$ together
with the $r$ sites and $e^{(1)}, \dots, e^{(l)}$, the columns of $B^{-1}$
corresponding to $e^{(1)}, \dots, e^{(l)}$ and the $r$ sites are precisely
\[
  d_1, \dots, d_l \in L_0, \qquad
  u_t \ \ (t \ne i), \qquad
  \widetilde u_i = u_i - \sum_{j=1}^l d_j,
\]
with $c d_j > 0$ for every $j = 1, \dots, l$. For each $j$ and each tested
site $t \in \{1, \dots, k\} \setminus \{i\}$, the same deletion test applied
to $(V - u_t) - d_j$ yields a $t$-exclusive position $e_{t,j}$ with
$e_{t,j} d_j = 1$. Hence the bordered determinant above proves
\eqref{eq:border} for every $d_j$ and every
$J \subseteq \{1, \dots, k\} \setminus \{i\}$, without yet using~(ii) or~(iii).

In particular, when $k \ge 4$, no position $f_0$ can hit all $k$ tested lifts:
applying \eqref{eq:border} to $d_1$ and any $3$-element subset
$J \subseteq \{1, \dots, k\} \setminus \{i\}$ would give $|f_0 d_1 - 3| \le 1$,
contradicting $|f_0 d_1| \le 1$. Thus under~(iii) with $k \ge 4$, the shared
position $f_0$ automatically misses some tested lift.

Now choose the omitted site $i \in \{1, \dots, k\}$ to lie outside the two
lifts sharing the centered hit $f_0$ in~(ii), or to be a tested lift missed
by the shared position $f_0$ in~(iii), and form $B$ and $d_1, \dots, d_l$ for
that choice of $i$. Applying \eqref{eq:border} to $f_0$ on the two shared
lifts $\{a, b\} \subseteq \{1, \dots, k\} \setminus \{i\}$ gives
$|f_0 d_j - 4/3| \le 1$ in~(ii) or $|f_0 d_j - 2| \le 1$ in~(iii). Since
$d_j \in \ker X$, $f_0 d_j$ is an integer (as $3P \equiv -H = 0$ on $\ker X$
for centered rows), and since $d_j$ is an inverse column, $|f_0 d_j| \le 1$.
Thus $f_0 d_j = 1$ for every $j = 1, \dots, l$. Evaluating $f_0$ on the
inverse column $\widetilde u_i$ gives
\[
  -1 \le f_0 \widetilde u_i = f_0 u_i - l.
\]
In~(ii) we have $f_0 u_i \le 2/3$, and in~(iii) we have $f_0 u_i = 0$; in both
cases $f_0 u_i < 1$, forcing $l = 1$. Set $d = d_1$ (the unique primitive
vector in the $1$-dimensional line $L_0$ with $cd > 0$, independent of the
valid choice of omitted site $i$); then $V - d \in K$ (since $d \in L_0$
vanishes on all zeros at $V$ and changes positive positions by at most $1$),
the vectors $\{u_t : t \ne i\} \cup \{u_i - d, d\}$ are joint columns of
$B^{-1}$, and $e^{(1)}$ together with $e_{t,1}$ ($t \ne i$) provide an
exclusive position reading $1$ on $d$ for every tested site. Finally, for any
$J \subseteq \{1, \dots, k\}$ containing $i$, form the bordered matrix on rows
$\{e_{t,1} : t \in J \setminus \{i\}\} \cup \{e^{(1)}, f\}$ and columns
$\{u_t : t \in J \setminus \{i\}\} \cup \{u_i, d_1\}$. Because
$u_i = \widetilde u_i + d_1$, subtracting the last column from the $u_i$-column
converts this to a minor of $M_0 B^{-1}$ without changing its determinant,
proving \eqref{eq:border} for all $J$.
\end{proof}

\subsection{Adjacent directions for a triple-sum certificate (Proof of \texorpdfstring{\cref{lem:adjacent}}{Lemma 6.6})}\label{app:adjacent}

\begin{proof}[Proof of \cref{lem:adjacent}]
For~(a), take a lift selection minimizing $\Phi$ on $\{p, z\}$ (refining by a
putative triple-sum certificate $\Psi$ before breaking ties generically when
ruling out a triple-sum certificate). For~(b), take the assumed simultaneous
minimizing lift selection on $\{p, y, z\}$. In either case, the sum of these
lifts is a vertex $V$ minimizing $\Phi$ on its indicator cone fiber (by
\cref{clm:fibers}). Relabeling the summands of $\Phi$, let $P_1, P_2$ be the
two hits on $u_p$ (by \cref{lem:masks}(c)), so $P_3$ misses $u_p$, while
$u_z$ misses all three of $P_1, P_2, P_3$ (since $z$ is $\Phi$-empty).

Consider the face cone $C_\Phi$ of feasible directions at $V$ that preserve
$\Phi$ (so $\Phi d = 0$). By \cref{lem:masks}(b)--(c), varying $u_p$ alone
gives a direction in $C_\Phi$ along which $P_1$ decreases. Decomposing
this direction into extreme rays gives a primitive ray $d$ with $P_1d < 0$.
On any such ray, $P_1d = -1$. If $P_2d = 1$, the rows $P_1, P_2$ on the
joint columns $u_p, d$ would give a $4/3$-minor. Thus $\Phi d = 0$ forces
the derivative triple $(-1, 0, 1)$ (type~1). Interchanging $P_1$ and $P_2$
gives type~2, $(0, -1, 1)$. Slicing $C_\Phi$ by setting
the sum of active inward position readings to $1$ yields a polytope on which
$P_2 = 0$ at any type-1 vertex while $P_2 < 0$ at every type-2 vertex. Moving
along a $P_2$-descending edge from a type-1 vertex gives an adjacent vertex
$b$ of type~2; thus there exist two adjacent extreme rays $a, b$ of $C_\Phi$
of types~1 and~2, respectively, spanning a $2$-face of the tangent cone at
$V$. In particular, $u_p, u_z, a, b$ are joint columns.

Let $Q$ be any centered row hitting both $u_p$ and $u_z$. We claim that
$(Qa, Qb)$ is either $(-1, 0)$ or $(0, -1)$. Since $Q$ hits $u_p$ alongside
$P_1$ and $P_2$, we cannot have $Qa = 1$ (a $4/3$-minor with $P_1$ on
$u_p, a$) or $Qb = 1$ (with $P_2$ on $u_p, b$). We cannot have
$(Qa, Qb) = (-1, -1)$, since evaluating rows $P_1, P_2, Q$ on columns
$u_z, a, b$ gives
\[
  \det \begin{pmatrix}
    -1/3 & -1 & 0\\
    -1/3 & 0 & -1\\
    2/3 & -1 & -1
  \end{pmatrix} = \frac{4}{3} > 1.
\]
We also cannot have $(Qa, Qb) = (0, 0)$, since evaluating rows $P_1, P_2, \Phi, Q$
(whose determinant equals that with $P_3$ in place of $\Phi$, hence has
magnitude at most $1$) on columns $u_p, u_z, a, b$ gives
\[
  \det \begin{pmatrix}
    2/3 & -1/3 & -1 & 0\\
    2/3 & -1/3 & 0 & -1\\
    1 & -1 & 0 & 0\\
    2/3 & 2/3 & 0 & 0
  \end{pmatrix} = \frac{4}{3} > 1.
\]
Hence $(Qa, Qb) \in \{(-1, 0), (0, -1)\}$.

For~(b), by \cref{lem:masks}(a) the two common hits $R_1, R_2$ of $\Psi$ on
$u_p$ and $u_z$ each have derivatives $(-1, 0)$ or $(0, -1)$ on $(a, b)$. The
third summand $R_3$ of $\Psi$ can increase by at most $1$ on $a$ and on $b$,
while $\Psi a, \Psi b \ge 0$ (by $\Psi$-minimality of $V$). Therefore one of
$R_1, R_2$ decreases on $a$ and the other decreases on $b$, and both $a$ and $b$
preserve $\Psi$ (with $R_3 a = R_3 b = 1$). Neither $a$ nor $b$ can be a
bounded edge of the three-site fiber: along $a$, the $z$-lift cannot move
(since $u_z$ misses the decreasing row $P_1$), and the $y$-lift cannot move
(since $u_y$ is $\Psi$-empty and hence misses the decreasing row of $\Psi$);
if $a$ moved only $u_p$, it would change the $\Psi$-mask of $u_p$ while
leaving $u_z$ fixed, contradicting \cref{lem:masks}(a) at the adjacent
$\Psi$-minimizing selection. Hence $a$ (and $b$) is an unbounded ray in $E$.
Since $y$ is $\Phi$-positive, \cref{lem:masks}(c) implies that $P_1$ hits
$u_y$ (and misses $u_z$), while the decreasing row of $\Psi$ hits $u_z$ (and
misses $u_y$). Finally, $a$ stays incident to the two-site vertex $u_y + u_z$
because the tangent cone of the $\{y, z\}$ fiber sits inside the three-site
tangent cone and contains $a$.

For~(a), because $P_1, P_2, P_3$ are all free, neither $a$ nor $b$ can be a
recession ray (since $P_1 a = -1$ and $P_2 b = -1$), so both $a$ and $b$ are
bounded edges. Every centered row hitting both $u_p$ and $u_z$ must decrease
on $a$ or $b$, which immediately rules out any universal hit on $\{p, z\}$
(hence any single-row or difference certificate). If $\Psi$ were a triple-sum
certificate for $\{p, z\}$, then $\Psi a,\Psi b \ge 0$ by our choice of
selection refining $\Phi$ by $\Psi$. At least two of the three summands
of $\Psi$ hit each lift, so one hits both. Choose $d \in \{a, b\}$ on
which this common hit decreases. Another summand must increase on $d$
and hence miss both lifts by the $4/3$-minor test. Thus both lifts have
exactly two hits and attain the unit minimum $1$ of $\Psi$. Neither
common hit can increase on $d$, so $\Psi d = 0$. The bounded
edge in direction $d$ cannot move $u_z$, which misses $P_1$ and $P_2$.
It therefore changes the $\Psi$-mask of $u_p$ alone, contradicting
\cref{lem:masks}(a) at the adjacent $\Psi$-minimizing selection.
Finally, if a position $d$
certified $\{p, z\}$, then $d u_p = d u_z = 1$ and $da, db \in \{0, -1\}$ (as
$d$ cannot exceed $1$ on the bounded edges $a, b$). Evaluating rows
$P_1, P_2, \Phi, d$ on columns $u_p, u_z, a, b$ yields a determinant of
magnitude
\[
  \Bigl|\det \begin{pmatrix}
    2/3 & -1/3 & -1 & 0\\
    2/3 & -1/3 & 0 & -1\\
    1 & -1 & 0 & 0\\
    1 & 1 & da & db
  \end{pmatrix}\Bigr|
  = \Bigl|2 + \frac{da + db}{3}\Bigr| \ge \frac{4}{3} > 1,
\]
ruling out a position certificate as well.
\end{proof}

\subsection{The same difference at two vertices (Proof of \texorpdfstring{\cref{lem:same}}{Lemma 6.8})}\label{app:same}

\begin{proof}[Proof of \cref{lem:same}]
Every site in $A$ has $g$-unit minimum at least $1$, hence exactly $1$ (since
$P - Q \le 1$ on every lift). No marked triple can lie inside $A$, since on a
height-$3$ ray we have $P \le 1$ and $Q \ge -1$, so $g \le 2 < 3$.

Suppose for contradiction that some site $z \notin A$ has $g$-unit minimum
$\ge 0$. First, $z$ must complete a marked triple with some pair $x, y \in A$:
otherwise $A \cup \{z\}$ is triple-free, hence supports no multisite ray by
\cref{lem:multi}, and \cref{lem:local} yields a unit cover retaining $A$ with
coefficient at least $0$ at $z$, contradicting either maximality of $A$ or
\cref{lem:anchor}(c). By \cref{lem:triple}(a), $P$ universally hits $z$.

\emph{Case 1: The $g$-unit minimum at $z$ is $0$.} Apply \cref{clm:shift} with
$d = a$ and $R_0 = T_0$ to shift the origin to $a/3$. In the new chart, $P$
and $Q$ become $-P$ and $-Q$, so the exact same unit cover now has
positive-bound form $(-Q) - (-P) = g$, and $g$ keeps the same unit minima at
all sites. Applying the first paragraph in the new chart shows that $-Q$
universally hits $z$ in the new chart.

Pick an old $g$-minimizing lift $u$ at $z$; since $Pu = 2/3$ and $gu = 0$, we
have $Qu = 2/3$. Because $P$ universally hits $z$ and $Pa = -1$,
\cref{lem:avoid} shows that all lifts at $z$ avoid $a$ and $u + \R_+ a$ is an
exposed edge of the unit fiber, so the image of $u$ modulo $\R a$ is a vertex
of the projected unit fiber. Moreover, every centered row $T$ with $Ta = 1$
must miss $u$ ($Tu = -1/3$, by the $4/3$-determinant with $P$ on $u, a$).
Consider the shifted vector $\widetilde u = u + a/3$: in the new chart it
satisfies every retained position (unchanged by $a$) and vanishes on every new
position $-T$ (since $T(u + a/3) = -1/3 + 1/3 = 0$, fixing the coordinate
along $a$ over the projected vertex), so $\widetilde u$ is a new lift at $z$.
Yet $(-Q)\widetilde u = -(2/3 - 1/3) = -1/3$, contradicting that $-Q$
universally hits $z$ in the new chart.

\emph{Case 2: The $g$-unit minimum at $z$ is $1$.} Project the old cone $K$
along $\R a$ (as in the first paragraph of \cref{clm:five}), retaining only
the positions vanishing on $a$ and slicing by setting one position positive on
$a$ to zero. By \cref{lem:avoid}(a), every lift of $x, y, z$ avoids $a$, so
the three sites retain their $g$-unit minima $1$ and universal hits under $P$,
while the projected height-$3$ ray on $\{x, y, z\}$ has $g \le 2$. Moreover,
$g$ is jointly TU with the retained positions: in any minor containing
row $g$, adjoin column $a$ and replace row $g$ by the two rows $P, Q$ (which
both read $-1$ on $a$); subtracting row $Q$ from row $P$ puts $0$ in column
$a$ and row $g$ in the remaining columns, so Laplace expansion on column $a$
shows the minor equals a minor of $M_0$ and hence has magnitude at most $1$.
At a generic refinement of $g$ in the projected cone, the three lifts $u_x, u_y, u_z$
fail to minimize on the triple fiber (since the projected marked ray costs at
most $2 < 3$), while every pair sum minimizes (since image rays lift to
original rays with the same site readings). Applying \cref{lem:border}(ii)
using the common hit $P$ yields $d$ with $|gd - 3| \le 1$ (from $J = \{x, y, z\}$),
contradicting $|gd| \le 1$.

Thus every site $z \notin A$ has $g$-unit minimum $-1$. Since any marked
triple $\{x, y, z\}$ with $x, y \in A$ would force $P$ to universally hit $z$
(giving $g$-unit minimum $\ge 0$ at $z$), no marked triple contains two sites
of $A$.
\end{proof}

\subsection{Graphs of pair traces (Proof of \texorpdfstring{\cref{clm:stars}}{Claim 7.D})}\label{app:stars}

\begin{proof}[Proof of \cref{clm:stars}]
We exclude three small induced configurations by checking $4 \times 4$ and
$5 \times 5$ determinants on joint columns. Write $\mathbf{J}$ (or
$\mathbf{J}_r$ for size $r \times r$) for the all-ones matrix; if a binary
matrix $M$ records hits ($1$) and misses ($0$), the actual matrix of centered
entries is $M - \frac13 \mathbf{J}$.

\emph{No triple induces a single edge.} Suppose $i, j, \ell$ has edge $j\ell$
and nonedges $ij, i\ell$. Let $R$ be a row hitting $u_i$ and $u_x$ and
missing $u_j, u_\ell$ (either the spoke $S_i$ when $k = 4$, or $P_{im}$ for a
neighbor $m \notin \{j, \ell\}$ of $i$ when $k \ge 5$). On columns
$u_i, u_j, u_\ell, u_x$, rows $P_{ij}, P_{i\ell}, P_{j\ell}, R$ have binary
hit matrix
\[
  \begin{pmatrix}
    1 & 1 & 0 & 0\\
    1 & 0 & 1 & 0\\
    0 & 1 & 1 & 1\\
    1 & 0 & 0 & 1
  \end{pmatrix}.
\]
Subtracting $\frac13 \mathbf{J}$ gives determinant of magnitude $4/3 > 1$ (subtracting
row~4 from rows~1--3 leaves $(0,1,0,-1)$, $(0,0,1,-1)$, $(-1,1,1,0)$, and
expanding yields magnitude $4/3$). Hence nonadjacency (together with equality)
is an equivalence relation, so $G$ is a complete multipartite graph.

\emph{No two parts of size $\ge 2$.} If $\{1, 2\}$ and $\{3, 4\}$ belonged to
two distinct non-singleton parts (so $12$ and $34$ are nonedges, while $13, 14, 23$
are edges), then on columns $u_1, u_2, u_3, u_4, u_x$, rows
$P_{12}, P_{13}, P_{14}, P_{23}, P_{34}$ have binary hit matrix
\[
  \begin{pmatrix}
    1 & 1 & 0 & 0 & 0\\
    1 & 0 & 1 & 0 & 1\\
    1 & 0 & 0 & 1 & 1\\
    0 & 1 & 1 & 0 & 1\\
    0 & 0 & 1 & 1 & 0
  \end{pmatrix},
\]
and subtracting $\frac13 \mathbf{J}$ again gives determinant magnitude $4/3 > 1$.
Thus $G$ has at most one part of size $\ge 2$ (all other parts are singletons).

\emph{No triangle disjoint from a spoke or edge.} If $i, j, \ell$ form a
triangle in $G$ and there is a fourth row $R$ hitting $u_x$ and missing all
three of $u_i, u_j, u_\ell$ (for $k = 4$, the spoke $S_m$ of the fourth vertex
$m$; for $k \ge 5$, an edge $P_{mr}$ disjoint from $\{i, j, \ell\}$), then on
$u_i, u_j, u_\ell, u_x$, rows $P_{ij}, P_{i\ell}, P_{j\ell}, R$ have binary
hit matrix
\[
  \begin{pmatrix}
    1 & 1 & 0 & 1\\
    1 & 0 & 1 & 1\\
    0 & 1 & 1 & 1\\
    0 & 0 & 0 & 1
  \end{pmatrix}.
\]
Subtracting row~4 from the first three leaves a $3 \times 3$ block of
determinant $2$ alongside $2/3$ in the corner, giving magnitude $4/3 > 1$.
For $k = 4$, this rules out any triangle, leaving only the empty graph (one
part of size $4$) or a full star (one singleton part and one part of size $3$).
For $k \ge 5$ without isolated vertices, if there were at least $3$ singleton
parts, picking two singletons and one vertex from the largest remaining part
(or a third singleton) leaves an edge disjoint from that triangle; hence there
are only $1$ or $2$ singleton parts, giving a full star or a double star.
\end{proof}

\subsection{Removing a marked triple (Proof of \texorpdfstring{\cref{clm:remove}}{Claim 7.E})}\label{app:remove}

\begin{proof}[Proof of \cref{clm:remove}]
Let $P$ be a free witness of one pair of $T$; by \cref{lem:triple}(a), $P$
universally hits all three sites of $T$. Refine the cost selecting
$(u_1, u_2, u_3, u_p)$ generically, and set $V = u_1 + u_2 + u_3 + u_p$.
Let $L_0$ be the kernel of the four sites and all positions vanishing at $V$.
Notice that $L_0 \ne \{0\}$: otherwise $u_1, u_2, u_3, u_p$ would be joint
columns, contradicting the spoke bound (\cref{clm:spokes}) applied to $P$
(which hits all three of $u_1, u_2, u_3$). Moreover, deleting any single site
of $T$ leaves a triple-free set on which the lift selection sum is uniquely
optimal. Applying \cref{lem:border}(ii) (with tested sites $T$, unmodified
lift $u_p$, and shared hit $P$) gives $\dim L_0 = 1$ and an integral vector
$d \in L_0$ with $Pd = 1$, satisfying \eqref{eq:border} for all subsets
$J \subseteq T$, with exclusive positions $D'_1, D'_2, D'_3$ (relative to
all four lifts) reading $1$ on $d$, and such that for every omitted site
$i \in \{1, 2, 3\}$ the vectors $\{u_t : t \ne i\} \cup \{u_i - d, d\}$ are
joint columns (since $P$ hits the remaining two tested sites).

By \eqref{eq:border} applied to each spoke $S_i$ on $\{i\}$ and on
$T \setminus \{i\}$, we have $|S_i d - 2/3| \le 1$ and $|S_i d + 2/3| \le 1$,
forcing $S_i d = 0$ for $i = 1, 2, 3$.

\paragraph{Step 1: Support disjointness and $d \in E$.}
For any position $b$, write $b_1, b_2, b_3, b_p \in \{0, 1\}$ and
$h = bd \in \{-1, 0, 1\}$ for its values on $u_1, u_2, u_3, u_p, d$. We claim
that for any permutation $(i, j, k)$ of $(1, 2, 3)$,
\begin{equation}\label{eq:remove-ineq}
  b_i + b_j + b_p - h \le 1, \qquad
  b_p + h - b_i \le 1, \qquad
  b_1 + b_2 + b_3 - h \le 1.
\end{equation}
The third inequality is \eqref{eq:border} with $J = T$. For the first, taking
$i$ as the omitted site in \cref{lem:border} makes $u_i - d, u_j, u_p, d$
joint columns. Because $D'_j d = 1$ and $D'_j u_i = 0$, we have
$D'_j(u_i - d) = -1$. Evaluating rows $S_k, D'_j, b$ on columns
$u_i - d, u_j, u_p$ and adding column~2 to column~1 gives
\[
  \det \begin{pmatrix}
    -1/3 & -1/3 & 2/3\\
    -1 & 1 & 0\\
    b_i - h & b_j & b_p
  \end{pmatrix}
  = \det \begin{pmatrix}
    -2/3 & -1/3 & 2/3\\
    0 & 1 & 0\\
    b_i + b_j - h & b_j & b_p
  \end{pmatrix}
  = -\frac{2}{3}\bigl(b_i + b_j + b_p - h\bigr).
\]
Since the determinant has magnitude at most $1$ and $b_i + b_j + b_p - h$ is
an integer, $|b_i + b_j + b_p - h| \le 1$, proving the first inequality of
\eqref{eq:remove-ineq}. For the second inequality, taking $k \ne i$ as the
omitted site in \cref{lem:border} makes $u_i, u_p, d$ joint columns;
evaluating rows $S_i, D'_i, b$ on $u_i, u_p, d$ gives
\[
  \det \begin{pmatrix}
    2/3 & 2/3 & 0\\
    1 & 0 & 1\\
    b_i & b_p & h
  \end{pmatrix}
  = -\frac{2}{3}\bigl(b_p + h - b_i\bigr),
\]
so $|b_p + h - b_i| \le 1$ by the same integrality argument.

Now inspect all values of $h \in \{-1, 0, 1\}$ using \eqref{eq:remove-ineq}:
\begin{itemize}
\item If $h = -1$, the first inequality gives $b_i + b_j + b_p \le 0$ for all
  $i, j$, forcing $b_1 = b_2 = b_3 = b_p = 0$; then $b$ vanishes at $V$,
  contradicting $d \in L_0$ (which requires $bd = 0$).
\item If $h = 0$, the first and third inequalities force at most one of
  $b_1, b_2, b_3, b_p$ to equal $1$.
\item If $h = 1$ and $b_p = 1$, the second inequality gives $b_i \ge 1$ for
  all $i = 1, 2, 3$, contradicting the third ($b_1 + b_2 + b_3 \le 2$). Thus
  $h = 1$ forces $b_p = 0$. At least one leaf bit must be $1$ (otherwise $b$
  vanishes at $V$, forcing $bd = 0$). Moreover, two leaf bits $b_i = b_j = 1$
  are impossible: taking $k$ as the omitted site so $u_i, u_j, u_p, d$ are
  joint columns, rows $S_i, S_j, D'_k, b$ on $u_i, u_j, u_p, d$ give
  \[
    \det \begin{pmatrix}
      2/3 & -1/3 & 2/3 & 0\\
      -1/3 & 2/3 & 2/3 & 0\\
      0 & 0 & 0 & 1\\
      1 & 1 & 0 & 1
    \end{pmatrix} = \frac{4}{3} > 1,
  \]
  found by expanding along row~3 and then subtracting row~2 from row~1.
  Hence $h = 1$ forces $b_p = 0$ and \emph{exactly one} leaf bit equal to $1$.
\end{itemize}
Therefore: the position supports of $u_1, u_2, u_3, u_p$ are pairwise
disjoint, $Dd \ge 0$, and $\supp(Dd)$ is contained in the union of the three
leaf supports. Since $d$ is primitive, lies in the $1$-dimensional line $L_0$
cut out by the sites and common zeros, and satisfies $Dd \ge 0$, $d$ generates
a ray of $E$.

\paragraph{Step 2: Persistence of spoke traces and free rows.}
Consider any generic path of costs on $\{1, 2, 3, p\}$. Because the four lift
supports are disjoint, at any single tie crossing along the path at most one
lift can move (every bounded move decreases some position, and parallel moves
share the same sense). Across a single-lift move, each spoke retains its required hits at $p$ and its
private leaf and cannot gain a second hit on $T$ by \cref{clm:gap}; Step~1
therefore reapplies at the new lift selection, preserving pairwise
disjointness of the four lift supports for the next crossing. By induction
across crossings, the private spoke traces persist at \emph{every} lift selection on $\{1, 2, 3, p\}$. Likewise, any
centered row hitting all three leaves at one selection hits them universally
(otherwise moving one lift would leave it hitting exactly two leaves,
contradicting \cref{clm:gap}). Consequently, every free centered row $R$ that
does \emph{not} universally hit all of $T$ misses at least one of $u_1, u_2, u_3$
at our selection; by \eqref{eq:border} on a missed lift ($|Rd + 1/3| \le 1$)
and freeness ($Rd \ge 0$), we get $Rd = 0$.

\paragraph{Step 3: Shifting the origin to $d/3$.}
Apply \cref{clm:shift} with $R_0 = P$ to shift the origin to $d/3$. By
\cref{clm:shift}, the sites, $W_*$, and $\Pi$ are unchanged, and every free
centered row $R$ not universally hitting all of $T$ (hence having $Rd = 0$)
remains free with the exact same set of universally hit sites. Moreover, for
any old lift $u$ at any site, the shifted vector $\widetilde u = u - \frac23 d$
belongs to the new unit fiber at that site: every retained position vanishes
on $d$ (keeping its value on $u$), and every new tight position $-R$ (from an
old centered row with $Rd = 1$) satisfies
$-R \widetilde u = \frac23 - Ru \ge 0$.

Finally, express $P$ using the dual representation of \cref{sub:projection} at
the pair $\{1, 2\} \subset T$:
\[
  P = \beta X + \sum_{b' \in B_P} b',
\]
where $\beta_1 = \beta_2 = 2/3$, $\beta_3 = -1/3$, and $B_P$ is a set of
positions. Evaluating on $d \in E$ gives $\sum_{b' \in B_P} b' d = Pd = 1$.
Since $Dd \ge 0$, \emph{exactly one} summand $b_* \in B_P$ has $b_* d = 1$.
Because $P = 2/3$ on $u_1$ and $u_2$ while $\beta X = 2/3$ there, every
summand of $B_P$ vanishes on $u_1$ and $u_2$; by Step~1, $b_* d = 1$ forces
$b_* u_3 = 1$. In the new chart at $d/3$, $-b_*$ is now the unique centered
row in the same projected cancellation (since $P$ became a tight position $-P$,
and all other $b' \in B_P$ stay tight positions), so $-b_*$ is a free centered
row universally hitting $\{1, 2\}$. Yet at $\widetilde u_3 = u_3 - \frac23 d$
we have $(-b_*)\widetilde u_3 = -(1 - 2/3) = -1/3$, so $-b_*$ does not
universally hit site $3$. By \cref{lem:triple}(a), $T$ is now unmarked.
\end{proof}

\clearpage
\section{Formal verification in Lean}\label{app:lean}

\paragraph{Model of computation.}
We use the arithmetic model of \cite[Appendix~J]{Companion}.
The formal statement of \cref{thm:main} fixes a single program and two
natural numbers $d,e$ before the dimensions and the data are given.
The program receives $A$, $b$, and the numerators and positive denominators
of the entries of $c$. It receives neither the rank of $A$ nor the constant
$R$ of \cref{thm:mass}. If the rank-order minors of $A$ have absolute value
at most $3$, the program makes no oracle calls. Its arithmetic cost is at
most $(m+n+2)^d$, and the width of every register is at most
$(m+n+L+2)^e$, where $L$ is the largest input register width.
In the same run it reports infeasibility, returns an optimal integer point,
or returns an integer feasible point and an integral improving recession
direction. The file \texttt{challenge-trimodular.lean} spells out these
requirements and checks that they agree by definition with the proposition
\texttt{Trimodular}.

\paragraph{Formal statements.}
The Lean~4 project is in \texttt{lean/trimodular/} at
\url{https://github.com/JonathanBodine/group-optimization}.
\Cref{tab:lean} lists the proposition corresponding to each theorem,
proposition, and corollary. The names are relative to the namespace
\texttt{GroupOptimization.TrimodularIP}, and the files are in
\texttt{TrimodularChallenges/}. These files state the results independently
of their proofs. For example, \texttt{TrimodularIP/Main.lean} proves
\texttt{trimodular} of type \texttt{Trimodular}.

\begin{table}[!ht]
\centering
\caption{Lean statements of the theorems, propositions, and corollaries.}\label{tab:lean}
\smallskip
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean proposition & Statement file\\
\midrule
Theorem~\ref{thm:main} & \texttt{Trimodular} & \texttt{Main.lean}\\
Theorem~\ref{thm:rep} & \texttt{RepresentingCongruence} & \texttt{Representative.lean}\\
Theorem~\ref{thm:mass} & \texttt{ChargedRayWeight} & \texttt{Weight.lean}\\
Proposition~\ref{prop:unit} & \texttt{ShortUnitReduction} & \texttt{Reduction.lean}\\
Theorem~\ref{thm:decision} & \texttt{UnitBox.BinarySolver} & \texttt{UnitProgram.lean}\\
Proposition~\ref{prop:rep-from-split} & \texttt{SignedSupportRepresentative} & \texttt{SignedSupport.lean}\\
Proposition~\ref{prop:coloring-switch} & \texttt{ColorFormErrors} & \texttt{Recoloring.lean}\\
Theorem~\ref{thm:integral} & \texttt{IntegralDecompositions} & \texttt{Mass.lean}\\
Corollary~\ref{lem:thin} & \texttt{NearMinimizingPositions} & \texttt{Thin.lean}\\
Theorem~\ref{thm:linked} & \texttt{CompleteLinkage} & \texttt{Linkage.lean}\\
Theorem~\ref{thm:cap} & \texttt{ExclusionOfCompleteLinkage} & \texttt{Linkage.lean}\\
Corollary~\ref{cor:neighbors} & \texttt{CheapPairNeighborhoods} & \texttt{Marks.lean}\\
Theorem~\ref{thm:negative} & \texttt{NegativeGains} & \texttt{Gains.lean}\\
Theorem~\ref{thm:positive} & \texttt{PositiveGains} & \texttt{Gains.lean}\\
Corollary~\ref{lem:tangent} & \texttt{RoundingPrices} & \texttt{Tangent.lean}\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\paragraph{Checking the proofs.}
The file \texttt{STATEMENTS.md} links each of the 57 numbered results and
15 lettered claims to its Lean proposition and proof. The Lean comparator
checked all 72 proofs against the corresponding statements. The only axioms
used are \texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}.
To limit memory use, the full check splits ten private proofs from
\cite{Companion} into smaller cases without changing the public statements.
The project README gives instructions for repeating the checks.
\clearpage

\section*{Use of AI}
The results and proofs in this paper were derived together with the help of AI agents, which also drafted
the manuscript. The authors directed the work and take full responsibility for its content. All
numbered results are formally verified in Lean 4; see \url{https://github.com/JonathanBodine/group-optimization}.

\emph{Remark:} After initially posting these results on Hexagon (in their currently heavily AI assisted form) to be available to the community, the authors are planning to spend significant time improving exposition, and looking for ways to simplify the mathematics and algorithms for future updates to the manuscript. With the current rapid pace of advances in complexity and algorithms, the authors felt compelled to release this earlier version on Hexagon.

\begingroup
\small\raggedright
\printbibliography

@inproceedings{AWZ,
  author = {Artmann, Stephan and Weismantel, Robert and Zenklusen, Rico},
  title = {A strongly polynomial algorithm for bimodular integer linear programming},
  booktitle = {Proceedings of the 49th Annual ACM SIGACT Symposium on Theory of Computing},
  publisher = {ACM}, year = {2017}, pages = {1206--1219},
  doi = {10.1145/3055399.3055473},
  note = {\href{https://doi.org/10.1145/3055399.3055473}{doi:10.1145/3055399.3055473}}
}

@book{Shevchenko,
  author = {Shevchenko, V. N.},
  title = {Qualitative Topics in Integer Linear Programming},
  series = {Translations of Mathematical Monographs},
  volume = {156},
  publisher = {American Mathematical Society},
  address = {Providence, RI}, year = {1997},
  doi = {10.1090/mmono/156},
  note = {Translated from the Russian by H. H. McFaden. \href{https://doi.org/10.1090/mmono/156}{doi:10.1090/mmono/156}}
}

@phdthesis{Artmann,
  author = {Artmann, Stephan},
  title = {Optimization of bimodular integer programs and feasibility for three-modular base block {IPs}},
  school = {ETH Z{\"u}rich}, year = {2020}, type = {Dissertation No. 26683},
  doi = {10.3929/ethz-b-000420070},
  note = {\href{https://doi.org/10.3929/ethz-b-000420070}{doi:10.3929/ethz-b-000420070}}
}

@article{NSZ,
  author = {N{\"a}gele, Martin and Santiago, Richard and Zenklusen, Rico},
  title = {Congruency-constrained {TU} problems beyond the bimodular case},
  journal = {Mathematics of Operations Research},
  volume = {49}, number = {3}, year = {2024}, pages = {1303--1348},
  doi = {10.1287/moor.2023.1381},
  note = {\href{https://doi.org/10.1287/moor.2023.1381}{doi:10.1287/moor.2023.1381}}
}

@misc{Companion,
  author = {Bodine, Jonathan and Kerger, Phillip},
  title = {Strongly polynomial algorithms for integer programming beyond total unimodularity},
  year = {2026},
  note = {Companion paper, \href{https://hexagonmath.org/2612.04119v1}{Hexagon 2612.04119v1}}
}

@misc{CompanionSFM,
  author = {Bodine, Jonathan and Kerger, Phillip},
  title = {Submodular minimization under congruence constraints for every fixed modulus},
  year = {2026},
  note = {Companion paper, \href{https://hexagonmath.org/2612.04099v1}{Hexagon 2612.04099v1}}
}

@article{FT,
  author = {Frank, Andr{\'a}s and Tardos, {\'E}va},
  title = {An application of simultaneous {D}iophantine approximation in combinatorial optimization},
  journal = {Combinatorica},
  volume = {7}, year = {1987}, pages = {49--65},
  doi = {10.1007/BF02579200},
  note = {\href{https://doi.org/10.1007/BF02579200}{doi:10.1007/BF02579200}}
}

@book{GLS,
  author = {Gr{\"o}tschel, Martin and Lov{\'a}sz, L{\'a}szl{\'o} and Schrijver, Alexander},
  title = {Geometric Algorithms and Combinatorial Optimization},
  edition = {Second corrected}, publisher = {Springer}, address = {Berlin},
  year = {1993}, series = {Algorithms and Combinatorics}, volume = {2},
  doi = {10.1007/978-3-642-78240-4},
  note = {\href{https://doi.org/10.1007/978-3-642-78240-4}{doi:10.1007/978-3-642-78240-4}}
}

@article{CGST,
  author = {Cook, William and Gerards, A. M. H. and Schrijver, Alexander and Tardos, {\'E}va},
  title = {Sensitivity theorems in integer linear programming},
  journal = {Mathematical Programming}, year = {1986}, volume = {34},
  number = {3}, pages = {251--264}, doi = {10.1007/BF01582230},
  note = {\href{https://doi.org/10.1007/BF01582230}{doi:10.1007/BF01582230}}
}

@article{FJWY,
  author = {Fiorini, Samuel and Joret, Gwena{\"e}l and Weltge, Stefan and Yuditsky, Yelena},
  title = {Integer programs with bounded subdeterminants and two nonzeros per row},
  journal = {Journal of the ACM}, volume = {72}, number = {1}, year = {2025},
  pages = {3:1--3:50}, doi = {10.1145/3695985},
  note = {\href{https://doi.org/10.1145/3695985}{doi:10.1145/3695985}}
}

@article{Aprile,
  author = {Aprile, Manuel and Fiorini, Samuel and Joret, Gwena{\"e}l and
    Kober, Stefan and Seweryn, Micha{\l} and Weltge, Stefan and Yuditsky, Yelena},
  title = {Integer programs with nearly totally unimodular matrices:
    The cographic case},
  journal = {Mathematics of Operations Research},
  year = {2026}, doi = {10.1287/moor.2024.0830},
  note = {\href{https://doi.org/10.1287/moor.2024.0830}{doi:10.1287/moor.2024.0830}}
}

@article{Alon1996,
  author = {Alon, Noga},
  title = {Independence numbers of locally sparse graphs and a {R}amsey type problem},
  journal = {Random Structures \& Algorithms},
  volume = {9}, number = {3}, year = {1996}, pages = {271--278},
  doi = {10.1002/(SICI)1098-2418(199610)9:3<271::AID-RSA1>3.0.CO;2-U},
  note = {\href{https://doi.org/10.1002/(SICI)1098-2418(199610)9:3<271::AID-RSA1>3.0.CO;2-U}{doi:10.1002/(SICI)1098-2418(199610)9:3<271::AID-RSA1>3.0.CO;2-U}}
}

@incollection{BaumTrotter,
  author = {Baum, Steven P. and Trotter, Jr., Leslie E.},
  title = {Integer rounding and polyhedral decomposition for totally unimodular systems},
  booktitle = {Optimization and Operations Research},
  editor = {Henn, Rudolf and Korte, Bernhard and Oettli, Werner},
  series = {Lecture Notes in Economics and Mathematical Systems},
  volume = {157}, publisher = {Springer}, address = {Berlin},
  year = {1978}, pages = {15--23},
  doi = {10.1007/978-3-642-95322-4_2},
  note = {\href{https://doi.org/10.1007/978-3-642-95322-4_2}{doi:10.1007/978-3-642-95322-4\_2}}
}

@article{Camion,
  author = {Camion, Paul},
  title = {Characterization of totally unimodular matrices},
  journal = {Proceedings of the American Mathematical Society},
  volume = {16}, year = {1965}, pages = {1068--1073},
  doi = {10.1090/S0002-9939-1965-0180568-2},
  note = {\href{https://doi.org/10.1090/S0002-9939-1965-0180568-2}{doi:10.1090/S0002-9939-1965-0180568-2}}
}

@article{Heller,
  author = {Heller, Isidore},
  title = {On linear systems with integral valued solutions},
  journal = {Pacific Journal of Mathematics},
  volume = {7}, number = {3}, year = {1957}, pages = {1351--1364},
  doi = {10.2140/pjm.1957.7.1351},
  note = {\href{https://doi.org/10.2140/pjm.1957.7.1351}{doi:10.2140/pjm.1957.7.1351}}
}

@article{KPS,
  author = {Keijsper, Judith C. M. and Pendavingh, Rudi A. and Schrijver, Alexander},
  title = {Adjacency, inseparability, and base orderability in matroids},
  journal = {European Journal of Combinatorics},
  volume = {21}, number = {4}, year = {2000}, pages = {487--502},
  doi = {10.1006/eujc.1999.0355},
  note = {\href{https://doi.org/10.1006/eujc.1999.0355}{doi:10.1006/eujc.1999.0355}}
}

@book{Oxley,
  author = {Oxley, James},
  title = {Matroid Theory},
  edition = {Second},
  series = {Oxford Graduate Texts in Mathematics},
  volume = {21},
  publisher = {Oxford University Press},
  address = {Oxford},
  year = {2011}
}

@incollection{Rockafellar,
  author = {Rockafellar, R. Tyrrell},
  title = {The elementary vectors of a subspace of {$\mathbb{R}^N$}},
  booktitle = {Combinatorial Mathematics and its Applications},
  editor = {Bose, Raj C. and Dowling, Thomas A.},
  publisher = {University of North Carolina Press},
  address = {Chapel Hill},
  year = {1969}, pages = {104--127}
}

@book{Schrijver,
  author = {Schrijver, Alexander},
  title = {Theory of Linear and Integer Programming},
  publisher = {John Wiley \& Sons},
  address = {Chichester},
  year = {1986}
}
\endgroup
\end{document}